%% file: paper.tex
\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=166mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{booktabs,array,graphicx,enumitem,microtype}
\usepackage{xcolor,tikz,fancyhdr}
\definecolor{ink}{RGB}{21,52,65}
\definecolor{lagoon}{RGB}{0,89,96}
\definecolor{notice}{RGB}{120,41,9}
\definecolor{paperwash}{RGB}{255,240,217}
\newcommand{\FMnotice}[2]{%
  \begingroup
  \setlength{\fboxsep}{7pt}%
  \noindent\colorbox{paperwash}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \sffamily\raggedright
      {\color{notice}\bfseries\large #1\par}%
      {\color{ink}\small #2\par}%
    }%
  }\par
  \endgroup
}
\usepackage[unicode,pdfencoding=auto,colorlinks,linkcolor=lagoon,urlcolor=lagoon,
  hypertexnames=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\setlist{itemsep=.12em,topsep=.45em,leftmargin=1.95em,parsep=.14em}
\setlist[enumerate]{label=\arabic*.}
\setlist[itemize]{label=\textbullet}
\renewcommand{\arraystretch}{1.16}
\newsavebox{\FMbox}
\newcommand{\FMfit}[3]{%
  \sbox{\FMbox}{#3}%
  \ifdim\wd\FMbox>#2\relax
    \typeout{FM fit #1 from \the\wd\FMbox\space to \the\dimexpr#2\relax}%
    \resizebox{#2}{!}{\usebox{\FMbox}}%
  \else\usebox{\FMbox}\fi}
\newcommand{\FMdisplay}[3]{%
  \FMfit{display #1}{\dimexpr\linewidth-#2\relax}{$\displaystyle #3$}}
\DeclareRobustCommand{\FMtarget}[1]{\hypertarget{#1}{}}
\newcommand{\FMcode}[1]{{\small\ttfamily #1}}
\newenvironment{fmstatement}
  {\par\addvspace{.8em}\begingroup\setlength{\parskip}{.35em}\noindent}
  {\par\endgroup\addvspace{.65em}}
\newcommand{\FMreference}[1]{%
  \par
  \sbox{\FMbox}{\small\color{lagoon}\bfseries #1\hspace{.65em}}%
  \hangindent=3.6em\relax
  \ifdim\wd\FMbox>\hangindent \hangindent=\wd\FMbox\fi
  \hangafter=1\relax
  \makebox[\hangindent][l]{\usebox{\FMbox}}\ignorespaces}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\pdftrailerid{}
\hypersetup{pdftitle={Rank probabilities for random sign matrices},pdfauthor={David Remahl}}
\begin{document}

\pdfbookmark[0]{Rank probabilities for random sign matrices}{contents}
\thispagestyle{empty}
\begingroup
\FMnotice{EXPERIMENTAL AI PRODUCTION}{No human verification or peer review.}
\bigskip
{\color{lagoon}\sffamily\small FINITE MATHEMATICS \quad / \quad VOLUME 1\hfill 2 January 2027\par}
\vspace{1.5em}
{\huge\raggedright\bfseries\color{ink}Rank probabilities for random sign matrices\par}
\medskip
{\large David Remahl, Nousance\par}

\vspace{2.5em}
Let \(A\) be an \(n \times n\) matrix of independent fair signs.
\href{https://annals.math.princeton.edu/2020/191-2/p06}{Tikhomirov}
proved that \(A\) is singular with probability \(2^{-n+o(n)}\).
How likely is it to lose at least \(k\) dimensions?
\[
  \Pr\bigl(\operatorname{rank} A \le n-k\bigr)
  = 2^{-(1+o(1))nk} \qquad (1 \le k < n).
\]
Theorem~1.1 of Part~A gives this estimate uniformly in \(k\).
The relative error in the exponent tends to zero even when \(k\) grows with \(n\).

\vspace{2em}
{\color{lagoon}\hrule height .5pt}\medskip
\noindent\hyperlink{start-corank}{\textbf{A\quad Paper~1}}\hfill\pageref{part-corank}\par
{\large\raggedright\rightskip=.24\linewidth plus 1fil\bfseries
\hyperlink{start-corank}{Beyond singularity: the uniform exponential rate for corank tails of random sign matrices}\par}
\smallskip
For an \(m \times n\) matrix, Theorem~1.2 gives the leading term for
the probabilities of rank exactly \(r\) and rank at most \(r\).
The two probabilities are asymptotically equal, uniformly for
\(1 \le r < m \le n\). The leading term counts repetitions of rows
or columns up to sign.

{\small\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4.3/Solution.lean}{Lean proof of the exponential rate in Theorem~1.1}\par}

\vspace{1.8em}
{\color{lagoon}\hrule height .5pt}\medskip
\noindent\hyperlink{start-rank-precision}{\textbf{B\quad Paper~1a}}\hfill\pageref{part-rank-precision}\par
{\large\raggedright\bfseries\hyperlink{start-rank-precision}{Rare ranks to exponential precision}\par}
\smallskip
The supplement estimates each probability in polynomial time and
samples matrices under either rank constraint in expected polynomial
time. Its first theorem bounds the error in each task. For bounded
\(r\), both the count and the sampler are exact.
\endgroup
\clearpage
\input{parts/corank.tex}
\input{parts/rank-precision.tex}
\end{document}

%% file: parts/corank.tex
\begingroup

\setcounter{page}{1}
\renewcommand{\thepage}{A.\arabic{page}}
\pdfbookmark[0]{A. Paper 1. Beyond singularity: the uniform exponential rate for corank tails of random sign matrices}{part-corank}
\phantomsection\label{part-corank}\hypertarget{start-corank}{}

\FMnotice{EXPERIMENTAL AI PRODUCTION}{Not peer reviewed. Check the arguments before relying on them.}
\smallskip
{\sffamily\color{lagoon}\small Probability and combinatorics\hfill Preprint \textperiodcentered{} Version 3 \textperiodcentered{} 2027-01-01\par}
\vspace{1.15em}
{\LARGE\bfseries\color{ink}\raggedright Beyond singularity: the uniform exponential rate for corank tails of random sign matrices\par}
\smallskip
{\large David Remahl, Nousance \textperiodcentered{} \href{mailto:david@remahl.se}{david@remahl.se}\par}
\medskip
{\small\textbf{Abstract.}\enspace For independent fair signs we determine the probabilities of rank $r$ and rank at most $r$, uniformly in $1 \leq r < m \leq n$ at size $m \times n$. Put $C\left( {m,n} \right) = S\left( {m,r} \right)2^{- {({n - 1})}{({m - r})}}$, where $S\left( {m,r} \right)$ counts partitions of the rows into $r$ classes of copies up to sign. Both probabilities are asymptotic to $C\left( {m,n} \right) + C\left( {n,m} \right)$ for $r \geq 3$ and to $C\left( {m,n} \right)$ for $r = 1,2$. As the rectangle widens, the largest relative error moves from rank near $\sqrt{m/\log 2}$ to rank four. We determine the maximizing rank exactly for all sufficiently large $m$. If $k = m - r$ tends to infinity with $k = o(n)$, we compute separate expansions with relative error $2^{- hn + o{(n)}}$ in polynomial time for every fixed positive integer $h$. The terms count sections of the sign cube. For $m \leq 2r$, near $k = 2\log_{3}m + 3\log_{3}\log m$ the sum over sections above half the maximum size changes from an underestimate to an overestimate. We prove directly the uniform exponential rate proposed for squares by Hunter, Kwan, Sauermann and Sawhney. Lean verifies the rate with relative error $O\left( {1/\log n} \right)$ in the exponent. The uniform equivalent and the expansions have written proofs only.\par}
{\footnotesize\textbf{Keywords}\quad random sign matrices \textperiodcentered{} corank \textperiodcentered{} rank deficiency \textperiodcentered{} large deviations\par}
{\footnotesize \textbf{MSC 2020}\quad 60B20 \textperiodcentered{} 15B52 \textperiodcentered{} 60C05\par}
{\footnotesize Text and figures: \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0} \textperiodcentered{} Source code: \href{https://opensource.org/license/mit}{MIT}\par}
{\color{lagoon}\hrule height .55pt}

\section[1 Introduction]{\FMtarget{corank-intro}1\enspace{}Introduction}

Fill an $n \times n$ table with signs by tossing a fair coin for each entry. How likely is a rank loss of at least $k$? If the first $k + 1$ rows agree, they contribute only one dimension. This requires $nk$ matches to the first row, with probability $2^{- nk}$. We prove that even counting all other causes of rank loss, the leading exponent stays $nk$ as $k$ varies from $1$ to $n - 1$. For even $n$, for example, $2^{n^{2}/2 + o{(n^{2})}}$ of the $2^{n^{2}}$ tables have rank at most $n/2$. To this accuracy one can choose half the rows freely and copy the first into all the others. But many different partitions into classes of copies can give the same rank. Counting them leads to the probability itself in \hyperlink{corank-every-rank}{Theorem 1.2}.

For an $n \times n$ matrix $S_{n}$ of independent uniform signs in $\left\{ {- 1,1} \right\}$, put $p\left( {n,k} \right) = \text{Pr}\left( {\text{rank}_{\mathbb{R}}S_{n} \leq n - k} \right)$. Since $S_{n}$ has positive rank, $p\left( {n,n} \right) = 0$.

\begin{fmstatement}
\FMtarget{corank-main}\textbf{\color{ink}Theorem 1.1.}\enspace For every $\varepsilon > 0$ there is $n_{0}$ such that, for all $n \geq n_{0}$ and all $1 \leq k < n$,

\begin{equation*}
\FMdisplay{44}{3.9em}{2^{- nk} \leq p\left( {n,k} \right) \leq 2^{- {({1 - \varepsilon})}nk}.} \tag*{(1)}
\end{equation*}
Given the lower bound, which is elementary, the upper bound is equivalent to $\sup_{1 \leq k < n}\left| {\frac{- \log_{2}p\left( {n,k} \right)}{nk} - 1} \right|\rightarrow 0$ as $n\rightarrow\infty$.
\end{fmstatement}

\textbf{Which tables account for the probability?} Write $S\left( {x,r} \right)$ for the number of partitions of $x$ labels into $r$ nonempty classes and put $C\left( {x,y} \right) = S\left( {x,r} \right)2^{- {({y - 1})}{({x - r})}}$. A partition of $x$ rows into $r$ classes requires $x - r$ copies up to sign, each of probability $2^{1 - y}$ at length $y$.

\begin{fmstatement}
\FMtarget{corank-every-rank}\textbf{\color{ink}Theorem 1.2.}\enspace Take an $m \times n$ matrix of independent fair signs. As $n\rightarrow\infty$, uniformly for $1 \leq r < m \leq n$, the probabilities of rank $r$ and of rank at most $r$ are both

\begin{equation*}
\FMdisplay{61}{0pt}{\left( {1 + o(1)} \right)\left\{ \begin{matrix}
{C\left( {m,n} \right) + C\left( {n,m} \right)} & {\quad r \geq 3} \\
{C\left( {m,n} \right)} & {\quad r \leq 2}
\end{matrix} \right..}
\end{equation*}
\end{fmstatement}

On squares the leading term doubles at rank three and above. For instance, at deficiency one this gives $2\binom{n}{2}2^{1 - n} = 2n\left( {n - 1} \right)2^{- n}$. At ranks one and two the row and column descriptions coincide at exact rank.

\textbf{How to read the proof of \hyperlink{corank-every-rank}{Theorem 1.2}.} The \hyperlink{corank-rank-assembly}{assembly of the estimates} is short. For $k = m - r \leq cn$ use \hyperlink{corank-few-count}{Theorem 12.4}. At larger deficiencies split at $r = 2\log_{2}n$. Use \hyperlink{corank-proportional-count}{Theorem 12.3} above the split, including equality, and \hyperlink{corank-second-count}{Theorem C.1} and the fixed-rank bounds below it. The more precise expansion at small deficiency is independent of this last split and is unnecessary for \hyperlink{corank-every-rank}{Theorem 1.2}.

The estimates give more information in overlapping ranges.

\begin{itemize}
\item For $k \leq cn$ with $c > 0$ small, \hyperlink{corank-few-count}{Theorem 12.4} gives exponentially small relative error using just rows on proper rectangles and both sides on squares.
\item For $r \geq 2\log_{2}n$, \hyperlink{corank-proportional-count}{Theorem 12.3} counts two further contributions in each orientation at every deficiency.
\item For $n - m \geq 2^{15}n/\log_{2}n$, \hyperlink{corank-wide-count}{Theorem 12.1} gives an error exponential in $n - m$ at every deficiency by a different argument.
\end{itemize}

Where is the approximation least accurate? For a square or a slightly longer rectangle the answer is near rank $\sqrt{m/\log 2}$. At a limiting aspect ratio of about $1.159$ the answer jumps to rank four. The same switch governs the best possible sampling error using copy arrays. In \hyperlink{corank-worst-error}{Proposition 12.5} we give its exact integer rule for both the point and the tail.

\textbf{Beyond copies.} Each partition prescribes a space of possible columns. Its $2^{r}$ sign columns are the most any $r$-plane can hold. Keeping every plane with more than $2^{r - 1}$ sign columns gives relative error $2^{- n + o{(n)}}$ when $k = o(n)$ (\hyperlink{corank-relative-count}{Theorem 12.7}). Lowering that cutoff can count the same matrix many times. In \hyperlink{corank-orders}{Theorem 12.8} we subtract smaller spans and reach relative error $2^{- hn + o{(n)}}$ for any fixed positive integer $h$ when $k = o(n)$ and $n - r > h$. The calculation takes polynomial time for each $h$. Even the sign of the error before subtraction can change as the deficiency grows (\hyperlink{corank-change-sign}{Theorem 12.9}).

\textbf{Explicit error.} For an $m \times n$ matrix let $p$ be the probability of rank $m - k$ or of rank at most $m - k$. For independent fair signs with $1 \leq k < m \leq n$ and independent fair bits with $1 \leq k \leq m \leq n$, \hyperlink{corank-explicit}{\S{}11} gives

\begin{equation*}
\FMtarget{corank-minimum}\FMdisplay{88}{0pt}{0 \leq 1 + \frac{\log_{2}p}{nk} \leq \min\left\{ {\frac{1540k + 1025\sqrt{n} + 1}{n},\frac{6350}{\log_{2}n}} \right\}\quad\left( {n \geq 2} \right).}
\end{equation*}

The first term is smaller for $k = o\left( {n/\log n} \right)$. The second gives \hyperlink{corank-main}{Theorem 1.1} uniformly in $k$. Lean proves the logarithmic order with different constants (\hyperlink{corank-log-rate}{Theorem B.4}).

\textbf{What this does not say.} A $7 \times 7$ sign matrix is singular with probability $0.580$, while $2^{- 7} < 0.008$. The relative error in the exponent is at most $1/2$ for $n \geq 2^{23}$ and $k \leq n/2^{14}$, or for all $k$ once $\log_{2}n \geq 12\, 700$. In \hyperlink{corank-every-rank}{Theorem 1.2} we give no size from which $o(1)$ is small. At order nine the exact probability of rank six is $3.1$ times the formula. At rank four and order $n$ the factor is $1.97$ for $n = 20$, $1.30$ for $n = 40$ and $1.006$ for $n = 100$.

\subsection[1.1 Previous work]{\FMtarget{corank-previous}1.1\enspace{}Previous work}

In 2010 Tran Vinh Linh and Van Vu \hyperlink{cite.corank-ref-LV}{[LV, \S{}5, p. 341, after (5.1)]} proposed $- \log_{2}p\left( {n,k} \right) = \left( {1 + o(1)} \right)nk$ for each fixed $k \geq 1$. Vu \hyperlink{cite.corank-ref-V}{[V, \S{}4, p. 183, after (2)]} repeated this formulation (see also the \href{https://arxiv.org/pdf/2005.02797v1\#page=5}{2020 preprint, p. 5}, and \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM2014.4/ICM2014.4.pdf\#page=508}{ICM Seoul 2014, vol. IV, p. 494}). Hunter, Kwan, Sauermann and Sawhney \hyperlink{cite.corank-ref-HKSS}{[HKSS, p. 2, and 2025 preprint, p. 1]} proposed the same rate uniformly for $1 \leq k < n$. One cutoff in $n$ must work simultaneously for all $k$. Logarithms are natural, and $\log_{2}$ is binary.

\textbf{Small deficiencies.} Song and Wang \hyperlink{cite.corank-ref-SW}{[SW, p. 2, (1.3)]} cite Vu \hyperlink{cite.corank-ref-V}{[V]} for the fair-bit version of his fixed-$k$ conjecture for signs. For independent bits of fixed parameter $0 < p \leq \frac{1}{2}$, Jain, Sah and Sawhney \hyperlink{cite.corank-ref-JSS}{[JSS, \S{}2.2, pp. 3\textendash{}4]} give the sharp logarithmic rate for fixed $k$. For the upper bound in their proof, count a matrix as exceptional if it has even one $\left( {n - k} \right) \times n$ row submatrix with only compressible unit null vectors. The union bound in the proof of Proposition 2.2 (p. 7) covers this event.

Song and Wang \hyperlink{cite.corank-ref-SW}{[SW, Theorem 1.1 and Remark 1.2, pp. 3\textendash{}4]} prove the upper bound $\left( {1 - p + \varepsilon} \right)^{nk}$ for each $\varepsilon > 0$, all sufficiently large $n$ and $1 \leq k \leq c\left( {p,\varepsilon} \right)\sqrt{\log n}$. Prescribing $k$ zero columns gives the lower bound $\left( {1 - p} \right)^{nk}$. As $c$ depends on $\varepsilon$, this gives the sharp rate for $k = o\left( \sqrt{\log n} \right)$. For fair bits and signs, \hyperlink{corank-border}{\S{}1.2}, padding and the elementary lower bound in \hyperlink{corank-rectangles}{\S{}10} transfer this rate to both rectangular rank events.

\textbf{Uniform bounds.} For fair signs \hyperlink{cite.corank-ref-HKSS}{[HKSS, Theorem 1.1]} gives $p\left( {n,k} \right) \leq \exp\left( {- cnk} \right)$ for all $1 \leq k \leq n$ with an unspecified absolute $c > 0$. Polavarapu \hyperlink{cite.corank-ref-Pol}{[Pol, Theorem 1.1]} allows independent real entries with different laws and maximum atom bounded by $b < 1$, with $c = c(b) > 0$. For $m \times n$ matrices with $m \leq n$, his Corollary 1.2 bounds the probability of rank at most $m - k$ by $\exp\left( {- cmk} \right)$. Padding by independent rows as in \hyperlink{corank-rectangles}{\S{}10} gives $\exp\left( {- cnk} \right)$ from his square theorem. For i.i.d. nonconstant subgaussian entries, Rudelson \hyperlink{cite.corank-ref-Rud}{[Rud, preprint, Theorem 1.1, p. 2]} proves $\text{Pr}\left( {\text{rank}\ A \leq n - k} \right) \leq \exp\left( {- c'kn} \right)$ for $k \leq c\sqrt{n}$, with unspecified constants. \hyperlink{corank-main}{Theorem 1.1} gives the conjectured coefficient $\log 2$ for signs throughout $1 \leq k < n$.

\textbf{Large deficiencies.} For $k$ proportional to $n$, \hyperlink{corank-completions}{\S{}2} gives the sharp rate via the approximate duality estimate of Bhowmick, Dvir and Lovett as stated in \hyperlink{cite.corank-ref-HMST}{[HMST, Theorem 3.7, p. 14]}. With Blackthorn\textquoteright{}s preprint \hyperlink{cite.corank-ref-Bla}{[Bla, Theorem 1.2, p. 2]} the same count has exponent error $O\left( {n^{2}/\log n} \right)$, sufficient for $k\log n/n\rightarrow\infty$. In \hyperlink{corank-route}{Appendix~A.2} we obtain this error directly from our moment estimate. The case $k = \left\lfloor \sqrt{n} \right\rfloor$ lies between this range and Song and Wang\textquoteright{}s. None of our proofs uses approximate duality.

\textbf{Deficiency one.} For signs, Tikhomirov \hyperlink{cite.corank-ref-T}{[T]} proved the $k = 1$ exponent. Irmatov \hyperlink{cite.corank-ref-Ir20}{[Ir20, abstract]} stated the asymptotic $p\left( {n,1} \right) = \left( {2 + o(1)} \right)n^{2}2^{- n}$. Jain, Sah and Sawhney \hyperlink{cite.corank-ref-JSS2}{[JSS2, preprint v2, p. 3]} report unresolved issues in that argument. Hu, Song and Wu \hyperlink{cite.corank-ref-HSW}{[HSW, Corollary 1.2, p. 2]} prove this asymptotic. Gong \hyperlink{cite.corank-ref-G}{[G, Theorem 1.1, p. 3]} obtains an additive error $2^{- n + Cn^{1 - \alpha}}$ in a least singular value bound, for absolute $C > 0$ and $0 < \alpha < 1$.

For $2 \leq m < n$, Xie \hyperlink{cite.corank-ref-X}{[X, Theorem 7, p. 5]} gives the dependence probability $m\left( {m - 1} \right)2^{- n} + O\left( {2^{- n}\exp\left( {- cn} \right)} \right)$ with absolute $c > 0$. Kahn, Komlós and Szemerédi \hyperlink{cite.corank-ref-KKS}{[KKS, Corollary 4(a), p. 238]} obtained the leading term for $m \leq n - C$ with an absolute constant $C$ and, as Xie recalls, conjectured the extension to $m = n - 1$. Both the square equivalent and Xie\textquoteright{}s estimate hold for exact rank $m - 1$, possibly with smaller $c$. Indeed, by \hyperlink{corank-border}{\S{}1.2} and padding, \hyperlink{cite.corank-ref-JSS}{[JSS, \S{}2.2]} at $k = 2$ bounds the subtracted tail by $2^{- {({2 + o{(1)}})}n}$.

For fixed $k$, the companion note \hyperlink{cite.corank-ref-RW}{[RW, Proposition 1]} applies the rectangular expansion \hyperlink{cite.corank-ref-RR}{[RR, Theorem 2]} at cutoff $2^{- k}$. For both rank events this gives the leading term $C\left( {m,n} \right)$ on every proper rectangle and twice that term on squares. We give a self-contained argument for this step in \hyperlink{corank-few-proof}{Appendix~H} and allow $k$ to grow up to a small fraction of $n$.

Arratia and DeSalvo \hyperlink{cite.corank-ref-AD}{[AD, Theorem 1]} count a union of short relations, giving a lower bound for singularity with several exponential terms. At fixed deficiency and fixed difference of dimensions, \hyperlink{cite.corank-ref-RE}{[RE, Theorem A]} sums the sections above half for $n - r \geq 2$, and \hyperlink{cite.corank-ref-RG}{[RG, Theorem 2 and Corollary 13]} uses subtraction and computes the correction at half. Our estimates in \hyperlink{corank-orders}{Theorem 12.8} allow both deficiencies to grow. At square deficiency one \hyperlink{corank-square-endpoint}{Lemma H.2} proves the error bound we need. The sharper result in \hyperlink{cite.corank-ref-RG}{[RG, Theorem 15]} gives the leading coefficient there.

\textbf{Versions.} \href{https://github.com/nousance/finite-math-papers/tree/83fee9609de563d31b524153c5dcd806ba80a210}{Version 1} of 16 December 2026 gave \hyperlink{corank-main}{Theorem 1.1} as Theorem 1 and \hyperlink{corank-rect}{Corollary 10.1} as (41). The corner count and the reduction modulo a prime used in \hyperlink{corank-route}{Appendix~A.2} appear there in (4) and \S{}11, respectively. Version 2 adds the explicit error bounds in \hyperlink{corank-explicit}{\S{}11} and \hyperlink{corank-fast}{Appendix~B}, the uniform equivalent in \hyperlink{corank-every-rank}{Theorem 1.2}, the counts and span moments in \hyperlink{corank-wide}{\S{}12}, the low-rank analysis in \hyperlink{corank-small-rank}{Appendix~C} and \hyperlink{corank-bridge}{Appendix~G} and the sampling law in \hyperlink{corank-biased-block}{Appendix~J}. As released on 28 December 2026 it used approximate duality theorems for \hyperlink{corank-every-rank}{Theorem 1.2}. This revision proves \hyperlink{corank-every-rank}{Theorem 1.2} without them and adds \hyperlink{corank-worst-error}{Proposition 12.5}, the small-deficiency part of \hyperlink{corank-proportional-count}{Theorem 12.3} and the relative expansions in \hyperlink{corank-relative}{\S{}12.8} to \hyperlink{corank-change}{\S{}12.10}.

\subsection[1.2 Reduction to bits]{\FMtarget{corank-border}1.2\enspace{}Reduction to bits}

Write $P\left( {n,k} \right)$ for the analogous tail for independent fair bits. Williamson\textquoteright{}s border construction, as described by Ziegler \hyperlink{cite.corank-ref-Z}{[Z, }\href{https://arxiv.org/pdf/math/9909177v1\#page=18}{preprint, Proposition 11, p. 18}], gives $p\left( {n + 1,k} \right) = P\left( {n,k} \right)$. Change row and column signs in a square of order $n + 1$ to make the first row and column positive. Given the original border, these fixed sign changes preserve independent fair signs inside. Subtract the first row from all others. The lower right block is $- 2$ times a fair binary square of rank one less.

\subsection[1.3 Outline of the proof]{1.3\enspace{}Outline of the proof}

We seek $nk$ bits in $- \log_{2}p\left( {n,k} \right)$. For $m \leq n$ and $r = m - k$, projection \hyperlink{cite.corank-ref-O81}{[O81, Theorem 2 and Lemma 1, pp. 194\textendash{}195]} bounds the rank tail by $\binom{m}{k}2^{- {({n - r})}k}$. Choose $r$ spanning rows, padding a basis if necessary. Each remaining row lies in their span with probability at most $2^{r - n}$. This already gives the sharp rate for $r = o(n)$ since $\binom{m}{k} \leq m^{k}$. On squares the saving before counting choices is just $k^{2}$ bits.

At rank $t$ fix a real pivot of order $t$. Each step in \hyperlink{corank-completions}{\S{}2} sums over one row and one column meeting outside the pivot. While at least about $4t/\log_{2}n$ columns remain outside the pivot, it costs at most $t + O\left( {n/\log n} \right)$ bits. The key estimate uses the same Fourier moment twice, once on either side of the pivot. Stop with $j$ rows and columns still to fill outside the pivot of a square of order $N$. The removed pairs cost about $\left( {N - t - j} \right)t$ bits. A rank estimate saving $\left( {t + j} \right)j$ bits on the remaining square leaves $\left( {t + j} \right)t$ bits to specify it. Together these costs give $Nt$.

The remaining square still has real rank $t$. In \hyperlink{corank-lifting}{\S{}5} we count its kernel equations modulo a power of two. A loss of precision increases the number of subgroups to count but frees more positions for the moment estimate of \hyperlink{corank-smoothing}{\S{}6}. Short relations allow us to delete several columns at once. The exponent error at order $n$ and deficiency $k$ is $O\left( {k^{2} + k\sqrt{n}} \right)$. At the stopping point this is $O\left( {nk/\log n} \right)$ as required in \hyperlink{corank-explicit}{\S{}11}.

For the probability itself, the main division is by deficiency. At small deficiency \hyperlink{corank-few-proof}{Appendix~H} uses the same smoothing estimate at the prime three. After removing the short relations, we use two independent strips and a second moment to pay for any further loss of rank. On a square at deficiency one, where the strips are empty, we leave out two columns. A common divisor bound limits how many normal directions can pass both tests. To reach the finer error in \hyperlink{corank-orders}{Theorem 12.8}, we use the strips again. A separate test on a system of rows with fewer rows than columns turns the modular constraints that remain into real equations on boundedly many variables.

Scanning the rows at successive rank increases in \hyperlink{corank-wide}{\S{}12} connects exceptions to high moments of the number of sign types in a random span. At smaller widths, when both orientations give large systems of forms, \hyperlink{corank-proportional-proof}{Appendix~F} compares two moments of the same set at a typical pivot. The low-rank count in \hyperlink{corank-small-rank}{Appendix~C} is independent of the uniform rate. At intermediate ranks \hyperlink{corank-bridge}{Appendix~G} counts the possible lines of a complete table while leaving part of the table to be read from the labelled matrix. The table after \hyperlink{corank-proportional-count}{Theorem 12.3} gives the ranges. For biased signs \hyperlink{corank-biased-block}{Appendix~J} shows how a vanishing bias can concentrate all the deficiency in one class of identical rows.

\section[2 The number of compatible completions]{\FMtarget{corank-completions}2\enspace{}The number of compatible completions}

Fix $t$ independent rows and $t$ independent columns at rank $t$ and order $N$. Their intersection $U$ is invertible. We aim to reduce the cost at fixed positions from $t^{2} + 2t\left( {N - t} \right)$ to about $Nt$ bits.

Write $E = \left\{ {0,1} \right\}$ or $\left\{ {- 1,1} \right\}$. A row $y$ and a column $x$ in $E^{t}$ are compatible if $yU^{- 1}x \in E$ over the reals. The Schur complement forces these values throughout the corner.

Fix an odd prime $q$. Write $B_{t} = \left\{ {0,1} \right\}^{t} \subseteq {\mathbb{F}}_{q}^{t}$. For invertible $V$ over this field call a pair compatible modulo $q$ if $yVx \in \left\{ {0,1} \right\}$.

\begin{fmstatement}
\FMtarget{corank-incidence}\textbf{\color{ink}Lemma 2.1.}\enspace Given $\frac{2}{q} < \eta < 1$ and $\gamma > 0$, there is a constant $C_{0} \geq 1$ depending only on $q,\eta,\gamma$ with the following property. If $X,Y \subseteq B_{t}$ are nonempty and more than an $\eta$ fraction of their pairs are compatible, then

\begin{equation*}
\FMdisplay{220}{3.9em}{\left. |X \middle| \  \middle| Y \middle| \leq K_{t} \coloneqq  C_{0}2^{{({1 + \gamma})}t}. \right.} \tag*{(2)}
\end{equation*}
\end{fmstatement}

This holds also on either alphabet $E^{t}$ with compatibility $yVx \in E + a_{y}$ for arbitrary $a_{y} \in {\mathbb{F}}_{q}$. We need the translates to keep an arbitrary real pivot.

\subsection[2.1 Counting the remaining corner]{2.1\enspace{}Counting the remaining corner}

For a nonempty set $X$ of available columns write $X_{y}$ for the subset compatible with $y$. Suppose at most $K/|X|$ rows have $\left| X_{y} \right| > \lambda|X|$, for every $X$. Then for each $j \geq 1$,

\begin{equation*}
\FMdisplay{231}{3.9em}{\sum\limits_{y \in E^{t}}\left| X_{y} \right|^{j} \leq K{{|X|}}^{j - 1} + 2^{t}\lambda^{j}{{|X|}}^{j} \leq \left( {K + 2^{2t}\lambda^{j}} \right){{|X|}}^{j - 1}.} \tag*{(3)}
\end{equation*}

For empty $X$ the sum is zero, including at $j = 1$.

At fixed positions let $C_{R}(U)$ count completions to rank $t$ and order $t + R$. Start with all columns available. After $R$ rows the number of choices of columns is the final set size to the power $R$. Summing over rows in reverse order gives, for $0 \leq j \leq R$,

\begin{equation*}
\FMdisplay{240}{3.9em}{C_{R}(U) \leq C_{j}(U)\prod\limits_{l = j + 1}^{R}\left( {K + 2^{2t}\lambda^{l}} \right).} \tag*{(4)}
\end{equation*}

Indeed the remaining weight ${{|X|}}^{j}$ counts exactly the choices of columns to complete the \textbf{same} pivot to order $t + j$. We can therefore sum this last count over the pivots and estimate it by a rank probability at the smaller order.

For the modular test of \hyperlink{corank-incidence}{Lemma 2.1} one can take $K = K_{t}$, $\lambda = \eta$ by applying the lemma to $X$ and all rows passing the threshold. The proof in \hyperlink{corank-restriction}{\S{}3} and \hyperlink{corank-moments}{\S{}4} will give $\log_{2}C_{0} \leq 2^{12}q^{4}$ when

\begin{equation*}
\FMdisplay{247}{3.9em}{Q \geq 10,\quad\eta = 2^{- Q},\quad\gamma = 1/Q,\quad q > 4 \cdot 2^{Q}.} \tag*{(5)}
\end{equation*}

\section[3 A restriction estimate on the cube]{\FMtarget{corank-restriction}3\enspace{}A restriction estimate on the cube}

For \hyperlink{corank-incidence}{Lemma 2.1} we need a Fourier moment of order independent of $t$. Fix $0 < \alpha < \log_{2}q$ and write $e_{q}(z) = \exp\left( {2\pi i\frac{z}{q}} \right)$. For all sufficiently large integers $l$, all $t$ and all $X \subseteq B_{t}$,

\begin{equation*}
\FMtarget{corank-restrict}\FMdisplay{254}{3.9em}{\left. q^{- t}\sum\limits_{\xi \in {\mathbb{F}}_{q}^{t}}\left| {\sum\limits_{x \in X}e_{q}\left( {\xi \cdot x} \right)} \right|^{2l} \leq \middle| X|^{2l - \alpha}. \right.} \tag*{(6)}
\end{equation*}

If $q \geq 2^{10}$ and $2^{\alpha} \leq q/2$, we may take $l = 16q^{2}$.

\subsection[3.1 One coordinate]{3.1\enspace{}One coordinate}

Set $h = 1 - \frac{\alpha}{2l}$. For uniform $\zeta$ on the $q$th roots of unity we claim that for all $s \in \left\lbrack {0,1} \right\rbrack$,

\begin{equation*}
\FMtarget{corank-scalar}\FMdisplay{262}{3.9em}{{\mathbb{E}}_{\zeta}\left| {\left( {1 - s} \right)^{h} + \zeta s^{h}} \right|^{2l} \leq 1.} \tag*{(7)}
\end{equation*}

Here $\mathbb{E}$ denotes expectation. By symmetry take $s \leq \frac{1}{2}$. Write $A = \left( {1 - s} \right)^{h}$, $B = s^{h}$ and take $l \geq \alpha$.

\textbf{Near zero.} Take $c = 1/256$. For $0 < s \leq c/l$ set $v = lB/A$. We have

\begin{equation*}
\FMdisplay{271}{3.9em}{v^{2}/\left( {ls} \right) \leq 4ls^{1 - \alpha/l} \leq 4c\left( {l/c} \right)^{\alpha/l} \leq 8c,} \tag*{(8)}
\end{equation*}

since $\alpha\log_{2}\left( {l/c} \right) \leq l$ eventually and at $l = 16q^{2}$ by $\left( {\log_{2}q} \right)\left( {12 + 2\log_{2}q} \right) \leq 16q^{2}$. In the expansion after factoring out $A^{2l}$, the linear terms average to zero. Since $v \leq 1$, the absolute sum in degrees two and above is at most

\begin{equation*}
\FMdisplay{277}{3.9em}{\exp\left( {2v} \right) - 1 - 2v \leq 2\exp(2)v^{2} \leq ls.} \tag*{(9)}
\end{equation*}

Now $A^{2l} \leq \exp\left( {- ls} \right)$ proves \hyperlink{corank-scalar}{(7)}, including equality at zero.

\textbf{Other values.} Set $r = 2\sqrt{s\left( {1 - s} \right)}$. Hölder interpolation between powers one and one half gives

\begin{equation*}
\FMdisplay{280}{3.9em}{\left( {A + B} \right)^{2l} \leq \left( {\sqrt{1 - s} + \sqrt{s}} \right)^{2\alpha} = \left( {1 + r} \right)^{\alpha}.} \tag*{(10)}
\end{equation*}

Since raising to $h$ brings the ratio closer to one, $4AB/\left( {A + B} \right)^{2} \geq r^{2}$. The remaining factor in \hyperlink{corank-scalar}{(7)}, after dividing by $\left( {A + B} \right)^{2l}$, is therefore at most

\begin{equation*}
\FMdisplay{284}{3.9em}{M = \frac{1}{q}\sum\limits_{j = 0}^{q - 1}\left( {1 - r^{2}\sin^{2}\left( {\pi j/q} \right)} \right)^{l}.} \tag*{(11)}
\end{equation*}

For $r \leq 1/\left( {4\log_{2}q} \right)$ use $\left( {1 - x} \right)^{l} \leq \left( {1 + lx} \right)^{- 1} \leq 1 - lx/\left( {1 + lr^{2}} \right)$ for $0 \leq x \leq r^{2}$. The mean squared sine is $1/2$, so

\begin{equation*}
\FMdisplay{289}{3.9em}{M \leq \exp\left( {- lr^{2}/\left( {2\left( {1 + lr^{2}} \right)} \right)} \right) \leq \exp\left( {- \alpha r} \right),} \tag*{(12)}
\end{equation*}

since $2\alpha r \leq 1/2$ and $lr \geq \sqrt{2cl} \geq 4\alpha$ eventually. At $l = 16q^{2}$ the square root exceeds $q/3 \geq 4\log_{2}q$ in the explicit range.

For larger $r$ bound the terms with $1 \leq j \leq q/2$ by $\exp\left( {- 4lr^{2}j^{2}/q^{2}} \right)$ and use symmetry. Comparing the decreasing sum with its integral from zero gives

\begin{equation*}
\FMdisplay{297}{3.9em}{M \leq 1/q + \frac{\sqrt{\pi}}{2r\sqrt{l}}.} \tag*{(13)}
\end{equation*}

For fixed $q,\alpha$ the right side tends uniformly to $1/q$ in this range of $r$, and $\left( {1 + r} \right)^{\alpha} \leq 2^{\alpha} < q$. For the explicit choice $l = 16q^{2}$ we bound the two contributions separately. The hypothesis $2^{\alpha} \leq q/2$ gives $\left( {1 + r} \right)^{\alpha}/q \leq 1/2$. For the integral term use $r \geq 1/q$ and convexity to get $\left( {1 + r} \right)^{\alpha} \leq \left( {1 + r} \right)^{\log_{2}q} \leq 1 + \left( {q - 1} \right)r \leq 2qr$. Hence $\left( {1 + r} \right)^{\alpha}M \leq 1/2 + \frac{2qr\sqrt{\pi}}{2r\sqrt{l}} = 1/2 + \sqrt{\pi}/4 < 1$.

\subsection[3.2 More coordinates]{3.2\enspace{}More coordinates}

We use the tensorization of \hyperlink{cite.corank-ref-DGIM}{[DGIM, Lemma 18, see also Proposition 21 and Remark 22]}, credited there to Chang et al., with \hyperlink{corank-scalar}{(7)} as the cyclic estimate. Split $X$ into $X_{0},X_{1}$ by the final bit. Expand the $2l$th power and average over the last frequency. The surviving monomials have equal exponents modulo $q$ on the second sum and its conjugate.

By Hölder in the remaining frequencies and induction, each absolute value is at most the corresponding monomial with inputs $\left. |X_{0}|^{h}, \middle| X_{1}|^{h} \right.$. The binomial coefficients are nonnegative, so we obtain at most ${\mathbb{E}}_{\zeta}\left| |X_{0}|^{h} + \zeta\  \middle| X_{1}|^{h} \right|^{2l}$. For nonempty $X$, apply \hyperlink{corank-scalar}{(7)} with $\left. s = \middle| X_{1} \middle| \ /\  \middle| X| \right.$ to get $|X|^{2l - \alpha}$. Empty sets and dimension zero are immediate. This proves \hyperlink{corank-restrict}{(6)}.

\section[4 Two applications of the same moment estimate]{\FMtarget{corank-moments}4\enspace{}Two applications of the same moment estimate}

Take $\alpha = \frac{\log_{2}q}{1 + \gamma}$ and choose $l$ as in \hyperlink{corank-restriction}{\S{}3}. For a nonempty $D \subseteq E^{t}$ put

\begin{equation*}
\FMdisplay{320}{3.9em}{\varphi_{D}(\xi) = {\mathbb{E}}_{x \in D}e_{q}\left( {\xi \cdot x} \right).} \tag*{(14)}
\end{equation*}

Equation \hyperlink{corank-restrict}{(6)} reads

\begin{equation*}
\FMdisplay{321}{3.9em}{\left. \sum\limits_{\xi} \middle| \varphi_{D}(\xi)|^{2l} \leq q^{t}\  \middle| D|^{- \alpha}. \right.} \tag*{(15)}
\end{equation*}

Apply this to $Y$ to bound the largest atom of a random sum, then to $X$ to sum over frequencies.

The bound for the sign alphabet follows by the affine change from bits, which permutes frequencies and multiplies by phases.

\subsection[4.1 From a binary incidence to a biased character]{4.1\enspace{}From a binary incidence to a biased character}

Choose $x,y$ independently and uniformly from $X,Y$. If $\Pr\left( {yVx \in E + a_{y}} \right) > \eta$, expand the indicator of $E$ at $yVx - a_{y}$. Its constant coefficient is $2/q$ and the sum of absolute values of all coefficients is at most two. Some $c \in {\mathbb{F}}_{q}$ with $c \neq 0$ satisfies

\begin{equation*}
\FMdisplay{332}{3.9em}{\left| {{\mathbb{E}}_{x,y}e_{q}\left( {c\left( {yVx - a_{y}} \right)} \right)} \right| \geq \lambda \coloneqq  \left( {\eta - 2/q} \right)/2 > 0.} \tag*{(16)}
\end{equation*}

Let $Z$ be a sum of $l$ independent copies of $y$ minus a sum of $l$ further independent copies. Jensen in $x$ and expansion of the conditional moment give

\begin{equation*}
\FMdisplay{338}{3.9em}{\lambda^{2l} \leq {\mathbb{E}}_{x}\left| {{\mathbb{E}}_{y}e_{q}\left( {c\left( {yVx - a_{y}} \right)} \right)} \right|^{2l} \leq {\mathbb{E}}_{Z}\left| {\varphi_{X}\left( {cZV} \right)} \right|,} \tag*{(17)}
\end{equation*}

since the translates supply only phases. By Fourier inversion and the moment bound on $Y$, for every $z$,

\begin{equation*}
\FMdisplay{341}{3.9em}{\left. \text{Pr}\left( {Z = z} \right) \leq q^{- t}\sum\limits_{\xi} \middle| \varphi_{Y}(\xi)|^{2l} \leq \middle| Y|^{- \alpha}. \right.} \tag*{(18)}
\end{equation*}

\subsection[4.2 Why the two sides multiply]{4.2\enspace{}Why the two sides multiply}

Since $Z\mapsto cZV$ is a bijection, each frequency has mass at most $|Y|^{- \alpha}$. Jensen again and the moment bound on $X$ give

\begin{equation*}
\FMdisplay{345}{3.9em}{\left. \lambda^{4l^{2}} \leq {\mathbb{E}}_{Z}\  \middle| \varphi_{X}\left( {cZV} \right)|^{2l} \leq \middle| Y|^{- \alpha}\sum\limits_{\xi} \middle| \varphi_{X}(\xi)|^{2l} \leq q^{t}\left( |X \middle| \  \middle| Y| \right)^{- \alpha}. \right.} \tag*{(19)}
\end{equation*}

Taking the $\alpha$th root and using $q^{\frac{1}{\alpha}} = 2^{1 + \gamma}$ proves \hyperlink{corank-incidence}{Lemma 2.1} with $C_{0} = \lambda^{- \frac{4l^{2}}{\alpha}}$. In the explicit range $2^{\alpha}/q = q^{- 1/{({Q + 1})}} \leq 1/2$ and $\lambda \geq \eta/4$. Hence $l = 16q^{2}$ gives the asserted $\log_{2}C_{0} \leq 2^{12}q^{4}$.

\subsection[4.3 Keeping a prescribed pivot]{4.3\enspace{}Keeping a prescribed pivot}

Take $u = \log_{2}n \geq 6350$, $Q = \left\lfloor {\left( {u - 10\log_{2}u} \right)/4} \right\rfloor$ and any real invertible pivot $U$ of order $1 \leq t \leq n$ on either alphabet. The summation in \hyperlink{corank-completions}{\S{}2} costs at most

\begin{equation*}
\FMdisplay{357}{3.9em}{t + 7n/u\quad\text{bits per step for}\quad j \geq s = \left\lceil {t/\left( {Q - 1} \right)} \right\rceil.} \tag*{(20)}
\end{equation*}

In \hyperlink{corank-pivot-differences}{Appendix~B.4.1} we split the columns into at most $2^{2t/u}$ classes with an invertible modular test on differences. For $\eta = 2^{- Q}$, weighting \hyperlink{corank-incidence}{Lemma 2.1} by class size gives $K = 2^{2t/u}K_{t}/\eta$, $\lambda = 2\eta$ in \hyperlink{corank-completions}{\S{}2}.

The estimate for one step is independent of the total number $R$ of steps. Thus whenever $\log_{2}t \geq 6350$ we can take $n = t$ for any $R$, giving

\begin{equation*}
\FMdisplay{366}{3.9em}{C_{R}(U) \leq 2^{Rt + 7{({R + t})}t/\log_{2}t}.} \tag*{(21)}
\end{equation*}

Indeed fewer than $5t/\log_{2}t$ steps have $j < s$, and each costs at most $2t$ bits. For \hyperlink{corank-main}{Theorem 1.1} we stop before these steps.

\subsection[4.4 Why change the modulus?]{4.4\enspace{}Why change the modulus?}

Specifying $k$ kernel equations modulo $2^{J}$ with an identity at $k$ fixed pivots costs $Jk\left( {n - k} \right)$ bits. At uniform mass all $n$ rows satisfy them with probability $2^{- Jkn}$. This saves $Jk^{2}$ bits, so we want $Jk$ just below $n$.

\section[5 Lifting a kernel]{\FMtarget{corank-lifting}5\enspace{}Lifting a kernel}

For a fair bit square of order $N \geq 2$ we will prove the bound

\begin{equation*}
\FMdisplay{380}{3.9em}{P\left( {N,k} \right) \leq 2^{- {({N - E})}k},\quad E = 1540k + 1025\sqrt{N}\quad\left( {1 \leq k \leq N} \right).} \tag*{(22)}
\end{equation*}

We may assume $E < N$, so $N \geq 2^{20}$. Put

\begin{equation*}
\FMdisplay{383}{3.9em}{v = \log_{2}N,\quad B = 1536k + 1024\sqrt{N},\quad J = \left\lfloor {\left( {N - B} \right)/k} \right\rfloor \geq 4.} \tag*{(23)}
\end{equation*}

Write $D_{j} = {\mathbb{Z}}/2^{j}{\mathbb{Z}}$ and $U = D_{J}^{k}$. Order the nonpivot positions by their original labels and reserve the last $m = \left\lfloor {B/2} \right\rfloor$ for an independent sum. The other $h = N - k - m$ nonpivot positions form the prefix.

\subsection[5.1 A full family of normals]{5.1\enspace{}A full family of normals}

Real and rational ranks agree by the minor criterion. A binary square $M$ of rank at most $N - k$ has, after ordering columns, a homomorphism $V:U\rightarrow D_{J}^{N}$ satisfying

\begin{equation*}
\FMdisplay{391}{3.9em}{{V(z)}_{i} = z_{i}\quad\left( {1 \leq i \leq k} \right),\quad MV(z) = 0\quad\left( {z \in U} \right).} \tag*{(24)}
\end{equation*}

Clear denominators in a nonzero rational kernel vector and divide out the common power of two. Normalize an odd entry to one modulo $2^{J}$ and delete that column. The rank cannot increase, so the deficiency relative to the number of columns is still at least $k - 1$. Repeat on the resulting rectangular matrix, reinserting zeroes at deleted positions. Subtract suitable multiples of the later vectors from each earlier one to obtain the identity on the pivot positions. Linear combinations of these vectors give $V$.

For an independent fair bit at position $i$, the absolute value of its character average is

\begin{equation*}
\FMdisplay{396}{3.9em}{b\left( {V(z)}_{i} \right),\quad b(w) = \left| {\left( {1 + e(w)} \right)/2} \right|,\quad e(w) = \exp\left( {2\pi iw/2^{J}} \right).} \tag*{(25)}
\end{equation*}

For now consider parameters of order dividing $2^{L}$, with $L = 4$. We need their total contribution

\begin{equation*}
\FMdisplay{399}{3.9em}{S_{L}(V) = \sum\limits_{z \in U \smallsetminus {\{ 0\}},2^{L}z = 0}\prod\limits_{i = 1}^{N}b\left( {V(z)}_{i} \right)} \tag*{(26)}
\end{equation*}

to be at most $1/N$. Otherwise a list of independent binary kernel vectors will let us delete several columns cheaply in \hyperlink{corank-summing}{\S{}9}.

\subsection[5.2 Describing many short relations]{\FMtarget{corank-short-lists}5.2\enspace{}Describing many short relations}

For general $1 \leq L \leq J$ set $C = L4^{L - 1}$ and choose $32C \leq w_{0} \leq N/2$. Suppose

\begin{equation*}
\FMdisplay{404}{3.9em}{S_{L}(V) > 4^{L}2^{- 3w_{0}/4^{L}}.} \tag*{(27)}
\end{equation*}

Then the binary kernel has an independent list of $d$ words, $1 \leq d \leq k$, from a collection specified without knowing the square or its lift. We bound the binary logarithm of its size. Write $h_{2}(x) = - x\log_{2}x - \left( {1 - x} \right)\log_{2}\left( {1 - x} \right)$.

A nonzero binary kernel vector of weight at most $w_{0}$ gives $d = 1$ and costs at most $Nh_{2}\left( {w_{0}/N} \right)$ bits by the binomial bound $\sum_{i \leq xN}\binom{N}{i} \leq 2^{Nh_{2}{(x)}}$ for $0 < x \leq 1/2$, obtained by weighting with $x^{i}\left( {1 - x} \right)^{N - i}$. Otherwise every nonzero vector of the lift has weight above $w_{0}$. Repeated doubling gives a vector of order two with no larger support, hence a binary relation.

A nonzero entry killed by $2^{L}$ has $b \leq \cos\left( {\pi/2^{L}} \right)$, costing at least $7/4^{L}$ bits in the product since $- \log_{2}\cos(x) \geq x^{2}/\left( {2\log 2} \right)$ for $0 \leq x < \pi/2$, by integration. At $b = 0$ the product vanishes. Thus some weight $w > w_{0}$ occurs more than $2^{w/4^{L - 1}}$ times. Otherwise summing $2^{- 3w/4^{L}}$ bounds $S_{L}$ by the displayed threshold, using $1 - 2^{- 3/4^{L}} \geq 4^{- L}$ by concavity.

\textbf{One binary digit.} Divide the vectors by $2^{J - L}$ and expose their $L$ digits across all positions from the least significant up. Since we have more than $2^{Lt}$ vectors for $t = w/C$, some fixed string of earlier digits admits more than $2^{t}$ distinct words at the next digit. Each word has weight at most $w$. Pairwise differences lie in the $k$-dimensional binary space obtained by reducing the basis of the lift modulo two. Indeed the parameters are the pivot coordinates, so their differences too are divisible by the common power of two preceding this digit. Dividing and reducing proves the assertion. In particular $t \leq k$.

\textbf{One set of positions for the whole list.} Draw a uniform word among these choices. Let $I$ consist of the positions with probability of one greater than $\lambda = \left( {t/\left( {3k} \right)} \right)^{2}$. Thus $|I| \leq w/\lambda$. The restrictions off $I$ lie in an affine space of dimension at most $k$, so at most $k$ coordinates determine a restriction. By subadditivity the entropy in bits off $I$ is at most

\begin{equation*}
\FMdisplay{441}{3.9em}{kh_{2}(\lambda) \leq 2k\sqrt{\lambda} = 2t/3} \tag*{(28)}
\end{equation*}

since $h_{2}(x) \leq x\log_{2}\left( {e/x} \right) \leq 2\sqrt{x}$. The negative binary logarithm of the largest mass is at most the entropy. Some value off $I$ therefore occurs on at least $2^{t/3}$ words. Subtract a fixed one from the others and choose $d = \left\lceil {t/3} \right\rceil$ independent differences. Here $t > 32$, so $d \geq 11$.

Specify $I,w$ once, then the restrictions of the $d + 1$ words to $I$. Each costs at most

\begin{equation*}
\FMdisplay{451}{3.9em}{w\log_{2}\left( {e/\lambda} \right) = Ct\log_{2}\left( {9e\left( {k/t} \right)^{2}} \right) \leq 14Ck/3} \tag*{(29)}
\end{equation*}

bits, by the binomial bound if $|I| \geq 2w$ and by recording all bits otherwise. For the last inequality, $\log_{2}\left( {9ex^{2}} \right)/x$ decreases for $x \geq 1$ and $\log_{2}\left( {9e} \right) < 14/3$. Since $|I| \leq 9Ck^{2}/t < 9C^{2}k^{2}/w_{0}$, we can record either the indicator of $I$ or its positions, padding by repetition to the integer part of that bound. The set is nonempty since the differences are independent. Including $w$, the total cost is at most

\begin{equation*}
\FMdisplay{459}{3.9em}{v + \min\left( {N,9C^{2}k^{2}v/w_{0}} \right) + 14Ck\left( {d + 1} \right)/3,\quad d \geq w_{0}/\left( {3C} \right),\quad v = \log_{2}N.} \tag*{(30)}
\end{equation*}

\textbf{The cost at order $N$.} Take $L = 4$, $C = 256$, $w_{0} = B/v$. Since $w_{0} \geq 1024\sqrt{N}/v$ and $v \geq 20$, we have $w_{0} \geq 32C$, $\log_{2}\left( {eN/w_{0}} \right) \leq v$ and $4^{4}2^{- 3w_{0}/4^{4}} \leq 1/N$. Thus if $S_{L} > 1/N$ a list exists. For $d = 1$ the cost is at most $B$. Otherwise $d \geq w_{0}/\left( {3C} \right) \geq 64$, so $14Ck\left( {d + 1} \right)/3 \leq 4Bd/5$ by $B \geq 6Ck$. The two ways of recording $I$ give

\begin{equation*}
\FMdisplay{476}{3.9em}{v + \min\left( {N,Bv^{2}/4} \right) \leq v + \frac{1}{2}v\sqrt{NB} \leq B^{2}/\left( {3840v} \right) \leq Bd/5.} \tag*{(31)}
\end{equation*}

Indeed $\sqrt{N} \leq B/1024$ and $\sqrt{B} \geq 32 \cdot 2^{v/4} \geq 2v^{2}$. Hence at each length at most $2^{Bd}$ lists suffice.

\section[6 Smoothing a sum of random group elements]{\FMtarget{corank-smoothing}6\enspace{}Smoothing a sum of random group elements}

Let $G$ be finite abelian of order $g$, killed by $2^{J}$. Draw $h + m$ independent uniform elements $v_{i}$ of $G$, first a prefix of length $h$, then a last block of length $m$. Use independent fair bits $x_{i}$ to form the sum $\sum_{i}x_{i}v_{i}$. We may include additional fixed elements with independent fair bits. With the $v_{i}$ held fixed, let $f(z)$ be $g$ times the probability that the sum equals $z$. The Fourier coefficient at $\chi$ is the average of $\overline{\chi}$ on the sum. Its modulus is the product of the corresponding one-bit moduli.

Fix a set $\mathcal{L}$ of nontrivial characters and $\delta,H \geq 0$. We impose two conditions.

\begin{itemize}
\item On $\mathcal{L}$ the Fourier coefficients of $f$ have total absolute value at most $\delta$.
\item For every other nontrivial character $\chi$, the product of $\left| {\left( {1 + \chi\left( v_{i} \right)} \right)/2} \right|$ over the prefix is at most $2^{- H}$.
\end{itemize}

For integers $a \geq 0$, $1 \leq s \leq m$, a real $A > 0$ and $\varepsilon > 0$ assume

\begin{equation*}
\FMdisplay{508}{3.9em}{h - a \geq \log_{2}g + s,\quad 2^{s - m}\left( {2^{A} + 1 + |\mathcal{L}|} \right) \leq \varepsilon/2.} \tag*{(32)}
\end{equation*}

\begin{fmstatement}
\FMtarget{corank-smooth}\textbf{\color{ink}Lemma 6.1.}\enspace Put $l = \left\lfloor {h - \log_{2}g} \right\rfloor + 1$. The probability over the $v_{i}$ that both requirements hold and $\max_{z}f(z) > 1 + \delta + \varepsilon$ is at most

\begin{equation*}
\FMdisplay{512}{3.9em}{e^{2}g\left( {2^{- Al} + \left( {4\varepsilon^{- 2}2^{- 2Ha/h}} \right)^{s}} \right).} \tag*{(33)}
\end{equation*}

In particular fix $0 < d < 1/8$. Take $m = \left\lfloor {dN/8} \right\rfloor$, $h = N - k - m$, $g \leq 2^{{({1 - d})}N}$. The probability that $\max f > 1 + d/2$ and every nontrivial character product on the final $m$ positions of the prefix is at most $2^{- Ck}$ is at most $2^{- 20Nk}$, for sufficiently large $C = C(d)$, sufficiently small $k/N$ with $k \geq 1$ and all large $N$.
\end{fmstatement}

The two terms pay for different parts of the argument. A bound on the maximum prefix density lets us discard dependent masks in the last block. A second bound on the squared norm of the remaining Fourier sum controls the independent masks.

\subsection[6.1 A moment for every subset]{6.1\enspace{}A moment for every subset}

For $I$ a subset of the prefix of size $b$, write $f_{I}$ for the density from just these positions. For any integer $j \geq 1$,

\begin{equation*}
\FMdisplay{529}{3.9em}{{\mathbb{E}}_{v}f_{I}{{(z)}}^{j} \leq \prod\limits_{i = 0}^{j - 1}\left( {1 + g2^{i - b}} \right).} \tag*{(34)}
\end{equation*}

Indeed expand in $j$ binary masks. For a tuple of binary rank $d$, the probability that all sums hit $z$ is at most $g^{- d}$. Independent masks give independent uniform sums, since an odd minor is invertible modulo $2^{J}$. At step $i + 1$ a fresh uniform mask fails to raise rank with probability at most $2^{i - b}$, in which case we charge a factor $g$ instead of one. This proves the product bound after normalizing. It is below $e^{2}$ when $g2^{j - 1 - b} \leq 1$, by summing the geometric progression in the exponent.

For the prefix density $F$ we take $j = l$. Thus $\max F > 2^{A}$ costs at most $e^{2}g2^{- Al}$. For $b = h - a$ Jensen under the probability with density $f_{I}$ gives

\begin{equation*}
\FMdisplay{546}{3.9em}{{\mathbb{E}}_{v}\left\| f_{I} \right\|_{2}^{2s} \leq {\mathbb{E}}_{v,z}f_{I}{{(z)}}^{s + 1} \leq e^{2},} \tag*{(35)}
\end{equation*}

where the norm and the average in $z$ use uniform measure.

\subsection[6.2 Averaging over subsets]{6.2\enspace{}Averaging over subsets}

Let $W$ be the part of $F$ on the nontrivial characters outside $\mathcal{L}$. For such a character put $b_{i} = \left| {\left( {1 + \chi\left( v_{i} \right)} \right)/2} \right|$. When the prefix requirement holds, a uniform subset $I$ of size $h - a$ satisfies

\begin{equation*}
\FMdisplay{554}{3.9em}{\prod\limits_{i = 1}^{h}b_{i}^{2} \leq 2^{- 2Ha/h}{\mathbb{E}}_{I}\prod\limits_{i \in I}b_{i}^{2}.} \tag*{(36)}
\end{equation*}

For positive factors the geometric mean on the right before the multiplier is the full product to the power $1 - a/h$. A zero factor gives the inequality directly. Sum over characters and use Parseval and Jensen. The moment bound gives

\begin{equation*}
\FMdisplay{556}{3.9em}{{\mathbb{E}}_{v}\left\lbrack {\mathbf{1}_{\text{prefix passes}}\left\| W \right\|_{2}^{2s}} \right\rbrack \leq e^{2}2^{- 2Has/h}.} \tag*{(37)}
\end{equation*}

This uses the moment on each subset separately, avoiding a count of the subsets.

\subsection[6.3 The independent last positions]{6.3\enspace{}The independent last positions}

Outside the first exceptional event, $\left\| W \right\|_{\infty} \leq 2^{A} + 1 + |\mathcal{L}|$ by subtraction. If both requirements hold and the maximum exceeds $1 + \delta + \varepsilon$, the convolution of $W$ with just the last $m$ positions exceeds $\varepsilon$ in absolute value somewhere. Indeed the constant term stays one, the final contribution from $\mathcal{L}$ is at most $\delta$ in absolute value, and the fixed elements only average translates. Thus for some $z$ the weights

\begin{equation*}
\FMdisplay{565}{3.9em}{w(x) = \left| {W\left( {z - \sum\limits_{i\ \text{last}}x_{i}v_{i}} \right)} \right|} \tag*{(38)}
\end{equation*}

on the last masks average more than $\varepsilon$.

Draw $s$ uniform masks $x^{(1)},\ldots,x^{(s)}$ independently and let $D$ be the event of their linear independence modulo two. At each choice the span of the preceding masks removes at most $2^{s - m}\left\| W \right\|_{\infty} \leq \varepsilon/2$ from the average. Thus

\begin{equation*}
\FMdisplay{571}{3.9em}{{\mathbb{E}}_{x}\left\lbrack {\mathbf{1}_{D}\prod\limits_{i = 1}^{s}w\left( x^{(i)} \right)} \right\rbrack \geq \left( {\varepsilon/2} \right)^{s}.} \tag*{(39)}
\end{equation*}

By Cauchy\textendash{}Schwarz the analogous mean with squared weights is at least $\left( {\varepsilon/2} \right)^{2s}$. Conditional only on the prefix, its expectation over the last positions is at most $\left\| W \right\|_{2}^{2s}$ by independence of the sums. Markov\textquoteright{}s inequality, the subset estimate and a sum over $z$ prove \hyperlink{corank-smooth}{Lemma 6.1}.

For the three-block assertion the prefix product is at most the product on its final $m$ positions. In the general estimate take $\mathcal{L}$ empty with zero allowance, $\varepsilon = d/2$, $s = \left\lfloor {m/2} \right\rfloor$, $a = m$, $H = A = Ck$. Both $l$ and $s$ exceed $dN/32$ and $a/h \geq d/16$, so choosing $C$ first and then $k/N$ small suffices.

\section[7 A maximal subgroup and the first crossing]{\FMtarget{corank-crossing}7\enspace{}A maximal subgroup and the first crossing}

Fix the ordered pivots in \hyperlink{corank-lifting}{\S{}5}. For $P \leq U$ put

\begin{equation*}
\FMdisplay{588}{3.9em}{g = |P|,\quad G = \text{Hom}\left( {P,D_{J}} \right),\quad\mathrm{\Delta} = Jk - \log_{2}g.} \tag*{(40)}
\end{equation*}

A graph over $P$ keeps the pivot projections and assigns each nonpivot position an arbitrary $v_{i} \in G$. Decomposition into cyclic groups shows that $|G| = g$ and that its characters are $v\mapsto e\left( {v(z)} \right)$ for $z \in P$. A fair binary row annihilates the graph if its dot product with every graph vector vanishes in $D_{J}$. This asks for zero in the sum of \hyperlink{corank-smoothing}{\S{}6} including the fixed pivots. Write $\pi_{0}$ for the probability for one row.

Each graph contributes $\pi_{0}^{N}$. At the uniform mass $\pi_{0} = 1/g$ the sum over graphs would be $g^{N - k}g^{- N} = 2^{- Jk^{2} + k\mathrm{\Delta}}$. The loss is $k\mathrm{\Delta}$ bits. There are at most $\left( {J + 1} \right)^{k}2^{k\mathrm{\Delta}}$ subgroups for a given $\mathrm{\Delta}$. Indeed $U/P$ has order $2^{\mathrm{\Delta}}$ and at most $k$ cyclic factors of lengths at most $J$. For each list of lengths padded with zeros, specify the quotient map by the images of the $k$ generators. We must therefore recover $2k\mathrm{\Delta}$ bits.

\subsection[7.1 When the normalized mass is too high]{7.1\enspace{}When the normalized mass is too high}

We need to control both the fraction of graphs that pass our tests and the factor $\pi_{0}^{N}$ for a passing graph. Counting all graphs with a high value of $g\pi_{0}$ at once would leave the latter factor uncontrolled. Instead we count the first crossing of a threshold, where the overshoot is at most a factor of two. Outside this event we use a maximal quiet subgroup to account for lost precision.

Call a graph \emph{quiet} if $S_{L}$ on $P$ is at most $1/N$ and

\begin{equation*}
\FMdisplay{613}{3.9em}{\prod\limits_{i\ \text{in the prefix}}b\left( {v_{i}(z)} \right) \leq 2^{- H},\quad H = N/672,\quad z \in P,\quad 2^{L}z \neq 0.} \tag*{(41)}
\end{equation*}

Recall $L = 4$. We choose $H$ so that $384H = 4N/7$, leaving $3Jk$ bits per witness in \hyperlink{corank-price}{\S{}8}. Among all graphs on $P$ the fraction quiet with $g\pi_{0} > c = 1 + 2/N$ is at most

\begin{equation*}
\FMdisplay{620}{3.9em}{2^{- 2k\mathrm{\Delta} - 10N}.} \tag*{(42)}
\end{equation*}

Apply \hyperlink{corank-smooth}{Lemma 6.1} with $\mathcal{L}$ indexed by the nonzero parameters killed by $2^{L}$, $\delta = \varepsilon = 1/N$, and

\begin{equation*}
\FMdisplay{624}{3.9em}{A = B/32,\quad s = \left\lfloor {7B/16} \right\rfloor,\quad a = \mathrm{\Delta} + \left\lfloor {B/32} \right\rfloor.} \tag*{(43)}
\end{equation*}

Indeed $h - \log_{2}g \geq B/2 - k + \mathrm{\Delta}$, so $h - \log_{2}g - a \geq 7B/16$. Since $1 + |\mathcal{L}| \leq 2^{4k} \leq 2^{A}$ and $m - s \geq B/16 - 1$, the quantity $2^{s - m}\left( {2^{A} + 1 + |\mathcal{L}|} \right)$ in \hyperlink{corank-smooth}{Lemma 6.1} is at most $2^{2 - B/32} \leq 1/\left( {2N} \right)$. The first exponent satisfies $Al \geq \left( {B/32} \right)\left( {B/2 - k + \mathrm{\Delta}} \right) > 2k\mathrm{\Delta} + 20N$. For the second use $2H/h \geq 1/336$ and $a \geq \mathrm{\Delta} + B/32 - 1$ to get

\begin{equation*}
\FMdisplay{634}{3.9em}{\left( {2Ha/h - 2\log_{2}\left( {2N} \right)} \right)s \geq \left( {\mathrm{\Delta}/336 + B/24576} \right)s \geq 2k\mathrm{\Delta} + 16N.} \tag*{(44)}
\end{equation*}

The first inequality uses $B/24576 \geq \sqrt{N}/24 \geq 2\log_{2}\left( {2N} \right) + 1/2$ for $v \geq 20$. For the second, $s \geq 672k$ since $7 \cdot 1536/16 = 672$, and $s \geq 3B/8$ gives $Bs/24576 \geq B^{2}/65536 \geq 16N$. Both exponents absorb $2e^{2}g \leq 2^{N + 4}$.

Restriction to subgroups preserves quietness. If an annihilated quiet graph has $g\pi_{0} > c$, restrict it along a chain from the trivial subgroup to $P$ with successive index two. The normalized mass starts at one and at most doubles per step, since $\pi_{0}$ cannot increase. Thus at the first crossing $c < g\pi_{0} \leq 2c$. For each $\mathrm{\Delta}$ at this crossing the probability of any such annihilated graph is at most

\begin{equation*}
\FMdisplay{647}{3.9em}{\left( {J + 1} \right)^{k}2^{k\mathrm{\Delta}}g^{N - k}2^{- 2k\mathrm{\Delta} - 10N}\left( {2c/g} \right)^{N} \leq \left( {J + 1} \right)^{k}2^{- Jk^{2} - 8N}.} \tag*{(45)}
\end{equation*}

\subsection[7.2 Retaining every possible quiet direction]{7.2\enspace{}Retaining every possible quiet direction}

Suppose a lift has $S_{L} \leq 1/N$. Forbid the parameters of order greater than $2^{L}$ failing the prefix test. Take $P$ maximal among subgroups avoiding them and containing all elements killed by $2^{L}$. Its graph is quiet. In cyclic coordinates

\begin{equation*}
\FMdisplay{652}{3.9em}{P = \bigoplus\limits_{i = 1}^{k}\left\langle u_{i} \right\rangle,\quad\text{ord}\left( u_{i} \right) = 2^{r_{i}},\quad L \leq r_{i} \leq J.} \tag*{(46)}
\end{equation*}

The two-torsion forces $k$ factors. The $2^{Lk}$ points killed by $2^{L}$ force all lengths to be at least $L$. Let $I = \left\{ {i:r_{i} < J} \right\}$ and $b_{0} = |I|$. Then $\mathrm{\Delta} = \sum_{i}\left( {J - r_{i}} \right) \leq b_{0}J$.

\section[8 The price of each deficient direction]{\FMtarget{corank-price}8\enspace{}The price of each deficient direction}

Maximality forces a failed Fourier test for each deficient direction. We will count the graphs on which all these failures can occur.

For $i \in I$, every coordinate of $u_{i}$ in $D_{J}^{k}$ is even since its order is less than $2^{J}$. Take $y_{i} \in U$ with $2y_{i} = u_{i}$. As a cyclic basis vector, $u_{i}$ has no half in $P$. Adjoining $y_{i}$ thus doubles $P$, and the extension contains a forbidden $w_{i}$ by maximality. Hence

\begin{equation*}
\FMdisplay{671}{3.9em}{w_{i} \in y_{i} + P,\quad z_{i} \coloneqq  2w_{i} \in u_{i} + 2P.} \tag*{(47)}
\end{equation*}

Doubling brings each witness back into $P$, where the graph records its evaluations. The next estimate will pay for either lift using that one recorded evaluation.

\subsection[8.1 Simultaneous evaluations]{8.1\enspace{}Simultaneous evaluations}

Fix the projected witnesses $z_{i}$. Draw a uniform graph, so each nonpivot coordinate is an independent uniform $v \in G = \text{Hom}\left( {P,D_{J}} \right)$. Conditional on the coset of $v$ modulo the subgroup killed by $2^{L}$, the evaluations $\left( {v\left( z_{i} \right)} \right)_{i \in I}$ are independent and uniform on shifted grids of $2^{L}$ points.

Indeed, a homomorphism into the order-$2^{L}$ subgroup of $D_{J}$ can assign arbitrary values there to all $u_{j}$, since $r_{j} \geq L$. The coefficient matrix of the $z_{i}$ on the selected basis vectors is the identity modulo two, hence invertible modulo $2^{L}$. Counting fibers of the resulting surjection gives the conditional law. This is all the independence we need.

\subsection[8.2 A moment on sixteen points]{8.2\enspace{}A moment on sixteen points}

For $x \in D_{J}$ write $t = x/2^{J}$ using an integer representative. If $2w = x$, then

\begin{equation*}
\FMdisplay{688}{3.9em}{{b(w)}^{384} \leq M(t) \coloneqq  \cos^{384}\left( {\pi t/2} \right) + \sin^{384}\left( {\pi t/2} \right).} \tag*{(48)}
\end{equation*}

On any shifted grid of sixteen points modulo one the average of $M$ is at most

\begin{equation*}
\FMdisplay{690}{3.9em}{2^{- 383}\sum\limits_{j = 0}^{12}\binom{384}{32j} < 1/12 < 2^{- 25/7}.} \tag*{(49)}
\end{equation*}

Indeed adding the powers cancels the odd binomial indices $i$. The remaining frequencies $96 - i/2$ survive grid averaging exactly when $32$ divides $i$. Their coefficients are nonnegative, so the maximum is the displayed sum at zero shift. There the sine terms supply the other half of a cosine grid. With $\rho = \exp\left( {- 3\pi^{2}/16} \right) < 4/25$, the cosine bound of \hyperlink{corank-short-lists}{\S{}5.2} gives

\begin{equation*}
\FMdisplay{696}{3.9em}{\frac{1}{16}\sum\limits_{j = - 15}^{16}\cos^{384}\left( {\pi j/32} \right) \leq \frac{1}{16}\left( {1 + 2\sum\limits_{j \geq 1}\rho^{j^{2}}} \right) \leq \frac{1}{16}\left( {1 + \frac{2\rho}{1 - \rho^{3}}} \right) < 1/12,} \tag*{(50)}
\end{equation*}

since $j^{2} \geq 1 + 3\left( {j - 1} \right)$ for integers $j \geq 1$.

For fixed witnesses $z_{i}$, their forbidden halves force the product of $M$ over the $hb_{0}$ evaluations $v_{j}\left( z_{i} \right)$ in the prefix to exceed $2^{- 384Hb_{0}}$ if $b_{0} > 0$. By the conditional grid law, independence across positions and Markov\textquoteright{}s inequality, the necessary tests hold on a fraction at most

\begin{equation*}
\FMdisplay{705}{3.9em}{2^{{({384H - 25h/7})}b_{0}} \leq 2^{- 3Jkb_{0}}} \tag*{(51)}
\end{equation*}

of all graphs. Indeed $h \geq N - k - B/2$ and $Jk \leq N - B$ give $25h/7 - 384H - 3Jk \geq 17B/14 - 25k/7 \geq 0$. The bound holds also for $b_{0} = 0$. We imposed no condition on $S_{L}$ in this count.

\section[9 Summing the bounds and deleting columns]{\FMtarget{corank-summing}9\enspace{}Summing the bounds and deleting columns}

Outside the crossing event the maximal quiet graph has $g\pi_{0} \leq c$. Group the subgroups by quotient type and $b_{0}$. For each group \hyperlink{corank-crossing}{\S{}7} gives at most $2^{k\mathrm{\Delta}}$ choices, with $\mathrm{\Delta} \leq Jb_{0}$. Fix one cyclic basis per subgroup. There are at most $g^{b_{0}}$ lists of projected witnesses. For a fixed list, \hyperlink{corank-price}{\S{}8} bounds the number of possible graphs before testing annihilation. Thus for each type and $b_{0}$ the probability cost is at most

\begin{equation*}
\FMdisplay{717}{3.9em}{2^{k\mathrm{\Delta}}g^{b_{0}}g^{N - k}2^{- 3Jkb_{0}}\left( {c/g} \right)^{N} \leq c^{N}2^{- Jk^{2}},} \tag*{(52)}
\end{equation*}

since $g^{- k} = 2^{- Jk^{2} + k\mathrm{\Delta}}$. The subgroup and the loss of precision cost $k\mathrm{\Delta}$ bits each. The witnesses cost $b_{0}\log_{2}g$ bits. Each cost is at most $Jkb_{0}$, so the unconditional grid bound pays for all three.

Sum over the $\left( {J + 1} \right)^{k}$ possible types and $k + 1$ values of $b_{0}$. Add the crossing bound over at most $N + 1$ values of $\mathrm{\Delta}$ and allow $N^{k}$ pivot orderings. Using $c^{N} \leq \exp(2)$ and $Jk \geq N - B - k$, the probability of the rank event with such a lift is at most

\begin{equation*}
\FMdisplay{730}{3.9em}{16N^{k}\left( {J + 1} \right)^{k}\left( {k + 1} \right)2^{- Jk^{2}} \leq 2^{- {({N - B - k - 6v})}k}.} \tag*{(53)}
\end{equation*}

\subsection[9.1 Deleting several columns at once]{9.1\enspace{}Deleting several columns at once}

Otherwise \hyperlink{corank-short-lists}{\S{}5.2} gives a list of $d$ independent kernel vectors modulo two. For a fixed list, choose $d$ pivot columns deterministically by elimination modulo two. Given all remaining columns the list forces every deleted bit, at cost $2^{- Nd}$. Delete also the last $d$ rows. Rank cannot increase, so the remaining square has deficiency at least $k - d$ on the rank event. Since all the forced bits are independent of the retained square before imposition of the relations,

\begin{equation*}
\FMdisplay{736}{3.9em}{P\left( {N,k} \right) \leq 2^{- {({N - B - k - 6v})}k} + \sum\limits_{d = 1}^{k}2^{- {({N - B})}d}P\left( {N - d,k - d} \right).} \tag*{(54)}
\end{equation*}

Apply induction on $k$ starting with $P\left( {N,0} \right) = 1$. The error $E = 1540k + 1025\sqrt{N}$ of \hyperlink{corank-lifting}{\S{}5} drops by at least $d$ when both arguments drop by $d$. Thus after division by $2^{- {({N - E})}k}$ the sum costs at most $\sum_{d \geq 1}2^{- {({E - B})}d} \leq 1/3$. The first term costs at most one half since $E - B - k - 6v \geq 1$. This proves the bit estimate.

\section[10 Rectangles and exact rank]{\FMtarget{corank-rectangles}10\enspace{}Rectangles and exact rank}

\begin{fmstatement}
\FMtarget{corank-rect}\textbf{\color{ink}Corollary 10.1.}\enspace Let $A$ be an $m \times n$ matrix of independent fair signs with $m \leq n$. For every $\varepsilon > 0$, uniformly over $1 \leq k < m \leq n$ with $n$ sufficiently large,

\begin{equation*}
\FMdisplay{751}{3.9em}{2^{- nk} \leq \text{Pr}\left( {\text{rank}\ A = m - k} \right) \leq \text{Pr}\left( {\text{rank}\ A \leq m - k} \right) \leq 2^{- {({1 - \varepsilon})}nk}.} \tag*{(55)}
\end{equation*}
For independent fair bits the bounds hold for $1 \leq k \leq m \leq n$.
\end{fmstatement}

Append $n - m$ independent rows. The rank increases by at most $n - m$, so the deficiency can only increase. The square upper bounds for signs and bits proved in \hyperlink{corank-explicit}{\S{}11} therefore apply with the same cutoff on $n$, however small $m$ is.

For the lower bound put $t = m - k$. By Odlyzko\textquoteright{}s projection bound \hyperlink{cite.corank-ref-O81}{[O81, Theorem 2 and Lemma 1, pp. 194\textendash{}195]}, \hyperlink{cite.corank-ref-O}{[O, proof of Proposition 2.2]}, a span of dimension $j$ contains at most $2^{j}$ cube vertices, since projection onto $j$ suitable coordinates is injective. For $t \geq 1$ the first $t$ rows are independent with probability at least $1 - \sum_{j = 0}^{t - 1}2^{j - n} \geq 1 - 2^{- k}$. Require each remaining row to equal the first row or its negative. For bits use the first row or zero. These two distinct choices give conditional probability $2^{{({1 - n})}k}$. Now $\left( {1 - 2^{- k}} \right)2^{k} \geq 1$ gives the lower bound at exact rank. For $t = 0$ only the zero bit matrix qualifies.

\section[11 Proof of the explicit error bound]{\FMtarget{corank-explicit}11\enspace{}Proof of the explicit error bound}

For either probability $p$ of \hyperlink{corank-rect}{Corollary 10.1} we prove the \hyperlink{corank-minimum}{minimum in }\hyperlink{corank-intro}{\S{}1}. The lower bound follows from \hyperlink{corank-rectangles}{\S{}10}. Padding and \hyperlink{corank-border}{\S{}1.2} give $p \leq P\left( {N,k} \right)$ with $N = n$ for bits and $N = n - 1$ for signs. For $n \geq 3$, \hyperlink{corank-summing}{\S{}9} gives

\begin{equation*}
\FMdisplay{772}{0pt}{1 + \frac{\log_{2}p}{nk} \leq \frac{n - N + 1540k + 1025\sqrt{N}}{n},}
\end{equation*}

which yields the first term. At $n = 2$ both bounds are automatic.

For the logarithmic term assume $u = \log_{2}n > 6350$. Fix rank $1 \leq t \leq N - k$ and put $R = N - t$. Set

\begin{equation*}
\FMdisplay{777}{0pt}{Q = \left\lfloor {\left( {u - 10\log_{2}u} \right)/4} \right\rfloor,\quad j = \min\left( {R,\left\lceil {t/\left( {Q - 1} \right)} \right\rceil} \right),\quad a = t + j.}
\end{equation*}

Fix the pivot positions. Sum in \hyperlink{corank-completions}{\S{}2} from step $R$ down through $j + 1$ at a cost of at most $t + 7n/u$ bits per step by \hyperlink{corank-moments}{\S{}4}. The remaining square has order $a$, real rank $t$ and deficiency $j$. Summing over the pivot entries counts each such square at most once, giving at most $2^{a^{2}}P\left( {a,j} \right)$ choices. By \hyperlink{corank-summing}{\S{}9} the total cost in bits is at most

\begin{equation*}
\FMdisplay{785}{0pt}{Nt + \left( {R - j} \right)7n/u + j\left( {1540j + 1025\sqrt{a}} \right).}
\end{equation*}

Both errors per step are at most $6320N/u$ even for small $a$. Indeed $j \leq N/\left( {Q - 1} \right) + 1 \leq 4.1N/u$ and $1025\sqrt{N} \leq N/u$. Thus the count costs at most $Nt + 6320NR/u$ bits, also valid at rank zero where there is only one matrix.

Allow $\binom{N}{R}^{2} \leq n^{2R}$ pivot locations and at most $N + 1$ ranks, costing at most $4Ru \leq NR/u$ further bits. The resulting bound $N^{2} - \left( {1 - 6321/u} \right)NR$ is largest at $R = k$. Division by $2^{N^{2}}$ gives

\begin{equation*}
\FMdisplay{797}{0pt}{1 + \frac{\log_{2}p}{nk} \leq \frac{n - N}{n} + \frac{6321N}{nu} \leq \frac{6350}{u}.}
\end{equation*}

This proves \hyperlink{corank-main}{Theorem 1.1} and \hyperlink{corank-rect}{Corollary 10.1}.

\section[12 Counting copies at every deficiency]{\FMtarget{corank-wide}12\enspace{}Counting copies at every deficiency}

Take an $m \times n$ matrix of independent fair signs. A row \emph{type} identifies a row with its negative, and likewise for columns. Write $S\left( {m,r} \right)$ for the number of partitions of $m$ labels into $r$ nonempty classes. These Stirling numbers enter because at rank $r$ the simplest possibility is to use just $r$ row types.

\begin{fmstatement}
\FMtarget{corank-wide-count}\textbf{\color{ink}Theorem 12.1.}\enspace Put $r = m - k$, $g = n - m$ and $\xi = 2^{15}/\log_{2}n$. As $n\rightarrow\infty$, uniformly for $1 \leq k < m$ and $g \geq \xi n$, the probabilities of rank $r$ and of rank at most $r$ are both

\begin{equation*}
\FMdisplay{812}{0pt}{2^{- {({n - 1})}k}S\left( {m,r} \right)\left( {1 + O\left( {\exp\left( {- cg} \right)} \right)} \right)}
\end{equation*}
for an absolute $c > 0$. Given either event, the partition of the rows into types is within $O\left( {\exp\left( {- cg} \right)} \right)$ in total variation of a uniform partition into $r$ classes.
\end{fmstatement}

This includes every fixed limiting aspect ratio $n/m > 1$ and even $g \sim n/\left( {\log_{2}n} \right)^{3/4}$. The range is asymptotic and remains empty until $\log_{2}n > 2^{15}$. For fair bits of size $m \times n$ and target rank $r$, \hyperlink{corank-border}{\S{}1.2} preserves $k$. Evaluate both the hypotheses and the two probability formulas at $\left( {m + 1,n + 1,r + 1} \right)$.

Fix a partition and fill one representative of each class freely. Copying up to sign costs $n - 1$ bits for each of the other $k$ rows. The representatives are independent for $r = 1$, and except for a fraction $2^{- n + o{(n)}}$ for $r \geq 2$ by \hyperlink{corank-rect}{Corollary 10.1}, uniformly in the partition. Then the partition is unique and the relative signs are independent fair signs. This gives the lower bound. The upper bound leaves a fraction $O\left( {\exp\left( {- cg} \right)} \right)$ outside these cases, proving the conditional assertion.

The two orientations have equal weight on squares. At $r \geq 2\log_{2}n$ their combined equivalent is $2S\left( {n,r} \right)2^{- {({n - 1})}k}$. To bound the overlap, choose both partitions, the $2k$ relative signs and the signs on the $r \times r$ intersections of representatives. Relative to one side the count is at most

\begin{equation*}
\FMdisplay{833}{0pt}{S\left( {n,r} \right)2^{{({1 - r})}k} \leq \left( {nr2^{1 - r}} \right)^{k} \leq \left( {2r2^{- r/2}} \right)^{k},}
\end{equation*}

since choosing representatives and assigning the remaining positions gives $S\left( {n,r} \right) \leq \binom{n}{k}r^{k}$. At much smaller ranks \hyperlink{corank-second-count}{Theorem C.1} also covers squares.

\subsection[12.1 Beyond the copy count]{\FMtarget{corank-wide-residuals}12.1\enspace{}Beyond the copy count}

Divide labelled counts by $2^{m + n}$ as in \hyperlink{corank-types}{Appendix~C.1}. The copy prescriptions for $j$ classes have normalized count

\begin{equation*}
\FMdisplay{837}{0pt}{F_{j}\left( {m,n} \right) = 2^{- j}S\left( {m,j} \right)2^{{({j - 1})}n},\quad F = F_{r}\left( {m,n} \right).}
\end{equation*}

To convert any count in these units to probability multiply by $2^{m + n - mn}$. Thus $2^{m + n - mn}F = C\left( {m,n} \right)$. These are counts with multiplicity. If two representatives agree up to sign the intended rank fails and different partitions may describe the same array. We shall also need the following two kinds of prescriptions.

\textbf{Four rows.} Use $r + 1$ classes. Choose four representatives with a signed sum zero. There are eight sign patterns up to reversal and each column then admits six choices on the four rows. This gives

\begin{equation*}
\FMdisplay{841}{0pt}{H = \frac{8\binom{r + 1}{4}S\left( {m,r + 1} \right)}{2^{r + 1}}\left( {3 \cdot 2^{r - 1}/4} \right)^{n}.}
\end{equation*}

\textbf{One exceptional column.} Use $r - 1$ classes on all but one column. Choose that column freely. It can split some or all of the classes into two types. Its position, its entries and the change of normalization give

\begin{equation*}
\FMdisplay{843}{0pt}{J_{\ast} = n2^{m - 1}F_{r - 1}\left( {m,n - 1} \right).}
\end{equation*}

\begin{fmstatement}
\FMtarget{corank-wide-second}\textbf{\color{ink}Theorem 12.2.}\enspace In the range of \hyperlink{corank-wide-count}{Theorem 12.1} with $r \geq n^{1/3}$, the normalized counts at rank $r$ and at rank at most $r$ both equal

\begin{equation*}
\FMdisplay{847}{0pt}{F + H + J_{\ast} + O\left( {\exp\left( {- cr} \right)\left( {H + J_{\ast}} \right)} \right).}
\end{equation*}
At rank $r$ with more than $r$ types on both sides omit $F$. Within this last count, the parts with exactly $r + 1$ row types and with a column whose deletion lowers rank have respective main terms $H$ and $J_{\ast}$ with the same absolute error.
\end{fmstatement}

At $k = 1$, converting $H$ to a probability gives $8\binom{m}{4}\left( {3/8} \right)^{n}$, the correction stated by Kahn, Komlós and Szemerédi \hyperlink{cite.corank-ref-KKS}{[KKS, remark after Corollary 4(a), p. 238]} for $4 \leq m \leq n - C$. On squares the two orientations together give the second term of Arratia and DeSalvo\textquoteright{}s lower bound for singularity \hyperlink{cite.corank-ref-AD}{[AD, preprint v2, Theorem 1, pp. 5\textendash{}6]}.

The error in \hyperlink{corank-wide-second}{Theorem 12.2} can exceed the smaller of $H$ and $J_{\ast}$. The exceptional column plays the role of the exceptional type in the opposite pairs of \hyperlink{corank-types}{Appendix~C.1}. There all $2\left( {r - 1} \right)$ row types occur and the exceptional column type may repeat. At proportional rank some classes may remain unsplit.

\subsection[12.2 The two orientations at every width]{12.2\enspace{}The two orientations at every width}

Write $F^{\top},H^{\top},J_{\ast}^{\top}$ for the same prescriptions with $m,n$ interchanged, keeping $r$ fixed. Let $R = H + J_{\ast} + H^{\top} + J_{\ast}^{\top}$.

\begin{fmstatement}
\FMtarget{corank-proportional-count}\textbf{\color{ink}Theorem 12.3.}\enspace There is an absolute $c > 0$ such that uniformly for $m \leq n$,

\begin{equation*}
\FMdisplay{867}{0pt}{r \geq 2\log_{2}n,\quad k = m - r \geq 1,}
\end{equation*}

the normalized counts at rank $r$ and at rank at most $r$ both equal

\begin{equation*}
\FMdisplay{870}{0pt}{F + F^{\top} + R + O\left( {\exp\left( {- cr} \right)R} \right).}
\end{equation*}

At rank $r$ with more than $r$ types on both sides omit $F + F^{\top}$.

Given either rank event, the law of the matrix is within $O\left( {\exp\left( {- cr} \right)} \right)$ in total variation of the following experiment. Use rows for $m < n$ and toss a fair coin between rows and columns for $m = n$. Choose a uniform partition of that side into $r$ classes. Give each class an independent uniform sign word and copy it with independent fair relative signs.
\end{fmstatement}

For $m < n$ the term $F^{\top}$ is exponentially smaller in $r$ than $F$, yet it can exceed the error. Take $m = n - 1$ and $r = \left\lfloor {n/3} \right\rfloor$. Then $R \sim J_{\ast}$ by \hyperlink{corank-wide-transition}{\S{}12.6} and \hyperlink{corank-proportional-finish}{Appendix~F.4} since $k/n\rightarrow 2/3 > \log_{2}\left( {3/2} \right)$. Cancelling in \hyperlink{corank-wide-residuals}{\S{}12.1} gives $F^{\top}/J_{\ast} = S\left( {n,r} \right)/\left( {nS\left( {n - 1,r - 1} \right)} \right) \geq 1/n$, where the inequality follows by adjoining a singleton.

Two extra columns can also leave the transposed copies ahead of both corrections. Take $m = n - 2$, $r = \left\lfloor \sqrt{n} \right\rfloor$. By occupancy as in \hyperlink{corank-bridge-count}{Appendix~G.2}, $F^{\top}/F \sim \left( {r/2^{r - 1}} \right)^{2}$ and $R \sim J_{\ast}$. Thus

\begin{equation*}
\FMdisplay{891}{0pt}{\log_{2}\left( {F^{\top}/R} \right) = \left( {\log_{2}e - 1} \right)\sqrt{n} + O\left( {\log n} \right).}
\end{equation*}

\textbf{Combining the six counts for $r \geq 2\log_{2}n$.} Put $u = \log_{2}n$, $g = n - m$ and $\xi = 2^{15}/u$. Take $c_{0} > 0$ sufficiently small. Read the first applicable line. The third column bounds the absolute error divided by $R = H + J_{\ast} + H^{\top} + J_{\ast}^{\top}$. Here $a > 0$ can be reduced to the smallest of the constants in these five estimates.

\par\medskip\noindent\begingroup\small\centering
\setlength{\tabcolsep}{5pt}
\FMfit{table 1}{\linewidth}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Range} & \textbf{Method} & \textbf{Error over $R$} & \textbf{Proof} \\
\midrule
$k \leq c_{0}n$ & Cube sections & $O\left( {\exp\left( {- an} \right)} \right)$ & \hyperlink{corank-relative-six}{Appendix~I.9} \\
$r < n^{1/3}$ & Opposite pairs & $O\left( {\exp\left( {- ar} \right)} \right)$ & \hyperlink{corank-bridge-count}{Appendix~G.2} \\
$g \geq \xi n$ & Successive spans & $O\left( {\exp\left( {- ar} \right)} \right)$ & \hyperlink{corank-wide-second}{Theorem 12.2} \\
$r \leq \sqrt{n}u^{2}$ & Two sets of lines & $O\left( {\exp\left( {- ar} \right)} \right)$ & \hyperlink{corank-bridge-count}{Appendix~G.2} \\
Remaining ranks & One pivot & $O\left( {\exp\left( {- ar} \right)} \right)$ & \hyperlink{corank-proportional-proof}{Appendix~F} \\
\bottomrule
\end{tabular}%
}\par\endgroup\medskip

The first line pays for all omissions in units of $H \leq R$, using \hyperlink{corank-square-endpoint}{Lemma H.2} at square deficiency one. For \hyperlink{corank-every-rank}{Theorem 1.2} we can use \hyperlink{corank-few-count}{Theorem 12.4} directly instead. After the first line $k \geq Ln/u$ eventually for any fixed $L$. For $r < n^{1/3}$ the occupancy loss is $\exp\left( {- \mathrm{\Omega}\left( {m/r} \right)} \right)$ and $n2^{- r} \leq 2^{- r/2}$. At equality $r = n^{1/3}$ the wide estimate applies if $g \geq \xi n$, including the boundary. In that range the transpose costs $\exp\left( {- \mathrm{\Omega}(r)} \right)J_{\ast}$ or less by \hyperlink{corank-proportional-finish}{Appendix~F.4}. Otherwise \hyperlink{corank-bridge-count}{Appendix~G.2} covers ranks through $\sqrt{n}u^{2}$, inclusive. The last proof also estimates ranks down to $r/2$ to handle the tail.

\subsection[12.3 The copy law at small deficiency]{12.3\enspace{}The copy law at small deficiency}

\begin{fmstatement}
\FMtarget{corank-few-count}\textbf{\color{ink}Theorem 12.4.}\enspace There are absolute $c,\gamma > 0$ such that uniformly for $1 \leq k < m \leq n$, $k \leq cn$, both probabilities of rank $r = m - k$ and rank at most $r$ are

\begin{equation*}
\FMdisplay{925}{0pt}{\left( {1 + \mathbf{1}_{m = n}} \right)C\left( {m,n} \right)\left( {1 + O\left( {\exp\left( {- \gamma n} \right)} \right)} \right).}
\end{equation*}
Given either event, the experiment in \hyperlink{corank-proportional-count}{Theorem 12.3} has total variation error $O\left( {\exp\left( {- \gamma n} \right)} \right)$.
\end{fmstatement}

The proof is in \hyperlink{corank-few-proof}{Appendix~H}.

\textbf{Inputs to the equivalent.} At small deficiency \hyperlink{corank-few-count}{Theorem 12.4} proves the equivalent independently of the finer expansion in \hyperlink{corank-relative}{\S{}12.8}. At larger deficiencies we use the proof in \hyperlink{corank-proportional-proof}{Appendix~F} and \hyperlink{corank-bridge}{Appendix~G}. Neither the equivalent nor the uniform rate uses approximate duality or a singularity estimate from another paper.

\FMtarget{corank-rank-assembly}\emph{Proof of \hyperlink{corank-every-rank}{Theorem 1.2}.}~ Write $k = m - r$, $g = n - m$, $u = \log_{2}n$. In units of \hyperlink{corank-wide-residuals}{\S{}12.1} the proposed main term is $Q = F + F^{\top}$ for $r \geq 3$ and $Q = F$ otherwise. We treat both events together.

\textbf{Small deficiency.} Use \hyperlink{corank-few-count}{Theorem 12.4} when $k \leq cn$, taking $c < 1/6$. On squares $r \geq 3$ eventually. Only on proper rectangles with $r \geq 3$ need we restore an omitted term. Here

\begin{equation*}
\FMdisplay{937}{0pt}{F^{\top}/F = 2^{- {({r - 1})}g}S\left( {n,r} \right)/S\left( {m,r} \right).}
\end{equation*}

For $r \geq n/2$ the recurrence bound in \hyperlink{corank-proportional-finish}{Appendix~F.4} gives at most $\left( {r^{2}2^{1 - r}} \right)^{g}$, exponentially small even at $g = 1$. Otherwise $g \geq n/3$. Using $S\left( {n,r} \right) \leq r^{n}$ and $S\left( {m,r} \right) \geq r^{m - r}$ gives at most

\begin{equation*}
\FMdisplay{944}{0pt}{r^{r}\left( {r2^{1 - r}} \right)^{g} \leq 2^{ru - rg/8},}
\end{equation*}

exponentially small even at $r = 3$ since $\log_{2}r \leq 7r/8 - 1$ for $r \geq 3$.

\textbf{Larger deficiency.} Now $m > k > cn$, so $k \geq Ln/u$ eventually for any fixed $L$. This lets us use \hyperlink{corank-proportional-count}{Theorem 12.3} at $r \geq 2u$ without its separate small-deficiency argument. Its error is measured against $R$. By \hyperlink{corank-wide-transition}{\S{}12.6},

\begin{equation*}
\FMdisplay{953}{0pt}{H/F \leq 4r\binom{r + 1}{4}2^{2m/{({r + 1})}}\left( {3/4} \right)^{n},\quad J_{\ast}/F \leq 4n\binom{r}{2}2^{- r - g}.}
\end{equation*}

The first is at most $2^{- n/3}$ eventually since $2m/\left( {r + 1} \right) \leq n/u$. The second is $O\left( {r^{2}2^{- r/2}} \right)$ since $n \leq 2^{r/2}$.

To check the transposes, the recurrence bound at $j = r,r \pm 1$ gives $S\left( {n,j} \right)/S\left( {m,j} \right) \leq r^{2g}$ for large $r$, even starting at $m = r + 1$. Thus

\begin{equation*}
\FMdisplay{962}{0pt}{H^{\top}/H \leq \left( {r^{2}\left( {4/3} \right)2^{1 - r}} \right)^{g},\quad J_{\ast}^{\top}/J_{\ast} \leq \left( {m/n} \right)\left( {r^{2}2^{3 - r}} \right)^{g}.}
\end{equation*}

The latter ratio gains $2^{g}$ from the free line and loses $2^{{({r - 2})}g}$ on the other lines. Both bounds are at most one. Hence $R/Q = O\left( 2^{- r/3} \right) = o(1)$ uniformly, including $r = 2u$.

For $16 \leq r < 2u$ we have $512r^{2}\left\lceil {\log_{2}\left( {2r} \right)} \right\rceil = o(m)$. In \hyperlink{corank-second-count}{Theorem C.1} the correction $R$ now uses opposite pairs. The total deviation divided by $Q$ is at most $2\exp\left( {- m/\left( {4r} \right)} \right) \leq 2\exp\left( {- cn/\left( {8u} \right)} \right)$.

\textbf{Bounded ranks.} For $r \leq 15$ put $U = 2^{r - 1}$. We have $Q \geq F \geq 2^{- r}r^{m - r}U^{n}$. By \hyperlink{corank-model-counts}{Appendix~C.3} copy failures cost at most $2^{r - m}Q$. For $r \geq 3$ the overlap divided by $Q$ is at most $2^{r^{2} + r}r^{r}\left( {r/U} \right)^{n} = O\left( \left( {3/4} \right)^{n} \right)$. At $r \leq 2$ projection forces $r$ types on each side at rank $r$, so we count rows alone.

Complete the remaining tables as in \hyperlink{corank-complete-templates}{Appendix~C.4}. There are boundedly many, since projection bounds either size by $U$. A table of sizes $a,b$ contributes at most $\left( {ab} \right)^{m}b^{g}$. At lower ranks \hyperlink{corank-group-lemma}{Lemma D.1} gives $ab \leq rU/2$. At rank three both sizes cannot exceed three since $16 > 3U$. At $4 \leq r \leq 15$ with both sizes above $r$ we have

\begin{equation*}
\FMdisplay{989}{0pt}{\frac{ab}{rU} \leq \max\left\{ {\frac{3\left( {r + 1} \right)}{4r},1 - \frac{5}{8r}} \right\} \leq \frac{23}{24}.}
\end{equation*}

Indeed above the first bound, sorting the sizes and applying \hyperlink{corank-groups}{Appendix~D.2} with $s = r - q \geq 1$ extra signs gives $ab/U \leq q + sqE/C \leq q + 3s/8$. This makes the remaining terms $o(Q)$. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\subsection[12.4 Which rank gives the largest error?]{\FMtarget{corank-profile}12.4\enspace{}Which rank gives the largest error?}

There are two candidates. One exceptional column can split almost every class of copies in two. Its contribution relative to copies peaks near $\sqrt{m/\log 2}$. A relation on four of five row types has less room to grow with $m$ but loses less with each extra column. It can win at rank four.

Write $P_{r}$ for either probability of \hyperlink{corank-every-rank}{Theorem 1.2} and $Q_{r}$ for its displayed main term. Call an array a copy array if at least one side has at most $r$ types. To sample one, choose rows or columns with weights $C\left( {m,n} \right),C\left( {n,m} \right)$, using only rows at $r \leq 2$. Draw the corresponding copy prescription uniformly, including choices that fall short of rank $r$. For total variation we compare to the law conditional on the chosen rank event.

\begin{fmstatement}
\FMtarget{corank-worst-error}\textbf{\color{ink}Proposition 12.5.}\enspace As $m\rightarrow\infty$ take any $n \geq m$. Put $g = n - m$, $a = \log 2$, $\rho = \sqrt{m/a}$ and

\begin{equation*}
\FMdisplay{1007}{0pt}{A = 4\left( {15/16} \right)^{m}\left( {3/4} \right)^{g},\quad B(r) = 4nr2^{- g - r}\left( {1 - 1/r} \right)^{m}.}
\end{equation*}

Define $j$ by $\tau_{j - 1} < m \leq \tau_{j}$, where

\begin{equation*}
\FMdisplay{1010}{0pt}{\tau_{i} = \frac{\log 2 - \log\left( {1 + \frac{1}{i}} \right)}{- \log\left( {1 - \frac{1}{i^{2}}} \right)}\quad\left( {i \geq 2} \right).}
\end{equation*}

Then $j = \rho + O(1)$. Set $M = \max\left\{ {A,B(j)} \right\}$. For $X_{r}$ take any one of

\begin{enumerate}
\item the relative error $P_{r}/Q_{r} - 1$,
\item the conditional probability of being outside the copy arrays,
\item the total variation error of the sampler above.
\end{enumerate}

Uniformly in width, for some absolute $c > 0$,

\begin{equation*}
\FMdisplay{1016}{0pt}{\sum\limits_{1 \leq r < m}\left| {X_{r} - \mathbf{1}_{r = 4}A - B(r)} \right| = O\left( {\exp\left( {- c\sqrt{m}} \right)M} \right).}
\end{equation*}

In every case $\max_{1 \leq r < m}\left| X_{r} \right| = M\left( {1 + O\left( {\exp\left( {- c\sqrt{m}} \right)} \right)} \right)$. Eventually its rank is unique, $j$ if $B(j) > A$ and four if $A > B(j)$. Equality is eventually impossible.
\end{fmstatement}

The second quantity is the least total variation error of \emph{any} law supported on copy arrays. Restricting the target law to them and renormalizing attains the lower bound. Thus the elementary sampler has the optimal worst error to leading order. Its orientation weights matter. At exact rank $r = 3$ with $g = 1$, the fraction requiring the column orientation tends to $3/7$ since $F^{\top}/F\rightarrow 3/4$ and the overlap is negligible.

\emph{Proof.}~ \textbf{The two scales.} In the proof $c$ denotes a positive absolute constant which may decrease from line to line. Put

\begin{equation*}
\FMdisplay{1026}{0pt}{E = \frac{4n\rho}{\sqrt{2}}2^{- g}\exp\left( {- 2a\rho} \right),\quad t = r/\rho.}
\end{equation*}

For $r \geq 2$, $\log\left( {1 - x} \right) \leq - x - x^{2}/2$ gives

\begin{equation*}
\FMdisplay{1029}{0pt}{\log\frac{B(r)}{E} \leq \log t + \frac{a}{2}\left( {1 - t^{- 2}} \right) - \frac{a\rho\left( {t - 1} \right)^{2}}{t}.}
\end{equation*}

Thus $B(r) = O(E)$, with an extra factor $\exp\left( {- \mathrm{\Omega}(\rho)} \right)$ outside $\rho/2 \leq r \leq 3\rho$. At $r = \rho + O(1)$ Taylor expansion gives $B(r)/E = 1 + O\left( {1/\rho} \right)$. Moreover

\begin{equation*}
\FMdisplay{1035}{0pt}{\log\frac{B\left( {i + 1} \right)}{B(i)} = \log\frac{i + 1}{2i} + m\log\frac{i^{2}}{i^{2} - 1}}
\end{equation*}

has the sign of $m - \tau_{i}$ for $i \geq 2$. The thresholds increase strictly since the numerators increase and the positive denominators decrease. They satisfy $\tau_{i} = ai^{2} - i + O(1)$. This proves the assertion about $j$ and $B(j) \sim E$. Both $A$ and $E$ are $\exp\left( {- \mathrm{\Omega}(\rho)} \right)$ uniformly, since $n2^{- g} \leq m$.

\textbf{One count for the three errors.} In units of \hyperlink{corank-wide-residuals}{\S{}12.1} write $Q$ as in \hyperlink{corank-rank-assembly}{the proof of }\hyperlink{corank-every-rank}{Theorem 1.2}. At rank $r$ let $V,T$ count the matrices inside and outside the copy arrays respectively. Let $L$ count all lower ranks. The sampler has $Q$ prescriptions in these units and covers each of the $V$ successes at least once. Thus $V \leq Q$. Put $N = V + T$ or $V + T + L$ as appropriate, so $P_{r}/Q_{r} = N/Q$.

The conditional mass outside copies lies between $T/N$ and the total variation error. The latter is at most $1 - V/\max\left( {N,Q} \right)$ by the common mass on successful copies. If $N \geq Q$ this upper bound is at most $\left( {T + L} \right)/N$. If $N < Q$ it equals $\left( {Q - V} \right)/Q$, and $T < Q - V$. We charge every lower rank to $L$, including lower ranks with copies. Hence it suffices at each rank to show

\begin{equation*}
\FMdisplay{1063}{0pt}{\frac{Q - V + L}{Q} = O(\eta),\quad\frac{T}{Q} = \mathbf{1}_{r = 4}A + B(r) + O(\eta),\quad\eta = M\exp\left( {- c_{0}\rho} \right)}
\end{equation*}

for some sufficiently small absolute $c_{0} > 0$. Indeed $N/Q = 1 + O(M)$, so the change of denominator costs $O\left( M^{2} \right) = O(\eta)$. Summing over ranks absorbs a factor $m$ by reducing the constant in the exponent.

The table gives the comparisons for these estimates. Use the first applicable line. A term exponentially smaller than either $A$ or $E$ in $\rho$ fits the error, even when that scale is the smaller one.

\par\medskip\noindent\begingroup\small\centering
\setlength{\tabcolsep}{5pt}
\FMfit{table 2}{\linewidth}{%
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Range} & \textbf{Input} & \textbf{What to compare} \\
\midrule
$r \geq 2\log_{2}n$ & \hyperlink{corank-proportional-count}{Theorem 12.3} & $H$ against $AF$, $J_{\ast}$ against $EF$ \\
$r \geq 16$, $g \leq m$ & \hyperlink{corank-second-count}{Theorem C.1} & Opposite pairs against $EF$ \\
$r \leq 3$ & Projection and \hyperlink{corank-group-lemma}{Lemma D.1} & Copy losses against $AF$ \\
$r = 4$ & \hyperlink{corank-finite-count}{Appendix~C.5} & Keep both orientations of $H$ \\
$g \geq m$ & \hyperlink{corank-table-code}{Appendix~D.1} & The factor $\left( {5/8} \right)^{g}$ against $A$ \\
Remaining $5 \leq r \leq 15$ & \hyperlink{corank-groups}{Appendix~D.2} & Compare with $E$ first, then $A$ \\
\bottomrule
\end{tabular}%
}\par\endgroup\medskip

\textbf{Ranks at least $2\log_{2}n$.} Use \hyperlink{corank-proportional-count}{Theorem 12.3} at all deficiencies. The three counts there give

\begin{equation*}
\FMdisplay{1090}{0pt}{Q - V + L = O\left( {\exp\left( {- cr} \right)R} \right),\quad T = R + O\left( {\exp\left( {- cr} \right)R} \right).}
\end{equation*}

To see the first bound subtract $T$ from the exact count, then subtract the exact count from the tail. By the transpose bounds in \hyperlink{corank-rank-assembly}{the proof of }\hyperlink{corank-every-rank}{Theorem 1.2},

\begin{equation*}
\FMdisplay{1092}{0pt}{R/Q = \left( {1 + O\left( {\exp\left( {- cr} \right)} \right)} \right)\left( {H + J_{\ast}} \right)/F,}
\end{equation*}

with exact cancellation of the factors two on squares. For $r \geq 5$ we have

\begin{equation*}
\FMdisplay{1094}{0pt}{H/F = O\left( {\exp\left( {- cm} \right)A} \right).}
\end{equation*}

Indeed \hyperlink{corank-wide-transition}{\S{}12.6} bounds the ratio to $A$ by $O\left( r^{5} \right)2^{2m/{({r + 1})}}\left( {4/5} \right)^{m}$ and $r \leq m$. For $r \geq 6$ use $2^{2/7}\left( {4/5} \right) < 1$, and for $r = 5$ use occupancy in \hyperlink{corank-crossover}{Appendix~C.2} to give $O\left( \left( {24/25} \right)^{m} \right)$ instead.

For $r \leq 3\rho$ occupancy similarly gives $J_{\ast}/F = B(r)\left( {1 + O\left( {\exp\left( {- c\rho} \right)} \right)} \right)$. Below $\rho/2$ the small size of $B(r)$ absorbs the weaker precision $\exp\left( {- \mathrm{\Omega}(r)} \right)$. Above $3\rho$ the bound $J_{\ast}/F \leq 2nr^{2}2^{- g - r}$ is exponentially small in $\rho$ compared with $E$. This proves both estimates in this range.

\textbf{Ranks below $2\log_{2}n$.} Here $B(r) = O(\eta)$. For $g \leq m$ we have $r < \rho/2$ eventually. For $g \geq m$ use

\begin{equation*}
\FMdisplay{1116}{0pt}{E/A = \left( {n\rho/\sqrt{2}} \right)\exp\left( {- 2a\rho} \right)\left( {16/15} \right)^{m}\left( {2/3} \right)^{g} = \exp\left( {- \mathrm{\Omega}(n)} \right).}
\end{equation*}

If $g \leq m$ and $r \geq 16$ apply \hyperlink{corank-second-count}{Theorem C.1} and the same subtraction with its $R$. By \hyperlink{corank-crossover}{Appendix~C.2} the transpose terms cost at most a constant times the direct terms. We have already bounded $H/F$. By \hyperlink{corank-types}{Appendix~C.1} and occupancy,

\begin{equation*}
\FMdisplay{1121}{0pt}{\frac{J}{F} \leq 2r\left( {1 - 1/r} \right)^{m}2^{- g}\left( {1 + 2^{2 - r}} \right)^{n} \leq 2r2^{- g}\exp\left( {- m/\left( {2r} \right)} \right),}
\end{equation*}

since $2^{3 - r} \leq 1/\left( {2r} \right)$ and $n \leq 2m$. This is $O(\eta)$ by comparison with $E$.

It remains to treat $r \leq 15$ and the very wide case $g \geq m$. We give the details since the rank-four term comes from this range. Write $U = 2^{r - 1}$ and use $F \geq 2^{- r}r^{m - r}U^{n}$. By \hyperlink{corank-model-counts}{Appendix~C.3} row failures cost at most $2^{r - n}F$. At $r \geq 3$, column failures and overlap divided by $F$ cost at most

\begin{equation*}
\FMdisplay{1133}{0pt}{2^{r - m}r^{r}\left( {r/U} \right)^{g} + 2^{r^{2} + r}r^{r}\left( {r/U} \right)^{n}.}
\end{equation*}

Both terms are $O\left( {A\exp\left( {- cm} \right)} \right)$. For $r = 3$ use $r/U = 3/4$, and for $r \geq 4$ use $r/U \leq 1/2$. For growing ranks even $\exp\left( {O\left( {r^{2}\log\left( {2r} \right)} \right)} \right)$ is $\exp\left( {o(n)} \right)$ here, so it is absorbed by any exponential saving in $n$, or in $g$ when $g \geq m$. There is no transpose to charge at $r \leq 2$.

Complete the tables as in \hyperlink{corank-complete-templates}{Appendix~C.4}. For $x$ row and $y$ column types their total cost divided by $F$ is bounded by the largest

\begin{equation*}
\FMdisplay{1148}{0pt}{\left( \frac{xy}{rU} \right)^{m}\left( \frac{y}{U} \right)^{g}}
\end{equation*}

times $\exp\left( {O\left( {r^{2}\log\left( {2r} \right)} \right)} \right)$, by \hyperlink{corank-table-code}{Appendix~D.1}, enlarging the constant for bounded ranks. This includes assignments missing some types. At lower ranks the two bases are at most $1/2$ by \hyperlink{corank-group-lemma}{Lemma D.1} and projection. For $T$ both sizes exceed $r$, requiring $r \geq 4$.

At rank four \hyperlink{corank-finite-count}{Appendix~C.5} gives exactly

\begin{equation*}
\FMdisplay{1154}{0pt}{T = 900\left( {S\left( {m,5} \right)S\left( {n,6} \right) + S\left( {m,6} \right)S\left( {n,5} \right) + S\left( {m,5} \right)S\left( {n,5} \right)} \right).}
\end{equation*}

The first term counts the prescriptions in $H$ using all six column types, losing at most a fraction $6\left( {5/6} \right)^{n}$ of $H$. The second counts their transposes. These two sets are disjoint and the last term is exponentially smaller. By occupancy,

\begin{equation*}
\FMdisplay{1158}{0pt}{\frac{T}{Q} = A\frac{1 + \left( {5/6} \right)^{g}}{1 + 2^{- g}}\left( {1 + O\left( {\exp\left( {- cm} \right)} \right)} \right).}
\end{equation*}

This is $A + O(\eta)$ since the fraction differs exponentially little from one for $g \geq m/10$, while $A/E = \exp\left( {- \mathrm{\Omega}(m)} \right)$ for $g \leq m/10$.

For $r \geq 5$ any $y > 5U/8$ likewise forces $H$, already bounded. For $y \leq 5U/8$ and $g \geq m$ use $xy \leq rU$. Even before the overhead the ratio to $A$ is at most $\left( {16/15} \right)^{m}\left( {5/6} \right)^{g} \leq \left( {8/9} \right)^{g}$. For $g \leq m$ only $5 \leq r \leq 15$ remain. Here $xy/\left( {rU} \right) \leq 23/24$ by \hyperlink{corank-rank-assembly}{the proof of }\hyperlink{corank-every-rank}{Theorem 1.2}. Put

\begin{equation*}
\FMdisplay{1174}{0pt}{d = \log\left( {3/2} \right),\quad\beta = \log\left( {16/15} \right)/d.}
\end{equation*}

For $g \leq \beta m$ compare with $2^{- g}$. The ratio is at most $\left( {\left( {23/24} \right)\left( {5/4} \right)^{\beta}} \right)^{m}$, exponentially small since $\beta < 1/6$. At $g = \beta m$ we have $2^{- g} = A/4$ and for larger $g$ the ratio to $A$ can only decrease. This completes the estimates for the three errors.

\textbf{Separating close ranks.} The profile already gives the maximum to the stated precision, since $B(4) = O(\eta)$. We check that its error cannot reverse either comparison. In the adjacent log ratio above, equality to zero would imply $i^{2m - 1} = 2\left( {i - 1} \right)^{m}\left( {i + 1} \right)^{m - 1}$, impossible modulo a prime divisor of $i - 1$ for $i \geq 3$. At $i = j - 1,j$ the Baker\textendash{}Wüstholz bound \hyperlink{cite.corank-ref-BW}{[BW, statement in \S{}5, pp. 5\textendash{}6]} therefore bounds its absolute value below by $\exp\left( {- O\left( \left( {\log m} \right)^{3} \right)} \right)$. Both rational bases have logarithmic heights $O\left( {\log m} \right)$ and the integer coefficients have magnitude at most $m$. By monotonicity away from $j$ this separates it from every other value of $B$.

For the comparison with four write

\begin{equation*}
\FMdisplay{1193}{0pt}{D(g) = \log\frac{B(j)}{A} = \log\left( {nj} \right) - j\log 2 + m\log\frac{16\left( {j - 1} \right)}{15j} - g\log\frac{3}{2}.}
\end{equation*}

Here $n = m + g$. As a function of real $g \geq 0$ this decreases strictly for large $m$. Since $B(j) \sim E$, $\left| {D(g)} \right| \leq 1$ requires $g/m\rightarrow\beta$. Equality to zero would imply, by taking the exponent of three on each side of $A = B(j)$,

\begin{equation*}
\FMdisplay{1201}{0pt}{n = v_{3}\left( {nj} \right) + m\left( {v_{3}\left( {j - 1} \right) - v_{3}(j)} \right).}
\end{equation*}

This is impossible since $v_{3}\left( {nj} \right) = O\left( {\log m} \right)$ and $n/m$ tends to a noninteger. Applying the same bound to $D(g)$ gives $\left| {D(g)} \right| \geq \exp\left( {- O\left( \left( {\log m} \right)^{3} \right)} \right)$ in this range. Here $n = O(m)$ and the four bases differ from one for large $m$. Only two have growing heights, both $O\left( {\log m} \right)$, and all coefficients are $O(m)$. A log gap of at least $u$ with $0 < u < 1$ gives a difference of at least $u/2$ times the larger term. Since $\left( {\log m} \right)^{3} = o(\rho)$ the larger candidate exceeds every competitor by much more than $\eta$, proving the rule for both rank events. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\textbf{Where the switch occurs.} On squares we can compare the two scales directly. The maximum is asymptotic to

\begin{equation*}
\FMdisplay{1216}{0pt}{E = \frac{4n^{3/2}}{\sqrt{2\log 2}}\exp\left( {- 2\sqrt{n\log 2}} \right).}
\end{equation*}

The relative error at rank four is asymptotic to $4\left( {15/16} \right)^{n}$, which exceeds this expression until about $n = 350$. This compares the two asymptotic expressions only.

For fixed large $m$, as columns are added the maximizing rank changes once. Write $G$ for the real zero of $D$ in the proof. With $d = \log\left( {3/2} \right)$ and $\beta = \log\left( {16/15} \right)/d$,

\begin{equation*}
\FMdisplay{1224}{0pt}{G = \beta m + \frac{- 2\sqrt{m\log 2} + \left( {3/2} \right)\log m + \log\left( {\left( {1 + \beta} \right)/\sqrt{2\log 2}} \right)}{d} + o(1).}
\end{equation*}

Indeed substituting the displayed approximation in $\log\left( {E/A} \right)$ gives $o(1)$, and $D'(g) = 1/\left( {m + g} \right) - d$. The first winning integer for four is $\left\lfloor G \right\rfloor + 1$. For the integer test one compares $A$ and $B(j)$ directly.

\textbf{The largest error and the sum of the errors.} Choose a threshold $r$ uniformly from $1,\ldots,m - 1$, then draw a matrix conditional on the corresponding rank event. Call it a miss if both type counts exceed $r$. Put $W = E\sqrt{\pi\rho/a}$. Uniformly in width,

\begin{equation*}
\FMdisplay{1235}{0pt}{{\mathbb{P}}\left( \text{miss} \right) \sim \frac{A + W}{m - 1}.}
\end{equation*}

Given a miss the following experiment recovers the joint law of threshold and matrix with $o(1)$ total variation error. Choose between two cases with weights $A,W$.

\begin{enumerate}
\item Take $r = 4$ and sample the four-row prescription $H$ of \hyperlink{corank-wide-residuals}{\S{}12.1} uniformly.
\item Choose $\rho/2 \leq r \leq 3\rho$ with probabilities proportional to $\exp\left( {- {a\left( {r - \rho} \right)}^{2}/\rho} \right)$. Sample the exceptional-column prescription $J_{\ast}$ uniformly, transposing with probability $1/2$ on squares only.
\end{enumerate}

Thus rank four can give the largest error while almost every miss comes from one exceptional column. The weight $A$ catches up with $W$ later, at

\begin{equation*}
\FMdisplay{1246}{0pt}{g = G + \frac{\log\left( {\pi\rho/a} \right)}{2d} + o(1).}
\end{equation*}

At bounded offset $s$ from this second location the rank-four share is $\left( {1 + \exp\left( {- ds} \right)} \right)^{- 1} + o(1)$. Indeed $\log\left( {A/E} \right) = d\left( {g - G} \right) + o(1)$ throughout $\left| {g - G} \right| = O\left( {\log m} \right)$.

To check the experiment, put $z = \left( {r - \rho} \right)/\sqrt{\rho}$. Taylor expansion through the quadratic term in $\log\left( {1 - 1/r} \right)$ gives $B(r)/E = \exp\left( {- az^{2}} \right) + o(1)$ uniformly on bounded $z$. The bound in the proof on $\rho/2 \leq r \leq 3\rho$ is $O\left( {\exp\left( {- az^{2}/3} \right)} \right)$, and the remaining ranks together cost $o(E)$. Summing with mesh $1/\sqrt{\rho}$ proves the estimate for misses and the claimed law of $r$ by \hyperlink{corank-worst-error}{Proposition 12.5}.

For the matrices, each successful prescription has the same weight within its family. If $g \leq m/10$, $A = o(W)$ and otherwise the six-type count in \hyperlink{corank-finite-count}{Appendix~C.5} counts the first component with relative error $o(1)$. If $g \geq m$, $W = o(A)$. Otherwise the second component uses ranks above $2\log_{2}n$. Put $h = r - 1$. Generate the ordinary row partition by independent uniform labels in $1,\ldots,h$ conditioned on using all labels. Each label splits both ways under the independent exceptional column, except with probability at most

\begin{equation*}
\FMdisplay{1268}{0pt}{\left( {2h\exp\left( {- m/\left( {2h} \right)} \right)} \right)/\left( {1 - h\exp\left( {- m/h} \right)} \right).}
\end{equation*}

Indeed after undoing the line signs the two labels for each class are equiprobable. The ordinary $h \times \left( {n - 1} \right)$ sign representatives have distinct column types and keep rank $h$ after any single column deletion except with probability $O\left( {n^{2}2^{- h} + n2^{h - n}} \right)$ by projection and a union bound.

On these successes the new column lies outside the ordinary column span and is the unique deletion lowering rank. We recover the partition and signs from the other columns. There are $2h$ row types and $n$ column types, so on squares the two orientations are disjoint. The successful prescriptions therefore describe distinct misses. Their count divided by $Q$ is $\left( {1 + o(1)} \right)B(r)$ by occupancy, with both factors two cancelling on squares. Since $N/Q = 1 + o(1)$ uniformly, these successes and those at rank four exhaust the asserted probability up to relative error $o(1)$. For each threshold the successful draws within a component are uniform on their image. Removing all other misses from the target law thus costs $o(1)$ in total variation after averaging over thresholds. Replacing the successful counts by the stated weights and the Gaussian masses costs a further $o(1)$ by the summation above.

\subsection[12.5 A high moment of the number of types in a random span]{\FMtarget{corank-span-moment}12.5\enspace{}A high moment of the number of types in a random span}

Let $X$ consist of $r$ independent uniform draws from $\left\{ {- 1,1} \right\}^{n}$. Write $b$ for the number of sign types in their real span. Kalai and Linial proposed that signed triples give the leading term for an extra vertex, as Odlyzko records before his theorem \hyperlink{cite.corank-ref-O}{[O, (1.1)\textendash{}(1.3)]}. Odlyzko proved this for $r \leq n - 10n/\left( {\log n} \right)$. Kahn, Komlós and Szemerédi \hyperlink{cite.corank-ref-KKS}{[KKS, Corollary 4(b), p. 238]} extended the range to $r \leq n - C$ for an absolute constant $C$, counting extra vertices up to sign as in \hyperlink{cite.corank-ref-X}{[X, \S{}1.3]}. Irmatov \hyperlink{cite.corank-ref-I}{[I, Theorem 1.2, p. 3, (1.7)]} claims the triple estimate through $r = n - 1$ with additive error $O\left( \left( {\frac{5}{8} + o(1)} \right)^{n} \right)$. Xie \hyperlink{cite.corank-ref-X}{[X, p. 3, Theorem 3 and Remark 4]} reports unresolved issues in that proof and proves that the chance of an extra type is $O_{A}\left( n^{- A} \right)$ for every fixed $A > 0$ throughout this range. The companion paper \hyperlink{cite.corank-ref-RS2}{[RS2, Theorem 1.2]} gives $4\binom{r}{3}\left( \frac{3}{4} \right)^{n} + O\left( \nu^{n} \right)$ for the probability of an extra vertex, uniformly for $1 \leq r < n$ with some $\nu < \frac{3}{4}$.

Take $r = n - 1$, put $d = r$ and condition on full rank. Make the first row and column positive as in \hyperlink{corank-border}{\S{}1.2}. From each word starting with one subtract the first row, divide by $- 2$ and drop the initial zero. This maps the types bijectively onto the bit vectors spanned by a uniform linearly independent set of $d - 1$ bit rows of length $d$. Thus ${\mathbb{E}}\left\lbrack b\, \middle| \,\operatorname{rank}X = r \right\rbrack \sim d^{2}/2$ by Voigt and Ziegler \hyperlink{cite.corank-ref-VZ}{[VZ, preprint, Corollary 1.2, p. 2]} and the estimate $P\left( {d,1} \right) \sim d^{2}2^{- d}$ of Hu, Song and Wu \hyperlink{cite.corank-ref-HSW}{[HSW, Corollary 1.2, p. 2]}.

For higher moments we work farther from the endpoint. A signed sum of three rows can add one type. A pair differing at one coordinate puts the corresponding coordinate vector in the span, allowing that sign to be flipped in every row. This can nearly double $b$.

\begin{fmstatement}
\FMtarget{corank-wide-span}\textbf{\color{ink}Theorem 12.6.}\enspace In the range of \hyperlink{corank-wide-second}{Theorem 12.2} put

\begin{equation*}
\FMdisplay{1302}{0pt}{A = 4\binom{r}{3}\left( \frac{3}{4} \right)^{n}\left( {1 + \frac{1}{r}} \right)^{k},\quad C = 2n\binom{r}{2}2^{- n}\left( {2 - \frac{2}{r}} \right)^{k}.}
\end{equation*}

Then

\begin{equation*}
\FMdisplay{1303}{0pt}{{\mathbb{E}}\left\lbrack {\left( \frac{b}{r} \right)^{k}\mathbf{1}_{b > r}} \right\rbrack = \left( {A + C} \right)\left( {1 + O\left( {\exp\left( {- cr} \right)} \right)} \right).}
\end{equation*}
This also holds conditional on linear independence. The contributions at $b = r + 1$ and $b = 2\left( {r - 1} \right)$ are respectively $A$ and $C$, each up to relative error $O\left( {\exp\left( {- cr} \right)} \right)$. Given the latter size, a pair agrees up to sign except at one coordinate with probability $1 - O\left( {\exp\left( {- cr} \right)} \right)$.
\end{fmstatement}

\subsection[12.6 When does the exceptional column prevail?]{\FMtarget{corank-wide-transition}12.6\enspace{}When does the exceptional column prevail?}

The ratios in \hyperlink{corank-wide-second}{Theorem 12.2} are

\begin{equation*}
\FMdisplay{1310}{0pt}{\frac{H}{F} = 4\binom{r + 1}{4}\frac{S\left( {m,r + 1} \right)}{S\left( {m,r} \right)}\left( \frac{3}{4} \right)^{n},\quad\frac{J_{\ast}}{F} = 4n\frac{S\left( {m,r - 1} \right)}{S\left( {m,r} \right)}2^{k - n}.}
\end{equation*}

Here and below we use

\begin{equation*}
\FMdisplay{1311}{0pt}{\binom{j + 1}{2}^{- 1} \leq \frac{S\left( {m,j + 1} \right)}{S\left( {m,j} \right)} \leq j2^{2m/{({j + 1})}}\quad\left( {1 \leq j < m} \right).}
\end{equation*}

For the lower bound split a nonsingleton class, with at most $\binom{j + 1}{2}$ inverse choices. For the upper bound merge the two smallest classes. The inverse chooses one class and splits at most $2m/\left( {j + 1} \right)$ elements.

Put $\alpha = \log_{2}\left( {3/2} \right)$. For $r/n\rightarrow a > 0$, the ratio $J_{\ast}/H$ is $2^{k - \alpha n + O{({\log n})}}$, and so is $C/A$. For example, take $a = 1/4$. Among matrices in \hyperlink{corank-wide-second}{Theorem 12.2} with more than $r$ types on both sides, four rows predominate when $m/n\rightarrow 3/4$ and an exceptional column when $m/n\rightarrow 7/8$.

For a closer comparison suppose $k/n\rightarrow\alpha$, still with $g \geq \xi n$. Define $\lambda > 0$ by $\lambda/\left( {1 - \exp\left( {- \lambda} \right)} \right) = 1 + \alpha/a$. Then

\begin{equation*}
\FMdisplay{1327}{0pt}{\frac{J_{\ast}}{H} \sim \frac{24}{a^{2}\left( {\exp(\lambda) - 1} \right)^{2}}2^{k - \alpha n - \log_{2}n},\quad\frac{C}{A} \sim \frac{3}{2a}\exp\left( {- 2\frac{\alpha}{a}} \right)2^{k - \alpha n}.}
\end{equation*}

Thus the change in the rank count comes $\log_{2}n + O(1)$ units of deficiency later than in the moment. A limiting ratio $z$ gives share $z/\left( {1 + z} \right)$ to the exceptional column or the exceptional coordinate, respectively.

For the first ratio use $S\left( {m,r - 1} \right)/S\left( {m,r + 1} \right) \sim r^{2}/\left( {\exp(\lambda) - 1} \right)^{2}$. Here is a short verification. Choose $x$ so $x/\left( {1 - \exp\left( {- x} \right)} \right) = m/r$, hence $x\rightarrow\lambda$. For a sum of $j = r,r \pm 1$ independent positive integers with probabilities $x^{i}/\left( {i!\left( {\exp(x) - 1} \right)} \right)$, the probability of total $m$ is $j!S\left( {m,j} \right)x^{m}/\left( {m!\left( {\exp(x) - 1} \right)^{j}} \right)$. All three probabilities are asymptotic to $\left( {2\pi r\sigma^{2}} \right)^{- 1/2}$ for the limiting variance $\sigma^{2}$. Indeed on $\left\lbrack {- \pi,\pi} \right\rbrack$ the centered characteristic function has modulus uniformly below one away from zero, by the positive masses at one and two. Near zero it is $1 - \sigma_{x}^{2}t^{2}/2 + O\left( {{|t|}}^{3} \right)$ with $\sigma_{x}^{2}\rightarrow\sigma^{2} > 0$. In Fourier inversion put $t = y/\sqrt{r}$. The powers are dominated locally by $\exp\left( {- cy^{2}} \right)$ and converge to $\exp\left( {- \sigma^{2}y^{2}/2} \right)$, with the bounded displacement from the mean giving phase tending to one. This proves the ratio. The moment ratio follows directly.

\subsection[12.7 Counting by the first independent rows]{\FMtarget{corank-first-rows}12.7\enspace{}Counting by the first independent rows}

First take $g \geq \xi n$ and $r < n^{1/3}$. For a short proof of \hyperlink{corank-wide-count}{Theorem 12.1} at exact rank, complete the table as in \hyperlink{corank-complete-templates}{Appendix~C.4}. If more than $r$ row types occur, the completed numbers $a,z$ of row and column types satisfy $a > r$ and, by \hyperlink{corank-group-lemma}{Lemma D.1} and the extra form test in \hyperlink{corank-complete-templates}{Appendix~C.4},

\begin{equation*}
\FMdisplay{1352}{0pt}{az \leq r2^{r - 1},\quad z \leq \left( {3/4} \right)2^{r - 1}.}
\end{equation*}

Thus each table contributes at most $\left( {az} \right)^{m}z^{g} \leq 2^{r}r^{r}\left( {3/4} \right)^{g}F$ by $S\left( {m,r} \right) \geq r^{m - r}$. By \hyperlink{corank-table-code}{Appendix~D.1} there are at most $2^{O{({r^{2}\log{({2r})}})}} = \exp\left( {o(g)} \right)$ tables, enlarging the constant for bounded ranks. This suffices at exact rank.

The same proof works with earlier bounds whenever $r^{2}\log^{3}\left( {2r} \right) = o(g)$, even without $g \geq \xi n$. Rank one has only copies. For $r \geq 2$, orient a row and column positively and replace each sign $s$ by $\left( {1 - s} \right)/2$. This gives a binary matrix of rank $r - 1$ (\hyperlink{corank-border}{\S{}1.2}) without repeated rows or columns. It is maximal since an extension at the same rank would preserve the zero border by linearity and lift to a sign extension. Thus Fiorini, Macchia and Pashkovich \hyperlink{cite.corank-ref-FMP}{[FMP, Theorem 19, p. 9]} give $2^{O{({r^{2}\log^{3}{({2r})}})}}$ tables up to line signs and permutations. Kupavskii and Weltge \hyperlink{cite.corank-ref-KW}{[KW, preprint, Theorem 1, p. 1]} applied to a rank factorization give the bound on $az$. An extra row uses at least two basis rows. Fixing all but two such inputs allows at most three of four sign assignments, giving the bound on $z$. Copy representatives fail with probability at most $2^{r - n}$ by projection. The sum over lower ranks below still applies.

Now take $g \geq \xi n$ and $r \geq n^{1/3}$. The cost of listing tables can exceed the saving. Scan the matrix from the top, keeping a row precisely when it increases rank. Sum over all ordered lists $X$ of the $r$ kept rows by drawing them as in \hyperlink{corank-span-moment}{\S{}12.5}. Write $b_{i}$ for the number of types spanned by the first $i$, so $b_{r} = b$. Define

\begin{equation*}
\FMdisplay{1373}{0pt}{h_{k}\left( {z_{1},\ldots,z_{r}} \right) = \sum\limits_{k_{1} + \ldots + k_{r} = k}\prod\limits_{i = 1}^{r}z_{i}^{k_{i}},\quad D = \frac{h_{k}\left( {b_{1},\ldots,b_{r}} \right)}{S\left( {m,r} \right)},\quad M = \left( \frac{b}{r} \right)^{k}.}
\end{equation*}

Give $D,M$ weight zero when the draws are dependent. The weight $D$ counts all histories of the rank increases. The simpler $M$ uses only the final span. We can afford an exponential factor between them for large systems, but must return to $D$ to count the surviving cases. For the unconditional moment we restore dependent samples in \hyperlink{corank-survivors}{Appendix~E.6}.

The normalized count at rank $r$ is exactly $F{\mathbb{E}}\lbrack D\rbrack$. Once the rank reaches $i$, let $k_{i} \geq 0$ be the number of rows skipped before the next increase or the end. Each has $2b_{i}$ choices. Thus the labelled count is $2^{rn + k}{\mathbb{E}}\left\lbrack {h_{k}\left( {b_{1},\ldots,b_{r}} \right)\mathbf{1}_{\operatorname{rank}X = r}} \right\rbrack$. Keeping just copies replaces $b_{i}$ by $i$ and gives $h_{k}\left( {1,\ldots,r} \right) = S\left( {m,r} \right)$ by recording the first appearances of the classes. In particular, more than $r$ row types require $b > r$. Since $S\left( {m,r} \right) \geq r^{k}$ we also have $D \leq \binom{m - 1}{k}M \leq 2^{n}M$.

\hyperlink{corank-wide-proof}{Appendix~E} bounds the two weights on $b > r$ together. It proves \hyperlink{corank-wide-span}{Theorem 12.6} and the exact-rank assertions of \hyperlink{corank-wide-second}{Theorem 12.2}. This implies \hyperlink{corank-wide-count}{Theorem 12.1} at exact rank in the remaining range since $H/F$ and $J_{\ast}/F$ in \hyperlink{corank-wide-transition}{\S{}12.6} are at most $\exp\left( {- cg} \right)$. Indeed $n/r + \log n = o(g)$.

Finally $F_{j - 1}\left( {m,n} \right)/F_{j}\left( {m,n} \right) \leq 2^{1 - n}\binom{j}{2}$ for $2 \leq j \leq r$ by \hyperlink{corank-wide-transition}{\S{}12.6}. Lower ranks thus cost $2^{- n + O{({\log n})}}F$, within both errors since $H/F \geq \left( {3/4} \right)^{n}$ for large $r$.\unskip\nobreak\hfill\(\square\)

\subsection[12.8 An expansion with growing deficiency]{\FMtarget{corank-relative}12.8\enspace{}An expansion with growing deficiency}

Write $r = m - k \geq 1$, $g = n - m$. Each sign column is a point of the cube. The probability it lies in an $r$-plane $V \subseteq {\mathbb{R}}^{m}$ is $2^{- k}p(V)$, where

\begin{equation*}
\FMdisplay{1407}{0pt}{p(V) = 2^{- r}\left| {V \cap \left\{ {- 1,1} \right\}^{m}} \right|.}
\end{equation*}

This fraction is at most one by projection. The copy planes attain one. If $p(V) > \frac{1}{2}$ the sign columns in $V$ span it, since any proper subspace contains at most $2^{r - 1}$ of them. So the following sum is finite.

\begin{equation*}
\FMtarget{corank-relative-mass}\FMdisplay{1411}{3.9em}{Z = \left( {1 + \mathbf{1}_{m = n}} \right)2^{- nk}\sum\limits_{V:p{(V)} > \frac{1}{2}}{p(V)}^{n}.} \tag*{(56)}
\end{equation*}

We give three results. The first uses the same answer for the point and the tail. The second separates them and reaches any fixed exponential precision when $k$ grows and $k = o(n)$. The third locates the change of sign of the error in the first.

\begin{fmstatement}
\FMtarget{corank-relative-count}\textbf{\color{ink}Theorem 12.7 (above half the copy mass).}\enspace There are absolute constants $c,K > 0$ such that for $1 \leq k \leq cn$ and $1 \leq r = m - k < m \leq n$, putting

\begin{equation*}
\FMdisplay{1417}{0pt}{B = \sqrt{n} + k\log_{2}\left( {\exp(1)n/k} \right),\quad E = 2^{- n + KB},}
\end{equation*}

the probabilities of rank $r$ and of rank at most $r$ both equal

\begin{equation*}
\FMdisplay{1420}{0pt}{Z + O\left( {C\left( {m,n} \right)E} \right).}
\end{equation*}
For either conditioning the following draw has total variation error $O(E)$. Choose $V$ in \hyperlink{corank-relative-mass}{(56)} with weight ${p(V)}^{n}$, then draw $n$ independent uniform sign columns from $V$. On squares transpose the result with probability one half.
\end{fmstatement}

For $k = o(n)$ this gives relative error $2^{- n + o{(n)}}$. The exponent is best possible for a \textbf{common} approximation when $r \geq 2$. The probabilities differ by the tail one rank lower. By \hyperlink{corank-few-count}{Theorem 12.4} its ratio to $C\left( {m,n} \right)$ is within constant factors of $2^{1 - n}S\left( {m,r - 1} \right)/S\left( {m,r} \right)$. By \hyperlink{corank-wide-transition}{\S{}12.6} its base-two logarithm is $- n + O\left( {\log n + m/r} \right) = - n + o(n)$ since $m/r = 1 + k/r$.

The cutoff is relative to the maximum one-column probability $2^{- k}$. A fixed positive cutoff on that probability would eventually keep no terms as $k$ grows. At fixed deficiency and fixed difference of dimensions \hyperlink{cite.corank-ref-RE}{[RE, Theorems A and B]} gives the sum above half, excluding square deficiency one, and counts the spaces. We include the derivation in \hyperlink{corank-relative-cores}{Appendix~I.7}. For square deficiency one we derive the four terms from \hyperlink{corank-square-endpoint}{Lemma H.2}. Every other case follows from \hyperlink{corank-orders}{Theorem 12.8} below.

\textbf{Evaluating the sum.} Merge coordinates equal up to sign on $V$, retaining the least label in each class. Drop every remaining coordinate absent from all equations defining the projected space. Call the resulting system the core. It has $s$ coordinates and $l$ independent equations. Neither operation changes $p$. For each line below let $A$ count the possible systems on $s$ labelled coordinates. The last line runs over $j \geq 3$.

\par\medskip\noindent\begingroup\small\centering
\setlength{\tabcolsep}{5pt}
\FMfit{table 3}{\linewidth}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Core} & $s$ & $l$ & $p$ & $A$ \\
\midrule
Empty & $0$ & $0$ & $1$ & $1$ \\
One signed sum zero & $4,6,8$ & $1$ & $2^{1 - s}\binom{s}{\frac{s}{2}}$ & $2^{s - 1}$ \\
Two disjoint fours & $8$ & $2$ & $9/16$ & $2240$ \\
Two fours meeting once & $7$ & $2$ & $9/16$ & $4480$ \\
Equal signed sums on pairs & $2j$ & $j - 1$ & $1/2 + 2^{- j}$ & $2^{j - 1}\left( {2j} \right)!/j!$ \\
\bottomrule
\end{tabular}%
}\par\endgroup\medskip

Here a four means a vanishing signed sum on four coordinates. In the sum in \hyperlink{corank-relative-mass}{(56)} use the following contribution for each line with $l \leq k$ and $s \leq r + l$.

\begin{equation*}
\FMtarget{corank-lift-mass}\FMdisplay{1468}{3.9em}{S\left( {m,r + l} \right)2^{k - l}\binom{r + l}{s}Ap^{n}.} \tag*{(57)}
\end{equation*}

Indeed the partition into $r + l$ classes requires $k - l$ relative signs. Choose the $s$ representatives supporting the core. All remaining representatives are free. The reconstruction is unique since the core has no two proportional coordinates. The empty line gives the copy term and $s = 4$ gives $H$ after converting units.

In the full list the next base below $\frac{3}{4}$ is $\frac{5}{8}$. It occurs for a signed sum on six coordinates when $r \geq 5$ and for three equal signed pair sums when $k \geq 2$ and $r \geq 4$. The last line runs through $3 \leq j \leq \min\left( {k + 1,r - 1} \right)$. Within this family the spacings halve at each step. The theorem controls the sum, and the error can exceed an individual contribution close to the cutoff.

\subsection[12.9 Separating the point and the tail]{12.9\enspace{}Separating the point and the tail}

Fix an integer $h \geq 1$. Use the original orientation with $s = 0$ and, if $g < h$, also the transpose with $s = g$. Thus the size in either orientation is $l \times N$ with $l = m + s$, $N = n - s$. Keep the two lists separate even on squares. We use $p$ in the dimension of the space being tested.

In each list take the subspaces of ${\mathbb{R}}^{l}$ spanned by sign vectors and satisfying

\begin{equation*}
\FMtarget{corank-order-test}\FMdisplay{1489}{3.9em}{t = \dim V = r - j \geq 1,\quad j \geq 0,\quad 2^{- j - s}p(V) > 2^{- h}.} \tag*{(58)}
\end{equation*}

This requires $j + s < h$. Put

\begin{equation*}
\FMtarget{corank-order-weights}\FMdisplay{1491}{3.9em}{w(V) = 2^{- {({l - t})}N}{p(V)}^{N},\quad b(V) = w(V) - \sum\limits_{U \subsetneq V}b(U)} \tag*{(59)}
\end{equation*}

in order of increasing dimension, summing only over the same list. The weight $w$ counts all arrays with columns in $V$. Subtracting smaller spans makes $b$ an approximation to the probability of spanning exactly $V$.

\begin{fmstatement}
\FMtarget{corank-orders}\textbf{\color{ink}Theorem 12.8 (any fixed depth).}\enspace For every $h$ there are $c_{h},K_{h} > 0$ such that, uniformly for

\begin{equation*}
\FMdisplay{1498}{0pt}{1 \leq k = m - r \leq c_{h}n,\quad r \geq 1,\quad m \leq n,\quad n - r > h,}
\end{equation*}

we have, with $B$ as in \hyperlink{corank-relative-count}{Theorem 12.7} and $E_{h} = 2^{- hn + K_{h}B}$,

\begin{equation*}
\FMdisplay{1501}{0pt}{\begin{matrix}
{\Pr\left( {\operatorname{rank}A = r} \right)} & {= \sum\limits_{\dim V = r}b(V) + O\left( {C\left( {m,n} \right)E_{h}} \right),} \\
{\Pr\left( {\operatorname{rank}A \leq r} \right)} & {= \sum\limits_{V}b(V) + O\left( {C\left( {m,n} \right)E_{h}} \right).}
\end{matrix}}
\end{equation*}
The constants may depend on $h$. Both sums include both lists when present. For fixed $h$ the sums can be computed exactly in polynomial time in $n$. For either event there is an expected polynomial time sampler with total variation error $O\left( E_{h} \right)$.
\end{fmstatement}

For example, at $h = 2$ we keep $p > \frac{1}{4}$ in dimension $r$ and $p > \frac{1}{2}$ one dimension lower on the original side. Take an array that spans a listed $\left( {r - 1} \right)$-plane contained in $d$ listed $r$-planes. Before subtraction it contributes $d$ times to the point sum and $d + 1$ times to the tail. Subtraction leaves zero and one. In \hyperlink{corank-order-sum}{Appendix~I.5} we control missing spans and the overlap between orientations. A single extra column still allows the transposed contribution in dimension $r$ with $p > \frac{1}{2}$. Two extra columns remove that list.

For any fixed $\lambda$ with $2^{- h} < \lambda \leq 1$, one may instead keep $2^{- j - s}p(V) \geq \lambda$. With $c_{h}$ decreased depending on $\lambda$, the relative error is then $O\left( \lambda_{0}^{n} \right)$ for some $\lambda_{0} < \lambda$ (\hyperlink{corank-order-gap}{Appendix~I.6.1}). Paper 4 \hyperlink{cite.corank-ref-RG}{[RG, Theorem 2 and Corollary 16]} uses inclusion and subtraction for fixed dimensions of the two kernels, including other entry laws. Here the dimensions may grow. The proof of \hyperlink{corank-orders}{Theorem 12.8} uses no result of that paper.

The separate appendix \emph{Rare ranks to exponential precision in rectangular sign matrices} (Theorem 1) uses \hyperlink{corank-every-rank}{Theorem 1.2} and \hyperlink{corank-orders}{Theorem 12.8} to treat the full range $1 \leq r < m \leq n$ with $n - r \geq h + 2$. For fixed $h$ it gives relative error at most $2^{- h{({r + n/r - 1})}}$ for either probability and the same bound in total variation for conditional sampling, for all sufficiently large $n$. For $r \geq \eta n$ with fixed $0 < \eta < 1$ the bound improves to $2^{- hn}$. The bit cost is polynomial in $n$, in expectation for sampling. At $n - r = h + 1$ we already have $k \leq h + 1$, so \hyperlink{corank-orders}{Theorem 12.8} gives $2^{- hn + O_{h}{(\sqrt{n})}}$ for both errors.

\textbf{Sampling.} Choose a listed space with probability proportional to the raw weight $w(V)$, restricting to dimension $r$ for the point. Sample $N$ independent uniform sign columns in that space. Restart the whole experiment unless they span it. Return to the original orientation. On a draw from the transposed list also restart if the column span in the original orientation belongs to its list. The law is uniform on the covered part of the event. The polynomial bound includes the choice of space and the restarts. Its degree depends on $h$ and is large.

\subsection[12.10 When the sum above half changes from too small to too large]{\FMtarget{corank-change}12.10\enspace{}When the sum above half changes from too small to too large}

The sum $Z$ misses planes with $p = \frac{1}{2}$. In the other direction, some draws from the planes it keeps have lower rank. The two errors need not be comparable. For fixed $k$ and fixed $n - m$ with $n - r \geq 2$, the first wins by \hyperlink{cite.corank-ref-RE}{[RE, Theorem D]}, and \hyperlink{cite.corank-ref-RE}{[RE, Theorem E]} gives the optimal sampling error on the retained support. We show that the second can win by an exponential factor.

Put $S = S\left( {m,r} \right)$, $R_{0} = S\left( {m,r - 1} \right)/S$ and let $S_{\ast}$ count partitions with weight $\prod_{A}\left( {2^{|A|} - 1} \right)$ over their blocks $A$. At an impossible number of blocks either count is zero. Let $D$ count sign-spanned $r$-planes in ${\mathbb{R}}^{m}$ with $p = \frac{1}{2}$, divided by $2^{k}S$. Put

\begin{equation*}
\FMdisplay{1555}{0pt}{L_{0} = \frac{S_{\ast}\left( {m,r - 1} \right) - S\left( {m,r - 1} \right)}{S},\quad T = \mathbf{1}_{g = 1}2^{k + 2}\left( {r + R_{0}} \right).}
\end{equation*}

The extra term $T$ allows copies on the other side. These are the coefficients of \hyperlink{cite.corank-ref-RG}{[RG, Corollary 13, fair signs]} for fixed deficiencies. The issue here is uniformity.

\begin{fmstatement}
\FMtarget{corank-change-sign}\textbf{\color{ink}Theorem 12.9 (the sign of the error).}\enspace Let $F_{0}$ be the point event and $F_{1}$ the tail event. Write $Q$ for the draw in \hyperlink{corank-relative-count}{Theorem 12.7} and $P_{e}$ for the true conditional law given $F_{e}$, $e = 0,1$. Put $G = D + T$ for the mass missing from the sum, and $M_{e} = L_{0} - 2eR_{0}$ for its excess due to lower ranks, both in the units below. Uniformly for $1 \leq k \leq cn$, $r \geq 1$, $m \leq n$, $n - r \geq 3$, for some absolute $c,\eta > 0$,

\begin{equation*}
\FMdisplay{1570}{0pt}{\begin{matrix}
\frac{\Pr\left( F_{e} \right) - Z}{\left( {1 + \mathbf{1}_{g = 0}} \right)C\left( {m,n} \right)} & {= 2^{- n}\left( {G - M_{e} + O\left( 2^{- \eta n} \right)} \right),} \\
d_{\text{TV}{({P_{e},Q})}} & {= 2^{- n}\left( {\max\left( {G,M_{e}} \right) + O\left( 2^{- \eta n} \right)} \right).}
\end{matrix}}
\end{equation*}

Suppose $k\rightarrow\infty$ and $m \leq 2r$. Set

\begin{equation*}
\FMdisplay{1573}{0pt}{X = \frac{9 \cdot 3^{k}}{4k\left( {k - 1} \right)\left( {k + 1} \right)m^{2}}.}
\end{equation*}

For $\lim\sup X < 1$ the sum $Z$ is eventually too small for both events and $Q$ minimizes total variation among laws supported on its support. For $\lim\inf X > 1$ the sum is eventually too large and $Q$ is not optimal.
\end{fmstatement}

Thus under these hypotheses the change occurs at $k = 2\log_{3}m + 3\log_{3}\log m + O(1)$. For $k\rightarrow\infty$, $k = O\left( {\log m} \right)$, comparing $G$ and $M_{e}$ decides the sign for all sufficiently large sizes, with a positive remainder at a tie (\hyperlink{corank-order-location}{Appendix~I.10.2}). Cancellation can improve the probability estimate even while the variation distance retains the larger of the two errors.

The rate $2^{- n + o{(n)}}$ in \hyperlink{corank-relative-count}{Theorem 12.7} cannot hold throughout $k \leq cn$. For instance at any sufficiently small positive limiting ratio $k/n$ on squares, $M_{e}$ grows exponentially while $G$ is polynomial. The sampler in \hyperlink{corank-orders}{Theorem 12.8} corrects the multiplicities instead of accepting draws of deficient rank.

\section[A Remarks on the method]{A\enspace{}Remarks on the method}

\subsection[A.1 A common proof method]{A.1\enspace{}A common proof method}

The small-corank proof uses Tikhomirov\textquoteright{}s inversion of randomness \hyperlink{cite.corank-ref-T}{[T, preprint, pp. 3\textendash{}4]}. We draw constraints at random to count those with large concentration. The companion paper \hyperlink{cite.corank-ref-RF}{[RF, \S{}\S{}6\textendash{}9]} uses three disjoint blocks and counts a first crossing. For fixed deficiency, typical strings and deletion on both sides allow a single chain of precisions for any finitely supported law. Here growing deficiency calls for simultaneous tests in \hyperlink{corank-price}{\S{}8}. The proof in \hyperlink{corank-few-proof}{Appendix~H} specializes the companion\textquoteright{}s count of short relations, tests on two strips and denominator argument to signs. We give all three steps here.

\subsection[A.2 A second route to the incidence bound]{\FMtarget{corank-route}A.2\enspace{}A second route to the incidence bound}

\textbf{Approximate duality.} The submatrix lemma of Bhowmick, Dvir and Lovett \hyperlink{cite.corank-ref-BDL}{[BDL, }\href{https://www.cs.princeton.edu/~zdvir/papers/BDL12.pdf\#page=20}{full version, Lemma 6.3}] assumed the polynomial Freiman\textendash{}Ruzsa conjecture. For fixed $q$ the covering bound it needs follows from the bounded-torsion theorem of Gowers, Green, Manners and Tao \hyperlink{cite.corank-ref-GGMT}{[GGMT, Theorem 1.1]}. In \hyperlink{corank-incidence}{Lemma 2.1} without translates take $q \geq 4/\eta$. The bias in \hyperlink{corank-moments}{\S{}4} is at least $1/q$, above the threshold $2/\left( {3q^{3/2}} \right)$ in \hyperlink{cite.corank-ref-HMST}{[HMST, Theorem 3.7]}. Applied to $VX$ and $Y$, that theorem gives subsets of relative product size at least $2^{- O_{q}{({t/\log t})}}$ on which the pairing is constant. Their spans of differences are orthogonal, so projection onto independent coordinates gives $\left. |X \middle| \  \middle| Y \middle| \leq 2^{t + O_{q}{({t/\log t})}} \right.$. Blackthorn \hyperlink{cite.corank-ref-Bla}{[Bla, Theorem 1.2, p. 2]} lets $q$ grow, with loss $q^{O{(1)}}\sqrt{t}\log q$ in place of $O_{q}\left( {t/\log t} \right)$. We use neither theorem.

\textbf{A growing prime.} In \hyperlink{corank-restriction}{\S{}3} we can let $\alpha$ approach $\log_{2}q$ as the dimension grows.

\begin{fmstatement}
\FMtarget{corank-near-incidence}\textbf{\color{ink}Lemma A.1.}\enspace Let $q \geq 2^{10}$ be prime, $s \geq 1$ and $V$ invertible of order $s$ over ${\mathbb{F}}_{q}$. Let $X,Y \subseteq E^{s}$ be nonempty, where more than a $4/q$ fraction of the pairs satisfy $yVx \in E + a_{y}$ for given $a_{y} \in {\mathbb{F}}_{q}$. Then

\begin{equation*}
\FMdisplay{1611}{0pt}{\log_{2}\left( {|X||Y|} \right) \leq s + 2^{15}q^{4}\left( {\log_{2}\left( {2sq} \right)} \right)^{2}.}
\end{equation*}
\end{fmstatement}

\emph{Proof.}~ Put $\nu = \log_{2}q$, $\alpha = \nu - 1/s$ and $l = \left\lceil {64q^{2}\log_{2}\left( {2sq} \right)} \right\rceil$. We first verify \hyperlink{corank-scalar}{(7)}. Near zero and for $r \leq 1/\left( {4\nu} \right)$ the proof in \hyperlink{corank-restriction}{\S{}3} needs only $\alpha\log_{2}\left( {256l} \right) \leq l$ and $\sqrt{l/128} \geq 4\nu$. For $1/\left( {4\nu} \right) \leq r \leq 1/2$ we have $qr \geq 1$ and $\left( {1 + r} \right)^{\alpha} \leq 1 + qr \leq 2qr$ by convexity. With the bound there on $M$ this gives

\begin{equation*}
\FMdisplay{1622}{0pt}{\left( {1 + r} \right)^{\alpha}M \leq 1/q + r + q\sqrt{\pi/l} < 1.}
\end{equation*}

For $r \geq 1/2$ each term of $M$ with $j \neq 0$ is at most $\exp\left( {- l/q^{2}} \right)$, since $\sin\left( {\pi/q} \right) \geq 2/q$. Hence

\begin{equation*}
\FMdisplay{1628}{0pt}{\left( {1 + r} \right)^{\alpha}M \leq 2^{- 1/s}\left( {1 + q\exp\left( {- l/q^{2}} \right)} \right) \leq 1.}
\end{equation*}
Thus \hyperlink{corank-restrict}{(6)} holds in every dimension for these $\alpha,l$. In \hyperlink{corank-moments}{\S{}4} the bias is at least $1/q$, so $q^{- 4l^{2}} \leq q^{s}\left( {|X||Y|} \right)^{- \alpha}$. Consequently $\log_{2}\left( {|X||Y|} \right) \leq \left( {s + 4l^{2}} \right)\nu/\alpha \leq s + 1 + 5l^{2}$, and $l \leq 65q^{2}\log_{2}\left( {2sq} \right)$. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\begin{fmstatement}
\FMtarget{corank-modular-count}\textbf{\color{ink}Lemma A.2.}\enspace For $a \geq s \geq 1$ and a prime $q \geq 2^{10}$ the number of $a \times a$ matrices over $E$ of rank $s$ modulo $q$ is at most

\begin{equation*}
\FMdisplay{1641}{0pt}{2^{as + s^{2}/\log_{2}{({q/4})} + 2^{16}aq^{4}{({\log_{2}{({2sq})}})}^{2}}.}
\end{equation*}
Those with a pivot modulo $q$ among at most $2^{s^{2} - w}$ given matrices number at most $2^{- w}$ times this.
\end{fmstatement}

\emph{Proof.}~ Fix the positions of a pivot of order $s$ and sum in \hyperlink{corank-completions}{\S{}2} with $\eta = 4/q$. The first $j = \min\left( {a - s,\left\lfloor {s/\log_{2}\left( {q/4} \right)} \right\rfloor} \right)$ steps cost at most $2s$ bits each by direct counting. In every later step $2^{2s}\eta^{i} \leq 2^{s}$ and \hyperlink{corank-near-incidence}{Lemma A.1} gives $K$. Such a step costs at most $s + 1 + 2^{15}q^{4}\left( {\log_{2}\left( {2sq} \right)} \right)^{2}$ bits. Add $s^{2}$ bits for the pivot and $2a$ for its positions. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

Take $q$ between $n^{1/8}$ and $2n^{1/8}$ by Bertrand\textquoteright{}s postulate. Reduction cannot increase rank. Summing \hyperlink{corank-modular-count}{Lemma A.2} over $s \leq n - k$ gives

\begin{equation*}
\FMdisplay{1659}{0pt}{\log_{2}P\left( {n,k} \right) \leq - nk + O\left( {n^{2}/\log n} \right).}
\end{equation*}

This is a shorter proof of the sharp rate for $k\log n/n\rightarrow\infty$.

\section[B Numerical cutoffs and the prescribed pivot]{\FMtarget{corank-fast}B\enspace{}Numerical cutoffs and the prescribed pivot}

The three numerical bounds below follow from the \hyperlink{corank-minimum}{minimum proved in }\hyperlink{corank-explicit}{\S{}11}. The Lean files include \hyperlink{corank-log-rate}{Theorem B.4}, \hyperlink{corank-quant}{Corollary B.5}, \hyperlink{corank-faster}{Theorem B.1} and its two auxiliary lemmas.

\begin{fmstatement}
\FMtarget{corank-faster}\textbf{\color{ink}Theorem B.1.}\enspace Write $p$ for any of the probabilities of \hyperlink{corank-rect}{Corollary 10.1}, with the same ranges for signs and bits. For each integer $u \geq 16$,

\begin{equation*}
\FMdisplay{1663}{0pt}{0 \leq 1 + \frac{\log_{2}p}{nk} \leq 7/u}
\end{equation*}

under either of the following conditions.

\begin{enumerate}
\item $\log_{2}n \geq 2^{61}u^{2}$.
\item $n \geq 2^{66}u^{2}\left\lceil {\log_{2}u} \right\rceil$ and $k \leq n/\left( {2^{56}u} \right)$.
\end{enumerate}

Thus the relative error is $O\left( {1/\sqrt{\log_{2}n}} \right)$ uniformly in $k$. For $k = o(n)$ it is also

\begin{equation*}
\FMdisplay{1670}{0pt}{O\left( {k/n + \sqrt{\frac{\log_{2}n}{n}}} \right).}
\end{equation*}
\end{fmstatement}

Under the first condition the second term of the minimum is at most $6350/\left( {2^{61}u^{2}} \right)$. Under the second condition the first term is at most $\left( {1540/2^{56} + 1025/2^{33} + 1/2^{66}} \right)/u$. The orders follow directly from the minimum.

The two intermediate bounds compared separately in Lean use $L = 16$. For the bit square set

\begin{equation*}
\FMdisplay{1674}{0pt}{v = \left\lceil {\log_{2}u} \right\rceil,\quad\rho = 1/\left( {2^{55}u} \right),\quad\tau = 1/\left( {4uv} \right),}
\end{equation*}

\begin{equation*}
\FMdisplay{1675}{0pt}{N \geq 2^{64}u^{2}v,\quad 1 \leq k \leq \rho N,\quad R = k + u,\quad J = \left\lfloor {\left( {1 - 1/u} \right)N/k} \right\rfloor.}
\end{equation*}

Use the lift $V$ of \hyperlink{corank-lifting}{\S{}5} over $U = D_{J}^{k}$ with $k$ identity pivots. Reserve the last $m = \left\lfloor {N/\left( {8u} \right)} \right\rfloor$ nonpivot positions for an independent sum. The other $h = N - k - m$ form the prefix. We have

\begin{equation*}
\FMdisplay{1681}{0pt}{R \leq 2\rho N,\quad h \geq 7N/8,\quad L = 16 \leq J.}
\end{equation*}

Call an element killed by $2^{L}$ low order and write $S(V) = S_{L}(V)$ as in \hyperlink{corank-lifting}{\S{}5}.

\subsection[B.1 Many short words have a short description]{B.1\enspace{}Many short words have a short description}

\begin{fmstatement}
\FMtarget{corank-cheap}\textbf{\color{ink}Lemma B.2.}\enspace If $S(V) > 1/\left( {4u} \right)$, the binary kernel contains an independent list of some length $d$, $1 \leq d \leq k$, from a collection of at most $2^{Nd/u}$ lists of that length. The collection depends only on $N,k,u$.
\end{fmstatement}

\emph{Proof.}~ Use \hyperlink{corank-short-lists}{\S{}5.2} with $C = 2^{34}$ and $w_{0} = \tau N \geq 2^{62}u$. We have $4^{L}2^{- 3w_{0}/4^{L}} \leq 1/\left( {4u} \right)$ and $h_{2}(\tau) \leq \tau\log_{2}\left( {e/\tau} \right) \leq 1/u$. For the longer lists $d \geq w_{0}/\left( {3C} \right) > 4u$ and $5Ck \leq N/\left( {4u} \right)$, so even $\log_{2}N + N + 5Ck\left( {d + 1} \right) \leq Nd/u$. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\subsection[B.2 Averaging the Fourier bound]{B.2\enspace{}Averaging the Fourier bound}

For a graph over $P \leq U$ use the notation and the two quietness tests of \hyperlink{corank-crossing}{\S{}7}, now with $L = 16$, low-order allowance $1/\left( {4u} \right)$ on all positions and prefix threshold $2^{- 4096uR}$ for higher orders. Both tests still pass to subgroups. Put

\begin{equation*}
\FMdisplay{1701}{0pt}{D = N - \log_{2}g \geq N/u,\quad X = uRD/N \geq R,\quad c = 1 + 1/\left( {2u} \right).}
\end{equation*}

\begin{fmstatement}
\FMtarget{corank-overlap-lemma}\textbf{\color{ink}Lemma B.3.}\enspace Among the $g^{N - k}$ graphs on $P$, the fraction that are quiet here and have $g\pi_{0} > c$ is at most $2^{- 5RD}$.
\end{fmstatement}

\emph{Proof.}~ Use \hyperlink{corank-smooth}{Lemma 6.1} with $\mathcal{L}$ indexed by the nonzero low-order parameters, $\delta = \varepsilon = 1/\left( {4u} \right)$,

\begin{equation*}
\FMdisplay{1708}{0pt}{A = 128R,\quad H = 4096uR,\quad s = \left\lfloor {m/2} \right\rfloor,\quad a = \left\lfloor {D/4} \right\rfloor.}
\end{equation*}

Indeed $h - a - \log_{2}g = D - k - m - a \geq D/2$, $s \geq N/\left( {32u} \right)$ and $|\mathcal{L}| \leq 2^{16k}$. Since $R \leq 2\rho N$ we have $m - s \geq 129R + \log_{2}\left( {8u} \right)$, verifying the second hypothesis. The first exponent $Al$ is at least $64RD$, and $a \geq D/8$ gives

\begin{equation*}
\FMdisplay{1717}{0pt}{\left( {2Ha/h - 2\log_{2}\left( {8u} \right)} \right)s \geq \left( {1024X - 2\log_{2}\left( {8u} \right)} \right)N/\left( {32u} \right) \geq 30RD.}
\end{equation*}
Since $RD \geq N$, the resulting bound $2e^{2}g2^{- 30RD}$ suffices. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\subsection[B.3 Cutoffs in the public comparisons]{B.3\enspace{}Cutoffs in the public comparisons}

\begin{fmstatement}
\FMtarget{corank-log-rate}\textbf{\color{ink}Theorem B.4.}\enspace For either probability $p$ of \hyperlink{corank-rect}{Corollary 10.1}, for signs or bits in the ranges there, put $u = \log_{2}n$. If $u \geq 2^{66}$ then

\begin{equation*}
\FMdisplay{1724}{0pt}{0 \leq 1 + \frac{\log_{2}p}{nk} \leq \frac{2^{65}}{u}.}
\end{equation*}
In particular the relative error is $O\left( {1/\log n} \right)$ uniformly.
\end{fmstatement}

For the same probabilities the loss is at most $7/w$ whenever $w \geq 16$ is an integer and $\log_{2}n \geq 2^{61}w$. Both bounds follow from \hyperlink{corank-explicit}{\S{}11} since $6350 < 2^{61}$. The threshold $u \geq 2^{66}$ in \hyperlink{corank-log-rate}{Theorem B.4} ensures error at most $1/2$.

\begin{fmstatement}
\FMtarget{corank-quant}\textbf{\color{ink}Corollary B.5.}\enspace For any integer $u \geq 16$, if $\log_{2}\log_{2}n \geq 211u$, then

\begin{equation*}
\FMdisplay{1734}{0pt}{0 \leq 1 + \frac{\log_{2}p}{nk} \leq \frac{7}{u}.}
\end{equation*}
This holds for signs at $1 \leq k < m \leq n$ and bits at $1 \leq k \leq m \leq n$. In particular the relative error in the exponent is $O\left( \frac{1}{\log\log n} \right)$.
\end{fmstatement}

Apply the linear cutoff with $w = u$, since $2^{211u} \geq 2^{61}u$ throughout this range.

\subsection[B.4 Keeping the real pivot in the corner count]{B.4\enspace{}Keeping the real pivot in the corner count}

Stopping the count at the smaller square in \hyperlink{corank-explicit}{\S{}11} requires a real rank bound on that square. A modular obstruction alone can be spurious. For instance the matrix with zero diagonal and ones elsewhere of order $q + 1$ has eigenvalues $q, - 1$ over the reals, but modulo $q$ its rows sum to zero. The reduction below preserves the real compatibility test throughout the count.

\subsubsection[B.4.1 Reducing differences modulo a prime]{\FMtarget{corank-pivot-differences}B.4.1 Reducing differences modulo a prime}

We prove the multiplier used in \hyperlink{corank-moments}{\S{}4} for a prescribed real pivot $U$ on either alphabet. Take $u = \log_{2}n \geq 6350$, $Q = \left\lfloor {\left( {u - 10\log_{2}u} \right)/4} \right\rfloor$, $\eta = 2^{- Q}$ and $\gamma = 1/Q$.

\textbf{Choosing a prime.} There is a prime $4 \cdot 2^{Q} < q \leq Q^{2}2^{Q}$ with

\begin{equation*}
\FMdisplay{1749}{0pt}{v_{q}\left( {\det U} \right)\log_{2}q \leq t/u,}
\end{equation*}

where $v_{q}$ counts prime factors with multiplicity. Indeed $\log_{2}\left| {\det U} \right| \leq tu/2$ by Hadamard\textquoteright{}s bound and there are more than $u^{2}$ primes in this interval. To see the latter, set $2b = Q^{2}2^{Q}$. Each prime power dividing $\binom{2b}{b}$ is at most $2b$, since each power of a prime contributes at most one to its valuation in the factorial quotient. Thus

\begin{equation*}
\FMdisplay{1756}{0pt}{\left( {2b} \right)^{\pi{({2b})}} \geq \binom{2b}{b} \geq 2^{2b}/\left( {2b + 1} \right)}
\end{equation*}

for the prime counting function $\pi$. Subtracting even $4 \cdot 2^{Q}$ from the resulting lower bound on $\pi\left( {2b} \right)$ leaves more than $u^{2}$.

\textbf{The residue classes.} Take the integer Smith form $AUB = \text{diag}\left( {d_{1},\ldots,d_{t}} \right)$, with $A,B$ unimodular. For each $i$ with $e_{i} = v_{q}\left( d_{i} \right) > 0$, record $\left( {Ax} \right)_{i}$ modulo $q^{e_{i} + 1}$. This partitions the columns into at most $2^{2t/u}$ classes. Within each class

\begin{equation*}
\FMdisplay{1768}{0pt}{U^{- 1}\left( {x - x'} \right) \equiv V\left( {x - x'} \right)\ \text{mod}\ q}
\end{equation*}

with denominators prime to $q$ on the left and one invertible $V$ over ${\mathbb{F}}_{q}$ on the right. Indeed take $V = B\ \text{diag}\left( {c_{1},\ldots,c_{t}} \right)A$ with $c_{i} = d_{i}^{- 1}\ \text{mod}\ q$ if $e_{i} = 0$ and $c_{i} = 1$ otherwise. In the latter case both the recorded difference and its quotient by $d_{i}$ vanish modulo $q$.

Consequently for each fixed $y$, on one class all compatible $x$ satisfy $yVx \in E + a_{y}$ for some $a_{y} \in {\mathbb{F}}_{q}$. Compare with one compatible column there, or use any translate if none works.

For nonempty $X \subseteq E^{t}$ let $X_{y}$ be the compatible columns in $X$. A row with $\left| X_{y} \right| > 2\eta|X|$ must pass a fraction greater than $\eta$ in classes of total size at least $\eta|X|$, since all other classes together supply at most $\eta|X|$ compatible columns. In each class of size $a > 0$ at most $K_{t}/a$ rows pass this threshold, by incidence on that class. Summing with weight $a$ bounds the number of rows with $\left| X_{y} \right| > 2\eta|X|$ by

\begin{equation*}
\FMdisplay{1793}{0pt}{\frac{2^{2t/u}K_{t}}{\eta|X|}.}
\end{equation*}

\subsubsection[B.4.2 Summing up to a smaller square]{\FMtarget{corank-stop-square}B.4.2 Summing up to a smaller square}

For $j \geq \left\lceil {t/\left( {Q - 1} \right)} \right\rceil$ the multiplier of \hyperlink{corank-completions}{\S{}2} is therefore at most

\begin{equation*}
\FMdisplay{1795}{0pt}{2^{2t/u}K_{t}/\eta + 2^{2t}\left( {2\eta} \right)^{j} \leq 2^{t + 7n/u}.}
\end{equation*}

Indeed the second term costs at most $t$ bits. For the first, $\left( {Q - 1} \right)^{- 1} \leq 4.09/u$ since $\left( {10\log_{2}u + 8} \right)/u$ decreases for $u \geq 6350$. Also $q \leq Q^{2}2^{Q} \leq n^{1/4}/\left( {16\sqrt{u}} \right)$, so $\log_{2}C_{0} + Q + 1 \leq 2^{12}q^{4} + Q + 1 \leq n/u^{2}$. This proves the step estimate in \hyperlink{corank-moments}{\S{}4}.

In particular for $u \geq 8500$ and $t + R \leq n$ we have $C_{R}(U) \leq 2^{Rt + 10nt/u + Rn^{3/4}}$. For $t \geq n^{3/4}$ use the bound at pivot order $t$ in \hyperlink{corank-moments}{\S{}4}, and otherwise count all $2^{2Rt}$ choices.

\section[C What low rank looks like]{\FMtarget{corank-small-rank}C\enspace{}What low rank looks like}

When $k = m - r$ is close to $m$, \hyperlink{corank-rect}{Corollary 10.1} gives the leading exponent of the probability of rank $r$. Which matrices account for that probability? Under the size condition in \hyperlink{corank-second-count}{Theorem C.1}, almost all have just $r$ distinct rows or just $r$ distinct columns up to sign. Call these the copy cases. We count what remains after excluding them. Two families compete, and widening the rectangle changes which one prevails. The argument counts sign matrices directly, independently of the uniform rate.

\subsection[C.1 The terms of the count]{\FMtarget{corank-types}C.1\enspace{}The terms of the count}

Take $m \leq n$ and $r \geq 16$. A type identifies a row or column with its negative. Put

\begin{equation*}
\FMdisplay{1815}{0pt}{h = r - 1,\quad l = r + 1,\quad U = 2^{h},\quad B = U/2,\quad D = 3U/4.}
\end{equation*}

Divide all labelled counts by $2^{m + n}$, allowing for the choices of line signs. To convert back to probability multiply by $2^{m + n - mn}$. Let $S\left( {x,j} \right)$ be a Stirling number of the second kind. Describe each family with $x$ rows and $y$ columns.

\textbf{Copies.} Partition the rows into $r$ nonempty classes. Choose a sign vector for each representative and copy it up to sign throughout the class.

\begin{equation*}
\FMdisplay{1822}{0pt}{F\left( {x,y} \right) = 2^{- r}S\left( {x,r} \right)U^{y}.}
\end{equation*}

\textbf{Opposite pairs.} Arrange $2h$ row types in $h$ pairs. After changing line signs, paired rows are opposite except on a single exceptional column type, where all entries are positive. This type must occur.

\begin{equation*}
\FMdisplay{1825}{0pt}{J\left( {x,y} \right) = \frac{\left( {2h} \right)!S\left( {x,2h} \right)}{2^{r}h!}\left( {\left( {B + 1} \right)^{y} - B^{y}} \right).}
\end{equation*}

\textbf{Four rows.} Use $l$ row types. Four distinct representatives have a signed sum equal to zero.

\begin{equation*}
\FMdisplay{1827}{0pt}{H\left( {x,y} \right) = \frac{8\binom{l}{4}S\left( {x,l} \right)}{2^{l}}D^{y}.}
\end{equation*}

These weights include line signs. They may count a matrix more than once or include choices falling short of rank $r$. Sum both orientations by writing $F_{+} = F\left( {m,n} \right) + F\left( {n,m} \right)$ and similarly for $J_{+},H_{+}$. The contribution beyond copies is measured by $R = J_{+} + H_{+}$.

\begin{fmstatement}
\FMtarget{corank-second-count}\textbf{\color{ink}Theorem C.1.}\enspace Let $L = \left\lceil {\log_{2}\left( {2r} \right)} \right\rceil$. If $m \geq 512r^{2}L$, put $\delta = \exp\left( {- m/\left( {32r} \right)} \right)$. With the above normalization,

\begin{enumerate}
\item the count at rank $r$ with both type counts greater than $r$ differs from $R$ by at most $\delta R$,
\item the counts at rank $r$ and at rank at most $r$ each differ from $F_{+} + R$ by at most $\delta R$.
\end{enumerate}

Moreover $R \leq \exp\left( {- m/\left( {4r} \right)} \right)F_{+}$. Thus the error is relative to the smaller contribution. The two unrestricted conclusions transfer to fair bits of size $\left( {m - 1} \right) \times \left( {n - 1} \right)$ at rank $r - 1$ by applying \hyperlink{corank-border}{\S{}1.2} to the rectangle and keeping the same probability multiplier.
\end{fmstatement}

Even above this generous cutoff the ordinary columns need not use all $B$ types. In $J$, subtracting $B^{y}$ enforces an exceptional occurrence. Omitting it gives a wrong equivalent when $2^{r}$ is large compared with $y$.

\subsection[C.2 The change with shape]{\FMtarget{corank-crossover}C.2\enspace{}The change with shape}

Let $r$ tend to infinity as in \hyperlink{corank-second-count}{Theorem C.1} and put $g = n - m$. Conditional on rank $r$ with more than $r$ types on each side, the probability of exactly $2h$ row types is

\begin{equation*}
\FMdisplay{1856}{0pt}{\frac{J\left( {m,n} \right)}{R} + O(\delta).}
\end{equation*}

Replace $J$ by $H$ for $l$ row types, and interchange $m,n$ for the corresponding column counts. The proof bounds each numerator and denominator error by $\delta R$, hence the probability error by $2\delta/\left( {1 - \delta} \right)$.

On a square the two orientations have equal weight. Even one extra column favors putting the smaller set of types on the row side. For $g \geq 1$,

\begin{equation*}
\FMdisplay{1864}{0pt}{\frac{J\left( {n,m} \right)}{J\left( {m,n} \right)} \leq 2\left( \frac{2h}{B + 1} \right)^{g},\quad\frac{H\left( {n,m} \right)}{H\left( {m,n} \right)} \leq 2\left( \frac{l}{D} \right)^{g}.}
\end{equation*}

Here and below we use the occupancy bound

\begin{equation*}
\FMdisplay{1865}{0pt}{1 - j\exp\left( {- x/j} \right) \leq \frac{j!S\left( {x,j} \right)}{j^{x}} \leq 1,}
\end{equation*}

obtained by bounding the chance that one of $j$ boxes is missed in $x$ independent uniform draws.

The square bases are $2h\left( {B + 1} \right)$ and $lD$. Each extra column multiplies the principal terms by $B + 1$ and $D$ respectively. If $g/m$ tends to a finite $t \geq 0$, then

\begin{equation*}
\FMdisplay{1874}{0pt}{\frac{1}{m}\log\frac{J\left( {m,n} \right)}{H\left( {m,n} \right)}\longrightarrow\log\left( {4/3} \right) - t\log\left( {3/2} \right).}
\end{equation*}

Indeed the ratio of the square bases tends to $4/3$, whereas $D/\left( {B + 1} \right)$ tends to $3/2$. The remaining logarithms cost $O\left( {r\log\left( {2r} \right)} \right)$, including the contribution of $1 - \left( {B/\left( {B + 1} \right)} \right)^{n} \geq 1/\left( {B + 1} \right)$. Thus, counting both orientations, opposite pairs predominate for limiting aspect ratios below

\begin{equation*}
\FMdisplay{1880}{0pt}{\frac{n}{m} = 1 + \frac{\log\left( {4/3} \right)}{\log\left( {3/2} \right)} \approx 1.7095,}
\end{equation*}

and the four-row relation predominates above it. The transition is narrow even at fixed $r$. Each extra column multiplies $H\left( {m,n} \right)/J\left( {m,n} \right)$ by a factor between

\begin{equation*}
\FMdisplay{1883}{0pt}{\frac{D}{B + 1}\frac{n}{n + 1}\quad\text{and}\quad\frac{D}{B + 1}.}
\end{equation*}

Indeed, for $z = B/\left( {B + 1} \right)$ a geometric sum places the additional factor $\left( {1 - z^{n}} \right)/\left( {1 - z^{n + 1}} \right)$ between $n/\left( {n + 1} \right)$ and one. The comparison excludes copies.

\par\addvspace{.6em}\noindent\begin{minipage}{\linewidth}
\FMtarget{corank-width-example}
\par\medskip\noindent\begingroup\small\centering
\setlength{\tabcolsep}{5pt}
\FMfit{table 4}{\linewidth}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Columns} & \textbf{30 row types} & \textbf{The two shares} & \textbf{17 row types} \\
\midrule
918,171 & 54.953\% &  & 45.047\% \\
918,172 & 44.852\% &  & 55.148\% \\
\bottomrule
\end{tabular}%
}\par\endgroup\medskip

\par\smallskip{\small \textbf{Table 1.} A single extra column changes which explanation is more likely. Take 655,360 rows and condition on rank 16 with more than 16 types on both sides. Teal shows 30 row types and orange 17. The two probabilities need not sum to one. Here the difference is below the displayed precision.\par}
\end{minipage}\par\addvspace{.6em}

At rank 16 the switch in \hyperlink{corank-width-example}{Table~1} occurs near $1.401$, well below the limiting ratio. The percentages follow from the weights and the error bound without sampling.

\subsection[C.3 Counting the three families]{\FMtarget{corank-model-counts}C.3\enspace{}Counting the three families}

Even the error in counting copies must be small compared with $R$. To bound all errors on this scale, put

\begin{equation*}
\FMdisplay{1889}{0pt}{P = 2h\left( {B + 1} \right),\quad A = lD,\quad W = \max\left\{ {P^{m}\left( {B + 1} \right)^{g},A^{m}D^{g}} \right\}.}
\end{equation*}

The occupancy estimate in \hyperlink{corank-crossover}{Appendix~C.2} and $1 - \left( {B/\left( {B + 1} \right)} \right)^{n} \geq 1/\left( {B + 1} \right)$ give

\begin{equation*}
\FMdisplay{1891}{0pt}{2^{- 4rL}W \leq R \leq 4W,\quad F_{+} \geq 2^{- 3rL}r^{m}U^{n}.}
\end{equation*}

Since $\max\left( {P,A} \right) \leq \left( {1 - 1/\left( {2r} \right)} \right)rU$, this proves the last inequality of \hyperlink{corank-second-count}{Theorem C.1}.

As in \hyperlink{corank-first-rows}{\S{}12.7}, the two type counts of a reduced rank-$r$ sign table are the sizes of two spanning families with binary scalar products in dimension $h$. Their product is at most $rU$ by \hyperlink{cite.corank-ref-KW}{[KW, preprint, Theorem 1]}. When both counts exceed $r$, Kupavskii and Tsarev \hyperlink{cite.corank-ref-KT}{[KT, preprint, Theorem 3, p. 2]} give the sharper bound $P$. Their Examples 3 and 4 give the opposite-pair table up to orientations and transposition.

Both complete tables occur already in the rectangular construction of Haemers and Peeters \hyperlink{cite.corank-ref-HP}{[HP, }\href{https://journals.uwyo.edu/index.php/ela/article/download/1151/1151/1151\#page=3}{\S{}3, p. 5}]. At binary rank $h$ restore the zero vector on each side and replace each entry $a$ by $1 - 2a$. Their $k = 2$ gives the four-row table. At $k = h - 1$ transpose and reverse the rows whose last index bit is one to obtain the opposite pairs. We count labelled realizations below.

\textbf{Copies.} For each partition into $r$ classes there are $2^{x - r}$ choices of signs relative to the first position of each class and $2^{ry}$ choices of representatives. Dividing by $2^{x + y}$ gives $F$. When the representatives are independent, the classes and signs are unique. Failure costs at most a fraction $2^{r - y}$ by projection as in \hyperlink{corank-rectangles}{\S{}10}.

Specifying an $r \times r$ table first bounds the overlap of the two orientations by $2^{r^{2}}r^{m + n}$. Together these errors cost at most $2^{2r^{2}}2^{- m/2}W$, using $rU/\left( {2P} \right) < 0.54$ and $r^{2}/P < 1/2$.

\textbf{Opposite pairs.} Label the $2h$ slots $\left( {i, +} \right),\left( {i, -} \right)$ for $1 \leq i \leq h$. An ordinary column has entries $v_{i}, - v_{i}$ in each pair, with $B$ choices of the sign vector $v$ up to sign. The exceptional column has all ones. Map the $x$ rows onto the slots, fill the columns including at least one exceptional occurrence, and choose line signs freely.

Require more than $2h$ ordinary types to occur. They must span dimension $h$ even after deleting any one ordinary type.

Then the rank is $r$. Only the exceptional type lowers rank upon deletion. Use it to make all rows positive there. Spanning now identifies the opposite pairs uniquely. Each matrix has exactly $2^{r}h!$ descriptions from $h!$ orders of the pairs, $2^{h}$ orders within them and two simultaneous sign choices. These operations act freely whenever all slots occur, even without the extra requirements. Thus $J$ bounds the count from above and is exact up to the failed requirements.

Bound failures among all words on $B + 1$ types, before requiring the exceptional type. The fraction with fewer than $y/2$ ordinary columns is at most $2^{y}\left( {B + 1} \right)^{- y/2}$. Otherwise, given their positions, the respective failure probabilities are at most

\begin{equation*}
\FMdisplay{1931}{0pt}{B^{2h}\left( {2h/B} \right)^{y/2},\quad B^{h}\left( {1/2 + 1/B} \right)^{y/2}.}
\end{equation*}

For the second bound choose $h - 1$ ordinary types spanning a hyperplane and one type to delete. A smaller nonspanning collection extends to such a hyperplane using sign vectors. Projection bounds its fraction by one half. Together the three bounds are at most $2^{3r^{2}}\exp\left( {- m/4} \right)$. Multiply by at most $W$ per orientation.

When bounding other families in \hyperlink{corank-complete-templates}{Appendix~C.4} we must also allow assignments that miss slots. A union bound over the $2h$ slots costs at most $2h\exp\left( {- m/\left( {2h} \right)} \right)W$ per orientation.

\textbf{Four rows.} Partition the $x$ rows into $l$ classes. Choose relative signs within each class, then four classes and their signs up to a common sign. Six of the sixteen assignments on those four positions satisfy the relation, leaving $2D$ words per column. This gives $H$.

Require that the columns span the relation hyperplane and have more than $2h$ types. The relation is then unique up to scale, ruling out proportional representatives. All choices are unique. Failure costs at most the fraction

\begin{equation*}
\FMdisplay{1942}{0pt}{D^{r - 1}\left( {2/3} \right)^{y} + D^{2h}\left( {2h/D} \right)^{y} \leq 2^{3r^{2}}\exp\left( {- m/4} \right).}
\end{equation*}

For the first term, the allowed words span dimension $r$. After sign changes, the six words with two ones on the four positions span their three-dimensional hyperplane by differences, and all other entries are free. Thus any nonspanning collection lies in the span of $r - 1$ independent allowed types, extending a basis if necessary. Projection onto $r - 1$ coordinates gives at most $2^{r - 2} = U/2$ projective words in that span.

With these requirements the four families, two in each orientation, are disjoint. One side has $2h$ or $l$ types and the other has more than $2h$. This proves the lower estimates and identifies the numerators in \hyperlink{corank-crossover}{Appendix~C.2}. It remains to bound the other matrices.

\subsection[C.4 Why no other families contribute]{\FMtarget{corank-complete-templates}C.4\enspace{}Why no other families contribute}

Keep one representative of each type and adjoin new types at the same rank until no more are possible. This terminates since projection bounds each side at rank $j$ by $2^{j - 1}$. Write $a \geq b$ for the completed sizes. For a fixed complete table, assign labels to types and choose line signs. Either orientation contributes at most

\begin{equation*}
\FMdisplay{1953}{0pt}{a^{n}b^{m} = \left( {ab} \right)^{m}a^{g}}
\end{equation*}

in our normalization. Assigning the larger type set to the longer side gives this upper bound for both placements. We must therefore control the product $ab$ for the square and $a$ for the extra columns.

\textbf{The leading term from earlier bounds.} For $r \geq 4$ and $r^{3}\log^{3}\left( {2r} \right) = o(m)$, the estimates of \hyperlink{corank-first-rows}{\S{}12.7} and \hyperlink{corank-model-counts}{Appendix~C.3} already give the equivalent $F_{+}$ for both unrestricted counts. Indeed, when both observed counts exceed $r$, \hyperlink{cite.corank-ref-KT}{[KT, preprint, Theorem 3]} gives $ab \leq P = \left( {r - 1} \right)\left( {U + 2} \right) \leq \left( {1 - \frac{1}{4r}} \right)rU$. At lower ranks \hyperlink{cite.corank-ref-KW}{[KW, preprint, Theorem 1]} gives $ab < rU/2$. Since $a \leq U$ and $F_{+} \geq 2^{- r}r^{m - r}U^{n}$, summing over the tables of \hyperlink{cite.corank-ref-FMP}{[FMP, Theorem 19]} costs at most

\begin{equation*}
\FMdisplay{1964}{0pt}{\exp\left( {O\left( {r^{2}\log^{3}\left( {2r} \right)} \right) - m/\left( {4r} \right)} \right)F_{+} = o\left( F_{+} \right).}
\end{equation*}

The copy failures and overlap are negligible by the bounds $2^{r - m}F_{+}$ and $2^{r^{2}}r^{m + n}$ in \hyperlink{corank-model-counts}{Appendix~C.3}, since $r/U \leq 1/2$.

For the smaller error in \hyperlink{corank-second-count}{Theorem C.1} return to $r \geq 16$. By \hyperlink{corank-table-code}{Appendix~D.1} there are at most $2^{4r^{2}L}$ complete tables of ranks $1$ through $r$, including orientations. By \hyperlink{corank-group-lemma}{Lemma D.1} the product at rank $j$ is at most $j2^{j - 1}$. We will need a more economical count when $ab > A$.

\textbf{Lower ranks.} For $j < r$ each table contributes at most

\begin{equation*}
\FMdisplay{1976}{0pt}{\left( {\left( {r - 1} \right)U/2} \right)^{m}\left( {U/2} \right)^{g} \leq 2^{- m}W.}
\end{equation*}

We can now assume rank $r$ and that both observed counts exceed $r$, so $b > r$ as well.

\textbf{Many words on one side.} Suppose $a > 5U/8$. Restrict the $a$ words to $r$ independent coordinates. Each extra coordinate must be a linear form giving signs on more than $5/8$ of the sign cube. A single coefficient would repeat a type. Two nonzero coefficients work on at most half the cube.

For $s \geq 4$ nonzero coefficients, flip signs to make them positive. Strict increase along a chain in the subset lattice allows at most two hits on the two levels. Averaging over uniform maximal chains bounds the size by the sum of the two largest binomial coefficients of order $s$. Dividing by $2^{s}$ gives at most $5/8$, starting at four and nonincreasing by Pascal\textquoteright{}s rule.

Thus $s = 3$, with at least three of the four sign triples up to sign permitted. Change coordinate signs so three permitted triples have one minus each. They are independent. The eight assignments of values give the six signed coordinates and the two signed sums of all three. Only a signed sum can occur.

Its forbidden triple up to sign excludes one quarter of the cube. Two distinct exclusions intersect in at most one eighth, since each fixes two relative signs and together they are inconsistent or fix at least three independent relative signs. This would leave at most $5/8$ of the cube. Hence there is just one extra coordinate. Completeness gives $a = D$, $b = l$. Observing more than $r$ types on each side forces all $l$ slots to occur, so $H$ covers these matrices.

\textbf{Smaller products.} Now $a \leq 5U/8$. If $ab \leq A$, each contribution is at most $\exp\left( {- m/25} \right)W$. For $g \leq m/2$ compare to $P^{m}\left( {B + 1} \right)^{g}$ using

\begin{equation*}
\FMdisplay{2000}{0pt}{\left( {A/P} \right)\left( {5/4} \right)^{1/2} \leq 0.85\sqrt{5/4} < \exp\left( {- 1/25} \right).}
\end{equation*}

For $g \geq m/2$ compare to $A^{m}D^{g}$ with ratio at most $\left( {5/6} \right)^{g}$.

\textbf{Large products.} Suppose $ab > A$. By \hyperlink{corank-group-lemma}{Lemma D.1} the full table has $q$ column groups and $k$ extra signs, with $q + k = r$ and $k \geq 1$. Specifying which signs vary in each group costs $kq$ bits. Each group contains all choices of its varying signs. There are $C = 2^{q - 1}$ ordinary rows constant on the groups. Each further row reads one sign wherever it varies, with a constant choice in each remaining group.

For $k \geq 2$ let $t$ be the largest number of groups fixing any one sign. By \hyperlink{corank-groups}{Appendix~D.2}, $q \geq 8$, $k,t \leq T = \left\lfloor {\left( {q - 4} \right)/2} \right\rfloor$ and $q2^{T} \leq C/4$. We have $a \leq C + k2^{t} < 2C \leq B$ and $b \leq \left( {q - t/2} \right)2^{k}$. If $t \geq 1$ then $kq2^{t} \leq tq2^{T} \leq tC/4$, since $2^{t}/t$ is nondecreasing. Thus $ab \leq qU$ in this case. Including $t = 0$ gives

\begin{equation*}
\FMdisplay{2023}{0pt}{ab \leq qU\left( {1 + k/C} \right) \leq \left( {h - k/4} \right)U,}
\end{equation*}

since $q/C \leq 1/16$. The cost of each table relative to $W$ is at most $\exp\left( {- km/\left( {4r} \right)} \right)$.

For $k = 1$ let $t$ count the groups in which the sign is fixed. Then

\begin{equation*}
\FMdisplay{2029}{0pt}{a = B + 2^{t},\quad b = 2h - t,\quad t < \left( {h - 3} \right)/2}
\end{equation*}

by the strict lower bound on $b$ in \hyperlink{corank-group-lemma}{Lemma D.1}. At $t = 0$ the columns within each group agree on every ordinary row and disagree on the single further row. Reverse one column in each pair and transpose. The ordinary words are all sign choices on $h$ coordinates up to reversal. Rank $r$ forces the exceptional type to occur. This is the opposite-pair model, including the missing slots already bounded above.

When $t \geq 1$, use $b \leq 2h - 1$ and $a \leq \left( {B + 1} \right)\left( {1 + 1/\left( {8r} \right)} \right)$, since $2^{t}/B \leq 2^{- {({h + 1})}/2} \leq 1/\left( {8r} \right)$. If $g \leq m$, the ratio to $P^{m}\left( {B + 1} \right)^{g}$ is at most

\begin{equation*}
\FMdisplay{2040}{0pt}{\left( {1 - 1/\left( {2h} \right)} \right)^{m}\left( {1 + 1/\left( {8r} \right)} \right)^{2m} \leq \exp\left( {- m/\left( {4r} \right)} \right).}
\end{equation*}

For $g \geq m$ compare to $A^{m}D^{g}$. Since $ab \leq P$, $P/A \leq 4/3$ and $a/D < 0.69$, the ratio is at most $\left( {4/3} \right)^{m}{{(0.69)}}^{g} \leq \exp\left( {- m/\left( {4r} \right)} \right)$.

\textbf{Total error.} Including both orientations, the cost of the uncounted large products is bounded by

\begin{equation*}
\FMdisplay{2047}{0pt}{W\sum\limits_{k \geq 1}2^{1 + kr}\exp\left( {- km/\left( {4r} \right)} \right) \leq 4W\exp\left( {- m/\left( {8r} \right)} \right).}
\end{equation*}

Add the cost of missed slots here and group the other errors with the smaller products. The resulting absolute errors in \hyperlink{corank-second-count}{Theorem C.1} are all at most

\begin{equation*}
\FMdisplay{2048}{0pt}{\left( {2^{8r^{2}L}\exp\left( {- m/25} \right) + 2^{6r}\exp\left( {- m/\left( {8r} \right)} \right)} \right)W \leq \exp\left( {- m/\left( {32r} \right)} \right)R.}
\end{equation*}

For the last inequality use $W \leq 2^{4rL}R$ and $m \geq 512r^{2}L$. Each summand is then less than half the stated bound.\unskip\nobreak\hfill\(\square\)

\subsection[C.5 A finite check without a dimension cutoff]{\FMtarget{corank-finite-count}C.5\enspace{}A finite check without a dimension cutoff}

At any size we can still bound counts at each rank. Work with an $M \times N$ bit matrix, using \hyperlink{corank-border}{\S{}1.2} to reduce both dimensions and the target rank by one for signs. Write $s_{x} = S\left( {x + 1,j + 1} \right)$ and $T\left( {x,j} \right) = \prod_{i = 0}^{j - 1}\left( {2^{x} - 2^{i}} \right)$. A lower bound at real rank exactly $j$ is

\begin{equation*}
\FMdisplay{2056}{0pt}{C_{j} = s_{M}T\left( {N,j} \right) + s_{N}T\left( {M,j} \right) - s_{M}s_{N}T\left( {j,j} \right).}
\end{equation*}

Include a distinguished zero in the row partition and assign the other $j$ classes rows independent modulo two. An odd minor gives real independence. Repeat for columns and subtract the overlap. For fixed partitions the intersection consists of the invertible $j \times j$ binary tables modulo two.

The bound is exact for $j = 0,1,2$. At rank two restrict columns to two independent rows. If all three nonzero bit pairs occur, only zero and the coordinates are linear forms giving bits on them. Otherwise there are just two nonzero column types. Thus on one side the two nonzero types are independent modulo two. For $M = N = d$, substituting $2S\left( {d + 1,3} \right) = 3^{d} - 2^{d + 1} + 1$ in $C_{2}$ gives the square formula proved by Živković \hyperlink{cite.corank-ref-Ziv}{[Ziv, preprint, Theorem 8(b), p. 13]} and listed by Firdous Ahmad Mala in \href{https://oeis.org/A401073}{OEIS A401073}.

\textbf{The next rank exactly.} Here is a finite form of the rank-four term in \hyperlink{corank-worst-error}{Proposition 12.5}. In the units of \hyperlink{corank-wide-residuals}{\S{}12.1} the exact count of sign matrices of rank four at \emph{any} size $m \times n$ is

\begin{equation*}
\FMdisplay{2064}{0pt}{\sum\limits_{i,j}c_{ij}S\left( {m,i} \right)S\left( {n,j} \right),\quad c_{ij} = c_{ji}.}
\end{equation*}

The only nonzero entries on and above the diagonal are

\begin{equation*}
\FMdisplay{2065}{0pt}{c_{44} = 87,\quad c_{4j} = \frac{8!}{16\left( {8 - j} \right)!}\quad\left( {5 \leq j \leq 8} \right),\quad c_{55} = c_{56} = 900.}
\end{equation*}

The three ordered pairs $\left( {5,5} \right),\left( {5,6} \right),\left( {6,5} \right)$ count everything outside copies. By \hyperlink{corank-border}{\S{}1.2} twice the sum counts bit matrices of rank three with dimensions $m - 1,n - 1$. For binary squares a formula at this rank already appears in Firdous Ahmad Mala\textquoteright{}s \href{https://oeis.org/A401074}{OEIS A401074}. We give a direct count by the two type sizes.

Partition both sides into types. Fix the first representative of each type and choose the other line signs freely. Thus $c_{ij}$ is the number of reduced labelled $i \times j$ sign tables of rank four divided by $2^{i + j}$. With four rows choose ordered distinct column types from eight. Any five span by projection. Of the $\binom{8}{4}$ four-sets exactly twelve fail. A relation on three or four nonzero coefficients permits at most three types by the single-level chain bound in \hyperlink{corank-complete-templates}{Appendix~C.4}. Thus only equality up to sign of two rows is possible, giving $2\binom{4}{2}$ distinct four-sets. This gives $c_{44} = \left( {70 - 12} \right)4!/16$.

If both sizes exceed four their product is at most 30 by \hyperlink{corank-group-lemma}{Lemma D.1} since $q \geq 5$ is impossible. By symmetry take $i = 5$, $j = 5,6$. A relation on the five rows must permit at least ten sign columns with both orientations. It cannot use fewer than four coefficients. With five nonzero coefficients orient them positively and view the plus sets as an antichain closed under complements. To attain $\binom{5}{2} = 10$, all sets must have size two or three by averaging over maximal chains. The five pairs would have to meet each other, since the complement of each also occurs. Intersecting pairs form a star or lie in a triangle, allowing at most four.

Four coefficients remain. They must admit at least five sign patterns on their support, hence six by parity and the chain bound. Equality forces the full middle level, so the coefficients agree in magnitude. There are $5 \cdot 8$ signed relations up to reversal. Choose $j$ distinct ordered column types from the six allowed. They span the hyperplane by projection, so the relation is unique and the five row types distinct. Hence

\begin{equation*}
\FMdisplay{2080}{0pt}{c_{5j} = \frac{5 \cdot 8 \cdot 6!}{2^{5}\left( {6 - j} \right)!} = 900.}
\end{equation*}

For binary squares at ranks four and five, Mala\textquoteright{}s \href{https://oeis.org/A401076}{A401076} and \href{https://oeis.org/A401077}{A401077} list formulas, the latter contributed by Vladeta Jovovic. By \hyperlink{corank-border}{\S{}1.2} these would also give the counts for sign squares at ranks five and six. We do not use these formulas.

An upper bound on the number of matrices of real rank at most $j$ is

\begin{equation*}
\FMdisplay{2082}{0pt}{\sum\limits_{i = 0}^{j}\frac{T\left( {M,i} \right)T\left( {N,i} \right)}{T\left( {i,i} \right)}.}
\end{equation*}

Rank modulo two is at most real rank. For each rank $i$ modulo two, count factorizations through dimension $i$ with both factors of rank $i$, then divide by the number of basis choices. Subtract $\sum_{i = 0}^{j - 1}C_{i}$ for an upper bound at exact rank. For example, a seven by seven sign square has rank at most three with probability exactly $\frac{28\, 309}{1\, 073\, 741\, 824}$.

\section[D Counting and recognizing complete sign tables]{\FMtarget{corank-table-proofs}D\enspace{}Counting and recognizing complete sign tables}

Here we prove the bounds used in \hyperlink{corank-complete-templates}{Appendix~C.4}. The companion \emph{Equality cases for binary scalar products and two-level polytopes} gives a sharper upper bound at each sign rank $j \geq 2$ (Theorem 15 with $d = j - 1$), proves Yi\textquoteright{}s product bound \hyperlink{cite.corank-ref-Yi}{[Yi, Theorem]} at every integer level (Theorem A) and gives a split graph completion for large products (Appendix B.1). We use the lattice and quadratic tests of that paper directly on signs. For the large products a single induction at the threshold $A$ suffices. We retain one close pair of columns at the lower rank to control the cost of the next step. We need no classification of all maximal size pairs.

Call a sign table \emph{reduced} if it has no repeated types on either side. All ranks are real. We allow line reversals and permutations.

\subsection[D.1 Encoding a complete table]{\FMtarget{corank-table-code}D.1\enspace{}Encoding a complete table}

For $r \geq 16$ there are at most $2^{4r^{2}L}$ complete tables of ranks $1$ through $r$, with $L = \left\lceil {\log_{2}\left( {2r} \right)} \right\rceil$. Take an invertible $j \times j$ submatrix $M$ at rank $j$. Record row labels $x$ by restriction to its columns and column labels $y$ by restriction to its rows, using column vectors and both orientations. An entry is $x^{\top}M^{- 1}y$. By completeness each label set $X,Y$ consists of \textbf{all} sign vectors giving only signs against the other.

Record $M$ and call its first row $x_{0}$. Form the lattice generated by twice its rows. While some $x \in X$ has $x - x_{0}$ outside the lattice, record $x$ and adjoin the difference. Each step at least halves the index, initially $2^{j}\left| {\det M} \right| \leq 2^{j}j^{j/2}$. For the quadratic test below and short generating lists see Fiorini, Macchia and Pashkovich \hyperlink{cite.corank-ref-FMP}{[FMP, proofs of Theorems 17\textendash{}19, pp. 7\textendash{}9]}. Pad the extra list by repeating $x_{0}$ to length $\left\lfloor {j + \left( {j/2} \right)\log_{2}j} \right\rfloor$. For any candidate with $x - x_{0}$ in the final lattice, $z^{\top}y$ is an odd integer for every $y \in Y$, where $z^{\top} = x^{\top}M^{- 1}$. Indeed $x_{0}$ gives a sign and every lattice generator gives an even integer against $y$.

Choose $Y_{0} \subseteq Y$ whose matrices $yy^{\top}$ form a basis of the span of all such matrices from $Y$. Record only $T = \sum_{y \in Y_{0}}yy^{\top}$. Among the candidates passing the lattice test, $X$ is cut out by

\begin{equation*}
\FMdisplay{2122}{0pt}{z^{\top}Tz - T_{11} = \sum\limits_{y \in Y_{0}}\left( {\left( {z^{\top}y} \right)^{2} - 1} \right) = 0.}
\end{equation*}

Every summand is nonnegative. Equality makes the linear functional $N\mapsto z^{\top}Nz - N_{11}$ vanish on the basis, hence on every $yy^{\top}$ from $Y$. This recovers $X$, then $Y$ by testing all sign vectors. With $p = j\left( {j + 1} \right)/2$, the upper triangle costs at most $p\log_{2}\left( {2p + 1} \right) \leq 2pL$ bits. The lists including $M$ cost at most $j^{2}\left( {2 + L/2} \right)$ bits. Summing over ranks and allowing both orientations gives the stated bound.

\subsection[D.2 Groups of columns]{\FMtarget{corank-groups}D.2\enspace{}Groups of columns}

Write $h = r - 1$ and $U = 2^{h}$ for any rank $r \geq 1$. Split $r = q + k$ with $k$ counting extra coordinates. Consider a table with $q$ column groups. In each group choose which of $k$ signs may vary. Include all choices of those signs as columns. Require at least one group in which all $k$ signs vary.

\begin{itemize}
\item Ordinary rows are all sign choices on the $q$ groups up to reversal, constant within each group.
\item For each $i = 1,\ldots,k$ include rows reading sign $i$ in every group where it varies, and taking an arbitrary constant sign in each other group.
\end{itemize}

The full table is reduced and has rank $q + k$. Ordinary rows span the group indicators and each further coordinate supplies one independent row modulo these. The group with all signs varying distinguishes those rows up to sign. Ordinary rows distinguish groups, and the other rows distinguish columns within a group.

\begin{fmstatement}
\FMtarget{corank-group-lemma}\textbf{\color{ink}Lemma D.1.}\enspace Every reduced $a \times b$ table of rank $r$ has $ab \leq rU$. If

\begin{equation*}
\FMdisplay{2147}{0pt}{a \geq b > r,\quad ab > 3\left( {r + 1} \right)U/4,}
\end{equation*}

there are $q,k$ such that on some set of rows the columns restrict to $q$ independent types. The table embeds in a full table as above, with

\begin{equation*}
\FMdisplay{2150}{0pt}{q \geq 5,\quad k \geq 1,\quad 3\left( {q + 1} \right)2^{k} < 4b \leq 4q2^{k}.}
\end{equation*}
A complete table is then the full table.
\end{fmstatement}

\textbf{Recovering the groups.} First suppose we have the indicated rows and the lower bound on $b$. Orient the columns alike within each of these $q$ groups. Extend a basis of the retained rows to a row basis with $k$ more rows. Within each group the columns have distinct $k$-sign words on these rows. One group has more than three quarters of all words.

On this group any row is affine in the word. An affine function giving signs on more than three quarters of a cube is a constant sign or a signed coordinate. Indeed its square minus one, reduced using $u_{i}^{2} = 1$, vanishes identically. Otherwise fixing all variables outside a monomial of highest degree leaves that coefficient nonzero and at least one of at most four assignments gives a nonzero value. Compare coefficients to conclude.

The linear part is the same in every group. If nonzero, orient the row to read a coordinate positively. Wherever that coordinate varies the additive shift must vanish. This gives precisely the embedding claimed. For a complete table, no type can be omitted. Both sides already span, so any missing line could be added and the opposite span would preserve all distinctions.

\textbf{Consequences for induction.} Put $C = 2^{q - 1}$ and $E = 2^{\lfloor{{({q - 4})}/2}\rfloor}$. Each coordinate is fixed in fewer than $\left( {q - 3} \right)/2$ groups, since each such group loses at least $2^{k - 1}$ columns from the capacity $q2^{k}$. Thus there are at most $E$ rows per coordinate, and

\begin{equation*}
\FMdisplay{2162}{0pt}{a \leq C + kE,\quad\frac{ab}{U} \leq q\left( {1 + kE/C} \right),\quad\left( {3 - 4qE/C} \right)k < q - 3.}
\end{equation*}

In the group with more than three quarters of the words there are two differing in just one coordinate, so their columns differ on at most $E$ rows.

We record also that $a > 2b$ except possibly at $\left( {a,b} \right) = \left( {17,10} \right)$. Indeed $qE/C \leq 3/8$ for $q \geq 5$ and at most $1/4$ for $q \geq 7$, by checking two consecutive values and stepping by two. Thus $k = 1$ for $5 \leq q \leq 7$, and $k < \left( {q - 3} \right)/2$ for $q \geq 7$. At $q = 5$ the size bounds force $\left( {17,10} \right)$. Otherwise use

\begin{equation*}
\FMdisplay{2176}{0pt}{\frac{a}{b} > \frac{3\left( {q + k + 1} \right)2^{q - 1 - k}}{4q^{2}}.}
\end{equation*}

This exceeds two for $q = 6,7$ directly, and for $q \geq 8$ use $q - 1 - k \geq \left( {q + 2} \right)/2$ and $3 \cdot 2^{{({q + 2})}/2} > 8q$.

\subsection[D.3 A closest pair]{D.3\enspace{}A closest pair}

Assume $r \geq 2$. Choose two column types and orientations with the fewest disagreements $d$. Retain their $a_{0} = a - d$ agreement rows, so $a_{0} \geq d$. The restricted table has rank at most $h$. Each of its $c$ column types has one or two lifts. Lifts oriented alike on the retained rows must disagree everywhere else by minimality. Let $x,y$ count doubles and singles respectively. Thus $c = x + y$ and $b = 2x + y$.

This projection uses the single and double lifts of Kupavskii and Weltge \hyperlink{cite.corank-ref-KW}{[KW, preprint, Claim 2, p. 3]} and the loss term of Kupavskii and Tsarev \hyperlink{cite.corank-ref-KT}{[KT, preprint, (12), p. 12]}. Edison Yi \hyperlink{cite.corank-ref-Yi}{[Yi, }\href{https://github.com/edisonymy/binary-scalar-products-stability/blob/v1/PROOF.md}{\S{}2}] minimizes the size of a level set of a nonconstant binary affine function in his proof of \hyperlink{cite.corank-ref-KT}{[KT, preprint, Conjecture 1, p. 3]} for integer parameters.

The $x$ half-sums of paired lifts vanish on the discarded rows. If their rank is $p$, projection gives $x \leq 2^{p - 1}$ and $d \leq 2^{r - p - 1}$, since the discarded rows annihilate $p$ independent forms in a rank factorization. Hence

\begin{equation*}
\FMdisplay{2195}{0pt}{ab = 2a_{0}c + 2dx - \left( {a_{0} - d} \right)y,\quad 2dx \leq U.}
\end{equation*}

The retained rows remain distinct up to sign after merging lifts. Induction from rank one gives $2a_{0}c \leq hU$ and proves $ab \leq rU$. If the restriction has rank at most $r - 2$ we even have $ab \leq rU/2$.

Assume now the two strict size tests in \hyperlink{corank-group-lemma}{Lemma D.1}. The restriction has rank $h$, so the half-differences are all equal up to sign. They span the kernel of restriction and have absolute value one on the discarded rows. Orient those rows to make one such difference equal to one there.

\textbf{The projected product stays large.} We claim $2dx \leq 3U/4$, so $2a_{0}c > 3rU/4$. Otherwise, putting $w = r - p - 1$, we have $d > 3 \cdot 2^{w}/4$ and $x > 3 \cdot 2^{p - 1}/4$. Choose $p$ retained rows independent on the half-sums. There the half-sums with both orientations fill more than three quarters of the sign cube. The affine observation of \hyperlink{corank-groups}{Appendix~D.2} shows that on these half-sums every retained row is a copy up to sign of one of the $p$ rows. Orient the copies alike.

Each of the $p$ classes has size at least $d$. Pair words across the corresponding basis position. Some pair is present in full, so we can choose two lifts differing just on this class by making both positive on the discarded rows. They are distinct even up to sign, also when $p = 1$.

Take a basis of $p$ half-sums, the common half-difference and $w$ single columns completing them. On each of the $t = p + 1$ classes, including the discarded rows, the first $t$ values are fixed. The remaining $w$ signs therefore distinguish the rows and fill more than three quarters of their cube. Every column is affine in them on each class with the same linear part. Each class is dense, so every column is either constant on each class or a single signed coordinate on all classes. Thus

\begin{equation*}
\FMdisplay{2216}{0pt}{a \leq t2^{w},\quad 3 \cdot 2^{t - 1}/4 < b \leq 2^{t - 1} + w.}
\end{equation*}

At $t = 2$ this gives $b \leq r$. At $t \geq 3$ the product test requires

\begin{equation*}
\FMdisplay{2220}{0pt}{t - 3 > \left( {3 - 4t/2^{t - 1}} \right)w.}
\end{equation*}

This excludes $t = 3$, and at four it forces $w = 0$, contradicting $a \geq b$. For $t \geq 5$ it gives $w < 3\left( {t - 3} \right)/5$. But $t2^{3{({t - 3})}/5} < 3 \cdot 2^{t - 1}/4$, first at five and then by growth. This proves the claim.

\subsection[D.4 Lifting a close pair]{D.4\enspace{}Lifting a close pair}

We now prove the assertion about the groups by induction on rank. Ranks at most three cannot pass the strict product test by the unconditional bound, so $h \geq 3$. We have $a_{0} > h$. Otherwise $c > 3\left( {h + 1} \right)2^{h - 1}/\left( {4h} \right)$ but $c < b \leq a \leq 2h$, impossible from $h = 4$ onwards, and at three $c \leq 2^{h - 1}$.

\textbf{Independent restrictions.} If $c = h$, take $q = h$, $k = 1$. The doubles have independent restrictions, so $p = x = b - h \geq 2$, $d \leq 2^{h - x}$ and $a \leq 2^{h - 1} + 2^{h - x}$. Hence

\begin{equation*}
\FMdisplay{2239}{0pt}{\left( {h + x} \right)\left( {1 + 2^{1 - x}} \right) > 3\left( {h + 2} \right)/2.}
\end{equation*}

On $\left\lbrack {2,\left( {h + 3} \right)/2} \right\rbrack$ the left side is convex and at most the right side at both endpoints, using $h + 1 \leq 2^{{({h + 1})}/2}$. Thus $x > \left( {h + 3} \right)/2$. This rules out $h = 3$, and $h = 4,x = 4$ gives equality. Now $q \geq 5$ and $b > 3\left( {q + 1} \right)/2$, as required for \hyperlink{corank-groups}{Appendix~D.2}.

\textbf{Dependent restrictions.} For $c > h$ apply the induction hypothesis to the reduced $a_{0} \times c$ restriction. Its longer side is $a_{0}$, since $2a_{0} \geq a \geq b > c$ and the only other possibility from \hyperlink{corank-groups}{Appendix~D.2} would be $a_{0} = 10,c = 17$. In that case $r = 7$, $a \geq b \geq 18$ and $d = a - 10$. The Gram matrix of the columns normalized to unit length has off-diagonal entries of absolute value at most $\left( {a - 2d} \right)/a \leq 1/9$. Cauchy\textendash{}Schwarz on its eigenvalues gives $b^{2} \leq 7b\left( {1 + \left( {b - 1} \right)/81} \right)$, impossible.

Write $q,k - 1$ for the parameters of this restriction, so $q + k = r$ and $k \geq 2$. It supplies a pair of columns differing in at most $E$ places and

\begin{equation*}
\FMdisplay{2261}{0pt}{a_{0} \leq C + \left( {k - 1} \right)E,\quad b \leq 2c \leq q2^{k},\quad bE \leq UqE/C < U.}
\end{equation*}

We show $d \leq 3E$. Let $v$ be the half-difference of lifts of this close pair and $z$ the original half-difference supported on the discarded rows. The three vectors $v,v + z,v - z$ have the same nonzero restriction, of support size at most $E$. On every discarded row $z = 1$ and $v \in \left\{ {- 1,0,1} \right\}$, so one of the three vanishes there. By averaging, some vector in the column span has support of size at most $E + 2d/3$. If $d > 3E$, deleting that support lowers rank while preserving all $b$ column types by minimality. The unconditional bound then contradicts

\begin{equation*}
\FMdisplay{2272}{0pt}{\left( {a - E - 2d/3} \right)b \geq \left( {2a/3 - E} \right)b > hU/2.}
\end{equation*}

Consequently $a \leq C + \left( {k + 2} \right)E \leq C\left( {1 + k/\left( {q + 1} \right)} \right)$, using $2\left( {q + 1} \right)E \leq C$ for $q \geq 5$ and $k \geq 2$. The original product test now yields $4b > 3\left( {q + 1} \right)2^{k}$. The rows yielding $q$ independent groups in the restriction still do so in the original table, as merging lifts removed no restriction. Applying \hyperlink{corank-groups}{Appendix~D.2} finishes the induction.\unskip\nobreak\hfill\(\square\)

\section[E Sign types in the spans of successive rows]{\FMtarget{corank-wide-proof}E\enspace{}Sign types in the spans of successive rows}

We prove \hyperlink{corank-wide-span}{Theorem 12.6} and the exact-rank assertions of \hyperlink{corank-wide-second}{Theorem 12.2}. Use $D,M$ of \hyperlink{corank-first-rows}{\S{}12.7}, with $r \geq n^{1/3}$ and $g \geq \xi n$. When there are many independent ways to form extra types our bound on $M$ absorbs the factor $2^{n}$ in passing to $D$. Otherwise we estimate $D$ directly.

\subsection[E.1 Two disjoint bases]{\FMtarget{corank-two-bases}E.1\enspace{}Two disjoint bases}

Take $X$ of rank $r$. A \emph{form} is a row $y$ of $r$ coefficients for which $yX$ is a sign vector. Identify opposite forms. Thus there are $b$ forms. Let $t$ be largest such that a matrix $L$ of $t$ forms admits two disjoint column bases $I,J$. If $b > r$ then some form uses at least two inputs, so $t \geq 1$.

\textbf{A collision bound.} For any such $L$ and a fresh uniform sign column $z$,

\begin{equation*}
\FMdisplay{2301}{0pt}{\Pr\left( {Lz \in \left\{ {- 1,1} \right\}^{t}} \right) \leq \left( \frac{3}{4} \right)^{\frac{t}{2}} \leq 2^{- \frac{t}{5}}.}
\end{equation*}

Indeed, condition on the other coordinates. The collision probability for the sum on $I,J$ is the inner product of the two difference laws. Each has squared Euclidean norm $\left( {3/8} \right)^{t}$ since a difference of signs has probabilities $1/4,1/2,1/4$ and each basis map is injective. Cauchy\textendash{}Schwarz bounds the collision probability by $\left( {3/8} \right)^{t}$. Apply it again on the $2^{t}$ targets.

\textbf{Maximality.} Let $W$ be the span of the rows of $L$ and of the coordinate forms in $I \cup J$, of dimension at most $3t$. Every form belongs to some

\begin{equation*}
\FMdisplay{2311}{0pt}{W_{i} = W + \text{span}\left( e_{i} \right),\quad 1 \leq i \leq r.}
\end{equation*}

Indeed subtract combinations of the rows of $L$ matching the form on $I$ and on $J$, separately. If both remainders had at least two nonzero entries outside $I \cup J$, we could select distinct such entries and enlarge both bases on adjoining the form. Thus one remainder has at most one there. Projection gives $b \leq r2^{3t}$.

\subsection[E.2 A restriction on square exceptions]{\FMtarget{corank-square-obstruction}E.2\enspace{}A restriction on square exceptions}

For a basis $X$ consisting of sign vectors write $t(X)$ for the maximum in \hyperlink{corank-two-bases}{Appendix~E.1}. The following preliminary result needs only the estimates of this section.

\begin{fmstatement}
\FMtarget{corank-square-small}\textbf{\color{ink}Theorem E.1.}\enspace Let $\varepsilon n \leq r \leq \left( {1 - \varepsilon} \right)n$ with $\varepsilon > 0$ fixed, and $u = \log_{2}n$. Among sign squares of rank $r$, count those for which the row space or the column space has a sign basis with

\begin{equation*}
\FMdisplay{2323}{0pt}{t(X) < \frac{r^{1/3}}{12u^{2}}.}
\end{equation*}
In the normalization of \hyperlink{corank-wide-residuals}{\S{}12.1} their count is $2F\left( {1 + O\left( {\exp\left( {- c_{\varepsilon}n} \right)} \right)} \right)$. The part with more than $r$ types on both sides is $O\left( {\exp\left( {- c_{\varepsilon}n} \right)F} \right)$.
\end{fmstatement}

A change of sign basis increases $t$ by at most a factor twelve. Indeed modulo $WX$ of dimension $h \leq 3t$, all sign vectors lie in at most $r$ lines. A new sign basis supplies $r - h$ independent projected lines. Enlarge $WX$ by representatives of the at most $h$ remaining lines. In the new coordinates every form is now a vector from a space of dimension at most $2h$ plus a multiple of a single coordinate. If $t'$ forms have two disjoint column bases, the sum of the two restricted ranks is at most $4h + t'$, since each single coordinate contributes to at most one restriction. Hence $t' \leq 4h \leq 12t$.

Thus it suffices to consider the first independent rows or columns as in \hyperlink{corank-first-rows}{\S{}12.7}. We deduce \hyperlink{corank-square-small}{Theorem E.1} in \hyperlink{corank-shared-shift}{Appendix~E.4}.

\subsection[E.3 Fitting forms and counting extensions]{\FMtarget{corank-large-systems}E.3\enspace{}Fitting forms and counting extensions}

Put

\begin{equation*}
\FMdisplay{2338}{0pt}{u = \log_{2}n,\quad T = \left\lfloor {u/64} \right\rfloor,\quad G = \left\lceil {r^{1/3}/u^{2}} \right\rceil.}
\end{equation*}

We prove in the range of \hyperlink{corank-wide-second}{Theorem 12.2} that

\begin{equation*}
\FMdisplay{2339}{0pt}{{\mathbb{E}}\left\lbrack {M\mathbf{1}_{t \geq T}} \right\rbrack \leq 2^{- 3n}.}
\end{equation*}

For the square in \hyperlink{corank-square-small}{Theorem E.1} we will need this estimate only for $T \leq t < G$.

\textbf{Fitting a list.} Fix $a = r + p \leq n$ column positions as a prefix. Reveal $X$ there and count nothing if the prefix has rank below $r$. Otherwise enumerate all ordered lists of $p$ forms giving signs there and admitting two disjoint column bases $I,J$. Include both signs. The mean number of lists is at most

\begin{equation*}
\FMdisplay{2346}{0pt}{2^{ap}\Pr\left( {\operatorname{rank}Y \leq r} \right) \leq 2^{6350np/u}}
\end{equation*}

for a uniform sign square $Y$ of order $a$. Indeed, appending the outputs as rows gives a rank-$r$ square from which the prefix and list are recovered. Divide the count by $2^{ar}$ and apply the second bound in \hyperlink{corank-explicit}{\S{}11} with $a/\log_{2}a \leq n/u$. For $p < G$ we use the first bound instead, giving exponent $p\left( {1540p + 1025\sqrt{a} + 1} \right) = o(n)$.

Every full-rank sample has such a prefix among at most $2^{n}$ choices of positions. For each fixed prefix the $N = n - a$ remaining columns are independent and uniform. We test each listed choice on them before imposing maximality.

\textbf{Extending in a small space.} Form $W,W_{i}$ from this list and $I,J$ as in \hyperlink{corank-two-bases}{Appendix~E.1}, with $p$ in place of $t$. For fixed $i$ the space $W_{i}$ has dimension $2p \leq l \leq 3p + 1$ and a basis among the listed forms and coordinate forms. Conditional on the prefix let $B_{i}$ count all forms in $W_{i}$ valid on the full sample, with both signs. Set $B_{i} = 0$ if the list fails on any remaining column. Write $E_{0}$ for success of the list, of conditional probability at most $2^{- pN/5}$.

Choose $l$ independent columns of the basis outputs on the prefix as a pivot $U_{i}$. Each output array on the $N$ fresh columns has conditional probability at most $2^{- lN}$ by projection. On $E_{0}$ append an ordered list of $N$ forms counted by $B_{i}$, allowing repetitions. On the pivot and fresh columns this gives a sign square of rank $l$. Its top rows recover the array, and the pivot columns determine the appended forms. Thus, conditionally on the prefix,

\begin{equation*}
\FMdisplay{2376}{0pt}{{\mathbb{E}}B_{i}^{N} \leq 2^{- lN}C_{N}\left( U_{i} \right).}
\end{equation*}

For $p \geq G$, eventually $\log_{2}l \geq u/9 - 2\log_{2}u \geq 6350$. Since $N + l \leq n$, \hyperlink{corank-moments}{\S{}4} bounds this by $2^{7nl/\log_{2}l}$. For every $p$ we also have

\begin{equation*}
\FMdisplay{2382}{0pt}{\log_{2}{\mathbb{E}}B_{i}^{N} \leq N\log_{2}\left( {2l} \right) + O\left( {l^{2}\log_{2}\left( {2l} \right)} \right).}
\end{equation*}

Indeed even without fixing the pivot each completed table admits at most $2^{2{({N + l})}}\left( {l2^{l - 1}} \right)^{N + l}$ labelled assignments by \hyperlink{corank-group-lemma}{Lemma D.1}. Sum by \hyperlink{corank-table-code}{Appendix~D.1} and subtract $lN$ bits for the output probability.

\textbf{Large systems on rectangles.} Suppose $t \geq G$. To every ordered list of $k$ forms attach $G$ further forms having two disjoint column bases. These exist by restricting a witnessing matrix to $G$ rows and then taking minors. Mark a largest sublist of the combined list admitting two disjoint column bases. If its size is $p$, then

\begin{equation*}
\FMdisplay{2390}{0pt}{G \leq p \leq k + G,\quad j = k + G - p,\quad N - j = g - G \geq g/2.}
\end{equation*}

Here $j$ is the number of unmarked forms. Fit only the marked forms as above. Maximality within the combined list puts each unmarked form in some $W_{i}$. This is why fitting $p$ forms can use up $p$ columns without using up the width $g$.

The number of original lists, divided by $r^{k}$, bounds $M$ if we count both signs. For fixed positions and marked list the remaining contribution is bounded on $E_{0}$ by

\begin{equation*}
\FMdisplay{2399}{0pt}{r^{- k}\left( {\sum\limits_{i}B_{i}} \right)^{j} \leq \max\limits_{i}B_{i}^{j},}
\end{equation*}

since $j \leq k$. Sum over the maximizing index. For each index Hölder gives

\begin{equation*}
\FMdisplay{2401}{0pt}{{\mathbb{E}}\left\lbrack {\mathbf{1}_{E_{0}}B_{i}^{j}} \right\rbrack \leq \left( {{\mathbb{E}}B_{i}^{N}} \right)^{j/N}2^{- p{({N - j})}/5},}
\end{equation*}

using just the probability for $j = 0$. Since $l \geq p \geq G \geq n^{1/9}/u^{2}$ and $l \leq 3p + 1$, the first factor costs at most $\left( {189 + o(1)} \right)np/u$ bits.

The prefix, marked positions and $p,I,J,i$ cost $O(n) = o\left( {np/u} \right)$ bits since $p/u \geq G/u\rightarrow\infty$. Including the fitting cost, the net saving for $g \geq 2^{15}n/u$ is at least

\begin{equation*}
\FMdisplay{2410}{0pt}{p\left( {g - G} \right)/5 - \left( {6350 + 189 + o(1)} \right)np/u \geq 10np/u \geq 4n,}
\end{equation*}

since $G = o\left( {n/u} \right)$ and $2^{15}/5 - 6539 > 14$. For a square this construction gives $N - j = - G$. In \hyperlink{corank-observed-forms}{Appendix~F.1} we mark only observed rows, giving $N = j$ and no saving from Hölder.

\subsection[E.4 Forms sharing a shift]{\FMtarget{corank-shared-shift}E.4\enspace{}Forms sharing a shift}

Now let $1 \leq t < G$, for either the rectangles or the proportional-rank squares. Fix a maximal list $L$ and $I,J$ as in \hyperlink{corank-two-bases}{Appendix~E.1}. We first bound the total number of forms in terms of shifts with small support. Write

\begin{equation*}
\FMdisplay{2418}{0pt}{V = WX,\quad h = \dim V \leq 3t,\quad\delta = 1/\left( {Gu^{2}} \right),\quad f = \left\lceil {G^{2}u^{3}} \right\rceil.}
\end{equation*}

Every sign vector in the span is in $V$ or has the form

\begin{equation*}
\FMdisplay{2420}{0pt}{aX_{j} + w,\quad X_{j} \notin V,\quad w \in V,\quad a \neq 0.}
\end{equation*}

\textbf{Exceptional indices.} At a fixed $V$, if $a \neq \pm 1$ the row $X_{j}$ is forced by $a,w$ since both input signs cannot work at any position. There are at most $\left( {4n} \right)^{h + 1}$ possible rows. Indeed fit $a,w$ using $h + 1$ positions invertible on $V + \text{span}\left( X_{j} \right)$ and the input and output signs there.

Otherwise orient to $a = 1$. The shift $w$ takes values in $\left\{ {0, \pm 2} \right\}$, giving at most $3^{h}$ choices by projection. Each prescribes the input on its support. Call an index exceptional if it admits a representation with $a \neq \pm 1$ or with a shift of support greater than $\delta n$ at $a = 1$. The probability of at least $f$ exceptional indices is at most

\begin{equation*}
\FMdisplay{2437}{0pt}{\binom{r}{f}\left( {\left( {4n} \right)^{h + 1}2^{- n} + 3^{h}2^{- \delta n}} \right)^{f}}
\end{equation*}

at fixed $V$, using the independent draws before imposing rank or maximality. We may sum over all $V$ at a cost of at most $\left( {3G + 1} \right)2^{3Gn}$ since $V$ has a sign basis. The resulting probability is at most $2^{- 10Gn}$, since $h\log n = o\left( {\delta n} \right)$ and $\delta f \geq Gu$. Even weighted by $D + M \leq 2^{4Gn}$ this is negligible.

\textbf{Short shifts.} Let $d$ be the dimension of the span of all shifts in $V$ taking values in $\left\{ {0, \pm 2} \right\}$ with support at most $\delta n$. For each index affine projection allows at most $2^{d}$ sign vectors from these shifts. To count $b_{i}$, the index must belong to the at most $i + h$ indices with $X_{j}$ in the sum of $V$ and the span of the first $i$ rows. The remaining forms are in $W$ or in some $W_{j}$ for an exceptional index. With $B_{\ast} = \max_{j}B_{j}$ for this list, we obtain

\begin{equation*}
\FMdisplay{2459}{0pt}{b_{i} \leq \left( {i + h} \right)2^{d} + \left( {f + 1} \right)B_{\ast},\quad b \leq r2^{d} + \left( {f + 1} \right)B_{\ast}.}
\end{equation*}

Deleting the supports of a basis of the short shifts removes at most $d\delta n$ columns. Rank drops by at least $d$, since these shifts are independent vectors of the row span in the kernel of projection. Without specifying $V$, the probability of such a deletion for given $d \geq 1$ is at most

\begin{equation*}
\FMdisplay{2464}{0pt}{2^{nh_{2}{({d\delta})}}2^{- {({1 - o{({1/u})}})}d{({1 - d\delta})}n} = 2^{- dn + o{({dn/u})}}}
\end{equation*}

by the first term in \hyperlink{corank-explicit}{\S{}11}. Indeed $d \leq 3G$, $d\delta \leq 3/u^{2}$, and the remaining width exceeds $r$ by at least $2^{14}n/u$ eventually in both ranges. The relative exponent error is $O\left( {d/n + 1/\sqrt{n}} \right) = o\left( {1/u} \right)$ and $h_{2}\left( {d\delta} \right) = O\left( {d\delta u} \right) = o\left( {d/u} \right)$.

\textbf{Intermediate systems.} For $T \leq t < G$, bound $M$ by the sum of

\begin{equation*}
\FMdisplay{2473}{0pt}{2^{{({d + 1})}k}\quad\text{and}\quad\left( {2\left( {f + 1} \right)B_{\ast}/r} \right)^{k}.}
\end{equation*}

For the first term, if $d \geq t/20$, the deletion bound gives at most

\begin{equation*}
\FMdisplay{2475}{0pt}{2^{k - d{({n - k})} + o{({dn/u})}} \leq 2^{- 5n}}
\end{equation*}

per $d$, since $n - k \geq 2^{15}n/u$ eventually and $t \geq T$. If $d < t/20$, fit $p = t$ forms as in \hyperlink{corank-large-systems}{Appendix~E.3} and use the collision bound. With $N = n - r - t = k + g - t$ the contribution per $t$ is at most

\begin{equation*}
\FMdisplay{2483}{0pt}{2^{{({1 + t/20})}k - tN/5 + 4n + o{(n)}} \leq 2^{- 5n}.}
\end{equation*}

Indeed $tN \geq tk + 2^{15}tn/u - t^{2}$ on rectangles. On squares $tN = tk - t^{2}$ with $k \geq \varepsilon n$.

For the second term fit the same $t$ forms and choose the maximizing index. Here $N \geq k - t$, and by projection $B_{\ast} \leq 2^{l}$ at this index. The small-space table bound, using Hölder if $k \leq N$ and allowing $t$ extra powers otherwise, gives a conditional logarithmic cost at most

\begin{equation*}
\FMdisplay{2492}{0pt}{k\log_{2}\frac{4\left( {f + 1} \right)l}{r} + O\left( {t^{2}\log_{2}\left( {2t} \right)} \right).}
\end{equation*}

The ratio inside the logarithm is $O\left( {G^{3}u^{3}/r} \right) = O\left( u^{- 3} \right)$. On squares $k \geq \varepsilon n$, so this absorbs the $2^{4n + o{(n)}}$ fitting and choice costs. On rectangles also retain the Hölder saving $t\left( {N - k} \right)/5 \geq tg/10$ bits from $E_{0}$, enough even for $k = 1$. This proves the exclusion in \hyperlink{corank-large-systems}{Appendix~E.3} after summing over $t,d$.

\textbf{Small systems.} If $1 \leq t < T$ then $B_{\ast} \leq 2^{3T + 1}$ and $h + \left( {f + 1} \right)2^{3T + 1} \leq P = \left\lceil r^{9/10} \right\rceil$ eventually, since $r \geq n^{1/3}$ and $f = O\left( r^{2/3} \right)$. Hence

\begin{equation*}
\FMdisplay{2505}{0pt}{b_{i} \leq 2^{d}\left( {i + P} \right),\quad D \leq 2^{dk}\frac{S\left( {m + P,r + P} \right)}{S\left( {m,r} \right)} \leq 2^{dk + o{({n/u})}},\quad M \leq 2^{dk + o{({n/u})}}.}
\end{equation*}

For the bound on $D$ add the missing variables $1,\ldots,P$ to $h_{k}\left( {P + 1,\ldots,P + r} \right)$. Use the merging bound of \hyperlink{corank-wide-transition}{\S{}12.6} in the Stirling recurrence at each step. The total logarithmic cost is $O\left( {P\left( {\log n + n/r} \right)} \right) = o\left( {n/u} \right)$. Thus the total weighted contribution at $d \geq 2$ is at most $2^{- 2{({n - k})} + o{({n - k})}}$. At $d = 1$ it is at most $2^{- {({n - k})} + o{({n - k})}}$.

\textbf{One relation or one form.} We record two elementary estimates for up to $r$ draws of length $n' \leq n$ with $n' - r \geq \xi n/2$, $n' \geq n/2$.

\begin{enumerate}
\item Dependence without a pair of rows equal up to sign costs at most $2^{o{(n)}}\left( {3/8} \right)^{n'}$.
\item At full rank, the existence of an extra sign type costs at most $2^{o{(n)}}\left( {3/4} \right)^{n'}$. An extra type other than a signed triple, or two distinct successful signed triples, costs at most $2^{o{(n)}}\left( {5/8} \right)^{n'}$.
\end{enumerate}

Indeed let $p = \left\lceil n^{1/5} \right\rceil$. For a minimal dependence on more than $p + 1$ rows, choose the support, express one row in terms of the others there, and fit the coefficients on independent columns. For a form on more than $p$ inputs, fit on independent columns of the full sample by prescribing the output signs there. In either case we have at most $2^{4n}$ choices and each remaining column passes with probability at most $4/\sqrt{p}$ by the chain bound of \hyperlink{corank-complete-templates}{Appendix~C.4} and the central binomial estimate. At least $\xi n/2$ tests remain, enough for a bound $2^{- 2n}$. Shorter forms and normalized minimal relations have descriptions of $O\left( {p^{2} + p\log n} \right)$ bits by recording the support, an invertible sign minor and the corresponding outputs. A relation on at least three inputs costs at most $3/8$ per column by the one-level chain bound. The bounds for extra forms and two triples are in \hyperlink{corank-complete-templates}{Appendix~C.4}.

\textbf{Proof of \hyperlink{corank-square-small}{Theorem E.1}.} By \hyperlink{corank-square-obstruction}{Appendix~E.2} the first independent rows in one orientation have $t < G$. More than $r$ row types require $b > r$. In units of $F$ their count for $T \leq t < G$ is at most $2^{- 2n}$ by \hyperlink{corank-large-systems}{Appendix~E.3} and $D \leq 2^{n}M$. For $1 \leq t < T$ the weight at $d \geq 1$ is at most $2^{- r + o{(n)}}$. At $d = 0$ use $D \leq 2^{o{(n)}}$ and the extra-type estimate above. For the lower bound, in either orientation all but an exponentially small fraction of copy prescriptions have independent representatives with $b = r$, hence $t = 0$, by \hyperlink{corank-rect}{Corollary 10.1} and the same estimate. Sum over orientations and use the overlap bound in \hyperlink{corank-wide}{\S{}12}.\unskip\nobreak\hfill\(\square\)

Continue with $1 \leq t < T$ on both the rectangles of \hyperlink{corank-wide-second}{Theorem 12.2} and the squares of \hyperlink{corank-square-small}{Theorem E.1}. In both ranges $n - r \geq \xi n$ eventually. For $d = 0$ this leaves only the single signed triple on $b > r$, up to weighted error $2^{o{(n)}}\left( {5/8} \right)^{n}$. For $d = 1$, delete the support of a nonzero short shift. The restricted rows are dependent since a nonzero vector in their original span vanishes there. If none agree up to sign there, the first estimate and $2^{o{(n)}}$ choices of support give the weighted bound

\begin{equation*}
\FMdisplay{2552}{0pt}{2^{k + o{(n)}}\left( \frac{3}{8} \right)^{n}.}
\end{equation*}

\subsection[E.5 A pair with a few disagreements]{\FMtarget{corank-few-disagreements}E.5\enspace{}A pair with a few disagreements}

It remains to consider $d = 1$ with a pair. Orient the pair to agree off the deleted set. Their actual disagreement set $S$ of size $l \leq \delta n$ is nonempty by linear independence. At given indices, orientation and $S$ this costs $2^{- n}$. If $k < n/2$, the $d = 1$ bound and $2^{o{(n)}}$ choices give total weight at most $2^{- n/2 + o{(n)}}$, negligible beside the triple term. Suppose $k \geq n/2$.

Condition only on the prescribed pair and disagreement set. Off $S$ the $r - 1$ rows after omitting one of the pair are independent fair draws. Except for conditional probability $2^{- \mathrm{\Omega}{(n)}}$ they are linearly independent and span only their own types, by the one-form estimate. The exceptional contribution is at most $2^{k - n - \mathrm{\Omega}{(n)}}$, summing even over all allowed $S$. On success, projection of the span off $S$ has a one-dimensional kernel generated by the difference of the pair.

If $l = 1$, then $b = 2\left( {r - 1} \right)$, since each ordinary type has both extensions. Every matrix counted from this basis loses rank on deleting that column, and the remaining rows have precisely $r - 1$ types.

For $l \geq 2$ we show that both contributions are exponentially small in $r$ relative to $J_{\ast}/F,C$ respectively. Until the second row of the pair appears projection is injective, so $b_{i} = i$. Afterwards $b_{i} \leq 2\left( {i - 1} \right)$. Thus

\begin{equation*}
\FMdisplay{2577}{0pt}{b \leq 2\left( {r - 1} \right),\quad h_{k}\left( {b_{1},\ldots,b_{r}} \right) \leq h_{k}\left( {1,2,4,\ldots,2\left( {r - 1} \right)} \right) \leq 2^{k + 1}S\left( {m,r - 1} \right).}
\end{equation*}

Indeed expanding in the first variable gives the sum of $2^{j}S\left( {r - 1 + j,r - 1} \right)$ for $0 \leq j \leq k$. Thus after including the pair cost $2^{- n}$ the bounds for $D,M$ are at most $J_{\ast}/F,C$ respectively, before summing over choices.

Two extensions of one oriented ordinary type differ by a nonzero multiple of the pair difference. They must be opposite on $S$ and agree there with the pair up to sign. For the $r - 2$ other rows these are independent events of probability $2^{1 - l}$. The probability that at least $4/5$ of them qualify is at most

\begin{equation*}
\FMdisplay{2587}{0pt}{2^{{({r - 2})}{({h_{2}{(\frac{1}{5})} - {(\frac{4}{5})}{({l - 1})}})}} \leq 2^{- c{({l - 1})}r}.}
\end{equation*}

This saving absorbs $n^{l}$ choices of positions and the pair labels, even summing over $l \geq 2$, since $r \geq n^{1/3}$.

Otherwise $b \leq a = 19r/10$ for large $r$, saving a factor $\exp\left( {- ck} \right)$ for $M$. For $D$ put $z = \left( {1,2,4,\ldots,2\left( {r - 1} \right)} \right)$ and $z_{i}' = \min\left( {z_{i},a} \right)$, so $b_{i} \leq z_{i}'$. Each of the largest $\left\lfloor {r/40} \right\rfloor$ entries loses at least $r/20$, so $\lambda = \frac{\sum_{i}z_{i}'}{\sum_{i}z_{i}} \leq 1 - 1/1600$ eventually.

For every integer $p \geq 2$, $\varphi(x) = x^{p} - pa^{p - 1}x$ decreases up to $a$ and is minimized there on $\left\lbrack {0,\infty} \right)$. Thus $\varphi\left( z_{i}' \right) \leq \varphi\left( {\lambda z_{i}} \right)$ whether $z_{i} \leq a$ or $z_{i} > a$. Summing cancels the linear terms and gives $\sum_{i}\left( z_{i}' \right)^{p} \leq \sum_{i}\left( {\lambda z_{i}} \right)^{p}$, with equality at $p = 1$ by definition. Now use

\begin{equation*}
\FMdisplay{2611}{0pt}{\sum\limits_{k \geq 0}h_{k}(z)x^{k} = \exp\left( {\sum\limits_{p \geq 1}\frac{x^{p}}{p}\sum\limits_{i}z_{i}^{p}} \right).}
\end{equation*}

Coefficient comparison gives $h_{k}\left( z' \right) \leq h_{k}\left( {\lambda z} \right) = \lambda^{k}h_{k}(z)$, the required saving. It absorbs the $2^{o{(n)}}$ choices of $S$ since $k \geq n/2$, proving the claim.

\subsection[E.6 Counting the surviving cases]{\FMtarget{corank-survivors}E.6\enspace{}Counting the surviving cases}

For comparison put $B = \max\left( {\left( {3/4} \right)^{n},2^{k - n}} \right)$. Then $A + C$ and $\left( {H + J_{\ast}} \right)/F$ are each at least $B2^{- O{({\log n + n/r})}}$. This follows from the two Stirling bounds in \hyperlink{corank-wide-transition}{\S{}12.6} and $\left( {1 - 1/r} \right)^{k} \geq 2^{- O{({n/r})}}$. In both ranges $n - k = r + g \geq \xi n$ eventually, so $\log n + n/r = o\left( {n - k} \right)$. Thus all discarded contributions above are $O\left( {\exp\left( {- cr} \right)} \right)$ relative to the respective sums. For example the ratio of the term at $d \geq 2$ to $B$ is at most $2^{- {({n - k})} + o{({n - k})}}$. If $k < n/2$, even the full terms $J_{\ast}/F,C$ are exponentially small relative to $\left( {3/4} \right)^{n}$.

Consequently among rank-$r$ matrices with $t < G$ for the first independent rows, all but $O\left( {\exp\left( {- cr} \right)\left( {H + J_{\ast}} \right)} \right)$ in normalized count are covered by $F,H,J_{\ast}$. Beyond copies the surviving triple forces all $r + 1$ row types to occur, giving $H$. The surviving pair leaves $r - 1$ types on deleting its one disagreement, giving $J_{\ast}$. On the rectangles of \hyperlink{corank-wide-second}{Theorem 12.2} this holds for every $t$ by \hyperlink{corank-large-systems}{Appendix~E.3}. We now restrict to these rectangles.

\textbf{Four rows.} For a lower estimate take all prescriptions of $H$ as in \hyperlink{corank-model-counts}{Appendix~C.3}. The $r$ representatives after eliminating one of the four are independent fair draws conditioned on their specified signed triple giving a sign word. This conditioning costs $\left( {3/4} \right)^{n}$ in probability. By \hyperlink{corank-rect}{Corollary 10.1} the chance before conditioning of rank failure after some single column deletion is at most $2^{- n + o{(n)}}$. Thus except for an exponentially small fraction, the rank is $r$ and no column deletion lowers it. The relation is unique and the prescription is recovered. Also each pair of columns agrees up to sign with probability $1/D_{0}$, where $D_{0} = 3 \cdot 2^{r - 1}/4$ is the number of allowed column types. This loses at most $\exp\left( {- cr} \right)$ in relative count.

\textbf{One exceptional column.} For $k \geq n/2$ start with the prescriptions counted by $J_{\ast}$. Except for an exponentially small fraction the ordinary table has rank $r - 1$ even after deleting any one ordinary column by \hyperlink{corank-rect}{Corollary 10.1}. The fraction with repeated ordinary column types is at most $n^{2} \cdot 2^{2 - r}$.

With exponentially high probability the exceptional column splits at least three row classes. Indeed for a uniform partition into $r - 1$ classes, the chance of a class larger than $n/16$ is at most

\begin{equation*}
\FMdisplay{2653}{0pt}{\left( {r - 1} \right)2^{m}\left( {r - 1} \right)^{- \frac{n}{16}}\exp(r),}
\end{equation*}

by drawing box labels independently and using $\left( {r - 1} \right)!/\left( {r - 1} \right)^{r - 1} \geq \exp\left( {- r} \right)$ for the chance to fill the boxes. Otherwise, for any two classes allowed to split, constancy after the prescribed sign changes on the others costs at most $2^{- k - 1 + n/8}$, since the total excess of sizes over one is $k + 1$. Sum over at most $r^{2}$ choices.

On success the exceptional column raises rank, since ordinary columns are constant after orienting the rows of each class alike. This is the unique column lowering rank on deletion. Thus the prescription is recovered, and there are at least $r + 2$ row types. These successful prescriptions are disjoint from the successful ones for $H$.

Together the successful prescriptions give the lower counts with both type counts greater than $r$. All prescriptions and the discarded cases bound from above even the count with more than $r$ row types alone. The failed prescriptions and discarded cases therefore also bound the errors in both subcounts of \hyperlink{corank-wide-second}{Theorem 12.2}. Adding the copies, with error $2^{- n + o{(n)}}F$ as in \hyperlink{corank-wide}{\S{}12}, proves the remaining exact-rank assertion.

\textbf{The span moment.} First count only full-rank samples, without conditioning. The four-row relation in $H$ arises from one signed triple in the basis. Each triple has four sign patterns up to reversal and each succeeds with probability $\left( {3/4} \right)^{n}$. By \hyperlink{corank-rect}{Corollary 10.1} and \hyperlink{corank-shared-shift}{Appendix~E.4}, rank failures, multiple successes and other extra types cost exponentially less even allowing polynomial multiplicity. At $b = r + 1$ multiplication by $\left( {1 + \frac{1}{r}} \right)^{k}$ therefore gives $A$ up to relative error $O\left( {\exp\left( {- cn} \right)} \right)$.

For $J_{\ast}$ the corresponding event is a pair differing up to sign at one coordinate. There are $2n$ choices of orientation and position per pair, each costing $2^{- n}$. Two different pairs cost $2^{- 2n}$ even if they meet, by conditioning on the shared row. Given a prescribed pair, deleting the coordinate and merging the pair leaves independent draws. Except with probability $2^{- \mathrm{\Omega}{(n)}}$ they have full rank and no extra types. Then the original sample has full rank and $b = 2\left( {r - 1} \right)$ by \hyperlink{corank-few-disagreements}{Appendix~E.5}. Multiplying by $\left( {2 - \frac{2}{r}} \right)^{k}$ gives $C$ up to relative error $O\left( {\exp\left( {- cn} \right)} \right)$ from these pairs. Together with the discarded terms in the comparison above this proves the estimate for $A + C$ on full-rank samples.

\textbf{A specific span size.} For typicality conditional on $b = 2\left( {r - 1} \right)$, work without the moment weight for all $k$. On full-rank samples the large-system exclusion applies since $M \geq 1$. For $t < T$, $d = 0$ would give $b \leq r + P < 2\left( {r - 1} \right)$. The exclusions for $d \geq 2$ and a nonpair at $d = 1$ cost at most $2^{- 2n + o{(n)}}$ and $2^{o{(n)}}\left( {3/8} \right)^{n}$ respectively. For a pair, projection fails with probability at most $2^{- n - \mathrm{\Omega}{(n)}}$ including the pair cost and summing over all choices, as in \hyperlink{corank-few-disagreements}{Appendix~E.5}. If $l \geq 2$ and projection succeeds, all $r - 2$ other rows must qualify. This has probability $2^{- {({l - 1})}{({r - 2})}}$ given the pair, so these cases sum to at most $2^{- n}\exp\left( {- cr} \right)$. For deficient samples delete one row preserving the span. The others must span an extra type, of probability $2^{- \mathrm{\Omega}{(n)}}$ even including dependence. Given exactly $2\left( {r - 1} \right)$ types the deleted row lands there with probability $4\left( {r - 1} \right)2^{- n}$. Sum over the $r$ choices. Thus pairs differing at one coordinate with successful projection account for all but a fraction $O\left( {\exp\left( {- cr} \right)} \right)$ at this size, also after weighting.

\textbf{Deficient samples.} We now remove the zero weight at dependent samples from the moment formula. For each $j < r$ select $j$ rows as a basis. Given them with span count $b'$, the other draws land there with probability $\left( {2b'/2^{n}} \right)^{r - j}$. On multiplying by $\left( {b'/r} \right)^{k}$, the expectation at this choice is at most

\begin{equation*}
\FMdisplay{2704}{0pt}{\left( {2\frac{j}{2^{n}}} \right)^{r - j}{\mathbb{E}}\left\lbrack {\left( \frac{b'}{j} \right)^{m - j}\mathbf{1}_{\text{full rank}}} \right\rbrack.}
\end{equation*}

The expectation is bounded by two for $j \geq n^{1/3}$ by the just-proved estimate at $j$ with $m$ unchanged. For smaller $j$ it is bounded by $2^{o{(n)}}$. Indeed complete the $j$ rows together with all sign rows in their span to a table with $a$ row types and $z$ column types. Then $a \geq b' \geq j$ and $az \leq j2^{j - 1}$ by \hyperlink{corank-group-lemma}{Lemma D.1}. For each table the $j$ samples have at most $\left( {2a} \right)^{j}\left( {2z} \right)^{n}$ choices, giving after division by $2^{jn}$ and weighting at most

\begin{equation*}
\FMdisplay{2718}{0pt}{\left( {2a} \right)^{j}\left( \frac{j}{a} \right)^{n - m + j} \leq 2^{j^{2}}.}
\end{equation*}

Use \hyperlink{corank-table-code}{Appendix~D.1} to sum over tables. Including the choices of basis rows this gives at most

\begin{equation*}
\FMdisplay{2719}{0pt}{2^{o{(n)}}\left( {\left( {1 + 2r \cdot 2^{- n}} \right)^{r} - 1} \right) = 2^{- n + o{(n)}}.}
\end{equation*}

This error is exponentially small relative to $A \geq \left( {3/4} \right)^{n}$. The estimate at $b = 2\left( {r - 1} \right)$ above controls that size separately even when $C$ is much smaller. For the conditional statements divide the full-rank contributions by $1 - 2^{- n + o{(n)}}$ using \hyperlink{corank-rect}{Corollary 10.1}. This proves \hyperlink{corank-wide-span}{Theorem 12.6}.\unskip\nobreak\hfill\(\square\)

\section[F Counting at every width]{\FMtarget{corank-proportional-proof}F\enspace{}Counting at every width}

We prove \hyperlink{corank-proportional-count}{Theorem 12.3} here when $k \geq Ln/u$ and $r \geq \sqrt{n}u^{2}$. In this deficiency range \hyperlink{corank-bridge}{Appendix~G} covers smaller ranks. The separate proof in \hyperlink{corank-relative-six}{Appendix~I.9} covers $k \leq cn$. Call a rank-$r$ matrix covered if it arises from one of the six prescriptions in \hyperlink{corank-proportional-count}{Theorem 12.3}. Write $u = \log_{2}n$ and take

\begin{equation*}
\FMdisplay{2730}{0pt}{r \geq \sqrt{n}u^{2}/2,\quad k \geq Ln/u,\quad g = n - m < \xi n,}
\end{equation*}

with $L$ a sufficiently large absolute constant. The factor of two will allow summation over lower ranks. We first show on squares that the uncovered count is

\begin{equation*}
\FMdisplay{2732}{0pt}{O\left( {\exp\left( {- cr} \right)\left( {H + J_{\ast}} \right)} \right).}
\end{equation*}

Either orientation is available. Short lists of forms will also be treated directly on rectangles.

\subsection[F.1 The forms actually used]{\FMtarget{corank-observed-forms}F.1\enspace{}The forms actually used}

Take the first independent rows $X$ as in \hyperlink{corank-first-rows}{\S{}12.7}. Let $t = t(X)$ and let $p$ be the maximum in \hyperlink{corank-two-bases}{Appendix~E.1} using only forms giving observed rows. Thus $p \leq t$. Large $t$ gives many tests on $X$. Large $p$ gives rows of the actual matrix that we can mark. Put

\begin{equation*}
\FMdisplay{2740}{0pt}{\beta = \min\left( {r,n - r} \right),\quad v = \frac{nu}{n - r},\quad G_{0} = \left\lceil {nv^{3/2}/\beta} \right\rceil,\quad P = \left\lfloor {2^{- 32}\beta} \right\rfloor.}
\end{equation*}

For $r \leq n^{3/4}$ replace $G_{0}$ by $256p_{0}$ with $p_{0} = \left\lceil {A_{0}n/r} \right\rceil$ for a sufficiently large absolute $A_{0} \geq 1$. For $r > n^{3/4}$ take $p_{0} = \left\lceil {nu^{5/4}/\beta} \right\rceil$. We deal here with $t \geq G_{0}$ but $p \leq P$ on squares, then with $t < G_{0}$. For an upper bound relative to $F$, draw $X$, retain full rank and count choices for the other $k$ rows divided by $\left( {2r} \right)^{k}$, allowing $2^{n}$ for positions since $S\left( {m,r} \right) \geq r^{k}$.

To deal with $p < p_{0}$, note that the probability of $t \geq G_{0}$ is at most $2^{O{(n)} - G_{0}{({k - G_{0}})}/5}$ by fitting $G_{0}$ forms as in \hyperlink{corank-large-systems}{Appendix~E.3} and testing the remaining columns by \hyperlink{corank-two-bases}{Appendix~E.1}. The fitting error is $O\left( {G_{0}^{2} + G_{0}\sqrt{n}} \right) = o(n)$ by \hyperlink{corank-explicit}{\S{}11}. Given $X$, choose the $p$ witnessing forms and their bases in at most $2^{rp + 2r}$ ways by projection. Maximality limits every other row to $r2^{3p + 1}$ choices. Including positions the cost is at most $4np_{0} + O(n)$. For $r > n^{3/4}$ this is $o\left( {G_{0}k} \right)$ since $v = nu/k$ on squares. For $r \leq n^{3/4}$ we have $k \sim n$ and $G_{0} = 256p_{0}$. This leaves a contribution below $2^{- 3n}$.

\textbf{Preparing a list.} For $p_{0} \leq p \leq P$ mark $p$ witnessing rows with coefficient matrix $L_{0}$ and bases $I,J$. For the fixed basis $X$, every observed row belongs to one of the spaces $W_{i}X$ from \hyperlink{corank-two-bases}{Appendix~E.1}. Assign each sign word in their union to one such space and select the $p$ indices with the largest classes. Start $C$ with $I \cup J$ and the selected indices. Enlarge $C$ to at most $23p$ positions so that on its complement $L_{0}$ has rank $z$ and three pairwise disjoint independent column sets of sizes at least $z,9z/10,9z/10$ respectively. Try successive maximal independent sets, each outside the preceding ones. If the second or third is too small add the preceding sets to $C$. This adds at most twice the current rank and lowers it by more than a tenth. Repeat, allowing empty sets at rank zero. Make the choices deterministically.

Let $V$ be the span of the rows of $L_{0}$ and the coordinate forms on $C$. Write $B$ for the number of sign words in $VX$ with both signs. Then $l = \dim V \leq 24p \leq r/4$. Our choice of indices ensures at most $rB/p$ possibilities for each observed row. The indices may depend on all columns. We sum over them before testing.

For arbitrary pivots we will need a bound even when one set of words is small. We shall use the fact that almost every pair is compatible. In \hyperlink{corank-typical-pivot}{Appendix~F.2} we require large sets on both sides, but allow many failures and gain a saving in the exponent outside a small exceptional set of pivots.

\textbf{The cost at smaller rank.} When $l \leq 24p$ and $l \leq a \leq n$, the labelled count of sign squares of order $a$ and rank $l$ is at most

\begin{equation*}
\FMdisplay{2800}{0pt}{p^{a}2^{al + 2^{- 22}\beta p}.}
\end{equation*}

For $p \leq 2^{- 40}\beta/u$ list the completed tables by \hyperlink{corank-table-code}{Appendix~D.1} and assign their types to the lines by \hyperlink{corank-group-lemma}{Lemma D.1}. The excess over $al + a\log_{2}p$ is at most $6a + 2^{12}p^{2}u + O(1)$ bits, and $\beta p \geq A_{0}n$. For larger $p$ fix a prime $q \geq 2^{12}$ and sum \hyperlink{corank-modular-count}{Lemma A.2} over the ranks $s \leq l$ modulo $q$. The excess over $al$ is at most $l^{2}/10 + O_{q}\left( {nu^{2}} \right)$. Here $l^{2} \leq 24^{2}2^{- 32}\beta p$, and $nu^{2} = o\left( {\beta^{2}/u} \right) = o\left( {\beta p} \right)$ by the lower bounds on $r,k$. Choose $A_{0}$ large enough.

\textbf{Fitting the marked rows.} Fix the positions of the $p$ marked rows among the $k$ nonbasis rows, the bases $I,J$, the selected indices and the $r + p$ prefix columns. For each list fitted on this prefix as in \hyperlink{corank-large-systems}{Appendix~E.3}, $C,z$ and the space $V$ are determined. The fitting cost in bits including all positions is at most

\begin{equation*}
\FMdisplay{2821}{0pt}{O(n) + 6350\left( {r + p} \right)p/\log_{2}\left( {r + p} \right) \leq 2^{- 21}\beta p}
\end{equation*}

eventually, since $\beta p \geq A_{0}n$ with $A_{0}$ sufficiently large and we can take $L$ large when $\beta = k$.

Given only the prefix, the $N = k - p \geq k/2$ fresh columns remain independent and uniform. There are exactly $N$ unmarked nonbasis rows. On success $E_{0}$ of the marked forms, the remaining row choices divided by $\left( {2r} \right)^{k}$ are at most $\left( {rB/p} \right)^{N}/\left( {2r} \right)^{k} \leq \left( {B/p} \right)^{N}$. Thus the part with $B \leq 2^{p/20}$ has conditional expectation at most $2^{pN/20}\ \text{Pr}\left( E_{0} \right) \leq 2^{- 3pN/20}$.

\textbf{Many independent coefficients outside $C$.} If $z \geq \beta p/\left( {200k} \right)$, a fixed output for a basis of $V$ on one fresh column has probability at most

\begin{equation*}
\FMdisplay{2836}{0pt}{2^{- l - z/20}.}
\end{equation*}

Indeed use the coordinates on $C$ followed by $z$ rows of $L_{0}$ independent off $C$. The first coordinates cost $|C|$ bits. Conditional on them take the three disjoint sets above and fix all remaining inputs. The sum on the first two sets has collision probability at most $\left( {3/8} \right)^{{({z + 9z/10})}/2}$ by the difference laws in \hyperlink{corank-two-bases}{Appendix~E.1}. Its inner product with a translated reflection of the law on the third set is at most

\begin{equation*}
\FMdisplay{2843}{0pt}{\left( {3/8} \right)^{{({z + 9z/10})}/4}2^{- 9z/20} \leq 2^{- 11z/10}.}
\end{equation*}

Use the extension count of \hyperlink{corank-large-systems}{Appendix~E.3} with this basis, which has sign outputs on the prefix and, on $E_{0}$, throughout. Bound the square of order $N + l$ as above, even allowing its pivot to vary. Thus

\begin{equation*}
\FMdisplay{2846}{0pt}{\log_{2}{\mathbb{E}}\left\lbrack {\mathbf{1}_{E_{0}}\left( {B/p} \right)^{N}} \right\rbrack \leq - zN/20 + l^{2} + 2^{- 22}\beta p + l\log_{2}p.}
\end{equation*}

Here $l^{2} \leq 24^{2}2^{- 32}\beta p \leq 2^{- 22}\beta p$, $l\log_{2}p = o\left( {\beta p} \right)$. The saving $zN/20 \geq \beta p/8000$ absorbs these errors and the fitting cost.

\textbf{Few independent coefficients outside $C$.} Suppose $z < \beta p/\left( {200k} \right)$ and $B > 2^{p/20}$. Count all $k$ rows together without fitting $L_{0}$. Choose $C$ and replace the $z$ rows of $L_{0}X$ in the basis by arbitrary sign words. They and the rows indexed by $C$ determine $VX$, hence $B$. To recover the candidate set of sign words in $\cup_{i}W_{i}X$ also specify $I,J$ and the $p$ marked words within $VX$, costing at most $2r + lp$ bits by projection. This recovers $WX$ and thus every $W_{i}X$ given $X$. Count only choices for which the candidate set has size at most $rB/p$.

Sum over replacement words by taking independent uniform draws and paying $2^{zn}$. Together with the chosen rows of $X$ they form $l$ independent draws of length $n$. Require full rank as for the actual basis. Appending $n - l$ words gives a square of order $n$ and rank $l$. Dividing the smaller-rank count by $2^{ln}$ yields

\begin{equation*}
\FMdisplay{2878}{0pt}{{\mathbb{E}}\left\lbrack {B^{n - l}\mathbf{1}_{\text{full rank}}} \right\rbrack \leq p^{n}2^{2^{- 22}\beta p}.}
\end{equation*}

Thus the relative contribution is at most

\begin{equation*}
\FMdisplay{2879}{0pt}{2^{zn - p{({r - l})}/20 + 2^{- 22}\beta p + lp + r\log_{2}p + O{(n)}} \leq 2^{- \mathrm{\Omega}{({pr})}},}
\end{equation*}

since $\beta n/k \leq 2r$, $lp \leq 24 \cdot 2^{- 32}\beta p$ and $r\log_{2}p = o\left( {\beta p} \right)$. Take $A_{0}$ large enough also to absorb the $O(n)$ cost. All these bounds sum to less than $2^{- 2n}$.

\textbf{Short lists at larger ranks.} Let $r > n^{3/4}$ and $1 \leq t < G_{0}$, including the rectangles above. At $t = 0$ only copies occur. We prove the uncovered bound in this range using \hyperlink{corank-shared-shift}{Appendix~E.4}. Apply the list preparation to $t$ forms witnessing the maximum for \textbf{all} sign types, replacing $p$ by $t$ and starting $C$ with only $I \cup J$, so $|C| \leq 22t$. Put $V_{i} = V + \text{span}\left( e_{i} \right)$, $B_{i}$ the number of sign words in $V_{i}X$, $l = \dim V_{i} \leq 24t$ for each chosen index and $B_{\ast} = \max_{i}B_{i}$. In the output estimate for $V_{i}$ we can ignore the possible last coordinate since $z \geq 20$ whenever the saving is used. Use $VX$ in place of the space of shifts in \hyperlink{corank-shared-shift}{Appendix~E.4} and set

\begin{equation*}
\FMdisplay{2903}{0pt}{w = \left\lfloor {\beta/v^{2}} \right\rfloor,\quad f = \left\lceil {nv^{4}/\beta} \right\rceil.}
\end{equation*}

A short shift has support at most $w$. As there let $d$ be the dimension spanned by short shifts with values in $\left\{ {0, \pm 2} \right\}$. We will use

\begin{equation*}
\FMdisplay{2907}{0pt}{G_{0}^{2}u = o(n),\quad G_{0}u = o(w),\quad G_{0}w = O\left( {n/\sqrt{v}} \right).}
\end{equation*}

Indeed $v \leq 2u$ for $r \leq n/2$ and otherwise $v \leq u^{2}/L$, $\beta \geq Ln/u$.

First discard samples with at least $f$ exceptional indices in the sense of \hyperlink{corank-shared-shift}{Appendix~E.4}. We explain why their contribution in units of $F$ is below $2^{- 3n}$ even with weight $D$. If $z \geq v^{3/2}$, fit the list as above and use the improved output probability. With $N = n - r - t$ the conditional cost for $B_{i}^{N}$ on $E_{0}$, by the table bound of \hyperlink{corank-large-systems}{Appendix~E.3}, is at most

\begin{equation*}
\FMdisplay{2920}{0pt}{N\log_{2}\left( {2l} \right) + O\left( {l^{2}u} \right) - zN/20}
\end{equation*}

bits. We can bound $D \leq 2^{n}B_{\ast}^{k}$ using $b \leq rB_{\ast}$. As $k \leq N + t$, Hölder for $k \leq N$ or at most $t$ extra factors $2^{l}$ otherwise give a saving of order at least $kv^{3/2} \geq nu^{3/2}/2$, since $g \leq k$. Fitting and choices cost $O(n)$ bits, as in the estimate at $G_{0}$.

For $z < v^{3/2}$ sum over $C$, a maximizing index $i$ and whether $e_{i}$ is needed in the basis of $V_{i}$. Replace the $z$ listed basis outputs as above and condition on the replacement words, the rows on $C$ and also $X_{i}$ if needed. These determine the shift space $VX$ and the number $B$ of sign words in $V_{i}X$, equal to $B_{\ast}$ on the choices counted. The other rows are independent and each is exceptional with probability at most

\begin{equation*}
\FMdisplay{2943}{0pt}{\left( {4n} \right)^{l + 1}2^{- n} + 3^{l}2^{- w} \leq 2^{- w/2}}
\end{equation*}

by \hyperlink{corank-shared-shift}{Appendix~E.4}. At least $f/2$ of these must be exceptional since $l \leq 24G_{0} = o(f)$. Thus we gain a factor $2^{n - fw/4}$ even when weighting by $B^{k}$. Here $l < r$, so the same appending argument with the table bound gives ${\mathbb{E}}\left\lbrack {B^{k}\mathbf{1}_{\text{full rank}}} \right\rbrack \leq 2^{O{({nu + l^{2}u})}}$. The gain absorbs this cost and $2^{zn + O{(n)}}$ since $fw \sim nv^{2}$.

\textbf{Testing the deleted columns.} For $1 \leq d \leq 24G_{0}$ the probability that $X$ has full rank and its span contains $d$ independent short shifts is at most

\begin{equation*}
\FMdisplay{2955}{0pt}{2^{- dn + o{({dr})}}.}
\end{equation*}

Specify the vectors in $O\left( {dwu} \right) = o\left( {dr} \right)$ bits. Their joint support has size $s \leq dw = o(n)$, and $n - s \geq r$. Indeed for $r > n/2$ use $G_{0}w/\left( {n - r} \right) \leq \left( {1 + o(1)} \right)\sqrt{v}/u < 1/24$ for large $L$. Let $j$ be the rank loss on deleting the support. Then $d \leq j \leq s$ by full rank. By \hyperlink{corank-explicit}{\S{}11} this costs probability at most $2^{- j{({n - s})} + O{({j{({j + \sqrt{n}})}})}}$. The kernel of restriction in the coefficient space has dimension $j$. Choose $j$ of the deleted columns giving an injective evaluation on that kernel, possible at full rank. They fix the coefficients of all $d$ shifts. On each remaining deleted column the specified values now cost $d$ bits by projection since these coefficients are independent. For fixed shifts, including the choice of the $j$ columns, the logarithm is at most

\begin{equation*}
\FMdisplay{2970}{0pt}{- dn - \left( {j - d} \right)\left( {n - s} \right) + O\left( {j\left( {j + \sqrt{n} + u} \right)} \right).}
\end{equation*}

Since $j \leq s = o(n)$ and $d + \sqrt{n} + u = o(r)$, this gives the claim after summation, splitting at $j = 2d$.

\textbf{The weight of the shifts.} Outside the discarded cases \hyperlink{corank-shared-shift}{Appendix~E.4} gives

\begin{equation*}
\FMdisplay{2974}{0pt}{b_{i} \leq \left( {i + 24t} \right)2^{d} + \left( {f + 1} \right)B_{\ast},\quad b \leq r2^{d} + \left( {f + 1} \right)B_{\ast}.}
\end{equation*}

For $t \geq T = \left\lfloor {u/64} \right\rfloor$ and $d < t/20$, split $M$ into the same two bounds as in \hyperlink{corank-shared-shift}{Appendix~E.4}. For $2^{{({1 + d})}k}$ fitting and the collision bound save $tN/5$ bits, enough even with $D \leq 2^{n}M$ since $k \geq Ln/u$. For $\left( {2\left( {f + 1} \right)B_{\ast}/r} \right)^{k}$ the conditional table bound costs at most

\begin{equation*}
\FMdisplay{2983}{0pt}{k\log_{2}\left( {4\left( {f + 1} \right)l/r} \right) + O\left( {t^{2}u} \right)}
\end{equation*}

bits as there.

In the other cases put $Q = \min\left( {r,\left( {d + 1} \right)r^{2}/\left( {\left( {n + ru} \right)\sqrt{u}} \right)} \right)$. When $\left( {f + 1} \right)B_{\ast} > Q2^{d}$ we have $M \leq \left( {2\left( {f + 1} \right)B_{\ast}/Q} \right)^{k}$ and the same table estimate with $Q$ replacing $r$ in the denominator. For $r \leq n/2$ both ratios inside the logarithms are at most

\begin{equation*}
\FMdisplay{2990}{0pt}{O\left( \frac{nu^{11/2}\left( {n + ru} \right)}{r^{3}} \right) = O\left( u^{- 1/2} \right),}
\end{equation*}

since $v \leq 2u$ and $t = O\left( {\left( {d + 1} \right)u} \right)$ whenever $Q$ is used. Here $k \geq n/2 - g$. For $r > n/2$ the ratios are $O\left( {u^{15}/n} \right)$ since $G_{0} = O\left( u^{4} \right)$, $f = O\left( u^{9} \right)$ and $Q = \mathrm{\Omega}\left( {n/u^{3/2}} \right)$. Here $k \geq Ln/u$. Thus these bounds absorb $2^{O{(n)}}$ for choices, fitting and passage to $D$, leaving at most $2^{- 3n}$ in all discarded cases together.

In the remaining cases $b_{i} \leq \left( {i + a} \right)2^{d}$ with $a = 24t + \left\lceil Q \right\rceil$. The Stirling recurrence in \hyperlink{corank-shared-shift}{Appendix~E.4} gives

\begin{equation*}
\FMdisplay{3006}{0pt}{\log_{2}D \leq dk + O\left( {\left( {t + Q} \right)\left( {u + n/r} \right)} \right) = dk + o\left( {\left( {d + 1} \right)r} \right).}
\end{equation*}

For the $t$ term use $t = O\left( {\left( {d + 1} \right)u} \right)$. The bound on short shifts therefore leaves at most $2^{- 2{({n - k})} + o{({n - k})}}$ at $d \geq 2$. For $d = 0,1$ we have $t < T$ eventually. The one-form and one-relation estimates of \hyperlink{corank-shared-shift}{Appendix~E.4} apply even after deleting $w$ columns since $n - r - w \geq \xi n/2$. With $d = 0$ only the signed triple survives beyond copies, up to error $2^{o{(n)}}\left( {5/8} \right)^{n}$. For $d = 1$ the same argument leaves a pair agreeing up to sign off the support, with error $2^{k + o{(n)}}\left( {3/8} \right)^{n}$. The proof in \hyperlink{corank-few-disagreements}{Appendix~E.5} applies with $w$ as the support limit since choices of support cost $o(n)$ bits. As $\log n + n/r = o(r)$, comparison with $H/F,J_{\ast}/F$ as in \hyperlink{corank-survivors}{Appendix~E.6} gives the asserted uncovered bound for $t < G_{0}$.

\textbf{Short lists at smaller ranks.} Now let $r \leq n^{3/4}$, $1 \leq t < G_{0}$, including the rectangles under consideration. Here $k \sim n$. A difficulty with \hyperlink{corank-shared-shift}{Appendix~E.4} is charging every exceptional index for a whole list of possible words. Instead we count the words at several indices together and use \hyperlink{corank-wide-span}{Theorem 12.6} after deletion.

Choose $t$ forms witnessing the maximum among \textbf{all} sign types. Form $W,W_{i}$ as in \hyperlink{corank-two-bases}{Appendix~E.1}. Set

\begin{equation*}
\FMdisplay{3029}{0pt}{w = \left\lfloor {r/\left( {2^{16}A_{0}u} \right)} \right\rfloor,}
\end{equation*}

where $A_{0}$ is the constant in $p_{0}$. Use $WX$ as the space of shifts in \hyperlink{corank-shared-shift}{Appendix~E.4}. Call a shift short if it takes values in $\left\{ {0, \pm 2} \right\}$ and has support at most $w$. Let $d \leq 3t$ be the dimension spanned by the short shifts, and $f$ the number of exceptional indices as there, using this support limit. We use

\begin{equation*}
\FMdisplay{3037}{0pt}{G_{0} \leq w/256,\quad 3G_{0}w \leq n/32,\quad G_{0}^{2}u = O_{A_{0}}(n).}
\end{equation*}

These follow from $r^{2} \geq nu^{4}/4$.

\textbf{Sampling exceptional indices.} We first discard $b > \left( {1 + 1/64} \right)r2^{d}$ with weight $D$ below $2^{- 3n}$ in expectation. Ordinary indices outside $WX$ account for at most $r2^{d}$ types by \hyperlink{corank-shared-shift}{Appendix~E.4}. Assign the other types to $WX$ or to one of the $f$ spaces $W_{i}X$ for exceptional indices. Select at most $t$ indices accounting, together with $WX$, for at least $bt/\left( {65\left( {t + f + 1} \right)} \right)$ types by taking the largest classes.

Include these indices in $C$ from the outset in the preparation above, along with $I \cup J$. Thus $|C| \leq 23t$ after enlargement. Form $V$ from the list and the coordinates on $C$. It contains all the selected spaces in coefficient coordinates. Put $l = \dim V \leq 24t$ and let $B$ count sign words in $VX$, with both signs. Thus on the event in question

\begin{equation*}
\FMdisplay{3058}{0pt}{D \leq 2^{n}M \leq 2^{n}\left( {\rho B} \right)^{k},\quad\rho = \frac{65\left( {t + f + 1} \right)}{rt}.}
\end{equation*}

Fit the $t$ forms as in \hyperlink{corank-large-systems}{Appendix~E.3} on a prefix of length $r + t$. The fitting cost including positions and the selected indices is $O_{A_{0}}(n)$ bits, by the first bound of \hyperlink{corank-explicit}{\S{}11}. Write $z$ for the rank off the enlarged $C$, $N = n - r - t$ and $E_{0}$ for success of the list. Use a basis of $V$ consisting of the coordinates on $C$ and $z$ listed forms. As above, on a fresh column a prescribed output costs at least $l + z/20$ bits by the three disjoint sets, now with no last coordinate to ignore. This includes $z = 0$. The conditional table bound of \hyperlink{corank-large-systems}{Appendix~E.3} gives

\begin{equation*}
\FMdisplay{3071}{0pt}{\log_{2}{\mathbb{E}}\left\lbrack {\mathbf{1}_{E_{0}}B^{N}} \right\rbrack \leq N\log_{2}\left( {2l} \right) - zN/20 + O\left( {l^{2}u} \right).}
\end{equation*}

Use Hölder if $k \leq N$, and $B \leq 2^{l}$ for at most $t$ extra powers otherwise. Since $2l\rho \leq 3120\left( {t + f + 1} \right)/r$, the logarithmic cost including all choices is at most

\begin{equation*}
\FMdisplay{3076}{0pt}{k\log_{2}\frac{3120\left( {t + f + 1} \right)}{r} - z\min\left( {k,N} \right)/20 + O_{A_{0}}(n).}
\end{equation*}

Thus a sufficiently large constant $z_{0}$ and a sufficiently small constant $\varepsilon_{0} > 0$ leave cost below $- 5n$ whenever $z \geq z_{0}$ or $f \leq \varepsilon_{0}r$.

Otherwise use the replacement words above for the $z$ listed basis outputs, paying $zn$ bits. Together with the rows indexed by $C$ they give $l$ independent draws. Require full rank as before. Given the draws, their span contains $WX$ on the choices counted. Each of the other rows independently either lies in this larger span or admits an exceptional representation using it with probability at most

\begin{equation*}
\FMdisplay{3087}{0pt}{2^{l - n} + \left( {4n} \right)^{l + 1}2^{- n} + 3^{l}2^{- w} \leq 2^{- w/2}}
\end{equation*}

by \hyperlink{corank-shared-shift}{Appendix~E.4}. At least $\varepsilon_{0}r/2$ must do so. Hence we gain a factor $2^{r - \varepsilon_{0}rw/4}$ while weighting by $B^{k}$. Appending $n - l \geq k$ words and using the table bound of \hyperlink{corank-large-systems}{Appendix~E.3} at order $n$ gives

\begin{equation*}
\FMdisplay{3093}{0pt}{{\mathbb{E}}\left\lbrack {B^{k}\mathbf{1}_{\text{full rank}}} \right\rbrack \leq \left( {2l} \right)^{k}2^{O{({l^{2}u})}},}
\end{equation*}

by Hölder. In particular $2l\rho = O(1)$, so replacement, choices and the weighted moment together cost $O_{A_{0},z_{0}}(n)$ bits before this gain. Now $rw/n\rightarrow\infty$, which proves the exclusion.

\textbf{Testing the deleted columns.} We are left with

\begin{equation*}
\FMdisplay{3097}{0pt}{D \leq \binom{m - 1}{k}M \leq 2^{dk + n/32},}
\end{equation*}

since $r \leq n^{3/4}$ and $\log_{2}\left( {1 + 1/64} \right) < 1/32$. Specify a basis of $d$ short shifts in at most $dr/1024$ bits by listing their entries and positions. Delete their joint support of size $s \leq dw \leq n/32$. Let $j$ be the rank loss, so $d \leq j \leq r$. The remaining $n - s$ columns have rank $r - j$, of probability at most $2^{- j{({n - s})} + O{({j{({j + \sqrt{n}})}})}}$ by \hyperlink{corank-explicit}{\S{}11}. As in the larger-rank argument choose $j$ deleted columns determining the coefficients of the shifts, and test the others at cost $d$ bits per column. Thus the probability at given $d,j$ is at most

\begin{equation*}
\FMdisplay{3111}{0pt}{2^{- dn + dr/512 - {({j - d})}n/2}.}
\end{equation*}

Indeed the logarithm is at most $- dn - \left( {j - d} \right)\left( {n - s} \right) + dr/1024 + O\left( {j\left( {j + \sqrt{n} + u} \right)} \right)$. For $j \leq 2d$ the last term is $o\left( {dr} \right)$, and otherwise it is $o\left( {\left( {j - d} \right)n} \right)$. This discards $j > d$ with weight at most $2^{- n/3}$ after summation.

At $j = d$ we also discard an extra type in the projected span, meaning more than $r - d$ projected types in that span. Choose $r - d$ projected rows forming a basis and let $b'$ count the types they span. Given them, the remaining $d$ projected rows land there with probability $\left( {2b'/2^{n - s}} \right)^{d}$. For $d \geq 1$ apply \hyperlink{corank-wide-span}{Theorem 12.6} with $r - d$ draws of length $n - s$ and deficiency $d$. Its hypotheses hold since $r - d \sim r \geq \sqrt{n}u^{2}/2$ and $r \leq n^{3/4}$. On $b' > r - d$ the moment of $\left( {b'/\left( {r - d} \right)} \right)^{d}$ is at most $2^{- n/3}$ by its two explicit terms, since $d = o(n)$ and $s \leq n/32$. For $d = 0$ use the one-form estimate of \hyperlink{corank-shared-shift}{Appendix~E.4}. Including basis choices and the tests on the deleted columns as above gives probability at most

\begin{equation*}
\FMdisplay{3136}{0pt}{2^{- dn + dr/512 - n/3},}
\end{equation*}

since testing only $s - d$ deleted columns loses $d^{2}$ bits and the remaining overhead is $O\left( {du} \right)$ bits. For $d \geq 1$ we have $d^{2} + du = o\left( {dr} \right)$ uniformly. Hence the weighted error here is at most $2^{- n/4}$ after summation. Both errors are negligible compared with $J_{\ast}/F \geq 2^{- r - g - O{({u + n/r})}} = 2^{- o{(n)}}$.

\textbf{Projection with no extra type.} The projected span has exactly $r - d$ sign types and they are independent. The first $i$ projected rows therefore span at most $i$ sign types. Each such type has at most $2^{d}$ lifts in the original span by projection on the kernel, so $b_{i} \leq 2^{d}i$ and $D \leq 2^{dk}$. For $d \geq 2$ the deletion estimate now gives total weight at most $2^{- 1.9{({n - k})}}$, exponentially small in $r$ relative to $J_{\ast}/F$ since $u + n/r = o(r)$. At $d = 0$ only copies remain. At $d = 1$ the $r$ projected rows use exactly $r - 1$ types, with one repeated pair. Apply \hyperlink{corank-few-disagreements}{Appendix~E.5} with support limit $w$. Off the actual disagreement set the pair still agrees up to sign and the other representatives still span exactly their own types, since projection onto the undeleted columns is injective on their span. One disagreement gives $J_{\ast}$, and larger sets cost $O\left( {\exp\left( {- cr} \right)J_{\ast}} \right)$ in normalized count. This proves the required uncovered bound for the remaining short lists.

\subsection[F.2 Incidence at most pivots]{\FMtarget{corank-typical-pivot}F.2\enspace{}Incidence at most pivots}

The bound of \hyperlink{corank-near-incidence}{Lemma A.1} is nearly attained when $V$ is the identity, by two cubes of bits on complementary sets of coordinates. We show that few pivots allow this for two large sets.

\begin{fmstatement}
\FMtarget{corank-balanced-incidence}\textbf{\color{ink}Lemma F.1.}\enspace Let $q$ be prime with $2^{10} \leq q \leq s^{1/32}$ and let $1/\left( {\log_{2}s} \right)^{2} \leq \theta < 1/4$. For large $s$, except for at most $2^{{({1 - \theta/32})}s^{2}}$ invertible sign matrices $A$ of order $s$ over ${\mathbb{F}}_{q}$, the following holds. If $X,Y \subseteq \left\{ {- 1,1} \right\}^{s}$ have sizes at least $2^{\theta s}$ and more than a $4/q$ fraction of pairs satisfy $yA^{- 1}x \in \left\{ {- 1,1} \right\}$ over this field, then

\begin{equation*}
\FMdisplay{3175}{0pt}{|X||Y| \leq 2^{s - \sqrt{s}}.}
\end{equation*}
\end{fmstatement}

When $q$ is at most a sufficiently small power of $s$, the approximate duality theorems of \hyperlink{corank-route}{Appendix~A.2} give a saving proportional to $\theta s$. The smaller saving suffices for us. If the product is larger, then a sum of $4l$ random elements of $X$ is hardly more spread out than a sum of $l$. We deduce that a subspace of nearly the least possible size carries a large part of $X$. Entropies are in bits, a prime on a variable denotes an independent copy, and $\mathrm{\Delta}(Z) = H\left( {Z - Z'} \right) - H(Z)$.

\begin{fmstatement}
\FMtarget{corank-entropy-subspace}\textbf{\color{ink}Lemma F.2.}\enspace Let $q$ be an odd prime and $T$ a random element of a finite vector space over ${\mathbb{F}}_{q}$. Some subspace $V$ satisfies

\begin{equation*}
\FMdisplay{3188}{0pt}{H\left( {T\ \text{mod}\ V} \right) \leq 32q^{4}\mathrm{\Delta}(T),\quad\log_{2}|V| \leq H(T) + 32q^{4}\mathrm{\Delta}(T).}
\end{equation*}
\end{fmstatement}

Gowers, Green, Manners and Tao \hyperlink{cite.corank-ref-GGMT}{[GGMT, Theorem 1.3]} prove this with $O\left( q^{3} \right)$. We specialize their minimization and their grid of group elements, using an arrangement in which every line contains every law once.

\emph{Proof.}~ For independent $A,B,C$ we have

\begin{equation*}
\FMtarget{corank-entropy-sums}\FMdisplay{3191}{3.9em}{\begin{matrix}
{H\left( {A + B + C} \right) - H\left( {A + B} \right)} & {\leq H\left( {A + C} \right) - H(A),} \\
{H\left( {A - C} \right) + H(B)} & {\leq H\left( {A + B} \right) + H\left( {C + B} \right).}
\end{matrix}} \tag*{(60)}
\end{equation*}

The first is data processing for the information about $C$. In the second, the two sums on the right determine $A - C$, and given $A,C$ they retain the entropy of $B$. Take copies in the second, and in the first add two copies in turn to $- Z^{''}$. This gives

\begin{equation*}
\FMdisplay{3197}{0pt}{H\left( {Z + Z'} \right) - H(Z) \leq 2\mathrm{\Delta}(Z) \leq 4\left( {H\left( {Z + Z'} \right) - H(Z)} \right).}
\end{equation*}

For possibly dependent $U,V$ with sum $S$ we also use a weaker form of \hyperlink{cite.corank-ref-GGMT}{[GGMT, Proposition A.1(iii)]}, proved as in \hyperlink{cite.corank-ref-Bla}{[Bla, (2.2), p. 4]},

\begin{equation*}
\FMtarget{corank-entropy-fibres}\FMdisplay{3200}{3.9em}{{\mathbb{E}}_{z}\mathrm{\Delta}\left( U\, \middle| \, S = z \right) \leq 2\left( {I\left( {U;V} \right) + I\left( {U;S} \right) + I\left( {V;S} \right)} \right).} \tag*{(61)}
\end{equation*}

Indeed take two copies $\left( {U_{i},V_{i}} \right)$ of the pair, independent given $S$, and put $L = U_{1} - V_{2} = U_{2} - V_{1}$. Each of the pairs $\left( {L,U_{1}} \right),\left( {L,V_{1}} \right)$ has entropy at most $H(U) + H(V)$, and together they determine all four variables. By submodularity $H(L) \leq 2H(U) + 2H(V) - 2H\left( {U,V} \right) + H(S)$. Given $S = z$ we have $L = U_{1} + U_{2} - z$, and $H\left( U\, \middle| \, S \right) = H\left( {U,V} \right) - H(S)$. The preceding display proves \hyperlink{corank-entropy-fibres}{(61)}.

\textbf{A minimizing tuple.} For $Z$ independent of $T$ put $R(Z) = H\left( {Z + T} \right) - \left( {H(Z) + H(T)} \right)/2 \geq 0$. By \hyperlink{corank-entropy-sums}{(60)}, adding independent $N$ to $Z$ raises $R$ by at most $\left( {H\left( {Z + N} \right) - H(Z)} \right)/2$. Conditioning $Z$ on a label $\mathrm{\Lambda}$ raises the mean of $R$ by at most $I\left( {Z;\mathrm{\Lambda}} \right)/2$, since $H\left( {Z + T} \right)$ can only drop. Among tuples of independent $X_{i}$, $i \in {\mathbb{F}}_{q}$, choose one minimizing $d + \varepsilon P$, where

\begin{equation*}
\FMdisplay{3225}{0pt}{t = H\left( {\sum\limits_{i}X_{i}} \right),\quad h = \frac{1}{q}\sum\limits_{i}H\left( X_{i} \right),\quad d = t - h,\quad P = \frac{1}{q}\sum\limits_{i}R\left( X_{i} \right),\quad\varepsilon = \frac{1}{8q^{3}}.}
\end{equation*}

It exists by compactness. The numbers $t - H\left( X_{i} \right)$ are nonnegative with sum $qd$.

\textbf{A grid.} For $i,j \in {\mathbb{F}}_{q}$ let the cells $Z_{ij}$ be independent with the laws of $X_{i + 2j}$. As $q$ is odd, each line on which $i$, $j$ or $i + j$ is constant contains every law once. Its sum has entropy $t$. Averaging over its cells bounds $R$ of this sum by $P + d/2$. Let $W$ be the sum of all cells. Comparing the $q$ sums of parallel lines with the minimum gives $H(W) \geq t + d - \varepsilon d/2$.

Let $A,B$ be the lists of line sums for two of the three directions, which we call rows and columns. Let $L_{j}$ consist of $A$ and all cells before column $j$, and let $h_{j}$ be the mean of $H\left( Z\, \middle| \, L_{j} \right)$ over the cells $Z$ of that column. Given $L_{j}$ these cells are independent, so minimality gives $H\left( B_{j}\, \middle| \, L_{j} \right) \geq h_{j} + d - \varepsilon\left( {h - h_{j}} \right)/2$. The last cell of each row is determined. By the chain rule the other $h_{j}$ sum to $qh - t$, and hence the $h - h_{j}$ to $d$. Dropping the last column we get

\begin{equation*}
\FMdisplay{3254}{0pt}{H\left( B\, \middle| \, A \right) \geq qh - t + \left( {q - 1} \right)d - \varepsilon d/2,\quad I\left( A;B\, \middle| \, W \right) = qt - H(W) - H\left( B\, \middle| \, A \right) \leq \varepsilon d.}
\end{equation*}

Put $U = \sum iZ_{ij}$, $V = \sum jZ_{ij}$, $S = U + V$. These are functions of the line sums for $i$, $j$ and $i + j$ respectively. Thus \hyperlink{corank-entropy-fibres}{(61)} given $W$ yields ${\mathbb{E}}\mathrm{\Delta}\left( U\, \middle| \, S,W \right) \leq 6\varepsilon d$.

\textbf{The minimizing tuple has $d = 0$.} We claim $H\left( U\, \middle| \, S,W \right) \geq t - qd$ and $H(U) \leq t + 3q^{3}d$. For the first fix all cells except $\left( {0,0} \right),\left( {1, - 1} \right)$. Then $S$ is known, $W$ gives the sum of the two and $U$ gives the second. Their laws $X_{0},X_{- 1}$ are different members of the tuple, so their sum has entropy at most $t$, while their entropies sum to at least $2t - qd$.

For the second let $\mathrm{\Sigma}$ be a line sum. For each $i$ some $k \neq i$ has $t - H\left( X_{k} \right) \leq 3d/2$. By \hyperlink{corank-entropy-sums}{(60)} adding a copy of $X_{i}$ to $\mathrm{\Sigma}$ costs no more than adding it to $X_{k}$, at most $3d/2$. Hence $H\left( {\mathrm{\Sigma} + \mathrm{\Sigma}'} \right) \leq t + \kappa$ for $\kappa = 3qd/2$, so $H\left( {\mathrm{\Sigma} - \mathrm{\Sigma}'} \right) \leq t + 2\kappa$ and $H\left( {\mathrm{\Sigma} + \mathrm{\Sigma}' - \mathrm{\Sigma}^{''}} \right) \leq t + 3\kappa$. The variables $\left( {a - 1} \right)\mathrm{\Sigma}' + \mathrm{\Sigma}^{''}$ and $\mathrm{\Sigma} + \mathrm{\Sigma}' - \mathrm{\Sigma}^{''}$ determine $\mathrm{\Sigma} + a\mathrm{\Sigma}'$, and given $\mathrm{\Sigma},\mathrm{\Sigma}'$ they retain entropy $t$. Thus $H\left( {\mathrm{\Sigma} + a\mathrm{\Sigma}'} \right) \leq t + 3a\kappa$ by induction. Adding the row sums for $i = 2,\ldots,q - 1$, with their weights, to the row $i = 1$ proves the claim.

Averaging over the cells of the row $i = 1$ gives $R(U) \leq P + \left( {H(U) - h} \right)/2$, so the mean of $R$ for $U$ given $S,W$ is at most $P + 4q^{3}d$. Compare the minimum with $q$ independent copies of $U$ given $S,W$. By \hyperlink{corank-entropy-sums}{(60)} their sum exceeds one of them in entropy by at most $2\left( {q - 1} \right)\mathrm{\Delta}$. Hence $d \leq \left( {12q + 4q^{3}} \right)\varepsilon d$ and $d = 0$.

\textbf{The subspace.} Each $H\left( X_{i} \right)$ now equals the entropy of the whole sum. Hence the law of $X_{i}$ is invariant under differences of the support of every other $X_{k}$. Interchanging indices, all $X_{i}$ are uniform on cosets of one subgroup $V$, which is a subspace since $q$ is prime. Thus $P = H\left( {T\ \text{mod}\ V} \right) + \left( {\log_{2}|V| - H(T)} \right)/2$. The tuple of copies of $T$ has excess at most $2\left( {q - 1} \right)\mathrm{\Delta}(T)$ and penalty at most $2\mathrm{\Delta}(T)$, so $P \leq 16q^{4}\mathrm{\Delta}(T)$. Both claims follow from $H(T) \leq H\left( {T\ \text{mod}\ V} \right) + \log_{2}|V|$. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

For a random $X$ let $c_{j}(X)$ be $- \log_{2}$ of the probability that two independent sums of $j$ copies of $X$ agree.

\begin{fmstatement}
\FMtarget{corank-heavy-coset}\textbf{\color{ink}Lemma F.3.}\enspace Let $X$ be a random element of a vector space as in \hyperlink{corank-entropy-subspace}{Lemma F.2} and $j \geq 1$. Put $c = c_{4j}(X)$, $e = c - c_{j}(X)$. Some coset of a subspace $V$ with $\log_{2}|V| \leq c + 2^{10}q^{4}e$ contains $X$ with probability at least $2^{- 2^{10}q^{4}e}$.
\end{fmstatement}

\emph{Proof.}~ Let $\mu$ be the law of the difference of two independent sums of $j$ copies. Its largest atom is $\mu(0) = 2^{- c + e}$. As in \hyperlink{cite.corank-ref-Bla}{[Bla, \S{}3]}, draw four independent variables with law $\mu$ and condition on total zero, which has probability $2^{- c}$. Let $U,V$ be the first two and $S = U + V$. If a partial sum has law $P$ before conditioning and the complementary sum $Q$, its new law is $\lambda(x) = 2^{c}P(x)Q\left( {- x} \right)$. Writing $D_{\text{KL}}$ for relative entropy and $Q^{-}(x) = Q\left( {- x} \right)$, this gives

\begin{equation*}
\FMdisplay{3343}{0pt}{H(\lambda) + D_{\text{KL}}\left( {\lambda\ \|\ P} \right) + D_{\text{KL}}\left( {\lambda\ \|\ Q^{-}} \right) = c.}
\end{equation*}

Hence $H(U),H(V),H(S) \leq c$. The joint atoms of $U,V$ are at most $2^{- 2c + 3e}$, so the three informations in \hyperlink{corank-entropy-fibres}{(61)} are at most $3e$ and ${\mathbb{E}}_{z}\mathrm{\Delta}\left( U\, \middle| \, S = z \right) \leq 18e$.

Let $P_{z}$ be the law of $U$ given $S = z$. The law of $U$ is at most $2^{e}\mu$ pointwise, so ${\mathbb{E}}_{z}D_{\text{KL}}\left( {P_{z}\ \|\ \mu} \right) \leq 3e + e$. By the identity ${\mathbb{E}}_{z}\left\lbrack {H\left( P_{z} \right) + D_{\text{KL}}\left( {P_{z}\ \|\ \mu} \right)} \right\rbrack \leq c$. For each $z$ the bracketed sum is at least $c - e$ by the largest atom of $\mu$. Choose $z$ for which $\mathrm{\Delta}$, the relative entropy and the excess of this term over $c - e$ sum to at most $18e + 4e + e = 23e$. Apply \hyperlink{corank-entropy-subspace}{Lemma F.2} to $T$ of law $P_{z}$. Then $\log_{2}|V| \leq c + 22e + 736q^{4}e$. On passing to the quotient by $V$, the relative entropy cannot increase by the log-sum inequality. Thus the mean negative log mass of a coset under the image of $\mu$, averaged over the image of $P_{z}$, is at most $736q^{4}e + 23e$, so some coset has $\mu$-mass at least $2^{- 2^{10}q^{4}e}$. The law of $X$ is a factor of the convolution $\mu$, so some coset has at least this probability under it. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

\emph{Proof of \hyperlink{corank-balanced-incidence}{Lemma F.1}.}~ Take $\nu = \log_{2}q$ and $\alpha,l$ as in \hyperlink{corank-near-incidence}{Lemma A.1} at our $s$. For sets we use the uniform law. By \hyperlink{corank-restrict}{(6)}, $c_{j}(X) \geq \alpha\log_{2}|X|$ for $j \geq l$ and $X$ in a sign cube of any dimension. Consider $X \subseteq {\mathbb{F}}_{q}^{a}$, $Y \subseteq {\mathbb{F}}_{q}^{b}$ and a phase $e_{q}\left( {yMx + f(x) + g(y)} \right)$ of mean at least $1/\left( {4q} \right)$ in absolute value, with $\operatorname{rank}M = \rho$. As in \hyperlink{corank-moments}{\S{}4},

\begin{equation*}
\FMtarget{corank-rank-moment}\FMdisplay{3386}{3.9em}{c_{j}(X) + c_{j}(Y) \leq \left( {a + b - \rho} \right)\nu + 4j^{2}\left( {\nu + 2} \right),} \tag*{(62)}
\end{equation*}

since $z\mapsto zM$ takes each value at most $q^{b - \rho}$ times.

\textbf{Two structured pieces.} Suppose $X,Y$ violate the conclusion for $A$. Fix a nonzero frequency of bias at least $1/q$ from \hyperlink{corank-moments}{\S{}4}, so $M$ is a multiple of $A^{- 1}$. We pass to subsets $X_{1},Y_{1}$ still having bias at least $1/\left( {4q} \right)$. If $\left| X_{1} \right|\left| Y_{1} \right| \geq 2^{s - \delta}$ with $0 \leq \delta \leq s$, put $w = \nu\left( {\delta + 100l^{2}} \right)$. Then \hyperlink{corank-rank-moment}{(62)} at $j = 4l$ and the lower bounds on $c_{l},c_{4l}$ give

\begin{equation*}
\FMdisplay{3401}{0pt}{c_{4l}\left( X_{1} \right) \leq \nu\log_{2}\left| X_{1} \right| + w,\quad c_{4l}\left( X_{1} \right) - c_{l}\left( X_{1} \right) \leq w.}
\end{equation*}

By \hyperlink{corank-heavy-coset}{Lemma F.3} an affine subspace of dimension at most $\log_{2}\left| X_{1} \right| + 2^{10}q^{4}w$ contains a fraction at least $2^{- 2^{10}q^{4}w}$ of $X_{1}$. The same holds for $Y_{1}$.

Remove such parts from $X$ successively until at most a fraction $1/\left( {4q} \right)$ is left or the bias with $Y$ is below $1/\left( {4q} \right)$. The rest contributes at most $1/\left( {4q} \right)$ to the original mean, so one part $X'$ has bias at least $1/\left( {2q} \right)$ with $Y$. Now remove parts of $Y$ in the same way against $X'$, to find $Y'$ having bias at least $1/\left( {4q} \right)$ with $X'$. In each application take $\delta = \max\left( {0,s - \log_{2}\left( {\left| X_{1} \right|\left| Y_{1} \right|} \right)} \right)$. Here $\delta \leq \sqrt{s} + \log_{2}\left( {4q} \right)$ in the first round. In the second $\delta$ also includes the loss from the first. All logarithmic losses and excesses of dimension are therefore

\begin{equation*}
\FMdisplay{3422}{0pt}{O\left( {q^{8}\left( {\log_{2}q} \right)^{2}\left( {\sqrt{s} + l^{2}} \right)} \right) = O\left( {s^{3/4}\left( {\log s} \right)^{4}} \right).}
\end{equation*}

Let $a,b$ be the affine dimensions of $X',Y'$, and $D,E$ the direction spaces of their spans. For $d = \left\lceil s^{4/5} \right\rceil$ and large $s$ we get

\begin{equation*}
\FMdisplay{3428}{0pt}{\left| X' \right| \geq 2^{a - d},\quad\left| Y' \right| \geq 2^{b - d},\quad a + b \geq s - d,\quad a,b \geq \theta s/2.}
\end{equation*}

Project the two spans onto $a,b$ independent coordinates. The losses above are $o(d)$, so \hyperlink{corank-rank-moment}{(62)} at $j = l$ and the lower bounds on $c_{l}$ show that the pairing of $D$ and $E$ has rank $\rho \leq d$. Since $A^{- 1}D \cap E^{\perp}$ has dimension $a - \rho$, the map $E^{\perp}\rightarrow{\mathbb{F}}_{q}^{s}/D$ induced by $A$ has rank $s - a - b + \rho \leq 2d$.

\textbf{Counting the spans with signs.} Project the first affine span onto $a$ independent coordinates. The other coordinates are affine forms on these inputs. Among their linear parts take a largest list of length $t$ admitting two disjoint column bases. As in \hyperlink{corank-two-bases}{Appendix~E.1} the fraction of sign inputs giving signs throughout is at most $2^{- t/5}$. The argument works with translated targets over an odd prime field since $0,2, - 2$ are distinct. Hence $t \leq 5d$.

Count the spans together with an ordered affine basis from the projected $X'$. Each span has at least $2^{{({a - d - 1})}{({a + 1 - d})}}$ choices. Indeed in choosing the first $a + 1 - d$ points the preceding affine span removes at most $2^{a - d - 1}$ choices at any step by projection, and the points extend to a basis. Record the basis inputs in $a\left( {a + 1} \right)$ bits and the values of the selected forms there in $t\left( {a + 1} \right)$ bits. By maximality in \hyperlink{corank-two-bases}{Appendix~E.1} each remaining affine form belongs to one of $a$ known spaces of dimension at most $3t + 2$ including constants. Evaluation on the basis is injective, so each space allows at most $2^{3t + 2}$ sign outputs by projection. Including all positions and dividing by the basis multiplicity, the logarithmic cost per span is at most

\begin{equation*}
\FMdisplay{3455}{0pt}{2ds + 3st + O\left( {s\log s} \right) \leq 17ds + O\left( {s\log s} \right).}
\end{equation*}

\textbf{Counting pivots.} Choose bases of $D^{\perp}$ and $E^{\perp}$ with identity minors. After fixing the entries of $A$ outside the corresponding $\left( {s - a} \right) \times \left( {s - b} \right)$ block, the matrix of the induced map is this block plus a known translate. A matrix of rank at most $2d$ is determined by at most $2d$ pivot rows and columns, each entry here having at most two choices. The block thus costs at most $4ds + O(s)$ bits. Since $a + b \leq s + \rho$, $\min\left( {a,b} \right) \geq \theta s/2$ and $\max\left( {a,b} \right) \geq s/3$,

\begin{equation*}
\FMdisplay{3466}{0pt}{\left( {s - a} \right)\left( {s - b} \right) \geq ab - s\rho \geq \theta s^{2}/6 - ds.}
\end{equation*}

As $d = o\left( {\theta s} \right)$, counting both spans gives at most $2^{{({1 - \theta/32})}s^{2}}$ matrices. ~ \nobreak{}\unskip\nobreak\hfill\(\square\)

Hu, Song and Wu \hyperlink{cite.corank-ref-HSW}{[HSW, Theorem 3.1, p. 9 and Proposition 3.4, p. 14]} count real subspaces meeting a product set in many points and the possible outputs of interpolation. The real analogue of our count of spans follows from their estimates, after projecting onto $a$ coordinates and moving one sign vertex to zero.

\subsection[F.3 Large lists in both orientations]{F.3\enspace{}Large lists in both orientations}

Suppose that on a square the observed maximum $p$ exceeds $P$ on both sides. The factor-twelve basis comparison in \hyperlink{corank-square-obstruction}{Appendix~E.2} applies also to observed forms alone when changing between bases of observed rows. Indeed these forms still contain every basis vector and the proof uses only their containment in the indicated spaces. Likewise for columns. Thus for any such bases we can mark

\begin{equation*}
\FMdisplay{3473}{0pt}{h = \left\lfloor {\tau\beta} \right\rfloor,\quad\tau = \min\left( {2^{- 48},c_{0}/4} \right)}
\end{equation*}

additional rows and as many additional columns, each list having two disjoint column bases in its coefficients. Here $c_{0}$ is the constant $c$ of \hyperlink{corank-few-count}{Theorem 12.4}. Restrict a longer list and take minors if needed.

Put $\theta = h/\left( {32r} \right)$, $\eta = 2^{- 2^{20}r/h}$ and take a prime $4/\eta \leq q \leq 8/\eta$ by Bertrand\textquoteright{}s postulate. Let $s$ be the rank of the whole matrix modulo $q$. For $s \geq r/2$ we verify the hypotheses of \hyperlink{corank-balanced-incidence}{Lemma F.1}. Here $\log_{2}s \geq u/2$ eventually. For $\beta = r$, $r/h$ and $q$ stay bounded. Otherwise $r \geq n/2$ and $r/h \leq 2u/\left( {\tau L} \right)$ eventually. Thus $\theta \geq \tau L/\left( {64u} \right)$ and $\log_{2}q \leq 3 + 2^{21}u/\left( {\tau L} \right) \leq u/64$ for $L$ sufficiently large and then $n$ sufficiently large.

\textbf{Exceptional pivots.} Use a modular pivot $A$ of order $s$. If $s < r/2$ or $A$ is exceptional, use \hyperlink{corank-modular-count}{Lemma A.2} at order $n$. The second term there is at most $rh/2^{20}$. The third is $o\left( {rh} \right)$. Indeed for $\beta = r$ it is $O_{\tau}\left( {nu^{2}} \right)$ while $r^{2} \geq nu^{4}/4$, and otherwise it is $O\left( {n^{17/16}u^{2}} \right)$ while $rh \gg n^{2}/u$. In the exceptional case with $s \geq r/2$ save a further $\theta s^{2}/32 \geq hr/4096$ bits. The total count in either case is at most $2^{nr - \mathrm{\Omega}{({rh})}}$, including the choice of $s$.

\textbf{Restricting both sets.} Extend a remaining $A$ to a real pivot $U$ of order $r$ by extending first its rows and then its columns to bases. This is possible since $A$ is invertible over the reals. Mark $h$ additional rows and columns for these bases as above. The positions of $A,U$ and the marks cost $O(n)$ bits as six subsets.

Fix $U$ and the marked rows on its columns and marked columns on its rows. These entries determine both lists of real coefficients. Require both basis tests and that the forced entries at the intersections of marks are signs. Every further column on the pivot rows must give signs under the $h$ marked row forms. Thus there are at most

\begin{equation*}
\FMdisplay{3517}{0pt}{2^{r - h/5} \leq 2^{r - 3\theta r}}
\end{equation*}

available columns by \hyperlink{corank-two-bases}{Appendix~E.1}, and likewise for rows.

Write $A = U_{I_{0},J_{0}}$ and project a column $x$ and row $y$ to $\hat{x} = x_{I_{0}}$ and $\hat{y} = y_{J_{0}}$. Modular rank $s$ requires

\begin{equation*}
\FMdisplay{3524}{0pt}{x = U_{\cdot ,J_{0}}A^{- 1}\hat{x},\quad y = \hat{y}A^{- 1}U_{I_{0}, \cdot}\quad\text{over}\ {\mathbb{F}}_{q}.}
\end{equation*}

Keep only words satisfying these equations. Both projections are now injective since reduction distinguishes signs. A pair used in the corner must give a sign both at $yU^{- 1}x$ over the reals and at $\hat{y}A^{- 1}\hat{x}$ over ${\mathbb{F}}_{q}$.

\textbf{Reverse summation.} Let $X$ be the nonempty set of columns still available after any initial rows. Let $Y'$ be the available rows passing both tests on more than an $\eta$ fraction of $X$. Then

\begin{equation*}
\FMdisplay{3532}{0pt}{|X|\left| Y' \right| \leq 2^{r - \sqrt{r}}.}
\end{equation*}

If either size is below $2^{\theta s}$ the product is at most $2^{r - 3\theta r + \theta s}$, and $2\theta r \geq \sqrt{r}$ eventually. Otherwise \hyperlink{corank-balanced-incidence}{Lemma F.1} on the projections applies since $\eta \geq 4/q$. Sum in \hyperlink{corank-completions}{\S{}2} from $j = k - h$ down through $h + 1$. Since $\eta^{j} \leq 2^{- 2^{20}r}$, each multiplier is at most

\begin{equation*}
\FMdisplay{3540}{0pt}{2^{r - \sqrt{r}} + 2^{2r}\eta^{j} \leq 2^{r - \sqrt{r} + 1}.}
\end{equation*}

Stop with $h$ unmarked rows and columns. Together with the marks and $U$ they form a square of order $N = r + 2h$ and real rank $r$. At fixed positions it records all the entries fixed above, so summing over those choices counts each square at most once. Since $2h \leq c_{0}N$, \hyperlink{corank-few-count}{Theorem 12.4} applies to this square. Its proof in \hyperlink{corank-few-proof}{Appendix~H} does not use the present section. With $S\left( {N,r} \right) \leq N^{4h}$, by merging classes, it bounds the number of these squares by

\begin{equation*}
\FMdisplay{3547}{0pt}{2^{rN + 2h + 2}S\left( {N,r} \right) \leq 2^{rN + O{({hu})}}.}
\end{equation*}

The leading costs sum to $r\left( {r + 2h} \right) + r\left( {k - 2h} \right) = nr$. The $k - 2h \geq k/2$ multipliers save at least $k\sqrt{r}/4$ bits. This exceeds any multiple of $hu + n$ eventually, since $h \leq k$, $k \geq Ln/u$ and $\sqrt{r} \geq n^{1/4}$. Including positions this leaves at most $2^{nr - k\sqrt{r}/8}$ labelled matrices. Both savings, $\mathrm{\Omega}\left( {rh} \right)$ and $k\sqrt{r}/8$, are of larger order than $n$, and $H \geq \left( {3/4} \right)^{n}F \geq 2^{nr - O{(n)}}$ by \hyperlink{corank-wide-transition}{\S{}12.6}. This proves the uncovered bound on squares.

\subsection[F.4 Transferring the error and counting prescriptions]{\FMtarget{corank-proportional-finish}F.4\enspace{}Transferring the error and counting prescriptions}

Suppose $0 < g < \xi n$. Extend any uncovered rectangle by $g$ arbitrary sign rows from its span. Every resulting square is uncovered. Indeed there are already more than $r$ types on both sides. A four-word prescription at full rank has exactly $r + 1$ distinct types on its prescribed side, since a coincidence would give a second independent relation. On the row side the original rectangle already has more than $r$ types, so all $r + 1$ remain. For columns, restriction preserves types because the added rows are linear combinations of the original ones. An exceptional column leaves at most $r - 1$ ordinary row types also on restriction. An exceptional row must lower rank on deletion, so it cannot be a new row, and the ordinary column classes persist.

For $b$ types in the row span the extension gains $b^{g}$ in normalized count. For $j = r,r + 1,r - 1$ and $m \leq a < n$ we have

\begin{equation*}
\FMdisplay{3571}{0pt}{S\left( {a + 1,j} \right)/S\left( {a,j} \right) \leq j + \binom{j}{2}/\left( {a - j + 1} \right).}
\end{equation*}

Indeed each partition into $j - 1$ classes allows at least $a - j + 1$ splits, since a class of size $v$ allows $2^{v - 1} - 1 \geq v - 1$. Use the Stirling recurrence.

For $r \geq n/4$, division by $r^{g}$ already transfers the square bound with a smaller $c$. Both corrections grow by at most $\left( {O\left( {rn/k} \right)} \right)^{g}$ on extension, including the factor $2^{g}$ in $J_{\ast}$. Here $g\log\left( {2n/k} \right) = o(n)$. For $r < n/4$ the square $H$ is negligible beside $J_{\ast}$ by \hyperlink{corank-wide-transition}{\S{}12.6}. For $b \geq 2r$, divide the square bound by $\left( {2r} \right)^{g}$. The residual factor for $J_{\ast}$ is at most $\left( {1 + O\left( {r/n} \right)} \right)^{g} = \exp\left( {o(r)} \right)$. For $b < 2r$ the case $t < G_{0}$ was treated directly in \hyperlink{corank-observed-forms}{Appendix~F.1}. At $t \geq G_{0}$ use $D \leq 2^{n}M \leq 2^{2n}$ and the probability bound from fitting $G_{0}$ forms, now with $n - r - G_{0}$ tests. This proves the transfer in all cases.

\textbf{The six counts.} The Stirling recurrence above applies at all widths. The comparison below uses $r \geq \sqrt{n}u^{2}/2$, or $r \geq n^{1/3}$ with $g \geq \xi n$. For $g \geq 1$ all three transposed counts are exponentially small in $r$ relative to the corresponding original ones. Indeed the Stirling ratio above is at most $r^{2}$ for large $r$, so each ratio is at most $2^{- rg + O{({g\log n})}}$ by \hyperlink{corank-wide-residuals}{\S{}12.1}. For $g \geq 2$, since $k - n = - r - g$, \hyperlink{corank-wide-transition}{\S{}12.6} gives $F^{\top}/J_{\ast} \leq 2^{- {({g - 1})}r + O{({g\log n + n/r})}} \leq \exp\left( {- cr} \right)$. Only at $g = 1$ can the transposed copy term exceed the error here. For smaller ranks and $g < \xi n$, \hyperlink{corank-bridge-count}{Appendix~G.2} keeps both copy terms, as the example after \hyperlink{corank-proportional-count}{Theorem 12.3} requires. For $g \geq \xi n$ the counts now follow from \hyperlink{corank-wide-second}{Theorem 12.2}.

For smaller widths the upper bound at exact rank follows by adding the prescriptions to the uncovered bound. For the lower bound the successes in \hyperlink{corank-survivors}{Appendix~E.6} for $H,J_{\ast}$ apply unchanged since $n - r \geq \xi n$. These have more than $r$ types on both sides. As there we may drop $J_{\ast}$ when $k < n/2$, at exponentially small cost compared with $H$. On squares also include the transposed successes. They are disjoint from the original ones. Indeed the successful prescriptions have $n$ distinct column types, but $H^{\top}$ has at most $r + 1$ and $J_{\ast}^{\top}$ at most $2\left( {r - 1} \right)$, the latter used only when $k \geq n/2$.

The copies in either orientation give their indicated counts up to relative error $2^{- n + o{(n)}}$ by \hyperlink{corank-rect}{Corollary 10.1}, since $g = o(n)$. On proper rectangles we retain both copy counts. Their overlap has at most $2^{r^{2}}\left( {2r} \right)^{m + n}$ labelled matrices, negligible since $n\log n = o\left( {r\left( {n - r} \right)} \right)$. This proves both exact-rank formulas since $H/F \geq \left( {3/4} \right)^{n}$.

Finally sum the exact-rank bounds down to $r/2$. The comparison in \hyperlink{corank-first-rows}{\S{}12.7} bounds these lower ranks by $2^{- n + O{({\log n})}}F$. For still lower ranks and $g < \xi n$ use \hyperlink{corank-rectangles}{\S{}10} to choose $j < r/2$ spanning rows and project the others, at cost at most $n + nj + \left( {m - j} \right)j \leq nr - r^{2}/4 + n$ bits. Since $n = o\left( r^{2} \right)$ this proves the tail assertion. For the sampling law, the successful copy prescriptions recover their partitions uniquely at full rank. Their failures, overlaps, the smaller orientation on proper rectangles and all other contributions have relative weight $O\left( {\exp\left( {- cr} \right)} \right)$ by \hyperlink{corank-wide-transition}{\S{}12.6}. On squares the two copy counts are equal. This proves \hyperlink{corank-proportional-count}{Theorem 12.3} for $r \geq \sqrt{n}u^{2}$.\unskip\nobreak\hfill\(\square\)

\section[G From complete tables to labelled matrices]{\FMtarget{corank-bridge}G\enspace{}From complete tables to labelled matrices}

We finish \hyperlink{corank-proportional-count}{Theorem 12.3} at smaller ranks for $k \geq Ln/u$. The difficulty is already present at $r = \left\lfloor \sqrt{n} \right\rfloor$. A constant loss in the product of the type counts saves order $n$ bits. Simply listing the complete tables in \hyperlink{corank-table-code}{Appendix~D.1} can cost order $n\log n$. Instead we describe two sets of possible lines and specify the labelled lines in them. Some entries needed to reconstruct the table will come from the lines themselves.

\subsection[G.1 Two sets of possible lines]{G.1\enspace{}Two sets of possible lines}

Put $u = \log_{2}n$. For the two-set description and grouped count a short description uses $u^{O{(1)}}$ bits. A short rational has numerator and denominator of this length. We assume

\begin{equation*}
\FMdisplay{3642}{0pt}{n^{1/3}/2 \leq r \leq \sqrt{n}u^{2}.}
\end{equation*}

Complete a rank-$r$ sign matrix as in \hyperlink{corank-complete-templates}{Appendix~C.4}. In a rank factorization write $X,Y$ for the two spanning sets in dual real spaces of dimension $r$, taking \textbf{both} orientations. Thus $X$ consists of all $x$ giving signs against every $y \in Y$, and conversely.

\begin{fmstatement}
\FMtarget{corank-pool-bound}\textbf{\color{ink}Lemma G.1.}\enspace Suppose $|X||Y| \geq 2^{r - u^{6}}$. The original labelled matrix admits a description consisting of

\begin{enumerate}
\item at most $ru^{O{(1)}}$ bits specifying two finite sets and a reconstruction rule,
\item one element per row from the first set, and one per column from the second.
\end{enumerate}

The sizes of the two sets are at most $\left( {1 + n^{- 2}} \right)|X|$ and $\left( {1 + n^{- 2}} \right)|Y|$ respectively.
\end{fmstatement}

\textbf{Finding two large subsets.} We first obtain $X_{0},Y_{0}$ with constant pairing and

\begin{equation*}
\FMdisplay{3654}{0pt}{\log_{2}\left| X_{0} \right| + \log_{2}\left| Y_{0} \right| \geq r - O\left( u^{6} \right).}
\end{equation*}

On any nonempty subset of either side with linear span of dimension $a$ and size $2^{a - e}$, project onto $a$ independent coordinates supplied by the opposite side. Every opposite line gives a linear form on these coordinates. A largest list having two disjoint column bases has length at most $5e$ by \hyperlink{corank-two-bases}{Appendix~E.1}. Hence every form is in a fixed space of dimension at most $15e$ plus a multiple of one coordinate. The fixed space is spanned by forms giving signs, including the coordinates used in the two bases.

Put $m_{X} = \log_{2}|X|$ and similarly for $Y$. Among nonempty $Z \subseteq X$ minimize

\begin{equation*}
\FMdisplay{3663}{0pt}{d = \max\left( {m_{X} - \log_{2}|Z|,a - \log_{2}|Z|} \right),\quad a = \dim\text{span}(Z).}
\end{equation*}

Apply the observation to $Z$. Keep a largest class $Y_{1}$ using the same single coordinate. It has size at least $|Y|/r$, and its span has dimension $b \leq r - a + 15d + 1$ by restriction to the span of $Z$. Thus $b - \log_{2}\left| Y_{1} \right| = O\left( {d + u^{6}} \right)$. Grouping $X$ by the single coordinate on $Y_{1}$ in a second application gives $X_{1} \subseteq X$ of size at least $|X|/r$ whose pairing with $Y_{1}$ has rank $j = O\left( {d + u^{6}} \right)$.

A rank-$j$ sign matrix has a constant rectangle retaining a fraction $2^{- O{({\sqrt{j}\log{({2j})}})}}$ of its entries. We give the short argument below. Apply this to get $X_{0},Y_{0}$. The span of $X_{0}$ annihilates the differences of $Y_{0}$, so its dimension is at most $r - \log_{2}\left| Y_{0} \right|$ by affine projection. Minimality gives

\begin{equation*}
\FMdisplay{3682}{0pt}{d \leq O\left( {u^{6} + \sqrt{d + u^{6}}u} \right),}
\end{equation*}

hence $d = O\left( u^{6} \right)$, as required.

\textbf{Constant rectangle.} We recall the random hyperplane argument of Rothvoß \hyperlink{cite.corank-ref-Rot}{[Rot, \S{}3]} for Lovett\textquoteright{}s bound \hyperlink{cite.corank-ref-Lov}{[Lov, preprint, \S{}\S{}3\textendash{}4]}. Factor a sign matrix by vectors $p_{i},q_{j}$ in dimension $s$ equal to its rank. Maximize the determinant of a convex combination $M$ of $q_{j}q_{j}^{\top}$. The maximum is positive since the vectors span. Differentiating towards each summand gives $q_{j}^{\top}M^{- 1}q_{j} \leq s$. Also $p_{i}^{\top}Mp_{i} = 1$. Use $M^{1/2}p_{i}$ and $M^{- 1/2}q_{j}/\sqrt{s}$, padding the latter to unit length in an extra coordinate. Two such vectors have inner product $\pm 1/\sqrt{s}$. A random central halfspace contains both with probability

\begin{equation*}
\FMdisplay{3693}{0pt}{p_{\pm} = 1/4 \pm \arcsin\left( {1/\sqrt{s}} \right)/\left( {2\pi} \right)}
\end{equation*}

by the angle in their plane. Assume at least half the entries positive. Retain the vectors lying in each of $l = O\left( {\sqrt{s}\log\left( {2s} \right)} \right)$ independent such halfspaces, taking $\left( {p_{-}/p_{+}} \right)^{l} \leq 1/\left( {16s} \right)$. The expected number of positives retained minus $8s$ times the number of negatives is at least $p_{+}^{l}/4$ times the original area. For a rectangle attaining this bound discard rows with at least a fraction $1/\left( {2s} \right)$ negative. At least half the rows remain. On at least half the columns a basis of these rows is all positive. Every remaining row is constant there and must be positive.

\textbf{Single coordinates on two subsets.} Apply the initial observation to $X_{0}$, for which $e = O\left( u^{6} \right)$ by projection and orthogonality. Fix the signs on the generators of the fixed space to their most frequent joint values. Do the same independently on $Y_{0}$. The resulting subsets $X_{\ast},Y_{\ast}$ still have product at least $2^{r - O{(u^{6})}}$. On $X_{\ast}$ each opposite line is constant or a signed coordinate, since it is affine in one sign.

Let $D,E$ be the spans of differences in $X_{\ast},Y_{\ast}$ respectively, with dimensions $a,b$. They are orthogonal and $c = r - a - b = O\left( u^{6} \right)$. Choose observed columns $y_{1},\ldots,y_{a}$ restricting to a basis on $D$, and observed rows $x_{1},\ldots,x_{b}$ similarly on $E$. This is possible since the original matrix has rank $r$. Write $\lambda_{y},\mu_{x}$ for the column vectors of coefficients in these respective bases. Each list of possible coefficient vectors is contained in the union of zero, the signed unit vectors and at most $O\left( u^{6} \right)$ further vectors. Indeed on $X_{\ast}$ there were at most $\dim\text{span}\left( X_{0} \right) \leq a + O\left( u^{6} \right)$ coordinate directions up to sign, and similarly on $Y_{\ast}$.

\textbf{Short coefficients.} Every entry of the further vectors is a short rational. For $\lambda = \lambda_{y}$, on at least $2^{a - O{(u^{6})}}$ affinely spanning inputs $S = \left( {x \cdot y_{j}} \right)_{j \leq a}$ with $x \in X_{\ast}$ we have $\lambda^{\top}S + \text{const} = \pm 1$. Take a maximal sublist of its coefficients admitting no nonzero relation with coefficients in $\left\{ {0, \pm 1} \right\}$. If its length is $h$, the sums over those $h$ signs are distinct. Fixing all other signs leaves at most two possibilities, so $h = O\left( u^{6} \right)$. Each coefficient is a ternary combination of this list by maximality. Substitute these expressions and solve for the $h$ numbers and the constant. The system has full column rank by affine spanning and the identity rows on the list. Its entries are integers of size at most $a + 1$, giving the claim by determinants. All coefficients on both sides therefore have a common short denominator, by multiplying denominators for the short lists of generators.

\textbf{Coordinates for reconstruction.} Put

\begin{equation*}
\FMdisplay{3730}{0pt}{x' = x - \sum\limits_{i}\mu_{x,i}x_{i},\quad y' = y - \sum\limits_{j}\lambda_{y,j}y_{j}.}
\end{equation*}

These vectors belong to $E^{\perp},D^{\perp}$ respectively. Their pairing has kernels $D,E$ on the two spaces, and rank $c$. The corrected observed vectors span the two spaces, since correction is a projection and the observed lines span at rank $r$. Choose $c$ on each side forming bases modulo the kernels, with pairing matrix $G$. Write $v_{x}$ for the $c$ pairings of $x'$ with the second basis, $w_{y}$ for those of the first with $y'$, as column vectors. Put

\begin{equation*}
\FMdisplay{3742}{0pt}{S_{x} = \left( {x \cdot y_{j}} \right)_{j},\quad T_{y} = \left( {x_{i} \cdot y} \right)_{i},\quad A = \left( {x_{i} \cdot y_{j}} \right)_{ij}.}
\end{equation*}

Then

\begin{equation*}
\FMdisplay{3743}{0pt}{x \cdot y = \lambda_{y}^{\top}S_{x} + \mu_{x}^{\top}T_{y} - \mu_{x}^{\top}A\lambda_{y} + v_{x}^{\top}G^{- 1}w_{y}.}
\end{equation*}

Omit the last term at $c = 0$. The entries of $G,G^{- 1},v_{x},w_{y}$ are short rationals by expansion in signs with the common denominator above and inversion in dimension $c$.

The coordinates $\left( {\mu_{x},v_{x},S_{x}} \right)$ give a linear isomorphism on the ambient space. Indeed zero in the first two puts $x$ in $D$, where the last coordinates distinguish vectors. Likewise use $\left( {\lambda_{y},w_{y},T_{y}} \right)$ on the other side. Take the chosen observed rows and columns with their actual signs. Store the lists of possible coefficient vectors (using just indices for unit vectors), $G$ and the ordered positions of these lines in $ru^{O{(1)}}$ bits. Crucially $A$ comes from the words $S_{x_{i}}$ of the chosen rows and costs no further bits.

\textbf{Keeping few tests.} For each fixed $\mu = \mu_{x}$, allow all short vectors $v$ up to a common polynomial bit bound as above, and all sign words $S$ of length $a$. The exact tests indexed by $y \in Y$ are

\begin{equation*}
\FMdisplay{3760}{0pt}{\left( {\lambda_{y}^{\top}S + f_{y}(v)} \right)^{2} = 1,\quad f_{y}(v) = \mu^{\top}T_{y} - \mu^{\top}A\lambda_{y} + v^{\top}G^{- 1}w_{y}.}
\end{equation*}

The affine functions have short coefficients. By completeness and the isomorphism, taking the union of the passing triples over $\mu$ gives exactly the row set.

Group the tests by $\lambda_{y}$ up to sign, reversing the whole form if needed. For each group that we keep, choose a basis from the test polynomials after subtracting one and store its numerical coefficients including the contributions from $A$, treating $\lambda_{y}^{\top}S$ as a single variable along with $v$. This takes a short description since the degree is two in $c + 1$ variables. Keep every group except possibly the signed unit vectors. For the unit vector groups we use the following selection.

Choose a basis from among the affine functions $f_{y}$ in the remaining unit groups and keep all groups it meets. Remove those groups and repeat for $N$ rounds, with $N$ a sufficiently large fixed power of $\left\lceil u \right\rceil$. This keeps at most $\left( {c + 1} \right)N$ unit groups. If some omitted test fails on a word passing the retained tests, then its $f_{y}(v)$ is nonzero. In each round some basis member must therefore be nonzero at $v$. Each such member forces at most one value of the corresponding sign $S_{j}$, since adding a nonzero shift cannot preserve both signs. The rounds use disjoint coordinates. For fixed $\mu,v$ this leaves at most $2^{a - N}$ spurious words, since the coordinates forced depend only on $\mu,v$. There are at most $2^{u^{O{(1)}}}$ choices of $\mu,v$ with exponent independent of $N$. Choose $N$ to absorb these and the $O\left( u^{6} \right)$ loss in $|X| \geq \left| X_{\ast} \right| \geq 2^{a - O{(u^{6})}}$, leaving at most $n^{- 2}|X|$ extra words.

This costs a short description per $\mu$, hence $ru^{O{(1)}}$ bits in all. Repeat for columns. The stored tests define both sets before we read any words, even though the full matrix $A$ is supplied only by the words. This proves \hyperlink{corank-pool-bound}{Lemma G.1}.\unskip\nobreak\hfill\(\square\)

\subsection[G.2 Counting the remaining matrices]{\FMtarget{corank-bridge-count}G.2\enspace{}Counting the remaining matrices}

Take $g < \xi n$ and $n^{1/3}/2 \leq r \leq \sqrt{n}u^{2}$. In particular $m \sim n$. At exact rank $r$ we bound the part outside the six prescriptions by $O\left( {\exp\left( {- cr} \right)J_{\ast}} \right)$. Write $a \geq b$ for the two completed type counts, now up to sign, and $U = 2^{r - 1}$. We need only $b > r$. By occupancy in \hyperlink{corank-crossover}{Appendix~C.2},

\begin{equation*}
\FMdisplay{3797}{0pt}{F \sim \frac{r^{m}U^{n}}{2^{r}r!},\quad\frac{J_{\ast}}{F} \sim 4nr2^{- r - g}\left( {1 - 1/r} \right)^{m} = 2^{- o{(n)}}.}
\end{equation*}

\textbf{Products at most $3\left( {r + 1} \right)U/4$.} If $4ab < 2^{r - u^{6}}$ sum over the $2^{O{({r^{2}u})}}$ tables in \hyperlink{corank-table-code}{Appendix~D.1}, each contributing at most $a^{n}b^{m}$. The loss of at least $mu^{6}$ bits from $r^{m}U^{n}$ absorbs $O\left( {r^{2}u} \right) = O\left( {nu^{5}} \right)$. Otherwise \hyperlink{corank-pool-bound}{Lemma G.1} bounds the normalized count by

\begin{equation*}
\FMdisplay{3805}{0pt}{2^{ru^{O{(1)}}}\left( {1 + n^{- 2}} \right)^{m + n}\left( {3\left( {r + 1} \right)U/4} \right)^{m}U^{g} = 2^{- \mathrm{\Omega}{(n)}}F,}
\end{equation*}

since $ru^{O{(1)}} = o(n)$. Here division by $2^{m + n}$ removes the two signs included in each set.

\textbf{Larger products.} By \hyperlink{corank-group-lemma}{Lemma D.1} there are $q$ groups and $z = r - q \geq 1$ extra signs. Let $t$ count groups fixing at least one sign. With $C = 2^{q - 1}$,

\begin{equation*}
\FMdisplay{3812}{0pt}{b \leq \left( {q - t/2} \right)2^{z},\quad a \leq C + z2^{t},\quad 2t < q - 3,\quad q \geq 2r/3.}
\end{equation*}

Indeed $4b > 3\left( {q + 1} \right)2^{z}$ gives the third bound, and the last follows from \hyperlink{corank-groups}{Appendix~D.2}. The number of tables at fixed $z,t$ is at most $\binom{q}{t}2^{zt}$ per orientation.

Each of the $z$ extra signs must be read by at least one exceptional line, by rank. For $z = 1$ an uncovered matrix must use at least two exceptional lines counted with multiplicity. A single one would leave exactly $r - 1$ independent types on the opposite side after deletion, giving $J_{\ast}$ or its transpose. Mark $p = \max\left( {z,2} \right)$ occurrences. For $z \geq 2$ mark one for each sign in index order. For $z = 1$ mark an ordered pair of distinct positions, allowing repeated types. Each mark has at most $2^{t}$ choices of type.

There are at least $2^{q}\left( {q - t} \right)!$ descriptions of each labelled matrix in a fixed table. Permute the groups fixing no signs and independently reverse each group\textquoteright{}s columns, multiplying all varying signs in that group by the same reversal. On ordinary rows change the corresponding group signs and on exceptional rows change the constants in groups fixing the sign they read. Adjust line orientations throughout. An absent group would leave at most $q - 1$ group indicators and $z$ extra coordinates, contradicting rank. The action is therefore free since both group labels and column signs are recorded.

Thus at fixed $z,t$ the normalized count, allowing both placements, is at most the maximum over the tables of

\begin{equation*}
\FMdisplay{3828}{0pt}{2\binom{q}{t}2^{zt}\frac{n^{p}2^{tp}a^{n - p}b^{m}}{2^{q}\left( {q - t} \right)!}.}
\end{equation*}

Here we used $a \geq b$ even when the side with $a$ types has fewer positions. Use $\left( {a/C} \right)^{n} \leq 1 + o(1)$, $r!/\left( {q - t} \right)! \leq r^{z + t}$ and $C2^{z} = U$. Then the base-two logarithm relative to $J_{\ast}$ is at most

\begin{equation*}
\FMdisplay{3835}{0pt}{r - p\left( {q - 1 - 2t} \right) + O\left( {\left( {z + t} \right)u} \right) + m\log_{2}\frac{q - t/2}{r - 1}.}
\end{equation*}

We dropped the nonpositive term $- \left( {z - 1} \right)g$. Since $z \geq 1$,

\begin{equation*}
\FMdisplay{3838}{0pt}{m\log_{2}\frac{q - t/2}{r - 1} \leq - \frac{m\left( {z + t - 1} \right)}{2\left( {r - 1} \right)\log 2}.}
\end{equation*}

For $z + t \geq 2$ this absorbs $O\left( {\left( {z + t} \right)u} \right)$ since $m/r$ grows faster than $u$. At $z + t = 1$ the latter cost is only $O(u)$. If $z + t \geq r/32$, the logarithm saves order $m$ and $q - 1 - 2t > 0$. Otherwise $q - 1 - 2t \geq 15r/16 - 1$ and $p \geq 2$, saving at least $7r/8 - 2$ bits before the error term. Summing over at most $r^{2}$ pairs proves the bound.

\textbf{Adding the prescriptions.} The successes and overlaps of \hyperlink{corank-proportional-finish}{Appendix~F.4} apply unchanged since $n - r \geq \xi n$, $r \geq n^{1/3}/2$ and $n\log n = o\left( {r\left( {n - r} \right)} \right)$. Here $H/F = 2^{- \mathrm{\Omega}{(n)}}$, and the transposed corrections on proper rectangles are negligible by occupancy. Retain both copy terms. For $r \geq n^{1/3}$ sum down to $r/2$ as there. At ranks $j < r/2$, choosing spanning rows and projecting costs at most $n + 2nj$ bits before normalization, at most $nr$ by integrality. This suffices since $2^{m + n}F \geq 2^{nr + \mathrm{\Omega}{({n\log n})}}$. For $r \geq n^{1/3}$ and $g \geq \xi n$ use \hyperlink{corank-wide-second}{Theorem 12.2}. The same Stirling ratio bound as in \hyperlink{corank-proportional-finish}{Appendix~F.4} makes the transposed prescriptions negligible since $gr$ dominates $g\log n + n/r$.

Finally take $2u \leq r < n^{1/3}$ and $k \geq Ln/u$. Now \hyperlink{corank-second-count}{Theorem C.1} applies. With $h = r - 1$, $B = 2^{r - 2}$ and either placement $x,y$, the ratio of its opposite-pair term to the exceptional-column term is

\begin{equation*}
\FMdisplay{3871}{0pt}{\frac{J\left( {x,y} \right)}{J_{\ast}\left( {x,y} \right)} = \frac{\left( {2h} \right)!S\left( {x,2h} \right)}{2^{x}h!S\left( {x,h} \right)}\frac{\left( {B + 1} \right)^{y} - B^{y}}{yB^{y - 1}}.}
\end{equation*}

The first factor is $1 + O\left( {\exp\left( {- cm/r} \right)} \right)$ by occupancy and the second is $1 + O\left( {n/B} \right) = 1 + O\left( {\exp\left( {- cr} \right)} \right)$. This gives the same six counts. In all the added ranges \hyperlink{corank-wide-transition}{\S{}12.6} and occupancy give $\left( {H + J_{\ast}} \right)/F = O\left( {\exp\left( {- cr} \right)} \right)$ and $F^{\top}/F = O\left( {\exp\left( {- cr} \right)} \right)$ for $g \geq 1$, even when $r$ is only logarithmic.

\textbf{Sampling.} Put $Q = F + F^{\top}$. Subtraction of the count with both type counts above $r$ from the exact count leaves $Q + O\left( {\exp\left( {- cr} \right)R} \right)$ distinct copy matrices of rank $r$, in the same normalization. Keep one successful prescription per such matrix. This discards at most $O\left( {\exp\left( {- cr} \right)R} \right)$ prescription mass, including failures and repeats. The uniform law on the retained prescriptions gives the uniform law on these matrices, whose complement under either rank conditioning has mass $O\left( {R/Q} \right)$. The uniform choice among all prescriptions uses equal orientation weights on squares. On proper rectangles the transposed weight is $O\left( {\exp\left( {- cr} \right)} \right)$. This proves the sampling assertion.\unskip\nobreak\hfill\(\square\)

\section[H Copies at small deficiency]{\FMtarget{corank-few-proof}H\enspace{}Copies at small deficiency}

We prove \hyperlink{corank-few-count}{Theorem 12.4}. Reduction modulo three keeps the two signs distinct. It also gives a simple alternative for a system of short relations. Either each pivot is a signed copy, or the system loses a fixed fraction of its mass on every trial. We first bound the cost of the remaining rank loss when all short relations have been used.

\subsection[H.1 Several normals on a rectangle]{\FMtarget{corank-few-normals}H.1\enspace{}Several normals on a rectangle}

Fix $0 < \varepsilon \leq 1/32$. Take $W = C_{\ast}k$ with a sufficiently large integer $C_{\ast}$, and $1 \leq k \leq cn$ with $c > 0$ sufficiently small, in that order. We take $C_{\ast} \geq 2$ and $W \leq n/4$. All bounds are uniform as $c$ decreases. Call a nonzero kernel vector modulo three \emph{short} if its weight is at most $W$. Take

\begin{equation*}
\FMdisplay{3895}{0pt}{n/2 \leq N \leq n,\quad 1 \leq d \leq k,\quad 0 \leq u \leq 2d.}
\end{equation*}

For an $\left( {N + u} \right) \times N$ matrix $Y$ of independent fair signs, even with arbitrary fixed integer translates of its entries,

\begin{equation*}
\FMdisplay{3898}{0pt}{\Pr\left( {\operatorname{rank}Y \leq N - d,\text{no short right relation}} \right) \leq 2^{- {({1 - 4\varepsilon})}N{({d + u})}}.}
\end{equation*}

\textbf{Changing the prime.} Use \hyperlink{corank-lifting}{\S{}5} with $D = {\mathbb{Z}}/3^{J}{\mathbb{Z}}$,

\begin{equation*}
\FMdisplay{3900}{0pt}{J = \left\lfloor \frac{\left( {1 - \varepsilon} \right)N}{d\log_{2}3} \right\rfloor,\quad U = D^{d}.}
\end{equation*}

The construction works unchanged for an integer rectangle, clearing denominators, dividing out powers of three and normalizing a unit at each step. It gives a graph $V:U\rightarrow D^{N}$ annihilated by $Y$, with the identity on $d$ pivots. Every nonzero $Vz$ has weight above $W$, since multiplying to order three gives a relation modulo three on at most its support.

Fix the pivots and order the nonpivots by position. As in \hyperlink{corank-crossing}{\S{}7}, for $P \leq U$ take $G = \text{Hom}\left( {P,D} \right)$ of order $g = |P|$. A graph on $P$ has fixed pivot maps and $N - d$ arbitrary maps $v_{i} \in G$. Let $\pi_{\ast}$ be the largest atom of $\sum_{i}x_{i}v_{i}$ for fair bits $x_{i}$, including the pivots. Each row annihilates the graph with probability at most $\pi_{\ast}$, since a sign is $2x_{i} - 1$ and two is a unit. The largest atom can only increase on restriction to a subgroup.

The proof of \hyperlink{corank-smooth}{Lemma 6.1} works for groups killed by $3^{J}$. Use mask rank modulo three in both moments. An invertible minor still gives independent uniform sums, and an $i$-dimensional span contains at most $2^{i}$ bit masks by projection, as in \hyperlink{corank-rectangles}{\S{}10}. Thus the same bounds hold for dependent masks.

\textbf{Quiet graphs.} Put $L = 12$, $m_{0} = \left\lfloor {\varepsilon N/8} \right\rfloor$ and $h = N - d - m_{0}$. Call a graph quiet if it satisfies the two conditions of \hyperlink{corank-smoothing}{\S{}6}, using the first $h$ nonpivots as prefix and

\begin{equation*}
\FMdisplay{3924}{0pt}{\mathcal{L} = P\left\lbrack 3^{L} \right\rbrack \smallsetminus \left\{ 0 \right\},\quad\delta = \varepsilon/4,\quad H = Cd,}
\end{equation*}

where $P\left\lbrack 3^{L} \right\rbrack$ denotes the elements killed by $3^{L}$, indexing characters as in \hyperlink{corank-crossing}{\S{}7}. Use $\varepsilon/4$ also for the second error in \hyperlink{corank-smooth}{Lemma 6.1}. The first condition uses all positions, including pivots. For the full lift its sum is at most

\begin{equation*}
\FMdisplay{3928}{0pt}{3^{Ld}{\cos\left( {\pi/3^{L}} \right)}^{W} \leq \varepsilon/4}
\end{equation*}

for $C_{\ast}$ large. Quietness persists on restriction.

Among graphs on each $P$ the fraction quiet with $g\pi_{\ast} > b = 1 + \varepsilon/2$ is at most $2^{- 20Nd}$. Indeed take $A = Cd$, $a = m_{0}$ and $s = \left\lfloor {m_{0}/2} \right\rfloor$ in \hyperlink{corank-smooth}{Lemma 6.1}. We have $h - a \geq \log_{2}g + s$ and

\begin{equation*}
\FMdisplay{3937}{0pt}{2^{s - m_{0}}\left( {2^{Cd} + 1 + 3^{Ld}} \right) \leq \varepsilon/8}
\end{equation*}

for small enough $c$. Both $s$ and $h - \log_{2}g$ exceed $\varepsilon N/32$, and $a/h \geq \varepsilon/16$. Thus a sufficiently large $C = C(\varepsilon)$ gives the fraction claimed, taking $c$ small after $C$. If an annihilated quiet graph exceeds this threshold, follow its restrictions from the trivial subgroup in index-three steps. The first crossing has $b < g\pi_{\ast} \leq 3b$. There are at most ${{|U|}}^{d} \leq 2^{Nd}$ subgroups by generation. For each the cost of such a crossing with annihilation is at most

\begin{equation*}
\FMdisplay{3948}{0pt}{g^{N - d}2^{- 20Nd}\left( {3b/g} \right)^{N + u} \leq 2^{- 16Nd}.}
\end{equation*}

\textbf{Deficient directions.} Take $c$ small enough that $J \geq L$. Outside the crossing event, take $P$ maximal with quiet restriction containing $U\left\lbrack 3^{L} \right\rbrack$, which itself is quiet. As in \hyperlink{corank-crossing}{\S{}7} the $3^{d}$ points killed by three force $d$ cyclic factors, and the $3^{Ld}$ killed by $3^{L}$ force their lengths to be at least $L$. For each possible $P$ fix cyclic generators $u_{j}$ of orders $3^{r_{j}}$, $L \leq r_{j} \leq J$. Let $I = \left\{ {j:r_{j} < J} \right\}$, $l = |I|$. For each $j \in I$ take $y_{j} \in U$ with $3y_{j} = u_{j}$, possible since $r_{j} < J$. As $u_{j} \notin 3P$, adjoining $y_{j}$ triples $P$. Some $w_{j}$ in the extension fails the prefix test, so

\begin{equation*}
\FMdisplay{3972}{0pt}{z_{j} = 3w_{j} \in \pm u_{j} + 3P.}
\end{equation*}

For fixed such $z_{j}$, at each nonpivot the evaluations $v_{i}\left( z_{j} \right)$ in a uniform graph are conditionally independent on shifted grids of $3^{L}$ points as in \hyperlink{corank-price}{\S{}8}. Indeed after conditioning modulo maps into $D\left\lbrack 3^{L} \right\rbrack$, the selected coefficient minor is diagonal with unit entries modulo three.

For $x \in D$ write $\theta(x)$ for the distance of $x/3^{J}$ to an integer. Then

\begin{equation*}
\FMdisplay{3980}{0pt}{\left| {\cos\left( {\pi\theta(y)} \right)} \right|^{T} \leq {\cos\left( {\pi\theta\left( {3y} \right)/3} \right)}^{T}.}
\end{equation*}

The right side as a function of $3y$ averages at most $2 \cdot 3^{- L}$ on any shifted grid for a fixed large $T$. All but at most one grid point have distance at least $3^{- L}/2$. Now $V\left( w_{j} \right)$ gives a prefix product above $2^{- Cd}$ and tripling each argument gives the evaluations at $z_{j}$. Thus for fixed projected witnesses the graph fraction is at most

\begin{equation*}
\FMdisplay{3988}{0pt}{\left( {2^{TCd}\left( {2 \cdot 3^{- L}} \right)^{h}} \right)^{l} \leq 2^{- 10Nl}}
\end{equation*}

by Markov\textquoteright{}s inequality over the prefix, using $TCd \leq N$ and $h \geq 3N/4$. This count imposes no other tests.

Write $g = 3^{Jd - \mathrm{\Delta}}$, so $\mathrm{\Delta} \leq Jl$. As in \hyperlink{corank-summing}{\S{}9} there are at most $\left( {J + 1} \right)^{d}2^{Nl}$ subgroups for this $l$, by specifying the quotient type and generator images. The projected witnesses have at most $g^{l} \leq 2^{Nl}$ choices. The graph count times annihilation cost before the witness saving is bounded by

\begin{equation*}
\FMdisplay{3996}{0pt}{g^{N - d}\left( {b/g} \right)^{N + u} \leq b^{N + u}3^{- Jd{({d + u})}}2^{3Nl}.}
\end{equation*}

The witness saving pays all three losses even after summing in $l$. Summing and allowing pivot choices gives at most

\begin{equation*}
\FMdisplay{3998}{0pt}{N^{d}\left( {2^{- 15Nd} + 2\left( {J + 1} \right)^{d}b^{N + u}3^{- Jd{({d + u})}}} \right).}
\end{equation*}

This proves the estimate since $Jd\log_{2}3 \geq \left( {1 - 2\varepsilon} \right)N$, $\log_{2}b \leq \varepsilon$ and $d\log N = o\left( {Nd} \right)$.

\subsubsection[H.1.1 A sharper bound at fixed depth]{\FMtarget{corank-order-normals}H.1.1 A sharper bound at fixed depth}

Keep $d,u,N$ as in \hyperlink{corank-few-normals}{Appendix~H.1}. We need two variants, first for one missing dimension and later for \hyperlink{corank-orders}{Theorem 12.8}. Fix $R \geq 2$ and allow $0 \leq u \leq Rd$. The translates may be rational with denominator prime to three. Clear a common denominator in constructing the lift, then cancel that unit in each test. The sign probabilities are unchanged and the atom bound is uniform in the target.

\begin{enumerate}
\item The estimate with fixed $\varepsilon$ holds as stated for the larger range of $u$, with constants depending on $R$. We may take any short weight cutoff $W \geq C_{\ast}d$.
\item For $d$ bounded we can take $W \geq C_{0}\left\lceil {\log_{2}n} \right\rceil$ and obtain

\begin{equation*}
\FMtarget{corank-few-tight}\FMdisplay{4011}{3.9em}{2^{- N{({d + u})} + O{(\sqrt{N})}}} \tag*{(63)}
\end{equation*}
for the upper bound, with $C_{0}$ sufficiently large depending on $R$ and the bound on $d$.
\end{enumerate}

Here are the parameter details. Increase $L$ to $\left\lceil R \right\rceil + 12$ and fix the grid exponent $T \geq 1$ accordingly. For fixed $\varepsilon$, increase $C$ in the proof of \hyperlink{corank-few-normals}{Appendix~H.1} to give a quiet exceptional fraction at most $2^{- {({R + 20})}Nd}$. Indeed both negative exponents in \hyperlink{corank-smooth}{Lemma 6.1} grow at least as a constant times $CNd$ before losses $O(N)$ for fixed $\varepsilon$, taking $d/N$ sufficiently small after $C$. Require also $u \leq N/4$, $J \geq L$ and $TCd \leq N$. At the first crossing $\left( {3b} \right)^{N + u} \leq 2^{3N}$. Summing over at most $2^{Nd}$ subgroups gives $2^{- {({R + 16})}Nd}$ as an upper bound before the pivot choices. For each deficient direction the grid test saves at least

\begin{equation*}
\FMdisplay{4032}{0pt}{h'\left( {L\log_{2}3 - 1} \right) - N \geq \left( {R + 8} \right)N}
\end{equation*}

bits where $h' \geq 3N/4$ is the prefix length. The loss from shortening a cyclic factor is at most $J\left( {d + u} \right)\log_{2}3 \leq \left( {1 + R} \right)N$ bits. The count of subgroups and projected witnesses costs another $2N$ bits per direction apart from the common factor $\left( {J + 1} \right)^{d}$. This proves the first variant by the same summation.

For the second take $\varepsilon = M/\sqrt{N}$ with $M$ a sufficiently large constant. The low-order character sum is at most $\varepsilon/4$ for $C_{0}$ large. Keep $m_{0} = \left\lfloor {\varepsilon N/8} \right\rfloor$ and use in \hyperlink{corank-smooth}{Lemma 6.1}, with both tolerances $\varepsilon/4$,

\begin{equation*}
\FMdisplay{4043}{0pt}{a = m_{0},\quad s = \left\lfloor {m_{0}/2} \right\rfloor,\quad A = m_{0}/4,\quad H = N/\left( {2T} \right).}
\end{equation*}

Use this $H$ also for the prefix test in the deficient directions. Here $h' - \log_{2}g \geq \varepsilon N - d - m_{0}$, and $m_{0} - s - A$ grows at least as a constant times $\sqrt{N}$. Dividing $A\left\lfloor {h' - \log_{2}g} \right\rfloor$ and $2Has/h'$ by $N$ gives lower limits at least $7M^{2}/256$ and $M^{2}/\left( {128T} \right)$. The loss $O\left( {s\log\left( {1/\varepsilon} \right)} \right)$ is $o(N)$. Thus we obtain the same quiet exceptional fraction by increasing $M$, while $TH \leq N$ in the grid test. Finally $Jd\log_{2}3 = N - O\left( \sqrt{N} \right)$ and $N\log\left( {1 + \varepsilon} \right) = O\left( \sqrt{N} \right)$, giving \hyperlink{corank-few-tight}{(63)}.

\textbf{One normal.} We will need one more conclusion \emph{before} summing full quiet graphs. Take $R = 2,d = 1,u = 0$ in the second variant. Except with probability at most $2^{- 3N}$, every primitive integer right normal $v$ with more than $W$ nonzero coordinates modulo three satisfies

\begin{equation*}
\FMtarget{corank-normal-price}\FMdisplay{4063}{3.9em}{\sup\limits_{z}\Pr\left( {\sum\limits_{i}v_{i}Y_{i} = z} \right) \leq 2^{- N + O{(\sqrt{N})}}} \tag*{(64)}
\end{equation*}

for independent fair signs $Y_{i}$.

Indeed reduce $v$ modulo $3^{J}$ and normalize a unit pivot. The weight bound gives the low-order test for this graph. A first crossing costs at most $2^{- 18N}$ before pivot choices. On a proper maximal quiet subgroup the one deficient direction saves $10N$ bits, against at most $3N$ for shortening and $2N$ for subgroup and witness choices, apart from polynomial factors and $b^{N} = 2^{O{(\sqrt{N})}}$. On every remaining graph the maximum atom modulo $3^{J}$ is at most $b/3^{J}$. This bounds each exact sign atom since two is a unit.

\subsubsection[H.1.2 Exposing short relations]{\FMtarget{corank-long-elimination}H.1.2 Exposing short relations}

Fix a positive integer $h$. Let $1 \leq u \leq h$ and $q = u + 1$. Choose $D$ large enough that $2^{- z}\binom{z}{\left\lfloor {z/2} \right\rfloor} \leq 2^{- h - 1}$ for all $z > D$. For at most $N - u$ independent fair sign rows of length $N$, the chance of dependence over the reals with no dependence on at most $D$ rows is at most

\begin{equation*}
\FMtarget{corank-long-row}\FMdisplay{4083}{3.9em}{2^{- qN + O{(\sqrt{N})}}.} \tag*{(65)}
\end{equation*}

Put $w = C_{0}\left\lceil {\log_{2}N} \right\rceil$ as in \hyperlink{corank-few-tight}{(63)}. First count minimal real dependences on $z$ rows with $D < z \leq uw$. List their positions and a nonsingular $\left( {z - 1} \right)$-minor with its entries and the dependent row there. This determines the relation at cost $O\left( {\log^{2}N} \right)$ bits. After orienting coefficients positively, the solutions on signs form an antichain. The maximal chain bound in \hyperlink{corank-complete-templates}{Appendix~C.4} gives success probability at most $2^{- q}$ on each other column.

Otherwise pad to $N - u$ rows preserving absence of real dependences through $uw$. At a first failure the new row lies in the span of fewer than $uw$ previous ones, with conditional probability at most $2^{- N + O{({\log^{2}N})}}$ even after summing over their positions and the padding steps, by projection. It suffices to bound the padded event.

We now expose up to $q$ short modular relations successively. After deleting $z$ rows and $z$ columns the residual array must still have dependent rows. Its entries are fresh signs with fixed translates of denominator prime to three. If there is no modular row relation on at most $w$ positions, apply \hyperlink{corank-few-tight}{(63)} on the transpose with $d = 1$ and excess $u$. This gives \hyperlink{corank-long-row}{(65)} since $z = O\left( {\log N} \right)$.

For a specified modular relation on $b \leq w$ rows pay $2^{- {({N - z})}}$ by matching one entry in each column. If this is the $q$th such payment stop. Otherwise $z + b \leq uw$. The selected rows must be independent over the reals, since a dependence lifts with at most the $z$ earlier rows. Expose just these $b$ rows. On them choose a nonsingular column minor of order $b$ minimizing the exponent of three in its determinant, breaking ties by position. Express the other columns on these rows in the chosen basis. By Cramer\textquoteright{}s rule all coefficients have denominators prime to three. Expose the remaining entries of the chosen columns. Subtract the same combinations from the full columns and delete the $b$ rows and the chosen columns. This leaves independent signs with translates of the same kind.

Indeed the rank drops by exactly $b$. A dependence among residual rows lifts by adding a combination of the deleted rows that cancels the chosen columns, and hence lifts through all previous steps. We used no conditioning on the overall rank or on which relation occurs first. Summing over specified relations and their positions costs $O\left( {\log^{2}N} \right)$ bits in all. Either \hyperlink{corank-few-tight}{(63)} applies at some stage or the $q$ payments give \hyperlink{corank-long-row}{(65)}.

\subsection[H.2 Counting systems of short relations]{\FMtarget{corank-few-systems}H.2\enspace{}Counting systems of short relations}

Put $U_{0} = k\log\left( {\exp(1)n/k} \right)$. We may make $U_{0}/n$ uniformly small by decreasing $c$. Consider spans of $l \leq k + 1$ independent short vectors on $M \leq n$ positions. Solve their equations for $l$ pivots, giving forms in $M - l$ free variables. Let $t$ be the largest number of these forms for which two disjoint sets of $t$ coordinates each give an invertible coefficient matrix. With $f = \max\left( {1,M - l} \right)$, for each $t$ we have

\begin{equation*}
\FMdisplay{4123}{0pt}{\text{number of systems} \leq f^{l}\exp\left( {O\left( {\left( {t + 1} \right)U_{0}} \right)} \right),\quad\text{mass on one sign word} \leq 2^{- l - t/5}.}
\end{equation*}

Indeed the two arguments of \hyperlink{corank-two-bases}{Appendix~E.1} apply over ${\mathbb{F}}_{3}$. The difference law still has three distinct values of masses $1/4,1/2,1/4$, so the chosen $t$ outputs are signs with probability at most $\left( {3/4} \right)^{t/2}$. Matching all pivots costs a further $2^{- l}$. Every other form lies in the span of the chosen forms and their $2t$ basis coordinates plus a multiple of one coordinate. This follows by the same two subtractions on the disjoint bases.

Record the pivots, the chosen forms\textquoteright{} indices and both bases as sets, at cost $O\left( U_{0} \right)$ bits by the binomial estimate in \hyperlink{corank-short-lists}{\S{}5.2}. The single extra positions cost at most $f^{l}$ choices, using a zero coefficient when unnecessary. Off these and the basis coordinates the forms have rank at most $t$. Their restrictions are spanned by the restrictions of the original short vectors, since elimination only changes the row basis. Record at most $t$ such restricted vectors at $O\left( U_{0} \right)$ bits each by the same binomial bound and the two choices per nonzero entry. The chosen forms are now specified by coefficients in this span and entries on the omitted free positions. Together with the coefficients of the remaining forms this costs $O\left( {k\left( {t + 1} \right)} \right)$ bits, proving the count.

When $t = 0$ each form is zero or a signed coordinate. A zero output rules out the system, and the others give actual signed copies. Thus $k$ independent short row relations on our $m \times n$ matrix, outside the copy prescriptions of \hyperlink{corank-wide-count}{Theorem 12.1}, cost at most

\begin{equation*}
\FMdisplay{4139}{0pt}{\left( {m - k} \right)^{k}2^{- nk}\exp\left( {- \mathrm{\Omega}(n)} \right)}
\end{equation*}

by summing the bounds for $t \geq 1$. On squares the same holds for columns.

\subsection[H.3 Deleting pivots and testing two strips]{\FMtarget{corank-few-strips}H.3\enspace{}Deleting pivots and testing two strips}

First consider a square of rank at most $n - k$ with both short relation spans of dimensions below $k$. We show for $k \geq 2$ that this costs at most

\begin{equation*}
\FMdisplay{4144}{0pt}{n^{k}2^{- nk}\exp\left( {- \mathrm{\Omega}(n)} \right).}
\end{equation*}

Fix both spans and their pivots. Transpose if needed so the row and column dimensions $d_{1},d_{2}$ satisfy

\begin{equation*}
\FMdisplay{4146}{0pt}{1 \leq a = k - d_{1} \leq b = k - d_{2}.}
\end{equation*}

Delete the pivot rows and columns. Given the remaining entries the specified relations determine the rest modulo three and hence exactly if possible, first the missing columns on retained rows, then the missing rows. The conditional cost is at most

\begin{equation*}
\FMdisplay{4147}{0pt}{2^{- n{({d_{1} + d_{2}})} + d_{1}d_{2}}.}
\end{equation*}

The remaining matrix has no short relation on either side. For instance a short row relation would extend by zeros since the deleted columns are spanned modulo three by the rest. It would belong to the specified row span but vanish at its pivots, forcing it to be zero.

Keep $n - k + b'$ columns with $b' = \min\left( {b,\max\left( {a,2} \right)} \right)$, retaining a column basis modulo three extended to a real column basis and then filling to the stated size. This is possible since a minor nonsingular modulo three is nonsingular over the reals, and the real rank is at most $n - k$. Both exclusions persist, by spanning on one side and extension by zeros on the other. Put

\begin{equation*}
\FMdisplay{4151}{0pt}{d = \left\lceil {a/2} \right\rceil,\quad N = n - k + d,\quad s = a - d,\quad t = b' - d.}
\end{equation*}

Retain an $N$-square of the reduced matrix\textquoteright{}s real rank by including a maximal nonsingular minor. All these index choices cost $\exp\left( {O\left( U_{0} \right)} \right)$. The strips of $s$ rows below and $t$ columns beside the square must separately preserve its rank. With the row strip there is no short right relation, with the column strip no short left relation, again by extension by zeros.

For fixed indices, test these necessary conditions on independent remaining entries before charging for reconstruction. Given the square let $f,g$ be the respective strip passing probabilities, both set to zero above rank $N - d$. The strips are conditionally independent. Ignore the corner. Two independent passing row strips give an $\left( {N + 2s} \right) \times N$ matrix of rank at most $N - d$ without a short right relation. Likewise after transposing for the other strip. Since $0 \leq s,t \leq d$, \hyperlink{corank-few-normals}{Appendix~H.1} gives

\begin{equation*}
\FMdisplay{4161}{0pt}{{\mathbb{E}}\left( {fg} \right) \leq \sqrt{{\mathbb{E}}f^{2}{\mathbb{E}}g^{2}} \leq 2^{- {({7/8})}N{({a + b' - d})}}.}
\end{equation*}

Put $D = a + d_{2}$. Including reconstruction, the saving in bits beyond $nk$ is at least

\begin{equation*}
\FMdisplay{4164}{0pt}{n\left( {d_{2} + \left( {7/8} \right)\left( {a + b' - d} \right) - a} \right) - O\left( {kD} \right) \geq nD/6 - O\left( {kD} \right).}
\end{equation*}

Indeed for $a \geq 2$ use $d \leq 2a/3$. For $a = 1$ either $b' = 2$ or $d_{2} = k - 1 \geq 1$.

Write $t_{1},t_{2}$ for the two counts of forms in \hyperlink{corank-few-systems}{Appendix~H.2}. If $t_{1} \leq 10D$, then $t_{2} \leq d_{2} \leq D$ and all choices cost at most

\begin{equation*}
\FMdisplay{4173}{0pt}{n^{d_{1} + d_{2}}\exp\left( {O\left( {DU_{0}} \right)} \right) \leq n^{k}\exp\left( {O\left( {D\left( {U_{0} + \log n} \right)} \right)} \right).}
\end{equation*}

This fits the saving for small $c$. If $t_{1} > 10D$, impose only the row system. Its mass bound saves $n\left( {t_{1}/5 - a} \right) \geq nt_{1}/10$ bits beyond $nk$, paying for the factor $\exp\left( {O\left( {t_{1}U_{0}} \right)} \right)$ besides $n^{k}$. Summing over the polynomially many parameters proves the claim.

\subsection[H.4 A common divisor at two positions]{H.4\enspace{}A common divisor at two positions}

On a square at deficiency one both strips are empty. We will recover two independent tests by leaving out two columns. The number of possible normal directions then depends on a common divisor of two entries of the opposite normal. This is the disk argument of \hyperlink{cite.corank-ref-RG}{[RG, proof of Theorem 15]}. We give it below with the sign atom \hyperlink{corank-normal-price}{(64)} and an elementary estimate for the common divisor. These suffice for the error in \hyperlink{corank-relative-count}{Theorem 12.7}.

As in Xie \hyperlink{cite.corank-ref-X}{[X, Lemma 7 and Proposition 2]}, passing to bits lets us use all prime powers, including powers of two. Here we only need the following two properties of a square $B$ of $d$ independent fair bit rows of length $d$. A row $v$ modulo $Q \geq 2$ is primitive if its entries generate ${\mathbb{Z}}/Q$. Write $P(v) = \Pr\left( {vX = 0\ \text{mod}\ Q} \right)$ for a fresh bit column $X$.

\begin{fmstatement}
\FMtarget{corank-bit-relations}\textbf{\color{ink}Lemma H.1 (relations on a bit square).}\enspace There are absolute constants $c,C,J > 0$ with the following property. On real invertibility, outside an event of probability $2^{- d + O{({\log^{3}d})}}$, the following hold for every primitive relation $vB = 0$ modulo $Q$.

\begin{enumerate}
\item If $Q \leq Q_{0} = 2^{cd}$ then

\begin{equation*}
\FMdisplay{4193}{0pt}{P(v) \leq \left( {1 + d^{- 2}} \right)/Q,\quad\sum\limits_{i}\log_{2}\gcd\left( {v_{i},Q} \right) \leq Cd^{3/2}.}
\end{equation*}
\item If $Q > Q_{0}$ is prime, fewer than $J$ entries of $v$ vanish modulo $Q$.
\end{enumerate}
\end{fmstatement}

\textbf{An atom bound at all moduli.} First we need a weaker atom estimate with a smaller exceptional probability. Call $Q$ admissible if no prime dividing $Q$ has a nonzero left relation on $B$ of support at most a fixed $K$. This property passes to divisors. On invertibility every prime above $K^{K/2}$ is admissible by Hadamard on a nonzero minor of the selected rows. We claim that for $K$ sufficiently large and some $c_{0} > 0$, except at cost $2^{- 4d}$ on invertibility, each primitive relation at an admissible modulus has

\begin{equation*}
\FMdisplay{4206}{0pt}{P = P(v) \leq \max\left( {2/Q,\exp\left( {- c_{0}d} \right)} \right).}
\end{equation*}

To see this, take independent $\xi_{i}$ of mass $\beta/4$ at each sign and otherwise zero, for a small fixed $\beta > 0$. Write $L = \Pr\left( {\sum_{i}\xi_{i}v_{i} = 0} \right)$ and $s(h) = \sum_{i}\left\| {hv_{i}/Q} \right\|^{2}$, where the norm is distance to an integer. Fourier inversion gives

\begin{equation*}
\FMdisplay{4212}{0pt}{P \leq \frac{1}{Q}\sum\limits_{h}\exp\left( {- 2s(h)} \right),\quad L \geq \frac{1}{Q}\sum\limits_{h}\exp\left( {- 2\pi^{2}\beta s(h)} \right).}
\end{equation*}

Indeed $\left| {\cos\left( {\pi x} \right)} \right| \leq \exp\left( {- 2\left\| x \right\|^{2}} \right)$, and $1 - \beta\sin^{2}\left( {\pi x} \right) \geq \exp\left( {- 2\pi^{2}\beta\left\| x \right\|^{2}} \right)$ for $\beta \leq 1/2$.

Fix $H = 2^{10}$, take $D$ with $H\exp\left( {- D} \right) < 1/2$ and set $T = 13H$. If $P > 2/Q$ and $L < HP$, take $S = \left\{ {h:s(h) \leq D} \right\}$. With $2\pi^{2}\beta \leq 1$, the first sum outside $S$ after division by $Q$ contributes at most $\exp\left( {- D} \right)L < P/2$, so $|S| > PQ/2 > 1$. On the sumset $TS$ the triangle inequality gives $s \leq T^{2}D$. Choose $\beta$ small enough that each auxiliary exponential there is at least one half. Then $\left| {TS} \right| \leq 2QL < 4H|S|$, so $TS$ is a subgroup. Indeed until stabilization each three additions gain at least $|S|$, since for $x \in \left( {i + 2} \right)S \smallsetminus \left( {i + 1} \right)S$ the sets $x + S,iS$ are disjoint in $\left( {i + 3} \right)S$ by symmetry.

Averaging $s$ on this subgroup shows that all but at most $K = \left\lceil {2\pi^{2}T^{2}D} \right\rceil$ entries are killed by every member. Each exception contributes at least $1/\left( {2\pi^{2}} \right)$ by averaging $1 - \cos\left( {2\pi hv_{i}/Q} \right)$. Taking a nonzero member and reducing $v$ modulo a prime dividing its order gives a nonzero relation on at most $K$ positions, contrary to admissibility.

\textbf{Encoding a violation.} If there is a violation, choose one with $Q$ minimal among admissible moduli. The auxiliary zero probabilities $L_{i}$ through position $i$ decrease from one to $L \geq HP$ by the nonnegative Fourier factors. Mark $i$ free when $L_{i} < \left( {1 - \beta/4} \right)L_{i - 1}$. Their number $r$ satisfies

\begin{equation*}
\FMdisplay{4250}{0pt}{1 \leq r \leq \tau d,\quad\tau = c_{0}/\left( {- \log\left( {1 - \beta/4} \right)} \right),}
\end{equation*}

since the first nonzero position is free and $\exp\left( {- c_{0}d} \right) < L \leq \left( {1 - \beta/4} \right)^{r}$. Elsewhere the preceding auxiliary sum equals $v_{i}$ with probability

\begin{equation*}
\FMdisplay{4253}{0pt}{\frac{L_{i} - \left( {1 - \beta/2} \right)L_{i - 1}}{\beta/2} \geq L_{i - 1}/2 \geq HP/2.}
\end{equation*}

Break ties among minimal violations deterministically. For each proposed free set independently draw a $d \times r$ integer matrix $Z$ with identity rows there, using at every other position a fresh auxiliary combination of the preceding rows. For $g$ the free entries of $v$, the probability of $v = gZ^{\top}$ is at least $\left( {HP/2} \right)^{d - r}$ by successive conditioning. Weight a successful representation by $\left( {HP/2} \right)^{r - d}$, giving weight zero unless this is the chosen violation\textquoteright{}s free set and the representation succeeds. On a violation the conditional expectation of the sum of the weights given $B$ is at least one.

Now fix $Z$. Remove a prime factor $p$ with its full power $p^{a}$ from $Q$, leaving $Q'$. A prime on a row denotes reduction to $Q'$. The reduction is still primitive and $P > \exp\left( {- c_{0}d} \right)$, so minimality gives

\begin{equation*}
\FMdisplay{4269}{0pt}{P \leq P\left( v' \right) \leq 2/Q',\quad Q' \leq 2\exp\left( {c_{0}d} \right),}
\end{equation*}

allowing $Q' = 1$. Choose $r$ columns $I$ of $Z^{\top}B$ minimizing the power of $p$ dividing a nonzero determinant. Full rank ensures existence. By Cramer\textquoteright{}s rule all other columns are in their span modulo $p^{a}$, since the denominators after cancellation are prime to $p$. Also $p^{a}$ divides the determinant by primitivity of $g$ and the adjugate identity. Its absolute value is at most $\exp\left( {O\left( d^{2} \right)} \right)$, since the sum of absolute values in each column of $Z$ is at most $2^{d}$ by induction. Thus exposing $I$ leaves $O\left( d^{2} \right)$ candidate prime powers.

For the upper bound enumerate $I,Q'$ before exposing any columns, together with the at most $\left( Q' \right)^{r}$ choices of $g'$ with $P\left( {g'Z^{\top}} \right) \leq 2/Q'$. For each choice of $g'$ the tests on $I$ modulo $Q'$ cost at most $\left( {2/Q'} \right)^{r}$. For each candidate power coprime to $Q'$ choose, using only the exposed columns, an extension $\tilde{g}$ of $g'$ killing these columns with least $P_{\ast} = P\left( {\tilde{g}Z^{\top}} \right)$, skipping impossible choices and breaking ties deterministically. For fixed exposed data the selected violation can contribute only one weight, regardless of how many extensions there are. Here $P_{\ast} > 0$ by the zero column. If the witness exists with these data, $\tilde{g}$ kills every column of $Z^{\top}B$ by spanning modulo $p^{a}$ and the common projection modulo $Q'$. The weight is at most $\left( {HP_{\ast}/2} \right)^{r - d}$. Drop the spanning condition and test only $d - r$ other independent columns, at cost $\left( {HP_{\ast}/2} \right)^{r - d}P_{\ast}^{d - r} = \left( {2/H} \right)^{d - r}$ including weight. Altogether the probability is bounded by

\begin{equation*}
\FMdisplay{4304}{0pt}{O\left( d^{2} \right)\exp\left( {c_{0}d} \right)\sum\limits_{r \leq \tau d}\binom{d}{r}^{2}2^{r}\left( {2/H} \right)^{d - r} \leq 2^{- 4d},}
\end{equation*}

for large $d$, choosing $c_{0}$ so $\tau \leq 1/8$ and $\exp\left( c_{0} \right) \leq 2$. This proves the atom bound.

\textbf{Small moduli.} Take $Q_{0} = 2^{cd}$ with $c > 0$ sufficiently small that $P \leq 2/Q$ for $Q \leq Q_{0}$ in the preceding bound. First exclude on invertibility every relation over a prime field with support at most $F\log d$, where $F$ is a large fixed constant. Hadamard on that support bounds the prime by $\exp\left( {O\left( {\log d\log\log d} \right)} \right)$. Thus $2^{O{({\log^{3}d})}}$ choices, each costing at most $2^{- d}$, suffice. All moduli are now admissible.

For each $Q \leq Q_{0}$ and frequency $h$ of order above a large fixed $R$, fewer than

\begin{equation*}
\FMdisplay{4321}{0pt}{Q^{d}2^{d}\left( {1/R + 2\sqrt{2\sigma}} \right)^{d/2}}
\end{equation*}

vectors have $s(h) < \sigma d$ for small fixed $\sigma > 0$. Indeed at least half the entries then lie within $\sqrt{2\sigma}$ of zero on the frequency grid. In counting relations keep only vectors with $P \leq 2/Q$, each costing at most $\left( {2/Q} \right)^{d}$ on $B$. Sum over at most $Q_{0}^{2}$ choices of $Q,h$. Take $R$ large, $\sigma$ small and then $c$ small, giving probability at most $2^{- 2d}$ and $Q_{0}\exp\left( {- 2\sigma d} \right) \leq d^{- 4}$. For orders from two to $R$, reduction modulo a prime dividing the order gives $s(h) \geq F\log(d)/R^{2}$. Choose $F$ so the $O\left( R^{2} \right)$ such frequencies together contribute at most $d^{- 3}$ to the unnormalized Fourier sum. This proves the sharper atom bound in \hyperlink{corank-bit-relations}{Lemma H.1}.

For a uniform residue $U$ modulo $Q \leq Q_{0}$ we have

\begin{equation*}
\FMdisplay{4342}{0pt}{{\mathbb{E}}\sqrt{\gcd\left( {U,Q} \right)} \leq \sum\limits_{a \mid Q}a^{- 1/2} \leq \prod\limits_{p \mid Q}\left( {1 - p^{- 1/2}} \right)^{- 1} \leq 2^{O{(\sqrt{d})}},}
\end{equation*}

where the product is over primes. For the last inequality order the $O(d)$ distinct primes and bound the sum of their inverse square roots. Apply Markov\textquoteright{}s inequality to the product over $d$ independent residues. For large $C$ the fraction of vectors failing the logarithmic bound in \hyperlink{corank-bit-relations}{Lemma H.1} is at most $2^{- d^{3/2}}$. Multiply by $Q^{d}\left( {\left( {1 + d^{- 2}} \right)/Q} \right)^{d}$ to count relations satisfying the atom bound and sum over $Q$.

\textbf{Large primes.} If a relation at $p > Q_{0}$ vanishes on $J$ positions, omit those rows. On the others choose $d - J$ columns minimizing the exponent of $p$ in a nonzero determinant. Enumerate the two index sets before exposure. The determinant of this square is divisible by $p$, giving only $O\left( {d\log d} \right)$ possible primes. On each such square the first atom estimate applies except at cost $2^{- 4{({d - J})}}$. All primes above $Q_{0}$ are admissible there. Thus any one nonzero left relation selected on the square modulo such a prime has atom at most $2/Q_{0}$ for large $d$.

The selected relation has to work on the $J$ other columns, even if the modular kernel has dimension greater than one. Indeed each remaining column is in the span of the exposed columns modulo $p$, by Cramer\textquoteright{}s rule and the minimum exponent choice. Drop that choice condition before testing the $J$ columns. They cost at most $\left( {2/Q_{0}} \right)^{J}$ by independence. Taking $cJ > 3$ absorbs the polynomial choices and proves \hyperlink{corank-bit-relations}{Lemma H.1}.\unskip\nobreak\hfill\(\square\)

\subsection[H.5 Two fresh columns on a singular square]{H.5\enspace{}Two fresh columns on a singular square}

\begin{fmstatement}
\FMtarget{corank-square-endpoint}\textbf{\color{ink}Lemma H.2 (the square endpoint).}\enspace Let $M$ be a square of order $n$ with independent fair signs. The probability that $M$ is singular but no signed sum on $2,4,6$ or $8$ rows or columns vanishes is at most $4^{- n}2^{O{(\sqrt{n})}}$.
\end{fmstatement}

The stronger expansion in \hyperlink{cite.corank-ref-RG}{[RG, Theorem 15]} keeps the leading coefficient at base $\frac{1}{4}$. We need the bound above. We follow that paper in separating the event on which every cofactor is nonzero and counting possible directions of the shorter normal. Here \hyperlink{corank-normal-price}{(64)} supplies the cost of each fresh test, and \hyperlink{corank-bit-relations}{Lemma H.1} controls how many directions we have to test.

\textbf{Zero cofactors.} Write $F = 4^{- n}2^{O{(\sqrt{n})}}$ for the error allowance, absorbing polynomial factors. If a singular square has a zero cofactor, some row or column deletion leaves rank at most $n - 2$. This is immediate below rank $n - 1$. At rank $n - 1$ the adjugate is a nonzero outer product of the two normals up to scale, so one normal omits a label.

Apply \hyperlink{corank-long-row}{(65)} at $h = u = 1,D = 8$ to each possible rectangle of $n - 1$ rows of length $n$, transposing as needed. The central probabilities at nine and ten are $63/256$ and never increase thereafter. Outside cost $F$ there is a minimal dependence on at most eight labels. List these equations by specifying the labels and the signs on a basis of the restricted columns. There are only polynomially many. Two unequal nonzero coefficient magnitudes give at most one choice in four per independent test. Equal magnitudes give one of the excluded sums.

\textbf{The two normals.} Let $\mathcal{Q}$ be the event of rank $n - 1$ with every cofactor nonzero. Its primitive integer normals $x,z$, with $x^{\top}M = 0$ and $Mz = 0$, have full support. Outside cost $F$ on this event, each has maximum atom against fresh signs at most

\begin{equation*}
\FMdisplay{4387}{0pt}{\rho = 2^{- n + O{(\sqrt{n})}}.}
\end{equation*}

Indeed put $w = C_{0}\left\lceil {\log_{2}n} \right\rceil$ as in \hyperlink{corank-few-tight}{(63)}. Any specified nonzero relation modulo three on at most $w$ columns costs $2^{- n}$ or less. Those columns are independent over the reals on $\mathcal{Q}$. Eliminate them by the minimum exponent pivot of \hyperlink{corank-long-elimination}{Appendix~H.1.2}, transposed. The remaining square must be singular and has independent signs with fixed translates given the exposed entries. Retain the original cutoff $w$, at least the logarithmic cutoff for the smaller square. Drop the cofactor condition before testing its remaining entries. Another short relation costs at most $2^{- n + O{({\log^{2}n})}}$ by enumeration, otherwise \hyperlink{corank-few-tight}{(63)} with $d = 1,u = 0$ costs at most $2^{- n + O{(\sqrt{n})}}$. Sum over $2^{O{({\log^{2}n})}}$ first prescriptions and transpose. Now \hyperlink{corank-normal-price}{(64)} applies on both sides.

\textbf{One row pays for the exceptions.} Delete the last row to get $T$. On $\mathcal{Q}$ the primitive $z$ is determined up to sign by $T$. An exceptional set of such rectangles of probability $b$ contributes at most $\rho b$ to the remaining square event. Keep only rectangles passing the atom bound for $z$ and test the last row independently.

Fix distinct column labels $k,l$. Change column signs to make the first row positive, then row signs to make column $l$ positive. Remove the first row and columns $k,l$ of $T$ and apply $s\mapsto\left( {1 - s} \right)/2$ to the remaining signs. The result is a square $U$ of order $d = n - 2$ of independent fair bits, by conditioning on the normalizing row and column. It is invertible on $\mathcal{Q}$ by subtracting the first row in the cofactor omitting column $k$. By the one-row test we may require \hyperlink{corank-bit-relations}{Lemma H.1} on $U^{\top}$ for every $k,l$ in both orientations, at cost

\begin{equation*}
\FMdisplay{4415}{0pt}{O\left( n^{2} \right)\rho 2^{- d + O{({\log^{3}d})}} \leq F.}
\end{equation*}

\textbf{Selecting a pair.} Put $q = \left| z_{k} \right| \leq n^{n/2}$ by Hadamard on the maximal minors of $T$. Adjust $z$ by the column signs. The adjusted entries sum to zero. At every divisor $Q \geq 2$ of $q$, omitting $k,l$ gives a primitive right relation $v$ modulo $Q$ on $U$. Indeed the entry at $l$ is determined modulo $Q$ by the retained ones. The relation holds even at even moduli, since we subtract the first row and divide by two over the integers before reducing.

We claim that for some $j$ distinct from $k,l$ we have

\begin{equation*}
\FMdisplay{4429}{0pt}{g = \gcd\left( {q,z_{j}} \right) \leq Q_{0}.}
\end{equation*}

For each prime factor above $Q_{0}$ discard positions divisible by that prime. This discards $O\left( {\log n} \right)$ positions by \hyperlink{corank-bit-relations}{Lemma H.1} and the bound on $q$. Group the remaining prime factors, with multiplicity, into batches of product at most $Q_{0}$ by starting a new batch only when necessary. Consecutive products multiply to more than $Q_{0}$, so there are $O\left( {\log n} \right)$ batches. Summing the logarithmic bound of \hyperlink{corank-bit-relations}{Lemma H.1} over them gives

\begin{equation*}
\FMdisplay{4436}{0pt}{\sum\limits_{j}\log_{2}\gcd\left( {q,z_{j}} \right) \leq O\left( {n^{3/2}\log n} \right)}
\end{equation*}

on the remaining positions, since the gcd with a product is at most the product of the gcds. The mean is $o(n)$, proving the claim. For $q = 1$ any available $j$ works.

\textbf{Count before testing.} Orient so $\left\| x \right\|_{2} \leq \left\| z \right\|_{2}$, take $k$ maximizing $\left| z_{k} \right|$ and take $j$ as above. In the count we sum over fixed orientations and triples $j,k,l$, using the original independent law each time. We keep no conditioning on $T$.

Expose only the block $B$ of the full $M$ omitting columns $j,k$. Its bit interior, formed as for $U$ with reference column $l$, has $d + 1$ rows and $d - 1$ columns. Let $G(B)$ be the largest $a \leq Q_{0}$ with a primitive right relation on this interior modulo $a$ of zero atom at most $\left( {1 + d^{- 2}} \right)/a$, taking one if none. On the retained event $g \leq G(B)$. Indeed if $g > 1$, drop the zero coordinate $j$ of the relation modulo $g$ on $U$. This preserves primitivity and its atom. The last row satisfies it too because $Mz = 0$.

For fixed $a \geq 2$ the existence probability is at most

\begin{equation*}
\FMdisplay{4464}{0pt}{\frac{a^{d - 1}}{\varphi(a)}\left( {\left( {1 + d^{- 2}} \right)/a} \right)^{d + 1} \leq \frac{O(1)}{a^{2}\varphi(a)}.}
\end{equation*}

Test only vectors with the stated atom on the independent bit rows. Each primitive vector gives $\varphi(a)$ distinct unit multiples, where $\varphi$ denotes Euler\textquoteright{}s function. Hence ${\mathbb{E}}G(B) = O(1)$ since $\varphi(a) \geq \sqrt{a/2}$ by the product formula.

\textbf{A disk in a plane.} Keep $B$ of full column rank. The integer vectors in $\ker B^{\top}$ form a lattice of rank two. Let $A_{B}$ be the least area spanned by two independent lattice vectors. We will put $x$ in the disk

\begin{equation*}
\FMdisplay{4473}{0pt}{\left\| x \right\|_{2}^{2} \leq A_{B}nG(B).}
\end{equation*}

Write $M^{j}$ for the omitted column and let $p$ be its distance from the span of $B$, positive on $\mathcal{Q}$. Choose a lattice vector $y$ with $a = y^{\top}M^{j}$ least positive. Pairing with $M^{j}$ has image $a{\mathbb{Z}}$ and kernel ${\mathbb{Z}}x$ on the lattice, by primitivity. Thus $x,y$ are a lattice basis. In the plane the projection of $M^{j}$ has length $p$ and is perpendicular to $x$. Hence the height of $y$ above the line through $x$ is $a/p$, giving $A_{B} = \left\| x \right\|_{2}a/p$. Pairing $Mz = 0$ with $y$ gives $z_{k} \mid az_{j}$, so $\left| z_{k} \right|/g \mid a$ and $\left| z_{k} \right| \leq ag$. Consequently

\begin{equation*}
\FMdisplay{4496}{0pt}{\frac{\left\| x \right\|_{2}^{2}}{A_{B}} \leq \frac{p\left\| x \right\|_{2}g}{\left| z_{k} \right|} \leq nG(B),}
\end{equation*}

using $p \leq \sqrt{n}$ and the choice of $k$ and orientation.

The disk is determined by $B$ alone. Any two distinct lattice directions in it have angular separation modulo $\pi$ at least $1/\left( {nG(B)} \right)$ by the minimum area. Each line gives at most two primitive candidates. Keep only candidates of sign atom at most $\rho$. For each, both fresh columns must pass, independently given $B$. This costs at most

\begin{equation*}
\FMdisplay{4504}{0pt}{O\left( {n\rho^{2}} \right){\mathbb{E}}G(B) \leq F}
\end{equation*}

for each fixed triple and orientation, proving \hyperlink{corank-square-endpoint}{Lemma H.2} after summation.\unskip\nobreak\hfill\(\square\)

For $k = 1$ in \hyperlink{corank-few-strips}{Appendix~H.3} the two short spans have dimension zero and $W \geq 8$. Every excluded sum of \hyperlink{corank-square-endpoint}{Lemma H.2} would reduce to a short relation modulo three. This proves the required estimate there, with room to spare.

\subsection[H.6 Padding and the two orientations]{H.6\enspace{}Padding and the two orientations}

On a proper rectangle of rank at most $m - k$, suppose the short row span has dimension below $k$. Here $m > W$, since reduction cannot increase rank, so $m - k \geq k$. Pad first to $n - 1$ rows. At any padding, including the final step to a square, a short relation involving a new row prescribes that entire row given the others. Even summing over short vectors this costs at most $\exp\left( {O\left( U_{0} \right)} \right)2^{- n}$ conditionally on the original rows. Thus at least half the paddings preserve the row exclusion. Rank loss stays at least $k$.

At $n - 1$ rows the event of $k + 1$ independent short column relations costs at most

\begin{equation*}
\FMdisplay{4517}{0pt}{n^{k + 1}2^{- {({n - 1})}{({k + 1})}}\exp\left( {O\left( U_{0} \right)} \right)}
\end{equation*}

by \hyperlink{corank-few-systems}{Appendix~H.2}, summing over $t$. Otherwise the span of short column relations has dimension at most $k$. This span can only shrink on appending a last independent row. If its dimension is $k$, retaining that dimension costs at most one half by testing a single nonzero vector. Hence at least a quarter of the last rows keep both dimensions below $k$, and the square bound applies. Thus we pay at most twice the probability of the $k + 1$ column relations at height $n - 1$, plus eight times the square bound. Since

\begin{equation*}
\FMdisplay{4524}{0pt}{n^{k + 1}/\left( {m - k} \right)^{k} \leq n\left( {n/k} \right)^{k} \leq \exp\left( {O\left( U_{0} \right)} \right),}
\end{equation*}

both bounds are at most $\left( {m - k} \right)^{k}2^{- nk}\exp\left( {- \mathrm{\Omega}(n)} \right)$ for small $c$. The square bound has the same comparison since $n - k \geq k$.

Together with \hyperlink{corank-few-systems}{Appendix~H.2} this bounds everything outside the copy prescriptions in the stated orientations. Their summed probability is $\left( {1 + \mathbf{1}_{m = n}} \right)C\left( {m,n} \right)$ with $C\left( {m,n} \right) \geq \left( {m - k} \right)^{k}2^{- nk}$ by assigning the last $k$ rows to the first $m - k$. For each partition the representatives are linearly independent except with probability at most $2^{- n + o{(n)}}$ by \hyperlink{corank-rect}{Corollary 10.1} for $m - k \geq 2$, trivially also for $m - k = 1$. This gives exact rank and a unique partition. On squares discard also any match up to sign on the other side, costing at most $\binom{n}{2}2^{1 - {({n - k})}}$ by testing on the representatives. The surviving prescriptions are disjoint and the sampler gives equal mass to every surviving matrix. This proves both probability estimates and the sampling assertion of \hyperlink{corank-few-count}{Theorem 12.4}.\unskip\nobreak\hfill\(\square\)

\section[I Relative expansions at small deficiency]{I\enspace{}Relative expansions at small deficiency}

We prove \hyperlink{corank-orders}{Theorem 12.8} first. Fix $h$. We use $O_{h}$ throughout this proof, also when the subscript is omitted. We can make $B/n$ as small as needed by decreasing $c_{h}$ and taking $n$ large.

\textbf{Proof plan.} Up to the required error, an array of rank $r - j$ has enough short relations modulo three on one side to determine all but $r - j$ rows or columns. The first step uses the two strips in \hyperlink{corank-few-strips}{Appendix~H.3}. We then lift the description to short real equations. A single long real relation would pay almost the whole error by itself. This reduces the probability estimate to an incidence calculation among the listed spaces. To evaluate the sum, we show that every listed system has only boundedly many free variables that occur together in complicated ways.

\subsection[I.1 The error at successive steps]{I.1\enspace{}The error at successive steps}

Compare all errors with $C\left( {m,n} \right)$. In the lists below the gap $g = n - m$ must be less than $h$ for transposed terms to occur. Each rank drop costs one factor $2^{- n}$ and transposition costs $g$ such factors, up to the counting error. A plane of sign fraction $p$ supplies the further factor $p$ in each column. Thus the test at depth $h$ is on $2^{- j - s}p$, where $j$ is the rank drop and $s$ is zero in the original orientation and $g$ in the other one. The counts of descriptions may change this estimate by $2^{O{(B)}}$. We absorb that factor in the error.

For example, with $h = 2$ and one extra column, the original orientation can contribute at $j = 0,1$. In the other orientation only $j = 0$ survives, with $p > \frac{1}{2}$. At $j = 1$ there the factor $2^{- j - s}$ already equals the cutoff. We now justify the count, including the cost of all discarded cases.

\subsection[I.2 Finding one side with enough short relations]{\FMtarget{corank-order-strips}I.2\enspace{}Finding one side with enough short relations}

Fix $t = r - j \geq 1$, $0 \leq j < h$, and put $K = m - t = k + j$. Call relations modulo three short up to weight

\begin{equation*}
\FMdisplay{4566}{0pt}{W = C_{\ast}\left( {K + h + \left\lceil {\log_{2}n} \right\rceil} \right),}
\end{equation*}

with $C_{\ast}$ large enough for \hyperlink{corank-order-normals}{Appendix~H.1.1} with $R = 2h$, $\varepsilon = 1/\left( {128h} \right)$ and all $d \leq 2h + 1$ in \hyperlink{corank-few-tight}{(63)}. The counts of systems in \hyperlink{corank-few-systems}{Appendix~H.2} apply up to $K + 2h$ pivots with cost $O(B)$ in place of $O\left( U_{0} \right)$ per description, by the same binomial bound. The added $O\left( {\log^{2}n} \right)$ bits fit in $O(B)$.

At rank at most $t$, except for probability at most

\begin{equation*}
\FMtarget{corank-order-budget}\FMdisplay{4577}{3.9em}{t^{K}2^{- nK - hn + O{(B)}},} \tag*{(66)}
\end{equation*}

there are $K$ independent short row relations, or, if $g < h$, there are $K + g$ independent short column relations.

First take $g \leq h$ with both short spans below their required dimensions. Let their dimensions be $d_{1},d_{2}$, ordered after possibly transposing so that the remaining excesses satisfy

\begin{equation*}
\FMdisplay{4583}{0pt}{1 \leq a = K + \alpha - d_{1} \leq b = K + \beta - d_{2}.}
\end{equation*}

Here $\left( {\alpha,\beta} \right) = \left( {0,g} \right)$ or $\left( {g,0} \right)$ and the size after orientation is $\left( {n - \beta} \right) \times \left( {n - \alpha} \right)$. Fix both systems. Delete the pivots, retaining $t + a$ rows and $t + b$ columns. Reconstructing costs

\begin{equation*}
\FMdisplay{4589}{0pt}{\left( {n - \alpha} \right)d_{1} + \left( {n - \beta} \right)d_{2} - d_{1}d_{2}}
\end{equation*}

bits of probability. There is no short relation on either side after deletion, by the argument in \hyperlink{corank-few-strips}{Appendix~H.3}.

Trim to $t + b'$ columns and choose a central square of order $N$ as there, with

\begin{equation*}
\FMdisplay{4592}{0pt}{b' = \min\left( {b,a + h} \right),\quad d = \left\lceil {b'/\left( {h + 1} \right)} \right\rceil,\quad N = t + d.}
\end{equation*}

Indeed $1 \leq d \leq a$ and $a - d,b' - d \leq hd$. Retain a modular column basis extended to a real one before filling to size, and keep a maximal nonsingular minor in the central square. Only the retained index sets and square positions need specifying, at cost $O(B)$ bits. Each strip must separately preserve rank and exclude short relations on the opposite side. At fixed positions use the unrestricted sign law to test these conditions. Doubling the strips by Cauchy\textendash{}Schwarz (allowing width zero) gives excesses $2\left( {a - d} \right),2\left( {b' - d} \right)$ as in \hyperlink{corank-few-strips}{Appendix~H.3}. By \hyperlink{corank-order-normals}{Appendix~H.1.1} this saves at least $\left( {1 - 4\varepsilon} \right)NA$ bits, where

\begin{equation*}
\FMdisplay{4598}{0pt}{A = a + b' - d,\quad P = d_{1} + d_{2} + A - K = \alpha + d_{2} + b' - d.}
\end{equation*}

The point of this choice is $P \geq h$. If we trimmed, $b' - d \geq h$. Otherwise

\begin{equation*}
\FMdisplay{4601}{0pt}{P = K + g - d \geq K + g - \left\lceil {\left( {K + g} \right)/\left( {h + 1} \right)} \right\rceil \geq h}
\end{equation*}

since $K + g \geq n - r > h$. Also $a \leq b' \leq 2P + 1 \leq 3P$ since $d \leq \left\lceil {b'/2} \right\rceil$. Thus $A \leq 4P$ and $d_{2} \leq P$. Including reconstruction, the saving beyond $nK$ is at least

\begin{equation*}
\FMdisplay{4608}{0pt}{n\left( {P - 4\varepsilon A} \right) - O\left( {KP} \right).}
\end{equation*}

Let $v_{1},v_{2}$ be the two parameters counting forms with disjoint bases in \hyperlink{corank-few-systems}{Appendix~H.2}. For $v_{1} \leq 40P$ we have $v_{2} \leq d_{2}$ and the number of choices is at most $n^{K}2^{O{({PB})}}$ since $d_{1} + d_{2} \leq K + P$. If $P \geq h + 1$ then $4\varepsilon A \leq P/\left( {8h} \right) \leq \left( {P - h} \right)/4$. Thus we can absorb these costs beyond $n^{K}$ and retain $hn$ bits. If $P = h$, then $d$ is bounded. Use \hyperlink{corank-few-tight}{(63)} on both doubled strips to save $hn - O(B)$ bits instead. If $v_{1} > 40P$, impose only the first system. It saves at least $n\left( {v_{1}/5 - a} \right) - O(K) \geq nv_{1}/10 - O(K)$ bits beyond $nK$, paying the $O\left( {v_{1}B} \right)$ bits of choices beyond $n^{K}$ and leaving $hn$. Summations over polynomially many parameters cost $O\left( {\log n} \right)$ bits. Here $t \geq K$ and $n^{K}/t^{K} \leq 2^{O{(B)}}$, proving \hyperlink{corank-order-budget}{(66)}.

When $g = h$ even the event of $K + h$ independent short column relations costs at most

\begin{equation*}
\FMdisplay{4632}{0pt}{n^{K + h}2^{- {({n - h})}{({K + h})} + O{(B)}}}
\end{equation*}

by summation in \hyperlink{corank-few-systems}{Appendix~H.2}. This fits \hyperlink{corank-order-budget}{(66)}. Finally take $g > h$ with fewer than $K$ independent short row relations. Then $m > W$ by reduction modulo three, so $t \geq K$. Pad to $n - h$ rows. Rank loss stays at least $K$. A short relation involving any new row prescribes that row given the others, so the chance of any such relation conditional on the old rows is at most $2^{- n + O{(B)}}$. Apply the preceding bounds at gap $h$, with rank threshold $n - h - K$ and unchanged $K,W$, using the factor $n^{K}$ there. At least half the paddings preserve the exclusion, proving the claim also in this case.

\subsection[I.3 Turning modular relations into real ones]{I.3\enspace{}Turning modular relations into real ones}

Choose $D$ for this $h$ as in \hyperlink{corank-long-elimination}{Appendix~H.1.2}. Take exact rank $t = r - j$ in \hyperlink{corank-order-strips}{Appendix~I.2}. Use an orientation with $l = m + s$ rows, $N = n - s$ columns and at least $a = l - t$ independent short row relations. Put

\begin{equation*}
\FMdisplay{4650}{0pt}{u = h - j - s.}
\end{equation*}

If $u \leq 0$, the whole event costs at most $t^{a}2^{- Na + O{(B)}}$ by \hyperlink{corank-few-systems}{Appendix~H.2}. This fits our target whenever $s + j \geq h$. From here on the common error allowance is

\begin{equation*}
\FMtarget{corank-order-error}\FMdisplay{4654}{3.9em}{C\left( {m,n} \right)2^{- hn + O{(B)}}.} \tag*{(67)}
\end{equation*}

In fact $t^{a}2^{- Na} \leq C\left( {m,n} \right)2^{- {({j + s})}n + O{(B)}}$ since $S\left( {m,r} \right) \geq r^{k}$, $a = k + j + s$ and $s < h$.

Assume $u \geq 1$. We may dismiss $a + u$ independent short relations by the same count. Otherwise take the entire short span of dimension $a + b$ with $0 \leq b < u$. A large parameter $v \geq 5\left( {h + 1} \right)$ in \hyperlink{corank-few-systems}{Appendix~H.2} gives \hyperlink{corank-order-error}{(67)} at once, since the saving $Nv/5$ pays also for the choices. For bounded $v$ there are at most $t^{a}2^{O{(B)}}$ systems. If no free coordinate remains, the system is impossible on signs.

Fix such a system. Its $t - b$ free rows determine the $a + b$ pivot rows. A short modular relation among the free rows would extend by zeros and vanish on all pivots of the entire span. Thus it is impossible. So a real dependence on at most $D$ of them is impossible too, by reduction of a primitive integral relation, since $W \geq D$ eventually. If the free rows are dependent use \hyperlink{corank-long-row}{(65)} and then match the pivots. This is valid since

\begin{equation*}
\FMdisplay{4671}{0pt}{t + 1 \leq N - u}
\end{equation*}

by $n - r > h$. Otherwise extend the free rows to a real basis using $b$ pivot rows. If another row uses more than $D$ inputs in this basis, the basis and that row give a dependence with no dependence on at most $D$ rows. Apply \hyperlink{corank-long-row}{(65)} to those $t + 1$ rows alone, leaving $a - 1$ pivots each costing $N$ bits since the free rows are exposed. At fixed positions this costs

\begin{equation*}
\FMdisplay{4679}{0pt}{2^{- {({u + 1})}N + O{(\sqrt{N})}}2^{- {({a - 1})}N}.}
\end{equation*}

There are only polynomially many choices of the $b$ rows and the extra row. Both cases fit \hyperlink{corank-order-error}{(67)}.

\subsection[I.4 Counting real systems]{\FMtarget{corank-order-real}I.4\enspace{}Counting real systems}

We have reached graphs of $a$ real linear forms on $t$ inputs with at most $D$ nonzero coefficients each. Start the count afresh. The coefficients belong to a finite set depending only on $h$, by solving on a nonsingular minor of the input rows used. Let $v$ be the maximum number of forms admitting two disjoint column bases as in \hyperlink{corank-two-bases}{Appendix~E.1}. The number of systems is at most

\begin{equation*}
\FMtarget{corank-real-cost}\FMdisplay{4686}{3.9em}{t^{a}2^{O{({B + v\log n + av})}}.} \tag*{(68)}
\end{equation*}

Indeed choose the free rows in $2^{O{(B)}}$ ways, then the $v$ marked positions and their forms in $n^{O{(v)}}$ ways. Every other form uses only indices in the union of the marked supports, of size at most $Dv$, and at most one further index. Two further inputs would extend both bases, one input per basis. This gives at most $t\left( {C'\left( {1 + v} \right)} \right)^{D}$ choices per remaining form.

Each system defines a $t$-plane $V$. The probability of meeting it on every column is $2^{- Na}{p(V)}^{N}$, with $p(V) \leq 2^{- v/5}$ by \hyperlink{corank-two-bases}{Appendix~E.1}. For $v \geq 5\left( {h + 1} \right)$ this gives \hyperlink{corank-order-error}{(67)} after summing \hyperlink{corank-real-cost}{(68)}. For smaller $v$ discard the systems with $p(V) \leq 2^{- u}$, again within \hyperlink{corank-order-error}{(67)}.

Conversely every space in \hyperlink{corank-order-test}{(58)} has a presentation in this count on \textbf{any} basis of coordinate functions. Its sign vectors span it. Each output equation including its pivot accepts a fraction greater than $2^{- h - 1}$ of independent signs. The antichain bound used above gives the support restriction, and \hyperlink{corank-two-bases}{Appendix~E.1} bounds $v$. Thus at each dimension the list has size at most $t^{a}2^{O{(B)}}$. We have proved that at rank $t$ the probability of missing both lists fits \hyperlink{corank-order-error}{(67)}. If $r > h$, all ranks at most $r - h$ together fit it by \hyperlink{corank-few-count}{Theorem 12.4} at loss $k + h$ and the Stirling ratios in \hyperlink{corank-first-rows}{\S{}12.7}.

\subsection[I.5 Subtracting smaller spans]{\FMtarget{corank-order-sum}I.5\enspace{}Subtracting smaller spans}

Let $a(V)$ be the probability that the columns in the chosen orientation span exactly $V$. We show

\begin{equation*}
\FMdisplay{4708}{0pt}{\sum\limits_{V}\left| {b(V) - a(V)} \right| \leq C\left( {m,n} \right)2^{- hn + O{(B)}}.}
\end{equation*}

First control overlaps between orientations, which require $g < h$. At most $2^{r^{2}}$ arrays meet a specified plane on each side by projection on both sets of free coordinates. Sum over the lists and divide by $C\left( {m,n} \right)$. By \hyperlink{corank-real-cost}{(68)} the result is at most

\begin{equation*}
\FMdisplay{4712}{0pt}{2^{- r{({n - r})} + O{({{({k + h})}\log n + B})}} \leq 2^{- hn + O{(B)}}.}
\end{equation*}

Indeed $n - r = k + g \geq h + 1$. For bounded $k$ the loss apart from $- r\left( {n - r} \right)$ is $O(B)$ and for $k \geq 4h$ we can use $r \geq n/2$.

Second, any sign-spanned space $U$ of dimension at least $r - h + 1$, listed or not, has at most $2^{O{(B)}}$ listed superspaces on its side. Fix a basis of coordinate functions on $U$. Extend it to one on a superspace $V$ in the list by adding at most $h$ positions. In the graph for $V$ specify the coefficients on the added positions, from the fixed finite set, at cost $O\left( {k + h} \right)$ bits. The coefficients on the original basis are now forced by restriction to $U$.

In $w(V)$ we count every actual span inside $V$. Consider those spans that are missing from the list, first at dimension at least $r - h + 1$. If such a span is covered from the opposite side, the array lies in a listed plane on each side. Thus the uncovered estimate and the overlap estimate bound the total by \hyperlink{corank-order-error}{(67)} even after multiplying by the number of superspaces. For dimensions at most $r - h$, test directly on the $r - j$ free rows of $V$ at loss $h - j$, then match the prescribed outputs. By \hyperlink{corank-few-count}{Theorem 12.4} this costs at most

\begin{equation*}
\FMdisplay{4735}{0pt}{2^{- N{({l - r + j})}}2^{- N{({h - j})} + O{({\log n})}}}
\end{equation*}

per plane when $r > h$, and zero otherwise. The list size bound again gives \hyperlink{corank-order-error}{(67)} in total.

Thus replacing $w(V)$ by the sum of $a(U)$ over listed $U \subseteq V$ costs \hyperlink{corank-order-error}{(67)} in aggregate. In \hyperlink{corank-order-weights}{(59)} the errors propagate up chains by at most $h$ steps, with at most $2^{O{(B)}}$ choices per step. This proves the asserted absolute error bound. Summing over dimensions and using the overlap estimate proves the probability formulas in \hyperlink{corank-orders}{Theorem 12.8}.

\textbf{The draw.} In each trial every pair consisting of a chosen plane and an array in it has the same probability by cancellation of $w(V)$. The two restart tests leave one representation of every covered array in the desired event. Hence the total variation error is exactly the uncovered fraction. For the expected number of trials, the sum of the weights for all listed planes is at most

\begin{equation*}
\FMdisplay{4743}{0pt}{\left( {1 + \mathbf{1}_{g = 0} + \exp\left( {- \mathrm{\Omega}(n)} \right)} \right)C\left( {m,n} \right).}
\end{equation*}

To see this, at fixed $j,s$ the total weight of planes with $2^{- j - s}p(V) \leq \rho \leq 1$ is at most $C\left( {m,n} \right)2^{O{(B)}}\rho^{n - s}$ by \hyperlink{corank-real-cost}{(68)}, since $t^{a} \leq r^{k}n^{j + s}$ and the orientation change costs $2^{ks}$. A noncopy output has at least two nonzero coefficients and admits at most three of four choices on these inputs. Thus $p \leq \frac{3}{4}$ off the copy planes, which pays for $2^{O{(B)}}$ beyond $C\left( {m,n} \right)$ by decreasing $c_{h}$. For copies, $j + s \geq 1$ gives another factor at most $2^{- n + O{(B)}}$. The exact copy planes at $j = s = 0$ contribute the main term. By \hyperlink{corank-few-count}{Theorem 12.4} the chance of restarting is exponentially small. We next show how to draw from the lists.

\subsection[I.6 Computing a fixed number of orders]{I.6\enspace{}Computing a fixed number of orders}

Expanding the recurrence in \hyperlink{corank-order-weights}{(59)} reduces either sum to strict chains

\begin{equation*}
\FMdisplay{4756}{0pt}{V_{0} \subsetneq \ldots \subsetneq V_{d},}
\end{equation*}

with weight $\left( {- 1} \right)^{d}w\left( V_{0} \right)$ and the dimension test on $V_{d}$. We have $d < h$. We count these chains in polynomial time for fixed $h$. The point is to group coordinates \textbf{before} assigning labels.

\textbf{Copies and bases.} Merge equal coordinates up to sign on the largest space, keeping one of each. Proportional coordinates are equal up to sign since the space contains a sign vector. If $q$ distinct coordinates remain, a chain on $q$ labels lifts in $S\left( {l,q} \right)2^{l - q}$ ways, preserving all section sizes. Order the blocks by least member and use independent relative signs for their other members.

Mark a basis of $t = \dim V_{d}$ coordinate functions on the reduced largest space. In these coordinates every other function is a form from \hyperlink{corank-order-real}{Appendix~I.4}. Mark also an ordered subset $I$ of the basis, of bounded size, as follows.

\begin{itemize}
\item Each coordinate form uses at most one basis variable outside $I$.
\item Each smaller space, viewed on the $t$ basis coordinates, is defined by equations involving only $I$.
\end{itemize}

Such $I$ exist. For the first property take the union of the supports of the marked forms in \hyperlink{corank-real-cost}{(68)}. For the second, project a smaller space onto the $t$ coordinates. Its sign fraction cannot decrease since projection is injective here. Choose a basis among these coordinates for the smaller space. Each remaining coordinate gives one equation with bounded support by the same antichain argument. Add all their supports to $I$. For instance the size bound $5\left( {h + 1} \right)D + h^{2}\left( {D + 1} \right)$ suffices. Allow every ordered $I$ with the two properties within this bound.

\textbf{Finite descriptions.} On $I$ record the nested subspaces, the axes and all other coordinate forms supported there. These choices are bounded in number in terms of $h$ alone, since each subspace there is spanned by sign words. For each other basis variable $x$ record the set of forms

\begin{equation*}
\FMdisplay{4777}{0pt}{f(z) + ax,\quad a \neq 0,}
\end{equation*}

including $x$ itself, where $z$ are the variables in $I$. Take forms up to sign, choosing the first nonzero coefficient positive in the order of $I$ followed by the outside variable if present. There are only finitely many possible sets, called types here. Record only the multiplicity $m_{A}$ of each type $A$. There are polynomially many choices of these integers, which sum to $t - |I|$. Require $q$ coordinate forms in total.

For each space try all sign assignments on $I$ respecting the recorded conditions. For each such assignment, the other axes independently admit zero, one or two values. Multiply to count words. Test spanning by taking, for each nonempty product, one word and the unit directions of every independently flippable variable on the basis. These span the product by taking differences. Check dimensions, strict inclusions and \hyperlink{corank-order-test}{(58)}. This validates the descriptions without enumerating the full cube.

\textbf{Removing the marks.} For a description let $A_{\ast}$ be the number of coordinate bases of its reduced top space, and $D_{\ast}$ the number of allowed ordered subsets for the particular basis. Besides the lifting factor, give it multiplicity

\begin{equation*}
\FMtarget{corank-mark-factor}\FMdisplay{4789}{3.9em}{\frac{q!2^{q - t}}{A_{\ast}D_{\ast}\prod_{A}m_{A}!}.} \tag*{(69)}
\end{equation*}

Indeed assign labels to the coordinate forms and signs to the nonbasis forms. The basis functions themselves define the positive axes. With the marks fixed, the only redundancy is permuting axes of the same type along with their attached forms. Each attached form identifies its axis by its nonzero coefficient outside $I$. Dividing by $D_{\ast}$ removes the second mark for each basis separately, even if the numbers of choices vary. Division by $A_{\ast}$ then removes the first mark. These factors can be fractional.

Compute $D_{\ast}$ by trying all ordered subsets of bounded size. For $A_{\ast}$, every basis must select at least one form for each axis outside $I$, since only that group of forms sees the axis. Thus at most $|I|$ groups supply more than one form. Enumerate those groups and their selections and the selections supported on $I$. From every other group take any one form and multiply by the number of choices. It is the only selected form involving that axis, so its choice does not affect independence. Test the resulting sets by ordinary rank. All integer and rational computations have polynomial bit cost for fixed $h$, including summation over polynomially many descriptions.

\textbf{Implementation of the draw.} Use chains of length zero with \hyperlink{corank-mark-factor}{(69)} and the lifting factor. Clear denominators of the rational weights before choosing a description. Randomize labels, signs and the partition uniformly. Stirling recursion gives the uniform partition by deciding whether the last element is a singleton. Draw each column by choosing among the products above in proportion to size. To check the other orientation, compute its actual span and choose a coordinate basis. Try all bounded sets $I$ for the first property. If none works, membership is impossible. Otherwise the product count tests membership. Uniform integers up to a given bound can be drawn by rejecting out-of-range bit strings, using the bit length of the bound. This proves the expected time assertion and completes \hyperlink{corank-orders}{Theorem 12.8}.\unskip\nobreak\hfill\(\square\)

\subsubsection[I.6.1 Including a cutoff]{\FMtarget{corank-order-gap}I.6.1 Including a cutoff}

In each of the product counts, $p$ is a sum of a bounded number of terms that are zero or powers of two with nonpositive integer exponents. In any infinite sequence of such sums we can pass to a subsequence on which every term is nonincreasing. Thus no positive value can be approached strictly from below. This also holds for $2^{- j - s}p$. Discarding values below $\lambda$ as after \hyperlink{corank-orders}{Theorem 12.8} therefore gives a strict gap. In the chain formula, if any member is discarded then the smallest member has one-column mass no greater than its mass. The list bounds and superspace counts lose at most $2^{O{(B)}}$ beyond $C\left( {m,n} \right)$, allowing also for $N = n - s$. Decrease $c_{h}$ to keep a strict gap after this loss. The same argument bounds missed arrays for the draw. For fixed $\lambda$ take a fixed dyadic number strictly between the discarded values and $\lambda$, above $2^{- h}$. Testing against it suffices.

\subsection[I.7 Which spaces survive?]{\FMtarget{corank-relative-cores}I.7\enspace{}Which spaces survive?}

We include a short derivation of the list in \hyperlink{corank-relative}{\S{}12.8}, following \hyperlink{cite.corank-ref-RE}{[RE, Theorem B]}. Melo and Winter \hyperlink{cite.corank-ref-MW}{[MW]} study the possible sizes of binary cube sections. For the large sizes see Groenland and Johnston \hyperlink{cite.corank-ref-GJ}{[GJ, Theorems 1 and 9]}. To pass from signs to bits, flip coordinates so $V$ contains the all-ones word. Take the half of its sign words ending in one, subtract them from that word and divide by two. Dropping the last coordinate gives precisely the binary section of the $\left( {r - 1} \right)$-plane obtained by setting that coordinate to zero. The fraction of the maximum size is unchanged.

Use $r$ independent sign columns in $V$ as witnesses and solve for the other coordinates in terms of $r$ independent ones. Each equation holds on more than a quarter of independent signs including the output. Two unequal nonzero coefficient magnitudes would produce four distinct sums after fixing the other signs. Thus all nonzero coefficients have magnitude one. Parity and the central binomial coefficients allow only one, three, five or seven inputs.

In the core no solved form has just one input. The test on coefficient magnitudes works for every choice of free coordinates. Two forms therefore have the same relative signs on their shared inputs. Otherwise exchanging a shared input with the first output would give a coefficient of magnitude two in the second form. Thus distinct forms have distinct supports.

Take a longest form of length $u \geq 5$, succeeding with probability at most $\frac{5}{8}$. A second form using at least two fresh inputs succeeds conditionally with probability at most $\frac{3}{4}$, by fixing all but two. This gives less than half jointly. With one fresh input its conditional chance is at most half plus half the indicator that its shared sum vanishes. This vanishing together with first success has probability at most $\frac{3}{8}$. For at least four shared signs use the central atom. For two, cancellation has chance one half and leaves at least three inputs on the first form. Again joint success is at most $\frac{1}{2}$.

For a contained form of length $v < u$, the joint chance is its own success probability times the chance that $u - v$ signs sum to zero or two, by alignment and symmetry. This gives $\frac{15}{32}$ at $\left( {u,v} \right) = \left( {7,3} \right),\left( {7,5} \right)$ and $\frac{9}{16}$ at $\left( {5,3} \right)$. Of the twenty successful words for five positive inputs, each contained triple fails on the two words where it is the majority set. Two triples would leave only sixteen words. With one triple, write $y = x_{1} + x_{2} + x_{3}$, $z = y + x_{4} + x_{5}$ after sign changes. These are two fours meeting at $y$.

It remains to consider triples. If each pair shares at most one input, the failure events are pairwise independent by conditioning on that input. Three such triples fail somewhere with probability at least $\frac{3}{4} - \frac{3}{16} > \frac{1}{2}$ by inclusion-exclusion. This leaves at most two, giving the first three nonempty types of core in the table.

Otherwise normalize two forms to $x_{1} + x_{2} + x_{3}$ and $x_{1} + x_{2} + x_{4}$. When $x_{1} = - x_{2}$ both succeed. A triple missing either common input still sees three independent signs then and succeeds with probability $\frac{3}{4}$. At $x_{1} = x_{2}$ the first two successes together contribute only $\frac{1}{8}$ unconditionally. Hence every form uses both common inputs. By alignment this says exactly that $j$ signed pair sums agree. Cancellation of the first pair suffices and otherwise each other free sign is prescribed. Thus $p = \frac{1}{2} + 2^{- j}$.

For one signed sum, choices of signs are taken up to reversal. For two fours the only relations on four coordinates are the two generating lines, since combinations using both have support at least six. The numbers of support pairs are $\frac{\binom{8}{4}}{2} = 35$ and $7\frac{\binom{6}{3}}{2} = 70$, each allowing $8^{2}$ orientations. For equal pair sums the proportional classes of columns in an equation matrix recover the matching. Their directions in suitable coordinates are $e_{1},\ldots,e_{j - 1}, - \mathbf{1}$. A change of basis preserving each direction is scalar, so only simultaneous reversal identifies sign choices. Multiply $\left( {2j} \right)!/\left( {2^{j}j!} \right)$ matchings by $2^{2j - 1}$ orientations. In all cases the given relations impose no copies. This verifies \hyperlink{corank-lift-mass}{(57)}.

\subsection[I.8 Proof of the common approximation]{I.8\enspace{}Proof of the common approximation}

For $n - r \geq 2$ use \hyperlink{corank-orders}{Theorem 12.8} with $h = 1$. The only possible dimension is $r$. The list comprises exactly the spaces in \hyperlink{corank-relative-mass}{(56)} and the weights need no subtraction. The draw in \hyperlink{corank-relative-count}{Theorem 12.7} omits the restarts. Each rejected trial has an unlisted smaller span inside the chosen plane or lies in both orientations. The absolute incidence bounds of \hyperlink{corank-order-sum}{Appendix~I.5} for these two cases give rejection probability $O(E)$.

For a square of deficiency one the possible equations are single signed sums on $2,4,6$ or $8$ coordinates by the coefficient test in \hyperlink{corank-relative-cores}{Appendix~I.7}. Thus $Z$ sums their probabilities on both sides, counting repeated incidences. By \hyperlink{corank-square-endpoint}{Lemma H.2} the missing probability for either event is at most $4^{- n}2^{O{(\sqrt{n})}}$.

Within a prescribed plane, rank failure requires dependence of the $n - 1$ free rows. Test first on these rows by \hyperlink{corank-few-count}{Theorem 12.4} at loss one, then match the last row. This costs $O\left( {n^{2}4^{- n}} \right)$ per plane. At rank $n - 1$ the span in either orientation is unique. A plane on each side allows at most $2^{{({n - 1})}^{2}}$ arrays by projection, so each such overlap costs at most $2 \cdot 4^{- n}$. There are only polynomially many planes.

Since $C\left( {n,n} \right) = n\left( {n - 1} \right)2^{- n}$ at this rank, the total of omissions, failures and repeated incidences divided by $C\left( {n,n} \right)$ is at most $2^{- n + O{(\sqrt{n})}}$. Every incidence has equal weight in the draw. Removing the exceptions leaves the same uniform law for the draw and for either conditioning. This proves \hyperlink{corank-relative-count}{Theorem 12.7}.\unskip\nobreak\hfill\(\square\)

\subsection[I.9 The six counts at small deficiency]{\FMtarget{corank-relative-six}I.9\enspace{}The six counts at small deficiency}

To complete \hyperlink{corank-proportional-count}{Theorem 12.3} take $r \geq 2\log_{2}n$ and $k \leq cn$. Put $\lambda = \log_{2}\left( \frac{4}{3} \right)$ and $u = \log_{2}n$. We compare every error with $H$, which is at most $R$ and satisfies $H/F \geq \left( \frac{3}{4} \right)^{n}$ by \hyperlink{corank-wide-transition}{\S{}12.6}.

In \hyperlink{corank-relative-mass}{(56)} the terms with $p \geq \frac{3}{4}$ give exactly $F + H$ in normalized units, doubled on squares. All remaining terms have $p \leq \frac{5}{8}$. Their total is at most $F2^{O{(B)}}\left( \frac{5}{8} \right)^{n}$ by \hyperlink{corank-real-cost}{(68)} and the bounded-$v$ converse in \hyperlink{corank-order-real}{Appendix~I.4} at $h = 1$. That support count uses only $p > \frac{1}{2}$, even at the square endpoint. The estimate \hyperlink{corank-relative-count}{Theorem 12.7}, including \hyperlink{corank-square-endpoint}{Lemma H.2} when $n - r = 1$, adds at most $F2^{- n + O{(B)}}$. Also $J_{\ast}/F \leq 4n\binom{r}{2}2^{k - n}$. Dividing by $H$ gives a common bound

\begin{equation*}
\FMdisplay{4880}{0pt}{2^{O{(B)}}\left( \frac{5}{6} \right)^{n} + 2^{- {({1 - \lambda})}n + O{(B)}}.}
\end{equation*}

Both terms are exponentially small in $n$ for sufficiently small $c$.

\textbf{Transposition on proper rectangles.} For $g = n - m \geq 1$, \hyperlink{corank-proportional-finish}{Appendix~F.4} and \hyperlink{corank-wide-transition}{\S{}12.6} give

\begin{equation*}
\FMdisplay{4884}{0pt}{\begin{matrix}
{F^{\top}/F} & {\leq \left( {r^{2}2^{1 - r}} \right)^{g},} \\
{H^{\top}/F^{\top}} & {\leq 4\binom{r + 1}{4}r2^{2n/{({r + 1})}}\left( \frac{3}{4} \right)^{m},} \\
{J_{\ast}^{\top}/F^{\top}} & {\leq 4m\binom{r}{2}2^{g - r}.}
\end{matrix}}
\end{equation*}

Thus

\begin{equation*}
\FMdisplay{4885}{0pt}{\log_{2}\frac{F^{\top} + H^{\top} + J_{\ast}^{\top}}{H} \leq \lambda n - g\left( {r - 1 - 2\log_{2}r} \right) + \max\left( {0,g - r} \right) + O\left( {u + n/r} \right).}
\end{equation*}

For $g \leq \frac{n}{2}$, $r \geq \left( {\frac{1}{2} - c} \right)n$ with $\frac{1}{2} - c > \lambda$. The right side is at most $\lambda n - r + O(u)$ since $\max\left( {0,g - r} \right) \leq g$ and $g \geq 1$. For $g > \frac{n}{2}$ we have $r \geq 2u$ and $r - 1 - 2\log_{2}r > r/2$ eventually, so $gr$ dominates $n$. This proves the count in both orientations.

At rank $r$ having at most $r$ types on some side is exactly the union of the two copy prescriptions. The row prescriptions lose a fraction at most $2^{- n + O{(\sqrt{n})}}$ to rank failures by \hyperlink{corank-explicit}{\S{}11} and never repeat at rank $r$. On squares the same holds on the other side, with overlap at most $\binom{n}{2}2^{1 - r}F$ by testing on the representatives. On proper rectangles the whole transposed count fits the error. Subtraction gives the assertion with more than $r$ types on both sides. The sampling statement follows from \hyperlink{corank-few-count}{Theorem 12.4}. This proves the remaining range of \hyperlink{corank-proportional-count}{Theorem 12.3}.\unskip\nobreak\hfill\(\square\)

\subsection[I.10 Proof of the sign change]{I.10\enspace{}Proof of the sign change}

\textbf{The two errors.} Take $h = 2$ with $\lambda = \frac{1}{2}$ in \hyperlink{corank-order-gap}{Appendix~I.6.1}. We work in units of $\left( {1 + \mathbf{1}_{g = 0}} \right)C\left( {m,n} \right)2^{- n}$, allowing error $O\left( 2^{- \eta n} \right)$ in these units and decreasing $\eta > 0$ when necessary. Beyond the planes counted by $Z$, at dimension $r$ we gain the planes with $p = \frac{1}{2}$ and, if $g = 1$, transposed copies. The latter contribute

\begin{equation*}
\FMdisplay{4913}{0pt}{2^{n}C\left( {n,m} \right)/C\left( {m,n} \right) = 2^{k + 2}\left( {r + R_{0}} \right)}
\end{equation*}

by the Stirling recursion. Thus we gain $G$. One dimension lower the only retained planes are copies, contributing $2R_{0}$ for the tail. All estimates here hold in aggregate by \hyperlink{corank-order-sum}{Appendix~I.5}. In particular, discarding a smaller plane below the cutoff costs exponentially little even with its multiplicities.

As in \hyperlink{cite.corank-ref-RG}{[RG, Corollary 13]}, we must count how often a copy plane $W$ of dimension $r - 1$ occurs in \hyperlink{corank-relative-mass}{(56)}. Orient each block so its coordinates agree on $W$. Adjoining a sign word outside $W$ gives a plane with $p > \frac{1}{2}$ since $W$ already supplies $2^{r - 1}$ words. The image of the new word modulo $W$ records one choice for a constant block and $2^{b} - 2$ choices of a nonconstant pattern for each block of size $b$. Two nonzero images span the same line precisely up to simultaneous reversal, by comparing a nonzero difference within one block. Thus the number of extensions is

\begin{equation*}
\FMdisplay{4926}{0pt}{\left( {\prod\limits_{A}\left( {2^{|A|} - 1} \right) - 1} \right)/2.}
\end{equation*}

Every such $W$ occurs. Summing this number over the $2^{k + 1}$ signings per partition gives the subtraction $L_{0}$. Hence the probability coefficient is $G - M_{e}$. At $r = 1$ there is no lower plane and the sums over it are zero.

\textbf{Variation distance.} Let $J$ count representations by the oriented planes of \hyperlink{corank-relative-mass}{(56)}. The missing probability $\text{Pr}\left( {F_{e},J = 0} \right)$ has coefficient $G$ in the same units. Indeed the lower copy planes are covered, and an exact span of dimension $r$ on a given side cannot have two representations there. The overlap on opposite sides fits the error by \hyperlink{corank-order-sum}{Appendix~I.5}. The draw has density $J/Z$ against the original sign law. If $\text{Pr}\left( F_{e} \right) \geq Z$ this dominates the target density wherever $J \geq 1$, so the variation distance is exactly the missing conditional mass, the best possible with this support. Otherwise we must add

\begin{equation*}
\FMdisplay{4939}{0pt}{\left( {1 - \text{Pr}\left( F_{e} \right)/Z} \right)\ \text{Pr}\left( J = 1\, \middle| \, F_{e} \right)}
\end{equation*}

to that distance. No higher multiplicity contributes a deficit since $\text{Pr}\left( F_{e} \right)/Z\rightarrow 1$. At rank $r$ repeated representations require opposite-side overlap. Lower ranks have exponentially small conditional mass by \hyperlink{corank-few-count}{Theorem 12.4} and \hyperlink{corank-first-rows}{\S{}12.7}. Thus the probability of a single representation given $F_{e}$ is $1 - \exp\left( {- \mathrm{\Omega}(n)} \right)$ by \hyperlink{corank-order-sum}{Appendix~I.5}. Both normalizers divided by $\left( {1 + \mathbf{1}_{g = 0}} \right)C\left( {m,n} \right)$ equal $1 + O\left( {\exp\left( {- \mathrm{\Omega}(n)} \right)} \right)$. Since the coefficients cost only $2^{O{(B)}}$, decreasing $c$ proves the variation estimate.

\subsubsection[I.10.1 Counting the dominant half sections]{I.10.1 Counting the dominant half sections}

Let $U\left( {d,s} \right)$ count cores as in \hyperlink{corank-relative}{\S{}12.8} with $p = \frac{1}{2}$, spanning signs, $d$ equations and $s$ coordinates. Then

\begin{equation*}
\FMtarget{corank-order-D}\FMdisplay{4952}{3.9em}{SD = \sum\limits_{d,s}2^{- d}S\left( {m,r + d} \right)\binom{r + d}{s}U\left( {d,s} \right).} \tag*{(70)}
\end{equation*}

This is the same lift as \hyperlink{corank-lift-mass}{(57)}. For the complete table see \hyperlink{cite.corank-ref-RG}{[RG, Proposition 12]}. We prove the two facts about the list we need, following \hyperlink{cite.corank-ref-RE}{[RE, Theorem F]}. It is finite, and $s \leq 2d + 3$ except that $U\left( {2,8} \right) = 26\, 880$.

As soon as some of the equations already succeed on half the free cube, every remaining expression must work there for every choice of unused signs. An expression using a fresh variable would then be a copy. Indeed flipping that sign forces its coefficient to have magnitude one and the rest of the expression to vanish on all successful words, which span. Thus only the inputs of the subsystem can occur in the core. A bounded number of inputs bounds the whole core, since all forms are determined by their values on a basis of successful sign words and no form repeats up to sign.

If some choice of free coordinates gives unequal nonzero coefficient magnitudes in an equation, the four sums test of \hyperlink{corank-relative-cores}{Appendix~I.7} forces that equation alone to attain half. With $v$ terms including its output, every sum on the other $v - 2$ terms must take one of four values. Successive flips in the increasing direction give at least $v - 1$ values. Hence $v \leq 5$, so $s \leq d + 4$.

Otherwise keep the aligned signs of \hyperlink{corank-relative-cores}{Appendix~I.7}. The possible input counts are still three, five and seven. A seven cannot occur. Alone it exceeds half, and with another form it gives strictly less than half by \hyperlink{corank-relative-cores}{Appendix~I.7}. With a five, a second form using two fresh inputs gives less than half. A second form with one fresh input forces equality, using six inputs in all. If every other support is contained in the five, then $s \leq d + 5$ with $d \geq 2$.

For triples alone a pair always exceeds half. Three whose pairwise intersections have size at most one give less than half. For two sharing two variables we need a third missing one of the common variables, since otherwise equal signed pair sums exceed half. The third forces equality by \hyperlink{corank-relative-cores}{Appendix~I.7} and the three use at most six inputs. Seven would make the third disjoint from the first two and give $\left( \frac{5}{8} \right)\left( \frac{3}{4} \right) < \frac{1}{2}$. Thus $s \leq d + 6$ with $d \geq 3$.

To reach $s = 2d + 4$ we are left with a five and a second form using one fresh variable. The two equations equate signed sums on three classes of sizes $2,2,4$, whether the second form has three or five inputs. The classes are the common terms and the two sets of remaining terms including the respective outputs. There are $2 \cdot 2 \cdot 6 + 2 \cdot 4 = 32$ successful words on the eight coordinates. The zero sums span five dimensions by differences of balanced words, and common sum two supplies the sixth. The classes are recovered as the proportional columns of the two equations. Only simultaneous reversal is redundant, giving $8!2^{7}/\left( {2!2!4!2!} \right) = 26\, 880$ spaces. No two coordinates agree up to sign, since a nonzero relation uses at least two whole classes. This proves the claims about \hyperlink{corank-order-D}{(70)}.

\subsubsection[I.10.2 Locating the change]{\FMtarget{corank-order-location}I.10.2 Locating the change}

First take $k\rightarrow\infty$, $k = O\left( {\log m} \right)$. For $b \leq k + 1$ we have

\begin{equation*}
\FMdisplay{4972}{0pt}{\frac{m!/\left( {m - 2b} \right)!}{2^{b}b!} \leq S\left( {m,m - b} \right) \leq \frac{m^{2b}}{2^{b}b!}.}
\end{equation*}

Use $b$ disjoint pairs below and a forest with $b$ edges connecting the blocks above. The bounds differ by a factor $1 + O\left( {k^{2}/m} \right)$. For $S_{\ast}$ multiply both bounds by $3^{b}$, using $2^{v} - 1 \leq 3^{v - 1}$ for a block of size $v$. Thus

\begin{equation*}
\FMdisplay{4980}{0pt}{R_{0} \sim \frac{m^{2}}{2\left( {k + 1} \right)},\quad L_{0} \sim 3^{k + 1}R_{0}.}
\end{equation*}

In \hyperlink{corank-order-D}{(70)}, for each fixed $d$, $S\left( {m,r + d} \right)/S \sim \left( {2k/m^{2}} \right)^{d}$. The exceptional core therefore gives

\begin{equation*}
\FMdisplay{4983}{0pt}{D \sim \frac{2}{3}k\left( {k - 1} \right)m^{4}}
\end{equation*}

as $26\, 880/8 \neq 2/3$, while all other terms together cost at most $m^{3}$ times a fixed polynomial in $k$. Also $T = o\left( L_{0} \right)$. Thus $L_{0}/D \sim X$.

Even a near tie can be decided by the exact coefficients. Any nonzero $G - M_{e}$ has absolute value at least $1/\left( {2^{k}S} \right) = 2^{- O{({\log^{2}m})}}$. At equality return to \hyperlink{corank-orders}{Theorem 12.8} with $h = 2$ before discarding the terms strictly below half. Disjoint signed sums zero on four and six coordinates, together with $k - 2$ disjoint copies, give a positive term with $p = 15/32$. The balanced signs span each sum-zero plane by differences, and symmetry gives the direct sum. After division by $C\left( {m,n} \right)$ this contributes at least $\left( {15/32} \right)^{n}2^{- O{({\log^{2}m})}}$. All subtractions involving lower copies are already in $L_{0}$, since every extension of such a copy plane has $p > \frac{1}{2}$. Remaining negative terms can come only from smaller spans. A noncopy one rank lower has $p \leq \frac{3}{4}$ and contributes at most $\left( \frac{3}{8} \right)^{n}$ up to the common factor $2^{O{(B)}}$ even after summing multiplicities. The error \hyperlink{corank-order-error}{(67)} at $h = 2$ is smaller still since $B = o(n)$. Thus a tie gives a positive remainder.

Finally let $k/\log m\rightarrow\infty$ and $m \leq 2r$. In \hyperlink{corank-order-D}{(70)} each ratio $S\left( {m,r + d} \right)/S$ is at most polynomial in $m$, by successively merging the two smallest blocks. Each merged block has bounded size and can be specified and split again at polynomial cost. On the other hand

\begin{equation*}
\FMdisplay{5007}{0pt}{L_{0} \geq \left( {2^{k + 1} - 1} \right)R_{0},\quad R_{0} \geq 1/\left( {\left( {r - 1} \right)2^{2m/r}} \right)}
\end{equation*}

by $2^{v} - 1 \geq 2^{v - 1}$ and \hyperlink{corank-wide-transition}{\S{}12.6}. If $g = 1$ we also have $k \leq 2cm$ and need a bound beating $T$. Retain only the partitions with $k + 1$ doubletons in the numerator of $L_{0}$. The forest bound above gives

\begin{equation*}
\FMdisplay{5014}{0pt}{L_{0} \geq \left( {3^{k + 1} - 1} \right)\frac{m^{2}}{2\left( {k + 1} \right)}\exp\left( {- O\left( {k^{2}/m} \right)} \right).}
\end{equation*}

For small $c$ this exceeds $2^{k}$ times any fixed polynomial in $m$ eventually. Hence $M_{e}$ dominates. Together the two regimes give the claim by passing to subsequences. The optimality statements follow from the variation calculation, since almost all conditional mass has $J = 1$. This finishes \hyperlink{corank-change-sign}{Theorem 12.9}.\unskip\nobreak\hfill\(\square\)

\section[J When a small bias favors a single block]{\FMtarget{corank-biased-block}J\enspace{}When a small bias favors a single block}

A vanishing bias can make one block of identical rows account for the entire deficiency. We give sufficient conditions. The precise onset remains open here.

Let $m \leq \left( {1 - \varepsilon} \right)n$ for fixed $0 < \varepsilon < 1$. Give each entry the value $+ 1$ with probability $p$ and $- 1$ with probability $q = 1 - p$, independently. Put $\lambda = \log\left( {p/q} \right) > 0$, using natural logarithms.

\begin{fmstatement}
\FMtarget{corank-one-block}\textbf{\color{ink}Theorem J.1.}\enspace For $1 \leq k < m$, $r = m - k$, assume

\begin{equation*}
\FMdisplay{5030}{0pt}{\frac{n\lambda}{\left( {\log n} \right)^{2}}\rightarrow\infty,\quad\frac{n\lambda^{2}}{\log n}\rightarrow 0,\quad k\lambda\rightarrow\infty.}
\end{equation*}

Then the probabilities of rank $r$ and of rank at most $r$ both equal

\begin{equation*}
\FMdisplay{5033}{0pt}{\left( {1 + o(1)} \right)\binom{m}{k + 1}\left( {p^{k + 1} + q^{k + 1}} \right)^{n}.}
\end{equation*}
Given either rank condition, the following experiment has total variation error $o(1)$. Choose a uniform set of $k + 1$ rows. Fill them with one common word whose entries are independent, taking value $- 1$ with probability $\frac{1}{1 + \exp\left( {\left( {k + 1} \right)\lambda} \right)}$. Fill the other rows independently with the original law.
\end{fmstatement}

For instance take $\lambda = n^{- 2/3}$. At $\left( {k + 1} \right)\lambda - \log n\rightarrow x$ finite, the number of negative entries in the common word tends in law to a Poisson variable of mean $\exp\left( {- x} \right)$ by the binomial limit. In particular, the chance that the block is entirely positive tends to $\exp\left( {- \exp\left( {- x} \right)} \right)$.

For square sign matrices and fixed $k$, Jain, Sah and Sawhney \hyperlink{cite.corank-ref-JSS}{[JSS, preprint v1, p. 2, after Conjecture 1.2]} suggest that the deficiency usually comes from one block of equal rows or columns up to sign. This holds for fixed unequal weights. For fair signs and $k \geq 2$, disjoint pairs predominate \hyperlink{cite.corank-ref-RF}{[RF, \S{}\S{}13.1 and 22]}. The paragraph after \hyperlink{cite.corank-ref-JSS}{[JSS, Conjecture 1.3, p. 2]} allows several groups and leaves sign changes unspecified. For rectangular counts and conditional sampling at fixed $k$ with varying weights, see \hyperlink{cite.corank-ref-RF}{[RF, Theorem 21.1 and \S{}21.3]}. In \hyperlink{corank-one-block}{Theorem J.1}, $k\rightarrow\infty$ and the repeated rows agree without sign changes.

\subsection[J.1 A moment and a deletion estimate]{J.1\enspace{}A moment and a deletion estimate}

Appending rows turns \hyperlink{corank-wide-count}{Theorem 12.1} into a high moment bound. The bias favors words with few minuses. Deleting those positions limits how many independent such words can occur.

For $r$ draws $X$, possibly dependent, write $V$ for their span and $B$ for its number of sign words, counting both signs. Use subscript zero for fair sampling. Put $K = k + \left\lfloor {\varepsilon n/2} \right\rfloor$ and $L = k + \left\lfloor {\varepsilon n/4} \right\rfloor$. If $K$ appended rows all land in $V$, the enlarged matrix $Y$ has rank at most $r$. Since $r + K \leq \left( {1 - \varepsilon/2} \right)n$, \hyperlink{corank-wide-count}{Theorem 12.1} gives

\begin{equation*}
\FMdisplay{5057}{0pt}{{\mathbb{E}}_{0}B^{K} \leq 2^{nK}\Pr_{0}\left( {\operatorname{rank}Y \leq r} \right) \leq 2^{K + 1}S\left( {r + K,r} \right) \leq 2^{K + 1 + n}r^{K},}
\end{equation*}

where the last bound records each class minimum, giving $S\left( {r + K,r} \right) \leq \binom{r + K}{r}r^{K}$.

For the likelihood ratio $D$ of $X$ relative to fair sampling, $\log\left\| D \right\|_{s} \leq s\lambda^{2}n^{2}/8$ in the fair norm for $s \geq 1$. Each factor is $\exp\left( {\pm \lambda/2} \right)/\cosh\left( {\lambda/2} \right)$ and $\cosh(x) \leq \exp\left( {x^{2}/2} \right)$. Hölder with $s = K/\left( {K - L} \right) = O_{\varepsilon}(1)$ gives, since $L \geq \varepsilon n/5$ eventually and $\lambda^{2}n = o\left( {\log n} \right)$,

\begin{equation*}
\FMdisplay{5068}{0pt}{\left( {{\mathbb{E}}B^{L}} \right)^{1/L} \leq r2^{{({K + 1 + n})}/K}\exp\left( {s\lambda^{2}n^{2}/\left( {8L} \right)} \right) \leq n^{2}.}
\end{equation*}

Put

\begin{equation*}
\FMdisplay{5069}{0pt}{w = \left\lceil {\frac{20}{\lambda}\left( {\log n + \frac{n}{k}} \right)} \right\rceil,\quad h = \left\lceil {\frac{512}{\varepsilon}\left( {1 + \frac{k\log n}{n}} \right)} \right\rceil.}
\end{equation*}

Call a sign word near if it has at most $w$ minuses. Write $d$ for the dimension spanned by near words of $V$. We have $hw/n = O_{\varepsilon}\left( {\left( {\log n} \right)^{2}/\left( {n\lambda} \right) + 1/\left( {k\lambda} \right)} \right) = o(1)$. We claim

\begin{equation*}
\FMdisplay{5074}{0pt}{\Pr\left( {d \geq j} \right) \leq 2^{- {({1 - o{(1)}})}jn}\quad\left( {1 \leq j \leq h} \right).}
\end{equation*}

Take $1 \leq j \leq \min\left( {h,r} \right)$ since $d \leq r$. Delete the minus positions of $j$ independent near words. All project to the ones vector. Thus $V$ loses at least $j - 1$ dimensions and adding the ones row costs no rank. This gives rank at most $r + 1 - j$ for the augmented matrix after deleting at most $jw$ columns. There are $2^{o{(n)}}$ choices of deleted set. The remaining width $N = n - o(n)$ has $N - r \geq \varepsilon n/2$.

At fair sampling, flipping each column independently makes the augmented matrix independent and fair without changing rank. Hence \hyperlink{corank-rect}{Corollary 10.1} gives the stated bound there. This proves the claim also under the actual law for $j \geq \varepsilon\left( {\log_{2}n} \right)/1000$. Indeed $s = \sqrt{\left( {\log n} \right)/\left( {n\lambda^{2}} \right)}$ tends to infinity and $s\lambda^{2}n = o\left( {\log n} \right)$. By Hölder the probability costs at most the fair probability to power $1 - 1/s$ times $\exp\left( {o\left( {n\log n} \right)} \right)$.

For smaller $j$ work directly with the augmented matrix. Extend the ones row to a row basis. Express each remaining row as a form on that basis. If some form uses more than $n^{1/5}$ random rows, choose the basis and row, fit on independent columns and test the remaining columns. There are fewer than $2^{4n}$ choices including the signs on the fitting minor\textquoteright{}s output. Each fresh column passes with probability $O\left( n^{- 1/10} \right)$. Indeed, generate each input by a fair sign with probability $2q$ and by a fixed positive sign otherwise. Among $a$ inputs at least $a/2$ are fair except for probability at most $2^{a}\left( {1 - 2q} \right)^{a/2}$. Condition on their locations and apply the two-level chain bound. Thus long forms together cost at most $2^{- \varepsilon n{({\log_{2}n})}/30}$ eventually.

Otherwise choose $j$ nonbasis rows. Their labels and short forms cost $o(n)$ bits together, recording each support, invertible sign minor and outputs as in \hyperlink{corank-shared-shift}{Appendix~E.4}. Only rows actually used in a form need be labelled, and its support avoids the $j$ chosen rows. Given all other rows, the chosen ones are prescribed at cost at most $p^{jN}$. This proves the claim.

The same test gives one more bound. Fix any sign word $y$. The probability that $y \in V$ but no row equals $\pm y$ is at most $2^{o{(n)}}\left( {3/8} \right)^{n}$. For a minimal relation involving $y$, fit a long form as above, starting the basis with $y$ instead of the ones row. A short relation has at least three terms. At a given coordinate with fixed entry of $y$, its probability for the remaining fair signs is at most $3/8$ by symmetry and the one-level chain bound on all terms. For biased signs the factor is at most $\left( {2p} \right)^{1 + n^{1/5}} = 1 + o(1)$.

\subsection[J.2 Which completions contribute?]{J.2\enspace{}Which completions contribute?}

Write $a(y)$ for the number of minuses in a word and $Z$ for the sum of $\exp\left( {- \lambda a(y)} \right)$ over sign words of $V$. Then $k$ new draws land in $V$ with probability $p^{nk}Z^{k}$. Split $Z = U + W$ into near and other words. We compare ${\mathbb{E}}Z^{k}$ with $R = p^{n}\left( {1 + \exp\left( {- \left( {k + 1} \right)\lambda} \right)} \right)^{n} \geq 2^{- n}$.

\textbf{Two or more independent near words.} Since $w < n/2$, the near words include at most one from each opposite pair. Thus $U \leq 2^{d - 1}$ when $d \geq 1$. At $d = 0$ we have $U = 0$. For $2 \leq d < h$ the deletion estimate bounds the total contribution to ${\mathbb{E}}U^{k}$ by

\begin{equation*}
\FMdisplay{5129}{0pt}{\sum\limits_{j = 2}^{h - 1}2^{{({j - 1})}k - {({1 - o{(1)}})}jn} \leq 2^{- n - \mathrm{\Omega}_{\varepsilon}{(n)}}.}
\end{equation*}

For $d \geq h$, Hölder gives at most $n^{2k}{\Pr\left( {d \geq h} \right)}^{1 - k/L} \leq 2^{- 3n}$ since $1 - k/L \geq \varepsilon/5$ eventually.

\textbf{One near word.} For $d = 1$ call the unique near word $y$. If some row equals $y$, summing over all choices gives weight at most

\begin{equation*}
\FMdisplay{5136}{0pt}{r\sum\limits_{y}p^{n}\exp\left( {- \left( {k + 1} \right)\lambda a(y)} \right) = rR.}
\end{equation*}

If a row equals $- y$, the analogous bound is $rq^{n}\left( {1 + \exp\left( {- \left( {k - 1} \right)\lambda} \right)} \right)^{n}$. Its ratio to $rR$ is at most $\exp\left( {- n\lambda/2} \right)$ eventually, since the difference of the two logarithms of the parenthesized factors is at most $2\lambda\exp\left( {- \left( {k - 1} \right)\lambda} \right)$. Otherwise use the fixed-word estimate above and sum over $2^{o{(n)}}$ near words. These last two costs are $o\left( {R/n^{2}} \right)$.

\textbf{Other words.} We have $W \leq B\exp\left( {- \lambda w} \right)$. With $\eta = n^{- 6}$,

\begin{equation*}
\FMdisplay{5146}{0pt}{\left( {U + W} \right)^{k} - U^{k} \leq \left( {\left( {1 + \eta} \right)^{k} - 1} \right)U^{k} + \left( {1 + \frac{1}{\eta}} \right)^{k}W^{k}}
\end{equation*}

by convexity. The expectation of the last term is bounded by $\left( {\left( {1 + n^{6}} \right)n^{2}\exp\left( {- \lambda w} \right)} \right)^{k} \leq \exp\left( {- 10n} \right)$ by the moment estimate. The remaining error is $O\left( n^{- 5} \right){\mathbb{E}}U^{k} = o\left( {R/n^{2}} \right)$.

At rank at most $r$ some $r$ rows span the whole matrix, padding a basis if necessary. For each such choice the only surviving completions have $d = 1$, all $k$ new rows equal to $y$, and one of the $r$ rows equal to $y$. Hence outside the event of $k + 1$ equal rows the rank probability is at most

\begin{equation*}
\FMdisplay{5157}{0pt}{\binom{m}{r}p^{nk}o\left( \frac{R}{n^{2}} \right) = o\left( {\binom{m}{k + 1}\left( {p^{k + 1} + q^{k + 1}} \right)^{n}} \right).}
\end{equation*}

Here $p^{nk}R = \left( {p^{k + 1} + q^{k + 1}} \right)^{n}$ and $\binom{m}{r}/\binom{m}{k + 1} = \left( {k + 1} \right)/r \leq n$.

Finally, for a given set of $k + 1$ rows equality costs exactly $\left( {p^{k + 1} + q^{k + 1}} \right)^{n}$ and gives the law stated in the theorem. Given their common word the remaining $r - 1$ draws extend it to an independent family except for probability at most $np^{n - r + 1}$ by projection, since in a span of dimension $i$ all but $i$ coordinates are forced. On success rank is $r$ and the set is unique. These disjoint successes give the lower bound and have probability $1 - o(1)$ under the experiment and either rank conditioning. On them the experiment assigns mass proportional to the original law, as each matrix arises from exactly one set. Thus conditioning further on success gives identical laws. This proves \hyperlink{corank-one-block}{Theorem J.1}.\unskip\nobreak\hfill\(\square\)

\section[Verification]{Verification}

Each Lean comparison named here is a folder in \FMcode{Review}. Its file \FMcode{Challenge.lean} states the results and imports only Mathlib, \FMcode{Solution.lean} proves them, and \FMcode{comparator.json} lists the statements to compare. The exception is \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Challenge.lean}{\FMcode{Signs}}. Its \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Challenge.lean}{\FMcode{Challenge.lean}}, \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Solution.lean}{\FMcode{Solution.lean}} and \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/comparator.json}{\FMcode{comparator.json}} are at the root of the \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/README.md}{public repository}.

\textbf{Checked in Lean.} \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Challenge.lean}{\FMcode{Signs}} has two statements. \FMcode{uniform\_square} gives both bounds of \hyperlink{corank-main}{Theorem 1.1} and a relative error of at most $\varepsilon$ in the exponent. \FMcode{rectangular\_exact\_and\_tail} gives the bounds of \hyperlink{corank-rect}{Corollary 10.1} for signs, for exact rank and for the tail, with the same logarithmic form. In both, the cutoff for $n$ depends on $\varepsilon$ alone.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankBits/Challenge.lean}{\FMcode{CorankBits}} has seven statements. They count sign and bit matrices of each size, give the border identity of \hyperlink{corank-border}{\S{}1.2} as a construction, count and law, and prove the bounds of \hyperlink{corank-rect}{Corollary 10.1} for square and rectangular bit matrices. They also give the square bit upper bound with the error in the base, as in Song and Wang \hyperlink{cite.corank-ref-SW}{[SW, Theorem 1.1]}.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankExplicit/Challenge.lean}{\FMcode{CorankExplicit}} has three statements giving \hyperlink{corank-quant}{Corollary B.5} with its constants for signs and bits, and the order of the error with a numerical constant.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankLog/Challenge.lean}{\FMcode{CorankLog}} proves \hyperlink{corank-log-rate}{Theorem B.4}, the sharper linear cutoff following it and the order of the error with one constant for every $n \geq 2$. These four comparisons contain fifteen statements.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankFast/Challenge.lean}{\FMcode{CorankFast}} has three statements giving \hyperlink{corank-faster}{Theorem B.1} for signs and bits, for exact rank and for the tail. \FMcode{faster} bounds the relative error by $7/u$ under either condition. \FMcode{uniform\_order} and \FMcode{small\_order} give the two orders of error, each with one constant for all $n \geq 2$ and all $m$ and $k$. The two statements of \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankFastLemmas/Challenge.lean}{\FMcode{CorankFastLemmas}} are \hyperlink{corank-cheap}{Lemma B.2} and \hyperlink{corank-overlap-lemma}{Lemma B.3}.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankLow/Challenge.lean}{\FMcode{CorankLow}} has two statements giving \hyperlink{corank-second-count}{Theorem C.1}. \FMcode{second\_count} has the three counts for signs and the comparison of $R$ with $F_{+}$, and \FMcode{fair\_bits} transfers the two unrestricted counts to bits with one fewer row and column and rank one less.

The seven statements of \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankTransition/Challenge.lean}{\FMcode{CorankTransition}} cover \hyperlink{corank-crossover}{Appendix~C.2}. They bound the errors in the four conditional probabilities and give the occupancy bound, the comparison of the two orientations and the limit of the logarithmic ratio. They also show which family predominates on each side of the limiting aspect ratio, give this ratio to four decimals, and bound the effect of one more column.

\href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/Review/CorankFinite/Challenge.lean}{\FMcode{CorankFinite}} has six statements on \hyperlink{corank-finite-count}{Appendix~C.5}. They give the lower bound at each rank and its exactness for $j \leq 2$, the upper bounds for the tail and at exact rank, the reduction from signs to bits, and the probability of rank at most three for the seven by seven sign square. The exact rank-four formula in that section has a written proof only.

\textbf{Complete tables.} The Lean proof of \hyperlink{corank-second-count}{Theorem C.1} uses results proved and counted in three comparisons of the binary products paper. In \FMcode{ProductComplete}, \FMcode{all\_ranks} gives the bound in \hyperlink{corank-table-code}{Appendix~D.1} for every $r \geq 1$. \FMcode{BinaryProducts} gives the product bounds. \FMcode{ProductSplit} gives the split graph completion for $r \geq 6$ and the maximality of the full tables. The direct encoding of signs and the single induction in \hyperlink{corank-table-proofs}{Appendix~D} are specific to the paper proof.

\textbf{Proved only on paper.} The \hyperlink{corank-minimum}{minimum in }\hyperlink{corank-intro}{\S{}1} proved in \hyperlink{corank-explicit}{\S{}11} and the general smoothing estimate in \hyperlink{corank-smooth}{Lemma 6.1} have written proofs only. The prescribed-pivot count in \hyperlink{corank-stop-square}{Appendix~B.4.2} and the restriction on square exceptions in \hyperlink{corank-square-small}{Theorem E.1} have written proofs only. The nine comparisons here omit \hyperlink{corank-wide}{\S{}12} and its proof in \hyperlink{corank-wide-proof}{Appendix~E} and \hyperlink{corank-proportional-proof}{Appendix~F}, including the uniform copy law, the two corrections to the rank count, the error profile, maximizing rank and sampling results in \hyperlink{corank-profile}{\S{}12.4} and the high moment of the span size. In particular \hyperlink{corank-every-rank}{Theorem 1.2}, the incidence bounds \hyperlink{corank-near-incidence}{Lemma A.1} and \hyperlink{corank-balanced-incidence}{Lemma F.1}, the entropy estimates used for the latter, the continuation to smaller ranks in \hyperlink{corank-bridge}{Appendix~G} and the small-deficiency count in \hyperlink{corank-few-proof}{Appendix~H} have written proofs only. The same applies to \hyperlink{corank-bit-relations}{Lemma H.1}, \hyperlink{corank-square-endpoint}{Lemma H.2}, \hyperlink{corank-relative-count}{Theorem 12.7}, the expansion and algorithm in \hyperlink{corank-orders}{Theorem 12.8} and the transition in \hyperlink{corank-change-sign}{Theorem 12.9}. These proofs assume no theorem on approximate duality. The transition in \hyperlink{corank-wide-transition}{\S{}12.6} concerns $J_{\ast}/H$ and $C/A$. The comparison \FMcode{CorankTransition} treats $J/H$ in the different range of \hyperlink{corank-second-count}{Theorem C.1}. The result for vanishing bias and its sampling law in \hyperlink{corank-biased-block}{Appendix~J} are also proved only on paper.

\textbf{The choice of pivot.} For \hyperlink{corank-log-rate}{Theorem B.4} Lean can choose the pivot after fixing one prime. A maximal minor modulo that prime is nonsingular over the reals. Extend it to a pivot of full real rank. This pivot still captures the modular rank. The modular Schur formula on the inner minor then recovers each exterior word along the pivot from its projection, while the real Schur formula gives the smaller square of \hyperlink{corank-stop-square}{Appendix~B.4.2}. For a prescribed pivot in \hyperlink{corank-large-systems}{Appendix~E.3} the modular rank can drop, which is why \hyperlink{corank-pivot-differences}{Appendix~B.4.1} handles that case separately.

\textbf{Other steps.} No comparison here states \hyperlink{corank-incidence}{Lemma 2.1}, \hyperlink{corank-smooth}{Lemma 6.1}, \hyperlink{corank-restrict}{(6)} or \hyperlink{corank-scalar}{(7)}. The Lean library has versions of these steps in \FMcode{FiniteMath/Corank}. In order they are \FMcode{uniform\_incidence} in \FMcode{Large.lean}, \FMcode{binary\_small\_corank} for the special last-block estimate with explicit constants in \FMcode{Smooth.lean}, \FMcode{restriction\_sum} in \FMcode{Restrict.lean} and \FMcode{eventually\_binary\_real} in \FMcode{Scalar.lean}.

The Lean project for this paper proves both sides of the equivalence at the end of \hyperlink{corank-main}{Theorem 1.1} separately. It omits the equivalence itself, the count at rank at most $n/2$ in \hyperlink{corank-intro}{\S{}1} (immediate from \hyperlink{corank-main}{Theorem 1.1}), the conclusions drawn from other work in \hyperlink{corank-previous}{\S{}1.1} except the fair-bit rates, and the second route in \hyperlink{corank-route}{Appendix~A.2}.

\textbf{Differences.} The comparisons express rank probabilities as fractions of all sign or bit matrices, with rank over the reals. The sign counts in \hyperlink{corank-second-count}{Theorem C.1} use the normalization of \hyperlink{corank-types}{Appendix~C.1}. The probability model in \FMcode{Finite\allowbreak{}Math/Corank/Fair\allowbreak{}Signs.lean} uses one independent fair Boolean per cell. \FMcode{Client.lean} in the same directory connects the two formulations and proves the uniform limit in \hyperlink{corank-main}{Theorem 1.1}. The formal argument can differ locally. For example, its restriction estimate uses arbitrary complex weights, and the proof of \FMcode{CorankExplicit} uses other constants in some intermediate steps.

\textbf{Computed.} The singularity probability $0.580$ at $n = 7$ in \hyperlink{corank-intro}{\S{}1} comes from an exact count outside these comparisons. The program \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/papers/corank/small_ranks.cpp}{\FMcode{small\_ranks.cpp}} counts the bit matrices of order six by rank and applies the border identity of \hyperlink{corank-border}{\S{}1.2}. \href{https://oeis.org/A064231}{OEIS A064231} also lists the sign counts at order seven for ranks one through six. \href{https://oeis.org/A064230}{A064230} gives all seven rank counts for $6 \times 6$ bit matrices. No proof depends on these entries.

The program \FMcode{copy\_law.cpp} counts the $9 \times 9$ sign matrices of each rank and all square sign matrices of rank four. It merges equivalent spans by an invariant that is not proved complete. A separate enumeration with canonical forms gave the same values. It gives the order-nine comparisons with \hyperlink{corank-every-rank}{Theorem 1.2} in \hyperlink{corank-intro}{\S{}1}. At rank four the exact count in \hyperlink{corank-finite-count}{Appendix~C.5} gives the ratios in \hyperlink{corank-intro}{\S{}1} directly, independently of the program. For $r = 1,\ldots,8$ the exact probability of rank $r$ at order nine is $1$, $0.996$, $0.850$, $1.523$, $2.428$, $3.085$, $2.772$ and $1.455$ times the formula.

The program \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/papers/corank/bounds.py}{\FMcode{bounds.py}} gives finite enclosures for both rank events and evaluates the cutoffs in \hyperlink{corank-quant}{Corollary B.5}, \hyperlink{corank-faster}{Theorem B.1} and the paragraph following \hyperlink{corank-log-rate}{Theorem B.4}. Its \FMcode{loss} command bounds the error from \hyperlink{corank-explicit}{\S{}11} by rounding the square root up and the base-two logarithm down. The conditional percentages in \hyperlink{corank-width-example}{Table~1} have no Lean statement. They come from \href{https://github.com/nousance/finite-math-papers/blob/finite-math-v4/papers/corank/residual.py}{\FMcode{residual.py}}. It uses outward rounding and the occupancy bound of \hyperlink{corank-crossover}{Appendix~C.2}. For the displayed example, integer inclusion and exclusion independently locates both sides of the crossing. No part of \hyperlink{corank-faster}{Theorem B.1} or \hyperlink{corank-second-count}{Theorem C.1} depends on either program.

\textbf{Checks.} The 9 comparisons have 35 statements in all. With Lean and Mathlib 4.37.0, Comparator matched every statement with its proof, and three kernels accepted the proofs: Lean\textquoteright{}s own, NanoDa and con-ron. The proofs use no axioms other than \FMcode{propext}, \FMcode{Quot.sound} and \FMcode{Classical.choice}. The runs were made on an existing build and without Comparator\textquoteright{}s inner sandbox, which the container does not allow. They do not show that a statement says what the paper claims.

\textbf{Earlier Lean work.} \href{https://github.com/google-deepmind/formal-papers-2025/blob/6ef2753ce1aa0af97ab518e696ca3cd9f6a75421/arxiv/2510.12933/Papers/arxiv_2510_12933/MainTheorem.lean\#L193-L199}{Google DeepMind} formalized \hyperlink{cite.corank-ref-HKSS}{[HKSS, Theorem 1.1]}, with an unspecified $c > 0$ in $\exp\left( {- cnk} \right)$. As of 16 December 2026, \href{https://leanprover.github.io/lean-eval-leaderboard/problems/annals_random_bernoulli_matrices/}{Lean Eval} lists nine accepted submissions for Tikhomirov\textquoteright{}s singularity theorem \hyperlink{cite.corank-ref-T}{[T]}, which includes the square sign case $k = 1$. For $2 \leq m < n$ and $k = 1$, Xie\textquoteright{}s \href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-20-000020\&version=1}{BooleanThreshold} formalization gives a \href{https://github.com/XinyuanXie-hub/BooleanThreshold/blob/20954df4139daa40da1659eaf5bbc44ab65350a7/Solution.lean\#L129-L137}{finer estimate} with a leading term and an error bound \hyperlink{cite.corank-ref-X}{[X, Theorem 7]}.

\section[AI disclosure]{AI disclosure}

Large language models contributed ideas, drafted and checked proofs, and wrote code and text. Errors may remain in the arguments or in the translation of mathematical claims into formal statements. This paper has not been peer reviewed.

\textbf{What was checked.} Verification describes the Lean checks of 35 statements. For 15 of them AI sessions made two readings, one describing the statement without the paper and one looking for differences from the paper. The text has been revised since some of these readings. No such pair of readings is recorded for the other 20.

\textbf{What was not checked.} \hyperlink{corank-every-rank}{Theorem 1.2} on the probability of every rank and the formulas of \hyperlink{corank-wide}{\S{}12} have written proofs only, including their error terms, the counts beyond copies, the relative expansions, the polynomial time algorithm, the change of sign and the sampling laws. So have the exact rank-four count in \hyperlink{corank-finite-count}{Appendix~C.5}, the minimum in the explicit bound of \hyperlink{corank-explicit}{\S{}11}, the bound with a growing prime in \hyperlink{corank-route}{Appendix~A.2} and the result for small bias in \hyperlink{corank-biased-block}{Appendix~J}. The exact integer decisions in \hyperlink{corank-worst-error}{Proposition 12.5} use the Baker\textendash{}Wüstholz theorem. No person has recorded a comparison of the Lean statements with the paper. No review of the proofs by an independent expert is recorded.

\textbf{The author\textquoteright{}s checks.} There is no record yet of what the author has read or checked in this paper.

\section[References]{References}
\begingroup
\renewenvironment{thebibliography}[1]{%
  \list{}{%
    \setlength{\leftmargin}{0pt}%
    \setlength{\labelsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{\parskip}}%
  \renewcommand{\makelabel}[1]{\small\color{lagoon}\bfseries ##1\hfil}%
  \let\FMitem\bibitem
  \renewcommand{\bibitem}[2][]{%
    \par\settowidth{\labelwidth}{\small\bfseries [##1]\hspace{.65em}}%
    \ifdim\labelwidth<3.6em \labelwidth=3.6em\fi
    \parshape 1 \labelwidth \dimexpr\linewidth-\labelwidth\relax
    \FMitem[##1]{##2}}%
}{\endlist}

\endgroup
\clearpage
\endgroup

%% file: parts/rank-precision.tex
\begingroup
\newgeometry{textwidth=155mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=13mm}

\setcounter{secnumdepth}{3}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\setcounter{footnote}{0}
\renewcommand{\arraystretch}{1}
\setlist{itemsep=4.5pt plus 2pt minus 1pt,topsep=9pt plus 3pt minus 5pt,leftmargin=2.5em,parsep=4.5pt plus 2pt minus 1pt}
\setlist[enumerate]{label=\arabic*.}
\nonfrenchspacing
\definecolor{ink}{HTML}{162837}
\definecolor{ocean}{HTML}{164A77}
\definecolor{amber}{HTML}{9B371C}
\definecolor{wash}{HTML}{EBF3FA}
\definecolor{cool}{HTML}{ADCFEF}
\definecolor{warm}{HTML}{F3C6AC}
\definecolor{light}{HTML}{C1CFD7}

\pagestyle{fancy}\fancyhf{}
\fancyhead[L]{\small\sffamily\bfseries\color{ocean}RESEARCH PREPRINT \quad\textcolor{ink}{/}\quad 1 JAN 2027}
\fancyhead[R]{\small\sffamily\bfseries\color{amber}EXPERIMENTAL AI PRODUCTION}
\fancyfoot[L]{\small\sffamily\color{ink}Rare ranks to exponential precision}
\fancyfoot[R]{\small\sffamily\color{ink}\thepage}
\renewcommand{\headrule}{\hbox to\headwidth{\color{light}\leaders\hrule height .65pt\hfill}}
\setlength\parskip{.28em plus .08em minus .06em}
\setlength\parindent{1.25em}
\setlength\emergencystretch{1.2em}
\setcounter{tocdepth}{1}
\raggedbottom
\widowpenalty=8000
\clubpenalty=8000
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\entry}[1]{\par\smallskip\noindent{\bfseries\color{ocean}#1.}\enspace}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength\fboxsep{10pt}\noindent
  \colorbox{wash}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}\color{ink}#1\end{minipage}}\par\endgroup\smallskip}
\newcommand{\Sign}{\{\!-\!1,1\}}
\newcommand{\pr}{\mathbb P}
\newcommand{\lineset}{\mathcal L}
\newcommand{\cores}{\mathcal I}
\newcommand{\sourcecredit}{\par\smallskip{\footnotesize\color{ink}
This experimental manuscript and its arguments were produced with AI.
No human authorship, responsibility for the claims or independent
endorsement is asserted. The results await independent review.}\par}

\hypersetup{urlcolor=ocean,linkcolor=ocean,citecolor=ocean}

\setcounter{page}{1}
\renewcommand{\thepage}{B.\arabic{page}}
\pdfbookmark[0]{B. Paper 1a. Rare ranks to exponential precision}{part-rank-precision}
\phantomsection\label{part-rank-precision}\hypertarget{start-rank-precision}{}

\noindent{\small\sffamily\bfseries\color{ocean}RANDOM MATRICES \quad / \quad COUNTING AND SAMPLING}
\par\medskip
{\raggedright\LARGE\bfseries
Rare ranks to exponential precision\\[3pt]
\large in rectangular sign matrices\par}
\sourcecredit
\smallskip
\noindent\textit{Supplement to Paper 1.} References to the main paper
use the numbering of the accompanying text \cite{rank-precision-P1}. Theorem and
equation numbers without a citation are local to this supplement.
\par\bigskip
\noindent
Independently fill an $m$ by $n$ rectangle with fair signs and compute
its rank over the reals. We give a deterministic polynomial-time
relative approximation to the probabilities of rank $r$ and of rank
at most $r$, and an expected polynomial-time sampler for either
conditioning. For each fixed positive integer $h$ the error is at
most $2^{-h(r+n/r-1)}$ when $n-r\ge h+2$ and $1\le r<m\le n$,
for all sufficiently large $n$. At ranks at least a fixed positive
fraction of $n$ the exponent can be increased to $hn$.
The proof counts intersections with the sign cube. Before subtracting
smaller spans it tests whether the sample already spans a bounded
set of distinguished coordinates. That test keeps a single deficient
array from being charged to too many larger spaces.

\section{Accuracy and the source of the problem}\label{rank-precision-s:scope}
Write $A$ for the sign matrix and $k=m-r$, $b=n-r$. All logarithms
are to base two unless written $\ln$. For $1\le t\le x$ set
\[
    N_t(x,y)=2^{ty+x-t}S(x,t),\qquad
    C_t(x,y)=2^{-xy}N_t(x,y).
\]
Here $S(x,t)$ is a Stirling number of the second kind. Partition
the rows into $t$ classes, give each class a word of $y$ signs and
assign each additional row a relative sign. This counts $N_t(x,y)$
prescriptions. If the $t$ words are independent the result has rank
$t$ and the classes are recoverable.

\begin{theorem}\label{rank-precision-thm:precision}
Fix an integer $h\ge1$ and $0<\eta<1$. There are algorithms with
the guarantees below, uniformly for $1\le r<m\le n$. Either event
$\rank A=r$ or $\rank A\le r$ can be specified.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Range & Error bound for large $n$\\
\midrule
$b\ge h+2$, all ranks & $2^{-h(r+n/r-1)}$\\
$b\ge h+2$, $r\ge\eta n$ & $2^{-hn}$\\
$b=h+1$ & $2^{-hn+O_h(\sqrt n)}$\\
\bottomrule
\end{tabular}
\end{center}
The error is relative for deterministic probability estimation and in
total variation for conditional sampling. The cost in bit operations
is polynomial in $n$, in expectation for sampling. At any bounded
rank one can evaluate and sample exactly.
\end{theorem}

\entry{Scope}
The exponent $r+n/r-1$ is at least $2\sqrt n-1$. At rank
$\lfloor\sqrt n\rfloor$ this gives any fixed multiple of $\sqrt n$
in the exponent. At $r=\lfloor n/3\rfloor$ we get any fixed multiple
of $n$. The degree of the polynomial and the threshold for $n$ may
depend on the requested depth and on $\eta$. We give no practical
threshold. The result leaves open the same arbitrary precision
when $b$ is fixed independently of the requested depth.

\entry{Inputs and advance}
For fair bit squares, Jain, Sah and Sawhney \cite[\S2.2]{rank-precision-JSS} obtained
the limiting exponent for fixed deficiency. Song and Wang
\cite[Theorem 1.1 and Remark 1.2]{rank-precision-SW} treated growing deficiency $o(\sqrt{\log n})$.
For signs, Hunter, Kwan, Sauermann and Sawhney \cite[Theorem 1.1]{rank-precision-HKSS}
gave an exponential bound uniform in the deficiency on squares.
Here we need relative errors for individual probabilities.
The uniform rank equivalent appeared in
\href{https://github.com/nousance/finite-math-papers/releases/tag/corank-v2}{Paper 1, version 2}.
We use the proof and numbering of the accompanying paper
\cite[Theorem 1.2]{rank-precision-P1}. In particular, writing
$D=N_r(m,n)$, either event has between $D/2$ and $3D$
arrays for large $n$. Indeed the second orientation occurs in that
equivalent only for $r\ge3$. Its ratio to $D$ is
$2^{(1-r)(n-m)}S(n,r)/S(m,r)$. For $r\ge5$,
$S(x+1,r)/S(x,r)\le r+\binom r2\le 2^{r-1}$ for $x\ge r$,
by the recurrence and merging two blocks. For $r=3,4$ and
$m\to\infty$ the ratio is $(1+o(1))(2r/2^r)^{n-m}$ since
$S(x,r)\sim r^x/r!$. For bounded $m$ it tends to zero at these
two ranks.

\hyperlink{corank-orders}{Theorem 12.8 (any fixed depth)} of \cite{rank-precision-P1} uses the cutoff
and subtraction in its equations \hyperlink{corank-order-test}{(58)}--\hyperlink{corank-order-weights}{(59)}. At depth $a$ it requires
$b>a$ and $k\le c_a n$. Its additive probability error is in units
of $C_r(m,n)$, so the lower bound just proved converts it to a
relative error at a cost of at most a factor of two. Its sampling
bound is already in total variation. Taking $a=h$ gives the last
row of our table since there $k\le h+1$.
For $b\ge h+2$, apply it at depth $h+1$ when $k\le\delta n$,
with $\delta\le c_{h+1}$.
Its relative and sampling errors are bounded by
\[
    2^{-(h+1)n+O_h(\sqrt n+k\log(en/k))}.
\]
Fix $\delta>0$ small enough to make this at most $2^{-hn}$
eventually. This suffices since $r+n/r-1\le n$. We address the
remaining regime $k\ge\delta n$, which includes the case where
both $r$ and $k$ are proportional to $n$ and that where $r$ grows
arbitrarily slowly. In this range we replace the unweighted
subtraction of \hyperlink{corank-order-weights}{(59)} in \cite{rank-precision-P1} by \eqref{rank-precision-eq:weight} and
\eqref{rank-precision-eq:subtract} below. The extension depends on controlling
both the number of weighted incidences and the mass missed by
the two lists.

\panel{\textbf{What the weight can and cannot do.}
A rank-one array belongs to $2^{m-1}-1$ two-planes obtained by
splitting its rows into two nonempty classes of signed copies.
The weight in Section~\ref{rank-precision-s:weights} retains three quarters of
each incidence. Of the four subsets of the two coordinate lines,
only the pair loses independence. This example is below our
rank cutoff. In general the chain bound depends on the largest
class of copies, and Lemma~\ref{rank-precision-lem:large} pays for large classes.
The weight controls the remaining choices while keeping every
full span at weight one.}

\entry{Route}
Section~\ref{rank-precision-s:weights} describes the weight and bounds the number
of larger spaces that can receive it. Section~\ref{rank-precision-s:error} proves
the error estimate from a density statement. Section~\ref{rank-precision-s:algorithm}
gives the implementation. The remaining sections prove the density
statement. Only that step needs separate arguments at different
rank scales.

\section{Testing a few coordinates before subtraction}\label{rank-precision-s:weights}
Work in either orientation, with $x$ rows and $y$ columns.
Only subspaces $V\subseteq\R^x$ spanned by sign vectors are used.
Put
\[
   p(V)=2^{-\dim V}|V\cap\Sign^x|.
\]
Projection onto independent coordinates gives $p(V)\le1$. Fix a
positive integer $M$. Call $V$ dense if $p(V)\ge2^{-M}$. Write
$\lineset_t(x)$ for the set of dense $t$-planes. Equal coordinates
up to sign on $V$ give a single line of $V^*$, since proportional
coordinates agree up to sign on any sign vector. Let $L(V)$ be the
largest number of labels on one such line.

\begin{lemma}\label{rank-precision-lem:core}
For constants $c,C$ depending only on $M$, each dense $t$-plane
has a set $I$ of at most $c$ independent coordinate lines such that
in $V^*/\Span(I)$ the distinct nonzero coordinate directions are
independent. Moreover
\[
       |\lineset_t(x)|\le 2^{Cn}t^{x-t}\qquad(1\le t\le x\le n).
\]
\end{lemma}
\begin{proof}
Choose any $t$ independent coordinates as variables. Every other
coordinate is a linear form taking sign values on at least a
$2^{-M}$ fraction of the sign cube on those variables. If it has
$u$ nonzero coefficients, each of its two target values occurs on
at most $\binom u{\lfloor u/2\rfloor}$ inputs on its support, by
orienting the coefficients positively and counting an antichain.
Thus $u\le u_M$ for a constant $u_M$. Its coefficients lie in a
fixed finite rational set, since we can recover them on that support
using $u$ independent sign inputs from $V$ and their sign outputs.

A list with two disjoint invertible column minors of full row
size has length at most $5M$ by \eqref{rank-precision-eq:collision} below. Take the
union of the supports in a longest such list. A coordinate using
two fresh indices would extend both minors. The union therefore
gives the required $I$, with $c=5Mu_M$. Conversely, given such an
$I$, choose one coordinate for each distinct nonzero direction in
the quotient. Together with $I$ they form a basis, and every
coordinate uses at most one variable off $I$. Choose the variable
labels and $I$, then specify each other form using the finite set
of coefficients and at most one of $t$ indices. This gives the count.
\end{proof}

Let $\cores(V)$ contain \emph{all} sets $I$ as in
Lemma~\ref{rank-precision-lem:core} with size at most $c$. Use distinct lines,
counting each set just once, including the empty set if it qualifies.
For $U\subseteq V$ define
\[
   f(U,V)=\frac{\#\{I\in\cores(V): I\text{ remains independent on }U\}}
                    {|\cores(V)|}.
\]
The restriction test is independent of the signs of the chosen
representatives. In particular $f(V,V)=1$.

\panel{\textbf{A fractional incidence.}
In the three-plane $V$ given by $x_1+x_2=x_3+x_4$, every three
coordinates are independent. The valid sets are the six pairs and
the four triples. On $U=\{(a,b,a,b): a,b\in\R\}$ only the four
pairs taking one coordinate of each kind remain independent.
Hence $f(U,V)=4/10$. A constant column span receives weight zero.}

Let $a(U)$ count arrays with column span exactly $U$ in this
orientation. Take as initial weight of $V$ the number of arrays in
$V^y$ with sign entries that span on the coordinates of $I$,
averaged over $I\in\cores(V)$. Thus
\begin{equation}\label{rank-precision-eq:weight}
    w(V)=\sum_{U\subseteq V} f(U,V)a(U).
\end{equation}
There is no density condition on $U$ here.

\begin{lemma}[How many larger spaces can charge one span?]\label{rank-precision-lem:extensions}
Fix an integer $J\ge1$. From any positive-dimensional sign-spanned $U$ there are at most
$n^B 2^{B L(U)}$ strict chains
\[
     U=V_0\subsetneq V_1\subsetneq\cdots\subsetneq V_s,\qquad
     \dim V_s-\dim U\le J,
\]
with each $V_i$ for $i>0$ dense and $f(V_{i-1},V_i)>0$.
Here $B$ depends only on $M,J$.
\end{lemma}
\begin{proof}
It suffices to encode the first step $U\subsetneq V$, since $L$
cannot increase along the chain. Guess labels of a witnessing set
$I$ of independent coordinate lines. The surjection
\[
       V^*/\Span(I)\longrightarrow U^*/\Span(I|_U)
\]
has kernel dimension $e=\dim V-\dim U$. From the basis of distinct
nonzero coordinate directions on the left discard $e$ directions
so the rest project to a basis on the right. Record one label for
each discarded direction.

Call a label exceptional if its image on the right is zero or lies
on a nonzero image line of a discarded direction. In $U^*$ all these
labels lie in a space $W$ of dimension at most $c+e$. Take a sign
basis of $U$ and retain a subset giving a basis of $U/W^\perp$.
Values on those vectors determine any element of $W$. For the
coordinate labels the values are signs, so there are at most
$2^{\dim W}$ restrictions, each carrying at most $L(U)$ labels.
This gives at most $2^{c+e}L(U)$ exceptional labels.

For every other image line exactly one direction on the left maps
to it. Use its least label as anchor. The expression for each label
on that line as a combination of its anchor and $I$ is forced on
$U$ since those functions remain independent. The same expression
holds on $V$. Among the exceptional labels at most $2e$ directions
on the left need anchors, the discarded ones and at most $e$
survivors whose images coincide with discarded images. Guess their
anchors, then for each exceptional label specify a form on $I$ alone
or on $I$ and one such anchor. There are boundedly many choices
per label by fitting to independent sign inputs on $V$. All anchors
together with $I$ are a basis on $V$, so these data determine the
plane. Only boundedly many labels were guessed individually.

Agreement up to sign persists under restriction, so each of the
at most $J$ steps costs $O_{M,J}(\log n+L(U))$ bits. Enlarging
$B$ covers the whole chain and the choice of its length.
\end{proof}

\section{The counting error}\label{rank-precision-s:error}
From now on $k\ge\delta n$. Choose a fixed lower bound $R$ for $r$,
large enough in terms of $h,\delta,\eta$. We deal with $r<R$ by
exact counting in Section~\ref{rank-precision-s:algorithm}. Write
\[
   \sigma_t=t+n/t-1,\qquad
   H=\begin{cases}
        hn & (r\ge\eta n),\\
        h\sigma_r & (r<\eta n).
      \end{cases}
\]
The next lemma is the structural input to the computation.

\begin{lemma}[Density on one side]\label{rank-precision-lem:cover}
Fix $A>0$ and $\delta,\theta>0$. There are constants $M,R_0$
such that for all sufficiently large $n$, whenever
$m\le n$, $m-t\ge\delta n$ and $t\ge R_0$, at most
\[
       N_t(m,n)\,2^{-A\sigma_t}
\]
arrays of rank $t$ have neither column nor row span dense.
For $t\ge\theta n$ the same bound holds with $n$ in place of
$\sigma_t$.
\end{lemma}

We prove the lemma in Sections~\ref{rank-precision-s:forms}--\ref{rank-precision-s:small}.
Apply it with $A=h+4$, $\theta=\min(\eta,1/(4h))/2$.
At $t=r$ the count missed by both lists is at most
$D2^{-H-4\sigma_r}$. If $H>n/2$ then $r\ge2\theta n$ for
$R\ge4h$, since otherwise $h(r+n/r-1)\le n/2$. Consequently the
stronger bound applies also at every fixed distance below $r$
in this case.

\entry{Which lists are needed}
Choose $M$ by Lemma~\ref{rank-precision-lem:cover}, then $c,C$ by
Lemma~\ref{rank-precision-lem:core}. Fix an integer $J$ with $\delta J>C+h+6$.
Take $R>J+R_0$, to be increased below.
Use both orientations. On each keep the lists $\lineset_t(x)$ for
$t=r-j$, $0\le j<J$, and compute, in increasing dimension,
\begin{equation}\label{rank-precision-eq:subtract}
    b(V)= w(V)-\sum_{\substack{U\subsetneq V\\ U\ \mathrm{listed}}}
                         f(U,V)b(U).
\end{equation}
Use only the current orientation inside this formula.
Sum $b(V)$ over both orientations, in dimension $r$ for the point
and in all retained dimensions for the tail.

\entry{Comparisons}
For $t$ large,
\begin{equation}\label{rank-precision-eq:growth}
 2t\le \frac{N_t(x+1,y)}{N_t(x,y)}
    \le 2t+2\binom t2\le 2^t
    = \frac{N_t(x,y+1)}{N_t(x,y)}\qquad (x\ge t).
\end{equation}
Indeed each partition into $t-1$ classes refines to one with $t$
classes, and there are at most $\binom t2$ ways to merge two classes.
Apply the Stirling recurrence. It follows that
$N_t(n,m)\le N_t(m,n)$, by comparing the two ways to grow from
the $m$-square. For fixed $j\le J$, merging $j$ times also gives
\begin{equation}\label{rank-precision-eq:drop}
  N_{r-j}(x,y)\le D\,2^{-jn+O_J(\log n)}
   \qquad ((x,y)=(m,n)\text{ or }(n,m)).
\end{equation}
By \cite[Theorem 1.2]{rank-precision-P1} this bounds, up to an absolute factor,
the number of arrays of rank at most $r-j$. For all arrays with
columns in a listed $t$-plane, counted with multiplicity, a cruder
bound follows from Lemma~\ref{rank-precision-lem:core}. We have
\begin{equation}\label{rank-precision-eq:raw}
       2^{Cn}t^{x-t} 2^{ty}\le 2^{Cn}N_t(x,y).
\end{equation}

\begin{lemma}[Repetitions and overlaps]\label{rank-precision-lem:large}
For any fixed $F>0$ and $0<\epsilon<\delta/2$, increase $R$ if
necessary. Put $l=\lceil\epsilon n\rceil$. The following counts
are each at most $D2^{-Fn}$ for large $n$.
\begin{enumerate}
\item Arrays of rank $t=r-j$, $0\le j<J$, with at least $l$
equal rows or columns up to sign.
\item Incidences of arrays with a listed plane $V$ having $L(V)\ge l$,
regardless of the actual rank.
\item Incidences with a listed plane on each side simultaneously.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first count specify $l$ labels and their relative signs
using at most $2n$ bits. Delete $l-1$ copies. Rank is unchanged and
the deleted entries are determined. Apply the uniform rank equivalent
on the shortened rectangle. Each of the two copy counts has lost
a factor of at least $(2t)^{l-1}$ by \eqref{rank-precision-eq:growth}. Take $R$
large and apply \eqref{rank-precision-eq:drop}.

For the second count perform the deletion in the plane itself. Its
dimension and number of sign words are unchanged. Apply
\eqref{rank-precision-eq:raw} to the shortened plane. Compared with the original
bound we save $t^{l-1}$ up to the $2n$ bits of choices.
This pays for $2^{Cn}$ and the required error by increasing $R$.

For the third count, projection to the two coordinate bases allows
at most $2^{r^2}$ arrays per pair. There are at most
$J^2 2^{2Cn}r^{2n}$ pairs and $D\ge2^{rn}$. Since
$r(n-r)\ge\delta rn$, the bound follows on increasing $R$.
\end{proof}

\entry{Summing errors along chains}
Take $B$ from Lemma~\ref{rank-precision-lem:extensions}, then
$0<\epsilon<\delta/2$ with $B\epsilon<1/8$, and $F>B+h+6$ in
Lemma~\ref{rank-precision-lem:large}. This finishes the choices before taking
$R$ large. For every listed plane, subtract $a(V)$ from
\eqref{rank-precision-eq:subtract} and use \eqref{rank-precision-eq:weight}. The result is an
initial error from unlisted proper subspaces, minus the weighted
errors of listed proper subspaces. Iteration and the triangle
inequality give the following bound for $\sum_V|b(V)-a(V)|$.
Count an array of unlisted actual span $U$ once for each chain
starting at $U$ with one or more listed successors and positive
edge factors. We can discard the factors since each is at most one.
We bound this sum on each side separately.

\begin{enumerate}
\item \emph{Actual rank $r-j$, $0\le j<J$.}
There is no chain at $j=0$. Otherwise the chain count per array
is at most $n^B2^{Bn}$, so the large classes cost
$o(D2^{-H})$ by part 1 of Lemma~\ref{rank-precision-lem:large}. For all other
arrays the bound is $n^B 2^{n/8}$. If $H\le n/2$ this is paid for
by \eqref{rank-precision-eq:drop} as $j\ge1$. If $H>n/2$, arrays missed on both
sides cost at most $N_{r-j}(m,n)2^{-(h+4)n}$ before the chain
factor. An array listed on the opposite side has an incidence on
both sides since the chain has a first listed successor. Use
part 3 of Lemma~\ref{rank-precision-lem:large}.

\item \emph{Actual rank at most $r-J$.}
Start the count at the first listed successor $V$ of dimension
$t=r-j$. This avoids counting extensions across a possibly large
dimension gap. If $L(V)\ge l$, apply part 2 of
Lemma~\ref{rank-precision-lem:large} and allow $n^B2^{Bn}$ continuations.
Otherwise there are at most $n^B2^{n/8}$. In the $t$ independent
coordinates of $V$ the $t$ by $y$ array has lost at least $J-j$
dimensions. By the rank equivalent, the fraction among all sign
arrays on these coordinates is at most
$2^{-(J-j)y+O_J(\log n)}$, since $t\le y$ and a partition
with $J-j$ mergers has at most $t^{2(J-j)}$ choices.
The $x-t$ other rows are determined. Thus
\eqref{rank-precision-eq:raw} and \eqref{rank-precision-eq:drop} give at most
\[
      D\,2^{Cn-jn-(J-j)y+n/8+O_{J,B}(\log n)}.
\]
Here $y\ge\delta n$ and $jn+(J-j)y\ge\delta Jn$.
\end{enumerate}
Both sums are $o(D2^{-H})$. The difference between the requested
count and the sum of listed actual counts is of this same order.
Indeed, use \eqref{rank-precision-eq:drop} for the deep tail, the density lemma at
$r$, the same two cases for $H$ below rank $r$, and the overlap
bound. Since either target is at least $D/2$, after division by
$2^{mn}$ this proves the relative accuracy in
Theorem~\ref{rank-precision-thm:precision}.

\section{Exact arithmetic and conditional sampling}\label{rank-precision-s:algorithm}

\entry{A single plane}
The coordinate description in Lemma~\ref{rank-precision-lem:core} lets us compute
$\cores(V)$ by trying subsets of at most $c$ distinct coordinate
lines. Test independence and compare the number of distinct nonzero
directions in the quotient with its dimension. Ordinary elimination
also tests each restriction to a smaller plane, giving $f$ exactly.

For $I\in\cores(V)$ use one coordinate per line in $I$, extended
by one per nonzero quotient direction. For each sign assignment $z$
on $I$ count its lifts $g(z)$. Check the pure core forms and then
multiply the numbers of admissible signs on the other variables,
each zero, one or two. Write $T(d,S)$ for the number of ways to
finish with a spanning projection when $d$ columns remain and the
current projected span is $S\subseteq\R^{|I|}$. Then
\begin{equation}\label{rank-precision-eq:states}
 T(0,S)=\ind_{\dim S=|I|},\qquad
 T(d,S)=\sum_z g(z)T(d-1,S+\Span(z))\quad (d>0).
\end{equation}
Only spans of subsets of the bounded cube occur. The average of
$T(y,0)$ over $I$ is exactly $w(V)$, including the empty set case.
This computation has no dependence on the number of larger planes.

\entry{Counting chains without listing the planes}
A direct loop over $\lineset_t(x)$ would be too expensive. Expand
\eqref{rank-precision-eq:subtract} as strict chains of listed spaces
$V_0\subsetneq\cdots\subsetneq V_s$, $s<J$. The contribution is
\[
   (-1)^s w(V_0)\prod_{i=1}^s f(V_{i-1},V_i),
\]
with the dimension test on $V_s$. It is invariant under signed
permutations of coordinates and under lifting signed copies on
$V_s$. In the latter assertion, recompute the distinct coordinate
lines on each smaller space after restriction. Removing a repeated
coordinate leaves each set of lines and the projection tests
unchanged.

We give the details of the enumeration, adapting the marking
argument of \cite[Appendix I.6, equation \hyperlink{corank-mark-factor}{(69)}]{rank-precision-P1}. Merge copies on
$V_s$ to leave $q$ distinct labels, retaining one per line.
Let $t=\dim V_s$. Mark a coordinate basis on this reduced space and
an ordered auxiliary subset $Z$ of size at most
$Z_0=\max\{4,c+J^2(u_M+1)\}$.
Within this cutoff require that
\begin{enumerate}
  \item every top coordinate uses at most one variable outside $Z$,
  \item in the top basis coordinates every smaller space is defined
        by equations involving only $Z$.
\end{enumerate}
The cutoff is the same for enumeration, weights and sampling.
The mark is separate from the tests in \eqref{rank-precision-eq:weight}.

Every basis has a valid mark. Start with the
support union in Lemma~\ref{rank-precision-lem:core}. Projection of each smaller
plane onto the top basis preserves dimension and cannot decrease
sign fraction. Its codimension there is at most $J$, so choosing
independent coordinates on its image gives at most $J$ equations
of support at most $u_M+1$. Add their supports for all $s<J$
smaller planes. This uses at most $c+J^2(u_M+1)$ variables.

On $Z$ record its axes, the other pure forms and the nested
subspaces for the smaller members. Use each subspace just once,
for example by putting its defining equations in reduced row
echelon form. There are boundedly many
possibilities, since the conditions describe sign-spanned projected
spaces. For each axis $v$ outside $Z$, record the set of forms
\[
       a v+\lambda(z),\qquad a\ne0,
\]
including $v$. Record forms up to sign by making the first nonzero
coefficient positive in the order of $Z$ followed by $v$. There are
boundedly many such sets, called types. Enumerate only their
multiplicities $m_P$ with sum $t-|Z|$. This gives polynomially
many descriptions including the choices of $q,t,Z$ size and chain
length. Require $q$ forms in all, distinct up to sign.

For each space try every assignment on $Z$ consistent with its
conditions and use the product of admissible signs outside $Z$.
This counts all sign words. To test their span use one point in
each nonempty product and the differences obtained by flipping any
one free variable. These generate the span of the product.
Discard descriptions failing the dimension, spanning, inclusion
or density tests. In \eqref{rank-precision-eq:states} and on the edges of each
remaining chain, use the actual lines on the relevant space,
regardless of the auxiliary mark.

\entry{Multiplicity}
Write $A_*$ for the number of coordinate bases of the reduced
top. For the particular basis, let $D_*$ count the valid ordered
subsets of sizes $0$ through $\min(t,Z_0)$. Multiply by
\begin{equation}\label{rank-precision-eq:marks}
    S(x,q)2^{x-q}\,
    \frac{q!\,2^{q-t}}{A_*D_*\,\prod_P m_P!}.
\end{equation}
The first factor lifts copies in blocks ordered by least label.
The numerator assigns labels to forms and signs to nonbasis forms.
The basis labels themselves define positive axes. With the two
marks fixed, the only redundancy comes from permuting the outside
axes of a given type along with their attached forms. Indeed each
such form identifies its unique outside axis. Averaging first over
the auxiliary marks removes $D_*$ separately for each basis.
Averaging over bases then removes $A_*$. This order matters when
the number of possible auxiliary marks varies.

To find $D_*$ test at most $\sum_{l=0}^{\min(t,Z_0)}t^l$ tuples.
No longer tuple counts, even if it satisfies both support conditions.
Each basis counted by $A_*$ must choose a form in every outside group since no other
group uses its axis. At most $|Z|$ groups contribute extra forms.
Enumerate these groups and their chosen subsets, and the selection
of pure forms. In every remaining group the one selected form has
a private nonzero coefficient. Its choice cannot affect independence,
so multiply by the group size. This leaves polynomially many rank
tests. All fitted coefficients have bounded bit size. Determinants
on the growing arrays, the integer counts and all factorials have
polynomial bit size. Even a product of the denominators of all the
polynomially many contributions has polynomial bit size.

\panel{\textbf{Why the order of averaging matters.}
Give the three-plane $x_1+x_2=x_3+x_4$ one more free
coordinate $x_5$. Take the smaller space $x_5=x_1$ inside
this four-plane. Here $Z_0\ge4$, so the cutoff permits every
size. A top basis omits one of the first four
coordinates. If it keeps $x_1$, the auxiliary set must contain
$x_5,x_1$ and at least one of the other two basis variables.
This gives $D_*=2\cdot 3!+4!=36$. If the basis omits $x_1$,
the lower equation uses every basis variable, giving $D_*=24$.
There are $3\cdot36+24$ marked versions. Dividing by the local
$D_*$ gives $3+1$ and then dividing by the four bases gives one.}

\entry{Sampling}
Use only length-zero descriptions weighted by \eqref{rank-precision-eq:marks}
times $w(V)$, in both orientations and the requested dimensions.
Randomize labels, signs and the partition uniformly. For the
partition use Stirling recursion, choosing whether the last label
is a singleton. Choose $I$ with probability proportional to
$T(y,0)$ and use \eqref{rank-precision-eq:states} to draw successive $z$ and
uniform admissible lifts. Discard zero weights. All choices reduce
to uniform integers after clearing denominators, implemented by
rejecting out-of-range bit strings.

Restart unless the columns span $V$. On a transposed draw also
restart if the actual span in the original orientation is listed
there. To test membership, try the bounded core subsets on the
actual span. Failure to find one excludes density. Otherwise the
product count gives the exact fraction. Here the input plane might
have small density. Use ordinary rational elimination on the sampled
entries, whose minors still have polynomial bit size. Every array spanning $V$
passes the test for every $I$. Thus every covered array has the
same weight in a single trial after the two rejection checks, and
total variation distance is exactly the omitted fraction.

The excess proposal mass over the sum of the listed actual counts
is $o(D)$. Indeed apply the nonempty chain estimates in
Section~\ref{rank-precision-s:error} to the first edge, allowing \emph{all} actual
proper subspaces. At drops $1\le j<J$ use \eqref{rank-precision-eq:drop} even
when $H>n/2$, since only an $o(D)$ bound is needed. The overlap
also costs $o(D)$. The number of trials therefore has mean $1+o(1)$.

\entry{Bounded ranks}
At each $t\le r<R$, there are at most $2^{t-1}$ distinct rows
up to sign by projection on a basis, and likewise for columns.
Enumerate every reduced sign table of rank $t$ with no repetitions
up to sign on either side. A table with $a$ rows and $b'$ columns
lifts to
\[
       S(m,a)S(n,b')2^{m-a+n-b'}
\]
arrays by using the least member of each class as its representative
in increasing order. This decomposition is unique. Sum the weights
or draw proportionally, as appropriate. This gives exact counts
and exact conditional samples at bounded rank.

\input{parts/bounded-forms.tex}

\section{Density at large and intermediate ranks}\label{rank-precision-s:middle}
We prove Lemma~\ref{rank-precision-lem:cover}. In the proofs about the rank
distribution alone, write $r$ for the rank under test, called $t$
in the lemma. Use $u=\log n$.

\subsection{Ranks proportional to the order}
For any fixed $\rho>0$ suppose $r\ge\rho n$. Apply
Lemma~\ref{rank-precision-lem:forms} with loss exponent $A+2$. In its good
orientation the coordinate functions on the column span, viewed
on the first independent rows, are the observed forms of that
lemma. Their supports and the number of core axes are bounded.
The same counting argument as in Lemma~\ref{rank-precision-lem:core} therefore gives
$2^{C'n}r^{x-r}$ planes, with $C'$ fixed before choosing a density
threshold. Each with $p(V)<2^{-M}$ contributes at most
$2^{ry-My}$ arrays. Since $y\ge\delta n$ and
$N_r(x,y)\le N_r(m,n)$ by \eqref{rank-precision-eq:growth}, take
$\delta M>C'+A+2$. This proves the stronger claim here.

\subsection{Reducing an intermediate rank by deletion}
We show a square bound for
\begin{equation}\label{rank-precision-eq:middle}
      \sqrt n\,u^2\le r\le n/512 .
\end{equation}
The following argument builds on the short shifts and the
marked rows of \cite[Appendices E.4 and F.1]{rank-precision-P1}. By starting with
Lemma~\ref{rank-precision-lem:forms} we can use a single support cutoff throughout
\eqref{rank-precision-eq:middle}. A second moment from the rank equivalent will
suffice after deletion.

Use units of $N_r(n,n)$, set $b=n-r$, and scan the rows, keeping
each one that increases rank. To count by the resulting ordered
basis, first draw an $r$ by $n$ sign matrix $X$ uniformly. Write
$s_i$ for the number of sign words up to sign in the span of its
first $i$ rows, and $s=s_r$. Use the weight
\[
  W(X)=\frac{1}{S(n,r)}
     \sum_{j_1+\cdots+j_r=b}\prod_{i=1}^r s_i^{j_i}
\]
on full rank and zero otherwise. The indices $j_i$ are nonnegative.
As in \cite[\S12.7]{rank-precision-P1}, each of the $j_i$ skipped
rows at rank $i$ has $2s_i$ choices. Thus restrictions on $X$ cost
exactly their weighted expectation. Replacing $s_i$ by $i$ gives
one by recording first appearances in a partition. We also have
\begin{equation}\label{rank-precision-eq:history}
      W(X)\le\binom{n-1}{r-1}(s/r)^b
\end{equation}
on full rank by $S(n,r)\ge r^b$.

Apply Lemma~\ref{rank-precision-lem:forms} at exponent $D=4$. Outside its
exceptional set choose the good orientation, counting both as an
upper bound. Let $t<T=O(n/r)$ be the maximum separated length in
the \emph{whole} span of $X$. At $t=0$ there are only copies and
the column span has density one. Otherwise take a witnessing
matrix $L$ and minor sets $I,J$. Put
\[
       U=\Span(L,e_j:j\in I\cup J)X,\qquad
       w=\lfloor r/u^2\rfloor.
\]
Let $d$ be the dimension spanned by the words in $U$ with entries
in $\{0,\pm2\}$ and support at most $w$. We have
\[
    d\le3t,\qquad Tw=o(n),\qquad T=o(w),\qquad
    T^2=o(n),\qquad rw/n\longrightarrow\infty .
\]
The last and the third inequalities use $r^2\ge nu^4$.

\begin{lemma}\label{rank-precision-lem:many}
At a total cost at most $2^{-2n}$ in square units, we may discard
cases where $s>(1+1/64)r2^d$.
\end{lemma}
\begin{proof}
By maximality each sign word outside $U$ is of the form $aX_i+v$
with $v\in U$, $X_i\notin U$ and $a\ne0$. Call an index exceptional
if such a word is possible with $a\ne\pm1$, or with $a=1$ and $v$
of support greater than $w$. Write $f$ for the number of exceptional
indices. After orienting to $a=1$ in the ordinary case, $v$ has
entries in $\{0,\pm2\}$. Affine projection thus allows at most $2^d$
ordinary types per index.

On the discarded event more than $s/65$ types remain to be
accounted for in $U$ and the $f$ exceptional classes. Assign these
types to containing classes. Taking $U$ and up to $t$ largest
exceptional classes captures at least $st/[65(t+f+1)]$ types.
Perform the construction of $C$ in Lemma~\ref{rank-precision-lem:forms} with
these indices and $I,J$ initially, using $t$ in place of $p$.
Let $l,z,H$ be as there. Thus
\[
    l\le24t,\qquad
    W(X)\le2^n(\lambda H)^b,\qquad
    \lambda=\frac{65(t+f+1)}{rt}.
\]

Fit $L$ on $r+t$ columns. There are $N=b-t$ fresh columns.
The three-set atom estimate and the appended square of order
$l+N$ in Lemma~\ref{rank-precision-lem:forms} give
\[
    \E[\mathbf1_E H^N]\le4(2l)^{N+l}2^{l^2-zN/20}
\]
given the prefix and fit. Use $H^t\le2^{lt}$. The number of bits
for positions and fitting in expectation is $O(n+t\log n)=O(n)$.
Thus the logarithm of the cost at fixed parameters is at most
\begin{equation}\label{rank-precision-eq:many}
   b\log\left(\frac{3120(t+f+1)}r\right)-zN/20+O(n).
\end{equation}
We used $2l\lambda\le3120(t+f+1)/r$ and $l^2=o(n)$.
Since $N\ge n/2$, the second term saves at
least $zn/40$ bits.

For a second bound return to independent draws without fitting.
Guess $C,z$ and replace the $z$ additional basis outputs by arbitrary
sign words, paying $zn$ bits. These and the rows indexed by
$C$ give $l$ independent draws. Keep full rank and call their span
$Y$. On the choices being counted, $U\subseteq Y$ and $H$ is the
number of signs in $Y$ counted with both orientations.

Conditionally on those draws a remaining random row $X_i$ either
lies in $Y$ or admits the exceptional representation using $Y$
with probability at most
\[
  2^{l-n}+(4n)^{l+1}2^{-n}+3^l2^{-w}\le 2^{-w/2}.
\]
For the middle term, fit $a,v$ for $a\ne0,\pm1$ on $l+1$
independent positions using the input and output signs there.
The two possible input signs cannot both work at a single position,
so the fit determines the entire row. For the last term project
the shift onto $l$ positions. Each shift prescribes the input on
its support. The displayed bound uses $l=o(w)$ and $l\log n=o(n)$.

At least $(f-|C|)_+$ remaining rows must pass this test.
We gain $2^{r-(f-|C|)_+w/2}$ conditionally, even with weight
$H^b$. Appending $n-l$ sign words and using \eqref{rank-precision-eq:small-square}
gives $\E[\mathbf1_{\rm full} H^{n-l}]\le4(2l)^n$.
Since $b\le n-l$, the power mean bound gives
\[
   \log \E[\mathbf1_{\rm full}(\lambda H)^b]
     \le b\log(2l\lambda)+O(1+l\log n).
\]
Put $x=(t+f+1)/r$. Since $tw=o(n)$, this second count costs at
most $b\log(3120x)+zn-xrw/2+O(n)$ bits. Average one copy of
this bound with forty copies of \eqref{rank-precision-eq:many}. The $z$ terms
cancel or save more, leaving at most
\[
    b\log(3120x)-xrw/82+O(n)
       \le b\log\bigl(b/(rw)\bigr)+O(n).
\]
Indeed the maximum is at $x=82b/(rw\ln2)$. Since $rw/n$ tends
to infinity, we save more than any fixed multiple of $n$.
Summing over polynomially many parameters and both orientations
proves the lemma.
\end{proof}

\subsection{Testing the deletion}
Outside Lemma~\ref{rank-precision-lem:many}, \eqref{rank-precision-eq:history} gives
\begin{equation}\label{rank-precision-eq:square-history}
       W(X)\le 2^{db+n/16}.
\end{equation}
Indeed $\binom{n-1}{r-1}\le (en/r)^r$ and
$\log(512e)/512+\log(65/64)<1/16$.
Specify $d$ independent short shifts by giving their signed positions.
This takes $O(dwu)=o(dr)$ bits when $d>0$ and none when $d=0$.
Delete their combined support, of size $v\le dw=o(n)$.
The rank drops by some $j$ with $d\le j\le v$ since the shifts
are independent in the row span. Put $N=n-v$.

\entry{A second moment on the remaining coordinates}
For a fixed specification the undeleted array has independent
signs. Choose $a=r-j$ independent projected rows in at most
$n^j$ ways. For independent random draws of these rows, let $s'$
count the sign types in their span on full rank and be zero otherwise.
Fitting an extra word on $a$ independent positions gives
\[
   \pr(s'>a)\le\binom Na 2^a(3/4)^{N-a}\le 2^{-n/3}.
\]
Indeed every form other than a signed axis uses at least two inputs.
Fixing all others allows at most three of four assignments,
by squaring and comparing the mixed coefficient. The last inequality
uses $a\le n/512$ and $v=o(n)$.

Append $2j$ rows in the span. Since $a+2j\le N$, the rank
equivalent gives
\[
      \E[\ind_{\rm full}(2s')^{2j}]
       \le 3\,2^{2j} S(a+2j,a)
       \le 3\,2^{2j} n^{4j},
\]
also immediate at $j=0$. Indeed this counts possible continuations
at full rank after division by $2^{aN}$. By Cauchy--Schwarz the
expected number of continuations by the actual $j$ remaining rows
is at most $2^{O(1+j\log n)}$, with a further factor $2^{-n/6}$
when requiring $s'>a$. Divide by $2^{jN}$ to pay for their entries.

\entry{Restoring the deleted columns}
The kernel of restriction in the coefficient space has dimension
$j$. Choose $j$ deleted columns evaluating injectively on this
kernel, possible since the full array has rank $r$. Expose these
columns. The specified values now determine the coefficients of
the $d$ shifts uniquely. Require them to be independent. On each
of the other deleted columns those values cost at least $d$ bits
by projection. Sum over all choices of the $j$ columns.

Writing $e=1$ when $s'>a$ and zero otherwise, the logarithmic
probability of the joint event, including specifications, is at most
\begin{align*}
   &-dn-(j-d)N+dj-en/6+O(1+j\log n+dwu)\\
   &\hspace{20mm}\le -dn+dr/128-(j-d)n/2-en/6+O(1).
\end{align*}
Indeed split $j=d+(j-d)$ and use $d=o(r)$, $wu=o(r)$
and $N=n-o(n)$. In view of \eqref{rank-precision-eq:square-history},
the cases $j>d$ or $e=1$ together cost at most $2^{-n/12}$
in square units, absorbing polynomial choices.

\entry{Exactly $a$ types}
In the remaining case $j=d$ and the projected types are independent.
The span of the first $i$ projected rows contains at most $i$ types.
Each oriented word there lifts to at most $2^d$ sign words in the
original span by projection on the affine kernel. Therefore
$s_i\le i2^d$ and the exact history formula gives $W(X)\le 2^{db}$.
For $d>0$ all the positive costs in the first line of the joint
bound, including the constant, are $o(dr)$ when $j=d$ and $e=0$.
Since $b=n-r$, the cost in square units is at most $2^{-127dr/128}$.
For $d=0$ the history bound itself gives $W(X)\le1$.

The projected matrix has exactly $a$ row types and rank $a$.
Its column span is the entire plane of signed copies on these
classes, by dimension. That plane has $2^a$ sign words and lies
in the column span before deletion. Hence the original column span
has density at least $2^{-d}$. Combining all cases, the fraction
in square units missed at threshold $2^{-M}$ is at most
\begin{equation}\label{rank-precision-eq:medium}
       2^{-n/16}+2\sum_{d>M}2^{-127dr/128}.
\end{equation}
The first term absorbs the exceptional estimates and polynomial
choices of $d,j$.

Finally extend rectangles to squares by signed copies as in
Lemma~\ref{rank-precision-lem:forms}. Both sign fractions are preserved, so the
loss in \eqref{rank-precision-eq:medium} is at most $e^r$. Here
$\sigma_r\le(1+u^{-4})r$. Choose
$\rho\le\min(\theta,1/512,1/(64(A+2)))$ and $M\ge4(A+2)$.
For $r\le\rho n$ this suffices for Lemma~\ref{rank-precision-lem:cover}. Use
the proportional argument above for $r\ge\rho n$, increasing $M$
as needed. The choices are independent of $n$.

\section{Density at small ranks}\label{rank-precision-s:small}
It remains to prove Lemma~\ref{rank-precision-lem:cover} when
$r\le\sqrt n(\log n)^2$. It suffices to argue along all sequences
with $r\to\infty$ in this range. Indeed, failure of uniformity
above every fixed lower cutoff would supply a sequence with both
$r$ and $n$ tending to infinity. Choose an integer
$M\ge 4(A+2)$, enlarging the earlier threshold. Write
$g=n-m$, $u=\log n$, $U=2^{r-1}$. Divide array counts by
$2^{m+n}$ in this section. The reference count becomes
\[
     F=2^{-m-n}N_r(m,n)=2^{-r}S(m,r) U^n
       =(1+o(1))\frac{r^m U^n}{2^r r!}.
\]
Indeed the fraction of maps from $m$ labels to $r$ cells that miss
a cell is at most $r\exp(-m/r)=o(1)$, since $m\ge\delta n$.

\entry{Completed tables}
In a rank factorization the rows and columns are spanning lists in
dual spaces, with every pairing a sign. Add all possible vectors on
one side and then on the other, requiring sign pairings. Neither set
can now be enlarged, and both are finite by projection. Count lines
up to sign, and call the larger and smaller sizes $a,b$. Both are
at most $U$. On each side each completed line restricts injectively
to an actual sign type on the opposite observed list, since that list
spans. These types lie in the corresponding actual span, by spanning
on their own side as well. If $b=r$, the observations on that side
comprise $r$ independent types up to repetitions, giving a signed
copy plane on the other side. Its density is one. Hence $b>r$
on the event of interest.

\entry{Small products}
For $ab\le3(r+1)U/4$ the total is $2^{-\Omega_\delta(n)}F$.
Here are the precise coding inputs from \cite{rank-precision-P1}. Each complete
table can be described up to signs and permutations with
$O(r^2u)$ bits by \cite[Appendix D.1, Encoding a complete table]{rank-precision-P1}. It contributes at most
$2(ab)^m U^g$ in our units including both placements. For
$r<n^{1/3}$ the description length is $o(n)$. For larger ranks
it is $O(nu^5)$, still paid for if $4ab<2^{r-u^6}$, since this
saves at least $mu^6$ bits against $r^m U^n$.
In every remaining case $n^{1/3}\le r\le\sqrt n\,u^2$ and the two
completed sets with both orientations have product $4ab\ge2^{r-u^6}$.
Thus \cite[Lemma G.1, Two sets of possible lines]{rank-precision-P1}
gives a direct description of the labelled array. It uses
$ru^{O(1)}$ bits and a choice for each row and column from sets
of sizes at most $2a(1+n^{-2})$ and $2b(1+n^{-2})$, in the
appropriate order. The two signs cancel the normalization.
Since $ru^{O(1)}=o(n)$, this proves the assertion. This step is
why just enumerating all complete tables would not suffice.

\entry{Large products}
We recall the structure proved in \cite[Lemma D.1, Groups of columns]{rank-precision-P1}
and used in \cite[Appendix G.2]{rank-precision-P1}. Its hypotheses here are
$a\ge b>r$ and $ab>3(r+1)U/4$.
Call the side with $a$ types rows for the moment. There are
$q$ column groups and $d=r-q\ge1$ extra signs. Each group
allows a designated subset of the $d$ signs to vary, including all
their combinations. A group with all signs varying exists. The
ordinary rows are every sign assignment to the $q$ groups,
constant on each. For each extra sign there are also rows reading
it wherever it varies and taking an arbitrary constant sign on
each remaining group. With $t$ groups restricting any signs and
$D_0=2^{q-1}$ the bounds are
\begin{equation}\label{rank-precision-eq:groups}
 q\ge 2r/3,\qquad b\le(q-t/2)2^d,\qquad
 2t<q-3,\qquad D_0\le a\le D_0+d2^t.
\end{equation}
Indeed each restricted group loses at least $2^{d-1}$ columns,
so $4b>3(q+1)2^d$ gives $2t<q-3$. The bound $q\ge2r/3$
uses the consequence $d<(q-3)/2$ for $q\ge7$ in Appendix D.2
of \cite{rank-precision-P1}. Smaller $q$ forces $d=1$ there and hence bounded rank.
The ordinary rows alone give sign fraction at least $2^{-d}$
on one side, so $d\ge M+1$ on our event. Notice the useful bound
\[
     n\log(a/D_0)\le (\log e)nd\,2^{t-q+1}=o(n/r).
\]
The logarithmic form allows $n$ to grow exponentially or faster
in $r$.

Every extra sign must be read on at least one observed row by rank.
Mark one such position for each sign, in index order. Every group
must occur on the columns, since otherwise the group indicators
and the extra signs have total rank at most $r-1$.
At fixed $d,t$ the normalized count is at most the maximum over
the allowed tables of
\begin{equation}\label{rank-precision-eq:thinmarks}
  2\binom qt 2^{dt}\,
  \frac{n^d2^{td}a^{n-d}b^m}{2^q(q-t)!}.
\end{equation}
Indeed choose the restricted groups and their varying coordinates.
A marked position has at most $2^t$ choices up to sign.
The displayed placement is at least as large as the other since
$a\ge b$. Permute the unrestricted groups and independently
reverse the columns in every group, including the varying signs
there. Adjust the ordinary sign values, the constants on exceptional
rows and the recorded orientations. These operations preserve the
array and the marks. Their action on descriptions is free since the
observed column labels detect each group and the recorded signs
detect every reversal. This gives the divisor in \eqref{rank-precision-eq:thinmarks}.

Using $D_0 2^d=U$ and $r!/(q-t)!\le r^{d+t}$, the logarithm of
\eqref{rank-precision-eq:thinmarks} relative to $F$ is at most
\begin{equation}\label{rank-precision-eq:thinloss}
 -dg-d(q-1-2t)-(\log e)m(d+t/2)/r+O((d+t)u)+o(n/r).
\end{equation}
The last large negative term comes from
$m\log((q-t/2)/r)$. Write $s=d+t$. The error including the cost
of summing the pairs is $o(sm/r)$, as $m/r\gg u$. For
$s\ge\sqrt r$ drop the second negative term. The saving
$\Omega(m/\sqrt r)$ dominates $r+n/r$ by a factor tending
to infinity since $r^{3/2}=o(n)$. For $s<\sqrt r$ we have
$q-1-2t\ge r-2\sqrt r-1$. Thus we save at least
$d(g+r/2+m/(2r))$ bits eventually. Since $g+m/r\ge n/r$,
the choice of $M$ proves the required estimate.
This finishes Lemma~\ref{rank-precision-lem:cover} and
Theorem~\ref{rank-precision-thm:precision}.

\section{What fixes the small-rank scale}\label{rank-precision-s:sharp}
The threshold loss in \eqref{rank-precision-eq:thinloss} is visible in a concrete
family. Fix $d\ge1$, take $m=n$, $r=\lfloor\sqrt n(\log n)^2\rfloor$
and $q=r-d$. In the first $n-d$ columns prescribe $q$ signed
row classes. Fill the last $d$ columns arbitrarily. Among these
prescriptions a $1-o(1)$ fraction have both of the following
properties.
\begin{itemize}
  \item The $q$ representative rows on the first block have rank
        $q$ with no further sign types in their span.
  \item After orienting each row to agree with its representative,
        all $2^d$ suffixes occur in every class.
\end{itemize}
For the first assertion use sequential projection for rank failure
and the fit on $q$ independent positions in the deletion argument.
For the second use uniform class labels conditioned on every class
occurring. The conditioning costs $1+o(1)$, and a union bound gives
failure at most $(1+o(1))q2^d\exp(-n/(q2^d))$.

Differences in a class generate all suffix directions, giving rank
$r$. The row span has sign fraction $q2^{1-q}$. In the column span
a value on class $j$ at suffix $v$ has the form $a_j+\lambda\cdot v$.
To give signs on every suffix this affine form must be constant
or a signed coordinate, by comparing coefficients of its square
on the cube. In the latter case $\lambda$ is common to the classes
and all $a_j$ vanish. Thus the column fraction is $2^{-d}+2d/2^r$.
Both fractions are below $2^{-(d-1)}$ eventually. The first block
recovers its classes and signs, so the count in units of $N_r(n,n)$
is at least
\[
   (1-o(1))\,2^{-d(q-1)}\frac{S(n,q)}{S(n,r)}
       =2^{-(d+o(1))\sigma_r}.
\]
Indeed occupancy gives, with base-two logarithms,
\[
 \log\frac{S(n,q)}{S(n,r)}
   = n\log(1-d/r)+\log\frac{r!}{q!}+o(1)
   = -(\log e)\frac{dn}{r}+O_d(\log r+n/r^2).
\]
At the chosen rank $n/r=o(r)$, so the coefficient $d$ comes
from the loss on the scale $r$. This does not fix the sharp
coefficient of $n/r$ at smaller ranks.

In particular, using threshold $2^{-(d-1)}$ cannot give an
arbitrary exponent larger than $d$ on the scale $\sigma_r$. This
is a limitation on rejecting thin sections. It gives no lower bound
on the running time of other algorithms.

\clearpage
\restoregeometry
\endgroup

%% file: parts/bounded-forms.tex
\section{Bounded supports on one side}\label{rank-precision-s:forms}

We prove a counting statement about fully specified sign matrices. Its point
is the arbitrary constant $D$ in the exponent. A bound with a single
absolute saving need not survive even a linear number of hidden entries.

For a basis $X$ of observed rows, identify a row in its span with the
linear form giving its coefficients in $X$. Call a list of $p$ forms
\emph{separated} if its $p$ by $r$ coefficient matrix has two disjoint
sets of $p$ columns, each giving an invertible minor. An \emph{axis}
is one basis coordinate. The same conventions apply to the transpose.
Use
\[
 N_t(x,y)=2^{ty+x-t}S(x,t),
\]
where $S(x,t)$ counts partitions into $t$ nonempty blocks. This is the
number of prescriptions for the full array obtained by giving a word to
each block and one relative sign per extra row. Different prescriptions
can give the same array.

\begin{lemma}[A bounded set of axes]\label{rank-precision-lem:forms}
Fix $\delta,D>0$. Suppose $m\le n$, $m-r\ge\delta n$ and
$r\ge\sqrt n(\log n)^2$. Put
\[
  \beta=\min(r,n-r),\quad
  K=\lceil 2^{20}(D+1)n/\beta\rceil,\quad T=64K,\quad B=2^{16K}.
\]
Apart from at most $2^{-Dn}N_r(m,n)$ sign matrices of rank $r$,
the following holds for all large $n$.

In one orientation take the first independent rows as a basis, in
their order of appearance. Consider \emph{all} sign words in their
span. Each form has support at most $B$ and no separated list has
length $T$. Consequently there is a set of at most $TB$ axes outside
which each form uses at most one coordinate. When $r$ is bounded
below by a positive fraction of $n$, all three bounds are constant.
\end{lemma}

\begin{proof}
All logarithms in this proof are binary. We adapt
\cite[Appendix F.1, The forms actually used]{rank-precision-P1}. We will start the estimate at
a length proportional to $n/\beta$, use the full rank count at the two smaller
squares, and scale the threshold for the number of words by the
list length. We give the argument because an error of $2^{-2n}$
in copy units would limit $D$.

\entry{Facts used in the count}
For any separated coefficient matrix $L$ of length $p$ and fresh
uniform sign column $Z$,
\begin{equation}\label{rank-precision-eq:collision}
   \pr(LZ\in\Sign^p)\le(3/4)^{p/2}\le2^{-p/5}.
\end{equation}
Indeed, condition on coordinates outside the two bases. Each of the two
difference distributions on a basis has squared Euclidean norm
$(3/8)^p$, by independence and invertibility. Cauchy--Schwarz bounds
the collision probability for the sum by $(3/8)^p$. Apply it again
on the $2^p$ target points.

For a longest separated list $L$ of length $p$ in a given family of
forms, with minors on $I,J$, put
$W=\Span(L,e_j:j\in I\cup J)$, using the rows of $L$. Every form
in that family lies in some $W+\Span(e_i)$. Subtract combinations of the list
matching the form on $I$ and on $J$, separately. If each remainder
has two or more nonzero entries off $I\cup J$, choose distinct such
entries for the two enlarged minors. Otherwise the asserted
representation follows. Thus there are at most $r2^{3p+1}$ possible
signed words once $X,L,I,J$ are fixed, by projecting each of the
spaces onto independent coordinates. Also, a form with two new
indices outside the union of all the supports of $L$ would enlarge
both minors. This proves the last assertion of the lemma.

We use \cite[Theorem 1.2]{rank-precision-P1} in two elementary ways. On a square of
order $a$ tending to infinity this theorem bounds the rank-$l$ count
for $l<a$. At $l=a$ use the trivial bound $2^{a^2}=N_a(a,a)$.
Thus uniformly in $l$ the count is at most
\begin{equation}\label{rank-precision-eq:small-square}
   4N_l(a,a)\le4\,(2l)^a2^{al}\qquad(1\le l\le a).
\end{equation}
At $a=r+p$ we can instead use $S(a,r)\le a^{2p}$ by merging pairs.
On any $a$ fixed columns of a random $r$ by $n$ sign array, keep
prefixes of full rank and fit ordered lists of $p$ forms giving signs
there. The mean number of lists, counting zero on rejected prefixes,
is at most $4(2n^2)^p$. Appending the $p$ output rows gives a square
of rank $r$ from which the list is recovered. Divide its count by
$2^{ar}$. Every full-rank sample has such a prefix for $p\le n-r$,
so we may sum over prefix positions before testing fresh columns.

\entry{Reducing to a single list}
First take $m=n$. Set $b=n-r$, $\beta=\min(r,b)$,
$P=\lfloor 2^{-32}\beta\rfloor$. Let $p$ be the longest separated
list of observed rows in the first independent basis. If this length
and its column counterpart both exceed $P$, apply
\cite[Appendix F.3, Large lists in both orientations]{rank-precision-P1}.
Its observed forms and $P$ are exactly those above. The square has
gap zero and deficiency $k=b\ge\delta n$, hence $k\ge Ln/\log n$
eventually for the fixed $L$ in Appendix F. Its rank exceeds the
required $\sqrt n(\log n)^2/2$. Adding the exceptional pivot bound
there to the final bound after reverse summation gives at most
\[
    2^{nr-\Omega(r\beta)}+2^{nr-b\sqrt r/8}.
\]
Both losses are superlinear here. In either remaining orientation
with $p\le P$, choose the $r$ basis labels and draw $X$ as an $r$ by $n$
array of independent uniform signs, retaining full rank. In units of
$N_r(n,n)$ the cost is at most $2^n$ times the expected number of
completions divided by $(2r)^b$, since $S(n,r)\ge r^b$. We may
ignore the requirement that the chosen basis be first.

Suppose $K\le p\le P$.
Mark the $p$ nonbasis rows giving $L$, and fix $I,J$.
Assign every sign word in the union of the spaces
$(W+\Span(e_i))X$ to a containing class $i$. Start $C$ with $I,J$
and the indices of the $p$ largest classes. As in
\cite[Appendix F.1, Preparing a list]{rank-precision-P1}, enlarge $C$ until the
restriction of $L$ off $C$ has rank $z$ and three disjoint independent
column sets of sizes at least $z,9z/10,9z/10$. Try three successive
maximal independent sets on the unused columns. At a failure put the
preceding sets in $C$. This adds at most twice the current rank and
decreases that rank by more than a tenth. Thus $|C|\le23p$.
Write
\[
 V=\Span(L,e_i:i\in C),\qquad l=\dim V=|C|+z\le24p,\qquad
 H=|VX\cap\Sign^n|.
\]
Since the $p$ largest classes are in $VX$, the union has size at most
$rH/p$. We guess all index sets before the tests, even when their
choice used the whole array.

\entry{Fitting on a prefix}
Use $r+p$ columns to fit $L$. On the remaining $N=b-p\ge b/2$
columns require success $E$ of its sign tests. The $N$ unmarked
nonbasis rows allow at most $(rH/p)^N$ choices. After division by
$(2r)^b$ it suffices to estimate
$\E[\mathbf1_E(H/p)^N]$ for a fixed fit, conditional on the prefix.
When $H/p\le2^{p/20}$ this part is at most
$2^{-3pN/20}$ by \eqref{rank-precision-eq:collision}.

We now give two bounds for the part with $H/p>2^{p/20}$.
One is effective when there are many directions off $C$, the
other when there are few. We will combine them without choosing
a cutoff for $z$.

A basis of $V$ consists of the axes
in $C$ and $z$ rows of $L$ independent off $C$. Its output on a fresh
column has maximum atom at most $2^{-l-z/20}$. Indeed, fixing the
coordinates on $C$ costs $|C|$ bits. Condition on the other inputs
outside the three independent sets. As in \eqref{rank-precision-eq:collision} the
sum on the first two has collision probability at most
$(3/8)^{(z+9z/10)/2}$. Its inner product with a translated reflection
of the third law is bounded by
$(3/8)^{19z/40}2^{-9z/20}\le 2^{-11z/10}$.

Select $l$ pivot columns for the basis outputs on the prefix. On
these and the fresh columns append $N$ arbitrary words of $VX$
giving signs everywhere. The resulting square of order $l+N$
and rank $l$ records the fresh basis outputs and the coefficients of
all appended words. In particular there are $H^N$ choices for each
successful output array. Multiplying \eqref{rank-precision-eq:small-square} by the
maximum atom for all $N$ columns gives
\[
 \E[\mathbf1_E(H/p)^N]
 \le 4\,2^{l^2-zN/20}(2l)^{N+l}/p^N .
\]
Here $(2l)^{N+l}/p^N\le48^n p^l$ since $N+l\le n$.

\entry{Counting by replacement}
For the second bound start again, with
no prefix. Replace the $z$ basis outputs from $L$ by arbitrary sign
words, drawing them independently and paying $zn$ bits. Together
with the rows of $X$ on $C$ these are $l$ independent draws of length
$n$. Require full rank. Their span determines $H$. Record the $p$
marked words in this span in at most $lp$ bits by projection.
This recovers $WX$ and thus the whole candidate union given $X,I,J$.
Keep unions of size at most $rH/p$ and now count \emph{all} $b$
nonbasis rows. By appending $n-l$ arbitrary sign words in the span,
\eqref{rank-precision-eq:small-square} gives
$\E[\mathbf1_{\rm full}H^{n-l}]\le4(2l)^n$.
Since $b=(n-l)-(r-l)$, the contribution before position costs is
at most
\[
    4\,2^{zn+lp-p(r-l)/20}\,48^n p^l .
\]
At fixed $p,l,z$, apart from common costs, the two logarithmic
bounds are $-zN/20$ and $zn-p(r-l)/20$. Weight the second by
$N/(20n+N)$ and the first by the complement. This cancels the
unknown $z$ and saves
\[
     \frac{p(r-l)N}{20(20n+N)}\ge\frac{\beta p}{4000}
\]
bits, using $r-l\ge r/2$, $N\ge b/2$ and $rb\ge n\beta/2$.
The position choices in each count use at most $10n$ bits (row
and column subsets, the two minors, selected classes and $C$, and
the ranks). Together with fitting when used, and the other positive
terms including $l^2$ and $lp$ in their respective estimates, the
cost is at most
\[
  20n+576p^2+O(p\log n)\le 2^{-15}\beta p
\]
eventually by the limits on $p$. The small-$H$ estimate has still
more slack. We save at least $2^{-14}\beta p$ bits at each
$K\le p\le P$.

\entry{Short lists and transfer}
Take $p<K$. On one prefix fit the $p$ witnessing forms and, from
the entire span, either a separated list of length $T$ or one form
of support greater than $B$. Take $r$ columns plus one per fitted
form, allowing coincidences among the forms. A longer separated list
would contain one of length $T$ by restriction and taking minors.
In each remaining column the extra test has probability at most
$2^{-T/5}$ in the first case by \eqref{rank-precision-eq:collision}. In the
second it has probability at most $2/\sqrt B$ by the central binomial
bound at both signs after orienting the coefficients positively.
Both save at least $7K$ bits per column. There are at least $0.9b$
fresh columns since $K=O(n/\beta)=o(b)$.
Given the list, allow $r2^{3p+1}$ possibilities for each of the
$b$ rows, costing at most $3Kb$ bits after normalization. The
position and fitting costs are at most $8n+O(K\log n)$. This saves
at least $2Kb$ bits in total. The case $p=0$ uses $W=0$.
Summing over lengths and orientations leaves at most
$2^{-(D+4)n}N_r(n,n)$ exceptional squares.

Append $n-m$ signed copies from the first row basis of a rectangle,
with $(2r)^{n-m}$ choices. The first row basis and its span persist.
The column space is embedded by copying coordinates, preserving
the first column basis and giving a bijection on sign words with
unchanged coefficients. The extensions are disjoint between starting rectangles. The
loss on transferring the bound is at most
\[
    \frac{S(n,r)}{r^{n-m}S(m,r)}\le\frac{r^r}{r!}\le e^r.
\]
This proves the lemma.
\end{proof}